\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[letterpaper,hmargin=1in,top=1in,bottom=.96in,headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,needspace}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{cite}
\usepackage{hyperref}

\definecolor{ink}{HTML}{122F49}
\definecolor{teal}{HTML}{006564}
\definecolor{amber}{HTML}{A0430D}
\definecolor{muted}{HTML}{4D6073}
\definecolor{accent}{HTML}{006564}
\tikzset{
	every picture/.style={line width=1pt},
	semithick/.style={line width=1pt},
	thick/.style={line width=1.35pt}
}
\hypersetup{
	colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=ink,
	bookmarksdepth=2,bookmarksnumbered=true,
	pdftitle={Graph Pouring: State Transfer Between Graphs with Different Structures},
	pdfauthor={Rongchao Ma and Hongliu Zou},
	pdfkeywords={Graph pouring, state transfer, directed paths, weighted routes, state reachability, continuation, factorization, recovery}
}
\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{example}[definition]{Example}
\theoremstyle{plain}
\newtheorem{theorem}[definition]{Theorem}
\newtheorem{proposition}[definition]{Proposition}
\newtheorem{corollary}[definition]{Corollary}
\newtheorem{criterion}[definition]{Criterion}
\newtheorem{lemma}[definition]{Lemma}

\newcommand{\RR}{\mathbb R}
\newcommand{\spill}{\operatorname{spill}}
\newcommand{\ones}{\mathbf 1}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\AtBeginDocument{%
	\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
	\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}%
	\setlength{\abovedisplayshortskip}{2pt plus 1pt}%
	\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}}
\setlist[enumerate]{nosep,beginpenalty=10000,leftmargin=1.55em,labelsep=.4em,align=right}
\allowdisplaybreaks[1]
\newcommand{\shorttitle}{Graph Pouring}
\makeatletter
\def\ps@pouring{%
	\def\@oddhead{\small\hfil\textsc{\shorttitle}\hfil\llap{\thepage}}%
	\def\@evenhead{\small\rlap{\thepage}\hfil\textsc{R. Ma and H. Zou}\hfil}%
	\let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
	{-3.4ex \@plus -1ex \@minus -.2ex}{1.8ex \@plus .2ex}%
	{\normalfont\Large\sffamily\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
	{-2.8ex \@plus -.8ex \@minus -.2ex}{1.3ex \@plus .2ex}%
	{\normalfont\large\sffamily\bfseries\color{ink}}}
\makeatother

\numberwithin{equation}{section}

\title{Graph Pouring: State Transfer Between Graphs with Different Structures}

\author{Rongchao Ma \and Hongliu Zou}

\begin{document}
	\thispagestyle{empty}
	\begin{center}
		{\sffamily\bfseries\color{ink}\fontsize{23}{27}\selectfont Graph Pouring: State Transfer Between Graphs with Different Structures\par}
		\vspace{13pt}
		\begin{minipage}[t]{.46\linewidth}
			\centering\large Rongchao Ma\par\vspace{3pt}
			\small Department of Physics\\University of Alberta\\Edmonton, Alberta, Canada
		\end{minipage}\hfill
		\begin{minipage}[t]{.53\linewidth}
			\centering\large Hongliu Zou\par\vspace{3pt}
			\small School of Mechanical and Aerospace Engineering\\Nanyang Technological University\\Singapore 639798, Singapore
		    \end{minipage}\par
		\vspace{8pt}
		{\small\today\par}
	\end{center}

	\vspace{2pt}
	
	\begin{abstract}		
		We introduce graph pouring, a mathematical framework for transferring states between directed graphs with different structures. A state assigns a value to each edge. A graph pour consists of a vertex map and a linear transfer of edge states that preserves net inflows under the vertex map.
		
		For signed chains with fixed feasible vertex maps and unrestricted supports, we characterize attainable kernels, determine minimum information loss and derive sharp approximation errors for prescribed transfers. For nonnegative chains with fixed vertex maps and independent feasible support constraints, we construct in polynomial time a chain maximizing the rank of every contiguous product. Deciding whether nonnegative pours permit exact recovery is NP-complete even for prescribed vertex maps. For weighted parallel routes, we relate rank, continuation and repair to matching, constrained partition and vertex cover.
		
		We also classify transfers under boundary-preserving changes of coordinates. On a fixed graph, we characterize state reachability and study equivalence generated by nonnegative vertex-fixing pours traversed in either direction. We introduce pouring homology to describe obstructions to integral equivalence. Each edge has a support mask containing it. For rational states, equivalence under real pours is decidable in polynomial time.
		
		For integral states and pours, suppose every nonloop edge whose mask contains a directed cycle has an alternative simple directed path from its tail to its head within that mask. For sufficiently large entries of both states, equivalence reduces to lattice membership. The worst-case uniform threshold is \(\frac{1}{2}\sqrt{d}+O(1)\), where \(d\) is the rank of the rerouting relations projected onto edges lying on no directed cycle in any mask. If the number of edges is polynomial in \(d\), a threshold of \(O((d\log d)^{1/3})\) suffices.
	\end{abstract}
	
	{
		\par
	}
	
	\begingroup
	\small
	\makeatletter
	\renewcommand*\@pnumwidth{2em}
	\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.1em}}
	\renewcommand*\l@section[2]{\vskip .065em\@dottedtocline{1}{0em}{1.9em}{#1}{\textbf{#2}}}
	\makeatother
	
	\tableofcontents
	
	\endgroup

	\section{Introduction}
	\label{sec:intro}

	\subsection{Motivation and framework}
	\label{sec:motivation}

	A network may need to transfer its state to another network with a different structure.
	For example, a network reduction may combine several links into one~\cite{dorflerbullo,loukas,hashemi}.
	A single link may also be replaced by a longer route.
	In either case, a transfer that preserves net inflows can lose information about individual edge values.

	On two parallel edges, the states $(2,3)$ and $(1,4)$ give the same net inflows.
	A receiver that records only the sum cannot distinguish these states.
	In Figure~\ref{fig:opening}, both $H$ and $B$ can preserve the two values separately in a direct transfer from $A$.
	With the indicated vertex assignments, however, every nonnegative transfer from $A$ through $H$ to $B$ records only their sum.
	The obstruction arises at the second stage.
	Even if the record in $H$ determines the input, the routes in $B$ may prevent a second pour from realizing the prescribed output.

	Our framework allows the source and receiver to have different vertex sets.
	A vertex assignment may identify vertices~\cite{hellnesetril}, and the transfer may be required to preserve nonnegativity, integrality or a weighted total, or to respect prescribed support constraints.
	Section~\ref{sec:FoundationsOfGraphPouring} develops the axioms and basic properties of graph pouring.
	We study four problems:
	\begin{enumerate}
		\item \emph{Loss and recovery.}
		How much information must a pour or a chain of pours lose, and when can another pour return the original state?
		(Sections~\ref{sec:information}, \ref{sec:return} and~\ref{sec:chain})
		
		\item \emph{Continuation.}
		Once a first transfer is fixed, can a second one still produce a desired output, and with what error?
		(Sections~\ref{sec:chain}, \ref{sec:routes} and~\ref{sec:fixedroutes})
		
		\item \emph{Repair.}
		Which paths of an intermediate graph must be replaced to make an exact continuation possible?
		(Section~\ref{sec:fixedroutes})
		
		\item \emph{Equivalence.}
		Which states on one graph can be connected by a sequence of pours, each traversed in either direction?
		(Sections~\ref{sec:cuts} and~\ref{sec:homology})
	\end{enumerate}
	These problems share the same incidence equation but differ in which graphs, vertex assignments, transfers and states are prescribed.

	\subsection{Principal results}

	\paragraph{The transfer law.}
	Let $B_G$ denote the incidence matrix of a directed multigraph $G$, with sign convention head minus tail.
	A vertex assignment $p:V_A\to V_B$ induces the linear map $P\mathbf e_v=\mathbf e_{p(v)}$.
	The corresponding transfer $T$ satisfies
	\[
	B_BT=PB_A.
	\]
	For fixed $p$, any two transfers differ by a map into the cycle space of $B$. If two inputs have the same assigned boundary, their images can differ only by a circulation.

	Pouring a working copy of $x$ into a receiver holding $y$ gives
	\begin{equation}\label{eq:fill}
		\big((A,x),(B,y)\big)\longmapsto
		\big((A,x),(B,y+Tx)\big)\,.
	\end{equation}
	Pouring the original empties the source and produces the same increment $Tx$.
	The information loss is $\dim\ker T$, and its minimum over admissible transfers for a fixed feasible vertex assignment is the \textbf{spill}.
	Zero spill permits exact recovery by a linear decoder.
	Recovery by a return pour requires additional conditions (Section~\ref{sec:recovery}).

	\paragraph{Two transfers that force a merge.}
	In Figure~\ref{fig:opening}, all transfers are nonnegative and the vertex assignments preserve the displayed vertex names.
	\begin{figure}[!htb]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
			pt/.style={circle,draw=ink,fill=white,minimum size=5.9mm,inner sep=0pt,font=\small},
			route/.style={->,line width=1.15pt},tr/.style={->,draw=muted,semithick},
			gpCaption/.style={font=\small\sffamily\bfseries},every node/.style={font=\small}]
			\node[pt](a) at (.32,0){$u$};\node[pt](b) at (2.36,0){$v$};
			\draw[route,teal](a) to[bend left=46] node[above]{\bfseries 2}(b);
			\draw[route,amber](a) to[bend right=46] node[below]{\bfseries 3}(b);
			\node[gpCaption] at (1.34,1.37){Source $A$};
			\draw[tr](2.85,.28)--(4.08,1.3)--node[above]{direct pour $S$}(9.06,1.3);
			\draw[tr](2.85,-.25)--node[left,xshift=-1pt]{$T$}(3.92,-1.57);
			\node[pt](c) at (4.43,-1.62){$u$};\node[pt](d) at (7.38,-1.62){$v$};
			\node[pt](e) at (5.91,-.62){$r_1$};\node[pt](f) at (5.91,-2.62){$r_2$};
			\draw[route,teal](c)--node[above left]{2}(e);
			\draw[route,teal](e)--node[above right]{2}(d);
			\draw[route,amber](c)--node[below left]{3}(f);
			\draw[route,amber](f)--node[below right]{3}(d);
			\node[gpCaption] at (5.91,-3.35){Intermediate $H$};
			\draw[tr](7.88,-1.62)--node[above]{$U$}(9.06,-1.62);
			\foreach \shift/\colp/\colq/\amtp/\amtq in {1.3/teal/amber/2/3,-1.62/ink/muted/5/0}{
				\begin{scope}[yshift=\shift cm]
					\node[pt](bu) at (9.57,0){$u$};\node[pt](bv) at (14.91,0){$v$};
					\node[pt](br) at (11.35,0){$r_1$};\node[pt](bs) at (13.13,0){$r_2$};
					\node[pt](bz) at (12.24,1.07){$z$};
					\draw[route,\colp](bu)--node[below]{\amtp}(br);
					\draw[route,\colp](br)--node[below]{\amtp}(bs);
					\draw[route,\colp](bs)--node[below]{\amtp}(bv);
					\draw[route,\colq](bu)--node[above left]{\amtq}(bz);
					\draw[route,\colq](bz)--node[above right]{\amtq}(bv);
			\end{scope}}
			\node[gpCaption] at (12.24,3.09){Receiver $B$ directly};
			\node[gpCaption] at (12.24,-2.75){Receiver $B$ through $H$};
		\end{tikzpicture}
		\caption{Two ways to update the same initially empty receiver. Edge labels show values. Corresponding vertices have the same name. Both updates retain the source state. With these assignments, every nonnegative pour through $H$ uses only the bottom route of $B$.}
		\label{fig:opening}
	\end{figure}

	The two receiving graphs are acyclic, so each source edge is mapped to a flow supported on directed paths between its assigned endpoints. A direct transfer to $B$ can use both routes $P=(u,r_1,r_2,v)$ and $Q=(u,z,v)$. Through $H$, however, both branches must follow $P$. Writing $\chi_P,\chi_Q$ for the route indicators, we obtain
	\begin{equation}\label{eq:opening}
		Sx=x_1\chi_P+x_2\chi_Q,\qquad UTx=(x_1+x_2)\chi_P .
	\end{equation}
	Thus the direct transfer has rank two, whereas every admissible two-stage transfer has rank one.

	Give each source edge weight $1$, each edge of $P$ weight $1/3$, and each edge of $Q$ weight $1/2$. Assign weights $(1/3,2/3)$ and $(2/3,1/3)$ to the two branches of $H$, respectively. Every route has total weight one, so both transfers in Figure~\ref{fig:opening} deliver five units to $B$.
	
	If the intermediate vertices may be reassigned, changing the weights of $Q$ to $(2/3,1/3)$ gives $z$ and $r_2$ the same cumulative weight $2/3$. Mapping $r_2$ to $z$ and fixing $r_1$ then separates the two branches while preserving the weighted amount.
	
	Hence the same graphs can force or avoid a loss of rank, depending on the edge weights (Section~\ref{sec:routes}).

	\paragraph{Loss and recovery.}
	Relabel the endpoints of each edge of $A$ by $p$, retaining all edge labels. The resulting graph $p_*A$ has incidence matrix $PB_A$. For any feasible assignment, Theorem~\ref{th:lossy} characterizes all attainable signed kernels and gives the spill
	\[
	\spill_B(p)=\max\{0,\beta_{p_*A}-\beta_B\},
	\]
	where $\beta_G$ denotes the cycle dimension of $G$.
	
	Theorem~\ref{th:contract} characterizes nonnegative recovery through distinct representative edges and directed paths within the fibers of a feasible reverse assignment. For prescribed vertex maps, recovery is decidable in polynomial time when the number of source loops is bounded by a fixed constant. Otherwise, the problem is NP-complete even for a loopless receiver (Theorem~\ref{cor:fixed-recovery}).
	For partial draws, optimal recovery can depend on edge-disjoint routing even when the residual state determines the input (Theorem~\ref{th:stable-paths}).
	
	\paragraph{Continuation and factorization.}
	Fix a first pour $T:A\to H$, a target $S:A\to B$ and a compatible, feasible second vertex map. Among signed pours $U:H\to B$ over this map, the minimum error is
	\[
	\min_U\|S-UT\|_{2\to2}=\|S|_{\ker T}\|_{2\to2}.
	\]
	The same $U$ minimizes every unitarily invariant error norm (Theorem~\ref{th:fixed-error}).
	
	For signed chains with fixed feasible vertex maps, the least loss equals the largest spill from the source to any stage under the cumulative vertex assignment. One chain minimizes loss at every stage (Theorem~\ref{th:flags}). Theorems~\ref{th:gp-multistage} and~\ref{th:error} characterize exact factorization and determine the minimum uniform approximation error.
	
	For nonnegative chains with fixed vertex maps and independent feasible masks, we maximize the ranks of all contiguous products simultaneously in polynomial time (Corollary~\ref{cor:interval}). Under feasible positive amount constraints, an optimal product admits factors with at most one independent undirected cycle per column support (Corollary~\ref{cor:observed}). The maximum one-step increase in spill caused by nonnegativity equals the cycle dimension of the receiver's condensation (Theorem~\ref{th:gap}).
	
	\paragraph{Weighted routes and continuation.}
	For weighted parallel routes, Theorem~\ref{th:matching} characterizes feasibility with and without injective vertex assignments. When feasible, the maximum two-stage rank is the smaller of the number of inputs and the matching number of the route compatibility graph. Injective feasibility is NP-complete even with two internal vertices per branch (Corollary~\ref{cor:route-complexity}).
	
	Fixing the first transfer reduces exact continuation to a constrained partition problem (Theorem~\ref{th:partition}). For rational data of bit length $L$, we count continuations in $2^h\operatorname{poly}(L)$ bit operations, where $h=m-\operatorname{rank}M$ for the first route matrix $M$ with $m$ rows (Theorem~\ref{th:count}).
	
	\paragraph{Path replacement and continuation error.}
	Replacing an intermediate path by a single edge allows its load to split among destinations. For Blackwell-equivalent records with a split of maximal support, Criterion~\ref{crit:least} identifies compulsory replacements, and Proposition~\ref{prop:repair-family} determines whether they suffice. For arbitrary row counts under Blackwell equivalence, Theorem~\ref{th:repair-dp} constructs a minimum repair within the same $2^h\operatorname{poly}(L)$ bit bound as the continuation test.
	For general rational records with $b$ destinations and a budget of $r$ replacements, Theorem~\ref{th:general-budget} gives a $2^{O(h+r)}b^h\operatorname{poly}(L)$ algorithm. The factor $b^h$ is unnecessary when the replaced rows of $M$ are required to be linearly independent.
	
	By varying only intermediate edge weights, we realize any conflict graph on $s$ optional paths while keeping $T,S$ fixed and both inputs recoverable (Proposition~\ref{prop:cover-realize}). For a uniform first target column, the initial error remains $1-1/s$, while the minimum injective repair size ranges from $1$ to $s$.
	
	After the compulsory replacement, the minimum vertex-cover weight gives the remaining error, and the minimum cover size gives the number of further replacements required (Corollary~\ref{cor:repair-error}). The largest gap between this error and the required replacement fraction equals the total variation distance of the route shares from uniformity, attained by a clique with isolated vertices (Theorem~\ref{th:uniformity}, Section~\ref{sec:paired-examples}).
	
	\paragraph{Classification of transfers.}
	For a fixed vertex assignment, the cycle and connecting maps classify signed transfers up to boundary-preserving changes of edge coordinates (Theorem~\ref{th:snake}). For nonnegative rational or integral transfers, equivalence testing and graph isomorphism reduce to each other in polynomial time (Corollary~\ref{cor:arrow-complexity}).
	
	\paragraph{States on a fixed graph.}
	We consider nonnegative states and pours fixing every vertex. Over the reals, one-step reachability from $f$ to $g$ is characterized by equal boundaries, directed path-metric inequalities and $f=0\Rightarrow g=0$ (Theorem~\ref{th:stateorder}).
	
	Mutual reachability differs from equivalence generated by steps traversed in either direction. Under support masks, real equivalence is determined by support closure and a sum of cycle spaces (Theorem~\ref{th:interior}). With unrestricted masks and a forest as the underlying multigraph of the condensation, real and integral equivalence coincide on integral states. Equal boundaries suffice if the graph has a loop. Otherwise, both states must also agree on whether they are zero (Corollary~\ref{th:state-invariants}).
	
	A \emph{rigid catalyst} is a nonloop edge whose mask contains a directed cycle but no alternative simple directed path from its tail to its head. If every rigid catalyst lies on a cycle in its own mask, integral equivalence is decidable and reduces to lattice membership for sufficiently large states (Theorem~\ref{th:integral}, parts~1--3). Theorem~\ref{th:frozen} extends this criterion to rigid catalysts with invariant values.
	When the values can change, decidability still holds if the dependencies among rigid catalysts lying on no cycle of their own mask are acyclic (Theorem~\ref{th:catalyst-dag}).
	
	Without rigid catalysts, the worst-case uniform threshold is
	\[
	\vartheta(d)=\tfrac12\sqrt d+O(1),
	\]
	where $d$ is the rank of the rerouting relations projected onto edges outside all directed cycles in individual masks. Adaptive rounding gives the upper bound $\lceil\sqrt d/2\rceil+6$, and acyclic graphs with saturated lattices give the matching asymptotic lower bound. For separated inputs, we determine the exact threshold at every rank (Theorem~\ref{th:integral}, parts~4--5).
	By Theorem~\ref{th:size-bound}, any family in this class whose least uniform thresholds are $\Omega(\sqrt d)$ must have $\exp(\Omega(\sqrt d))$ edges.

	\Needspace{5\baselineskip}
	\subsection{Relation to earlier work}
	\label{sec:related}

	\paragraph{Graph maps and flows.}
	Graph rewriting changes graph structures~\cite{g51-rewrite}, while path homomorphisms map edges to walks~\cite{gp4-hajac}. Kron reduction preserves electrical responses at retained vertices~\cite{dorflerbullo}, and spectral coarsening approximates selected spectral properties~\cite{loukas}. For a survey of graph reduction, see~\cite{hashemi}.
	
	The incidence matrix records the net inflows of a network flow~\cite{kirchhoff,fordfulkerson62,g51-flows,max-flow,chenmaxflow}. Its kernel is the cycle space~\cite[Chapter~4]{biggs}. Interpreting incidence matrices as cellular boundary maps, our transfer law $B_BT=PB_A$ is the chain-map identity in degree one. For oriented representations of undirected graphs on a common vertex set with $P=I$, this is the demand-preservation condition for a flow embedding of Kelner et al.~\cite[extended version, Definition~13]{klos}, up to incidence convention. Their analysis concerns congestion. We study information preservation under transfers that may identify vertices.
	
	\paragraph{Information and observation.}
	Network tomography infers origin--destination traffic from link observations~\cite{vardi,hazelton}. In graph pouring, the transfer determines the observations and may itself be chosen. Blackwell's comparison of experiments~\cite{blackwell,rauh} concerns stochastic post-processing. For weighted routes, a stochastic map between records may have no realization by a single vertex assignment and a transfer defined on every intermediate edge. Path replacement can restore such a realization.
	
	\paragraph{Rank, approximation and recovery.}
	The signed spill formula specializes Uhlig's rank theorem for $AX=B$~\cite{uhlig}. Multistage rank and approximation also have counterparts in realization theory and Hankel-norm approximation for time-varying systems~\cite{veendewilde,dewildeveen}.
	
	Related rank problems arise in matrix products with prescribed zero patterns~\cite{pt}, network coding~\cite{ahlswede,koetter}~\cite[Lemma~2.2]{hkm} and affine column independent matrices~\cite{bhz}. Our block formulation incorporates incidence constraints and intermediate state equations. For nonnegative chains, we apply the defect form of Rado's theorem~\cite{rado,perfect} and realize the selected representatives by admissible flows.
	
	Classical singular-value approximation~\cite{v29-eckart,g51-mirsky} gives stagewise error bounds. Related rank-constrained problems appear in~\cite{gp14-friedland,gp17-lilim}. Nested boundary kernels allow simultaneous attainment of the largest lower bound in operator norm, which can fail in Frobenius norm (Section~\ref{sec:frobenius}). For continuous encoders, we use the antipodal argument from nonlinear approximation~\cite{gp14-borsuk,gp4-devore}. Recovery by a return pour also imposes incidence constraints on generalized nonnegative inverses~\cite{bermanplemmons}.
	
	\paragraph{Combinatorial methods.}
	Weighted route assignments lead to classical matching problems~\cite{beldiceanu,bessiere,hall} and, under vertex injectivity, list edge coloring~\cite{schauz,holyer}. For prescribed first transfers, we reduce a vector partition problem~\cite{onn,bentz} before applying the labeled partition algorithm of Bj\"orklund, Husfeldt and Koivisto~\cite[Theorem~3]{bhk}.
	
	\paragraph{Conflict graphs and repairs.}
	Vertex cover appears in correcting improper colorings~\cite{garnero}, online recoloring~\cite{azar}, database repair~\cite{lkr} and measuring distance to bounded-derivative properties~\cite[preprint, Lemma~2.5]{cdjs}. In graph pouring, shared internal levels create conflicts between paths. Replacing a path preserves its assigned share while allowing that share to split among destinations.
	
	\paragraph{State reachability and equivalence.}
	Our capacity test uses classical multiflow duality~\cite{iri,onaga}. For real states, generated equivalence corresponds to reachability in a reversible continuous Petri net~\cite{murata,fraca-haddad,blondin}. Short linear path schemes witness reachability in continuous vector addition systems with states~\cite{almagor}. Discrete reachability is Ackermann-complete in general~\cite{czerwinski-orlikowski} and elementary in dimension three~\cite{czerwinski3vass}. We compute the relation spaces and lattices directly from the masks, avoiding an explicit list of potentially exponentially many paths and cycles.
	
	\paragraph{Pouring homology.}
	On comparison digraphs of finite posets, pouring homology agrees in degree one with the homology of the order complex~\cite{simplicial}, reachability homology~\cite{reachability} and path homology~\cite{muranov}. The magnitude--path spectral sequence relates these directed homology theories~\cite{hepworthroff}. On the directed diamond, pouring homology differs from both reachability and path homology.
	
	For integral states, we determine when single-unit substitutions can be implemented by whole-column transfers. Our threshold estimates use circulation integrality, randomized rounding~\cite{raghavan} and Hoeffding's inequality~\cite{hoeffding}. Section~\ref{sub:root-lower} discusses earlier lattice criteria.
	
	\subsection{Guide to the paper}
	\label{sec:guide}
	
	Section~\ref{sec:FoundationsOfGraphPouring} establishes the axioms, definitions and basic properties of graph pouring.
	
	\paragraph{Transfers between graphs.}
	Sections~\ref{sec:information}--\ref{sec:chain} study information loss, recovery and factorization, with Section~\ref{sec:nonneg} marking the transition from signed to nonnegative chains. Sections~\ref{sec:routes} and~\ref{sec:fixedroutes} treat weighted routes with a freely chosen and a prescribed first transfer, respectively. For exact continuation and path replacement, see Sections~\ref{sec:prescribed-routes} and~\ref{sec:repair}. Section~\ref{sec:classification} classifies graphs and transfers.
	
	\paragraph{States on a fixed graph.}
	Sections~\ref{sec:cuts} and~\ref{sec:homology} develop state reachability, generated equivalence and pouring homology from the definitions in Section~\ref{sec:FoundationsOfGraphPouring}.
	
	Sections~\ref{sub:integral}--\ref{sub:inf} treat integral classification and infinite graphs. Sections~\ref{sub:sqrt-upper}--\ref{sub:separated} give the threshold estimates.
	
	Section~\ref{sec:end} discusses open questions. Appendix~\ref{sec:checks} presents computational checks.
	
	\Needspace{10\baselineskip}
	\section{Foundations of graph pouring}
	\label{sec:FoundationsOfGraphPouring}
	
	The receiver axioms determine both the form of the update and the boundary it must preserve. By Theorem~\ref{th:representation}, the three axioms, together with continuity at zero in the signed case, force a linear transfer $T$ satisfying
	\[
	B_BT=PB_A.
	\]
	
	We prove the independence of the axioms, derive the balance laws for both updates and examine closure under composition. Propositions~\ref{th:g51-connect} and~\ref{prop:amount-feasible} give feasibility criteria for signed, nonnegative, integral and amount-preserving pours. Lemma~\ref{lem:lattice} gives integral splittings of the incidence sequence, and Corollary~\ref{cor:pathimage} characterizes walk substitutions.
	
	Section~\ref{sec:classes} defines the admissible classes of pours and spill. Table~\ref{tab:notation} summarizes the notation.
	
	\Needspace{5\baselineskip}
	\subsection{Edge states and incidence}
	\label{sec:states}
	
	Except in Section~\ref{sub:inf}, all graphs are finite directed multigraphs with at least one vertex and labeled edges. Loops and parallel edges are allowed. Isolated vertices count as weak components.
	
	An \textbf{edge state} $x\in X_G=\RR^{E_G}$ assigns a value to each edge of $G=(V_G,E_G)$. Its boundary $B_Gx$ records the net inflow at each vertex, where the incidence matrix $B_G$ satisfies
	\[
	B_G\mathbf e_e=\mathbf e_{t(e)}-\mathbf e_{s(e)},
	\]
	with $s(e)$ and $t(e)$ denoting the tail and head of $e$. For nonnegative states, we write $X_G^+=\RR_+^{E_G}$, where $\RR_+=[0,\infty)$.
	
	The \textbf{boundary space} and \textbf{cycle space} are
	\[
	D_G=\operatorname{im} B_G,\qquad Z_G=\ker B_G.
	\]
	Throughout, the cycle space is signed. If $G$ has $c_G$ weak components, the standard incidence identities~\cite{g51-flows,g51-diestel} give
	\begin{equation}\label{eq:beta}
		\begin{aligned}
			D_G&=\left\{b\in\RR^{V_G}:\sum_{v\in W}b_v=0\text{ for every weak component }W\right\},\\
			\beta_G&=\dim Z_G=|E_G|-|V_G|+c_G.
		\end{aligned}
	\end{equation}
	
	For integral states, write $\ZZ_+=\{0,1,\ldots\}$ and
	\[
	X_G^{\ZZ}=\ZZ^{E_G},\qquad D_G^{\ZZ}=B_GX_G^{\ZZ},\qquad Z_G^{\ZZ}=Z_G\cap X_G^{\ZZ}.
	\]
	The last two groups have ranks $|V_G|-c_G$ and $\beta_G$, respectively. A subgroup of a finite-rank free abelian group is \textbf{primitive} if its quotient is torsion-free, equivalently, if it is a direct summand~\cite[Lemma~3 in the preprint]{luohp}.
	
	Unless otherwise specified, a path has no repeated vertices, a directed cycle repeats only its starting vertex at the end, and a walk may repeat vertices and edges. A loop is a directed cycle.
	
	\paragraph{Undirected graphs.}
	For signed pours without the amount constraints of Section~\ref{sec:amount}, undirected multigraphs may be oriented arbitrarily. Reversing selected edges transforms
	\[
	(B_A,B_B,T)\longmapsto(B_A\Sigma_A,B_B\Sigma_B,\Sigma_BT\Sigma_A),
	\]
	where $\Sigma_A,\Sigma_B$ are diagonal matrices with entries $\pm1$. This preserves the incidence law, integrality, rank, nullity and Euclidean errors.
	
	For nonnegative pours, orientation matters. Representing an undirected edge by two oppositely directed edges with independent values changes both the state space and the cycle dimension.
	
	\subsection{Axioms for the receiver}
	\label{sec:axioms}
	
	Fix a vertex assignment $p:V_A\to V_B$ and let $P\mathbf e_v=\mathbf e_{p(v)}$. If $B$ initially holds $y$, let $R(x,y)$ denote its state after receiving input $x$ from $A$. We impose three axioms on $R$ without assuming linearity.
	
	\begin{definition}[Nonnegative and signed graph pouring transformations]
		\label{def:pour}
		\leavevmode
		\begin{enumerate}
			\item \textbf{Nonnegative transformation.}
			A \textbf{nonnegative graph	pouring transformation} from $A$ to $B$ is a pair $(p,R)$ with $R:X_A^+\times X_B^+\to X_B^+$ satisfying, for every $x,x'\in X_A^+$ and $y,y'\in X_B^+$,
			\begin{align}
				R(x,y+y')&=R(x,y)+y', \label{eq:resident-law}\\
				R(x+x',y)&=R(x',R(x,y)),\label{eq:split-law}\\
				B_B\big(R(x,y)-y\big)&=PB_Ax.\label{eq:boundary-law}
			\end{align}
			
			\item \textbf{Signed transformation.}
			A \textbf{signed graph pouring transformation} is a pair $(p,R)$ with $R:X_A\times X_B\to X_B$ satisfying~\eqref{eq:resident-law}--\eqref{eq:boundary-law} for every $x,x'\in X_A$ and $y,y'\in X_B$, such that $x\mapsto R(x,0)$ is
			continuous at zero.
		\end{enumerate}
	\end{definition}
	
	The first law preserves existing contents additively.
	The second says	that two portions applied successively have the same effect as their sum.
	The third identifies the incoming contribution by its net effect at the assigned vertices.
	These are requirements on the receiver alone.
	They leave open whether the source remains in use.
	
	\begin{theorem}[Linear representation]
		\label{th:representation}
		In either case there is a unique real linear map $T:X_A\to X_B$ such that
		\begin{equation}\label{eq:law}
			\boxed{R(x,y)=y+Tx,\qquad B_BT=PB_A.}
		\end{equation}
		The response formula holds throughout the specified domain.
		In the nonnegative case $T$ is entrywise nonnegative.
		Conversely every such $T$ defines a response of the corresponding kind.
	\end{theorem}
	
	\begin{proof}
		Set $f(x)=R(x,0)$.
		Equation~\eqref{eq:resident-law} gives $R(x,y)=y+f(x)$.
		Equation~\eqref{eq:split-law} now gives $f(x+x')=f(x)+f(x')$ and in	particular $f(0)=0$.
		On a nonnegative ray, each component of $f(t\mathbf e_e)$ is nondecreasing, by additivity and nonnegativity.
		For nonnegative rational $t$ the value is $t f(\mathbf e_e)$.
		Bounding a real $t\ge0$ from both sides by rationals gives the same formula for all $t\ge0$.
		In the signed case additivity gives rational homogeneity and continuity at zero gives continuity everywhere, hence real homogeneity.
		Summing over the coordinates yields $f(x)=Tx$ with the uniquely determined columns $T\mathbf e_e=f(\mathbf e_e)$.
		Applying~\eqref{eq:boundary-law} to those columns gives the matrix identity.
		Direct substitution proves the converse.
	\end{proof}

	\paragraph{Signed responses without regularity.}
	For signed responses satisfying the three identities alone, the complete representation is
	\[
	R(x,y)=y+T_0x+a(x),\qquad a:X_A\longrightarrow Z_B\ \text{additive},
	\]
	where $T_0$ is any fixed linear lift satisfying $B_BT_0=PB_A$.
	One such lift is obtained by setting $T_0\mathbf e_e=f(\mathbf e_e)$ on the edge basis and extending linearly.
	For each fixed lift, $a=f-T_0$ is uniquely determined, additive and valued in $\ker B_B=Z_B$. Conversely, substitution verifies all three identities.
	For a feasible assignment, the three identities force real linearity of the increment for every signed response exactly when $X_A=0$ or $Z_B=0$.
	Otherwise, for $0\ne z\in Z_B$ and a source edge $e$, the choice $a(x)=\phi(x_e)z$ with a discontinuous additive function $\phi$ on $\RR$ obtained from a Hamel basis gives a nonlinear response.
	Local boundedness of $f$ suffices in place of continuity. If $\|f(x)\|\le C$ for $\|x\|<\delta$, then $\|f(x)\|\le C/n$ for $\|x\|<\delta/n$ by additivity, for every positive integer $n$. This gives continuity at zero and hence everywhere.
	
	We henceforth represent a pour by $(p,T)$ and call $T$ its \textbf{transfer map}.
	We also use \textbf{incidence morphism} for $(p,T)$ and \textbf{lift} of $p$ for $T$.
	Integrality and nonnegativity refer to entries of $T$.
	The assignment is part of the data.
	The matrix alone need not determine where a vertex goes.
	Unless stated otherwise the assignments are fixed.
	
	For $W\subseteq V_G$ let $\Phi_G(W,x)=\ones_W^\top B_Gx$ denote net inflow across the cut of $W$.
	Internal edges cancel.
	Consequently the incidence identity in~\eqref{eq:law} is equivalent to
	\begin{equation}\label{eq:cut}
		\Phi_B(W,R(x,y))-\Phi_B(W,y)=\Phi_A(p^{-1}W,x)
		\qquad(W\subseteq V_B).
	\end{equation}
	For the converse take singleton cuts.
	This gives a test of the structural law by observations at vertices.
	
	\paragraph{Independence of the axioms.}
	The three laws are independent even on nonnegative states.
	On one loop	at one vertex the boundary law is automatic.
	The rule $R(x,y)=e^x y$	obeys successive application but violates~\eqref{eq:resident-law}.
	The rule $R(x,y)=y+x^2$ preserves existing contents but fails \eqref{eq:split-law} at $x=x'=1$.
	
	On a single nonloop edge with identity assignment, $R(x,y)=y$ obeys both update laws but violates \eqref{eq:boundary-law}.
	Thus the boundary law is exactly what ties an additive response to the graph, through the vertex assignment.
	
	\subsection{Pouring the original or a working copy}
	\label{sec:updates}
	
	Let $z$ be the portion of the source state $x$ to be poured. For nonnegative states, $0\le z\le x$ componentwise. For signed states, $z\in X_A$ is arbitrary.
	
	By~\eqref{eq:law}, the receiver gains $Tz$ whether we pour from the original or a working copy. The two updates differ only in the resulting source state.
	\begin{equation}\label{eq:portion}
		\begin{aligned}
			\mathcal P^{\rm draw}_{p,T}(x,y;z)&=(x-z,\ y+Tz)
			&&\text{(source-depleting)},\\
			\mathcal P^{\rm keep}_{p,T}(x,y;z)&=(x,\ y+Tz)
			&&\text{(source-preserving)}.
		\end{aligned}
	\end{equation}
	For the second update, let $A'$ be a working copy of $A$ with identical edge labels. In the order $(A,A',B)$,
	\begin{equation}\label{eq:working-copy}
		(x,0,y)\ \xrightarrow{\ \text{copy }z\ }\ (x,z,y)\
		\xrightarrow{\ \text{pour all of }A'\ }\ (x,0,y+Tz).
	\end{equation}
	Only the working copy is depleted. Omitting the empty $A'$ gives the source-preserving update, which reduces to~\eqref{eq:fill} when $z=x$.
	
	As an update of $A'$, copying uses the identity transfer on $z$.
	The joint record has a different type.
	Viewed as a single edge map from $A$ to $A\sqcup A'$, the diagonal $x\mapsto(x,x)$ generally admits no vertex assignment.
	Duplicating one nonloop edge produces two positive and two negative boundary entries.
	Assigning its two endpoints can produce at most one of each.
	
	With $z=x$ the joint output in~\eqref{eq:fill} determines the initial pair by $(x,y')\mapsto(x,y'-Tx)$.
	On nonnegative states this inverse is defined on the image.
	A decoder that sees only $B$, given $y$, can distinguish $x$ and $x'$ precisely when $T(x-x')\ne0$.
	Unless stated otherwise we study this receiver alone. Section~\ref{sec:split} returns to joint observation.
	
	\subsection{Composition and the role of intermediate states}
	\label{sec:composition}
	
	Two pours $(p,T):A\to H$ and $(q,U):H\to B$ compose according to
	\begin{equation}\label{eq:composition}
		(q,U)\circ(p,T)=(q\circ p,UT),\qquad B_BUT=QPB_A,
	\end{equation}
	where $P,Q$ represent $p,q$, respectively. The identity pour is $(\mathrm{id},I)$.
	
	If $H$ initially holds $h$ and passes its entire updated state to $B$, then
	\[
	R_U(R_T(x,h),y)=y+U(h+Tx)=R_U(h,y)+UTx.
	\]
	Thus $UTx$ is precisely the contribution of the original input $x$.
	
	For example, two source-preserving updates~\eqref{eq:portion} give
	\[
	(x,0,y)\longmapsto(x,Tx,y+UTx).
	\]
	The composite~\eqref{eq:composition} omits the retained intermediate state $Tx$.
	
	Throughout a chain, each stage uses only the state passed by its predecessor. Unless otherwise specified, intermediate states are initially zero.
	
	\subsection{Gluing, masks and feasibility}
	\label{sec:masks}
	
	Given a vertex assignment $p:V_A\to V_B$, form the graph $p_*A$ on $V_B$ by relabeling the endpoints of each edge $e$ as $p(s(e))$ and $p(t(e))$, retaining its label. This operation glues vertices with the same image and may create parallel edges or loops.
	
	Since $B_{p_*A}=PB_A$, every pour admits the canonical factorization
	\begin{equation}\label{eq:glue}
		A\xrightarrow{(p,I)}p_*A\xrightarrow{(\mathrm{id},T)}B .
	\end{equation}
	The first step preserves all edge values. The second transfers them to $B$ while fixing the vertices.
	
	A \textbf{mask} $M_e$ is a spanning subgraph of $B$ restricting the support of the column $T\mathbf e_e$. Unrestricted support corresponds to $M_e=B$. We allow paths of length zero when their endpoints coincide.
	
	\begin{proposition}[Feasibility of signed, nonnegative and integral pours]
		\label{th:g51-connect}
		Fix an assignment $p$ and masks $M_e$.
		\begin{enumerate}
			\item \emph{Signed pours.}
			A signed pour exists if and only if the	assigned ends of each $e$ lie in the same weak component of $M_e$.
			Without masks this condition is $PD_A\subseteq D_B$.
			
			\item \emph{Nonnegative pours.}
			A nonnegative pour exists if and only if, for each $e$, the assigned head is reachable from the assigned tail in $M_e$.
			
			\item \emph{Integral pours.}
			Whenever the test of item~1 or item~2 succeeds, there is an integral pour in the corresponding class.
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Signed pours.}
			The column $T\mathbf e_e$ must be supported on $M_e$ and have boundary $PB_A\mathbf e_e=\mathbf e_{p(t(e))}-\mathbf e_{p(s(e))}$.
			By~\eqref{eq:beta} applied to $M_e$, such a vector exists exactly when the two assigned ends lie in one weak component of $M_e$, and a signed path between them supplies it.
			Without masks $M_e=B$ for every $e$, and the condition for all $e$ reads $PB_AX_A\subseteq D_B$, that is, $PD_A\subseteq D_B$.
			
			\item \emph{Nonnegative pours.}
			A directed path from the assigned tail to the assigned head gives a nonnegative column.
			Conversely, if the head is unreachable, the	vertices reachable from the tail in $M_e$ have no outgoing edge of $M_e$, so every nonnegative vector on $M_e$ has nonnegative net inflow into this set.
			The required net inflow on this set is $-1$, a contradiction.
			
			\item \emph{Integral pours.}
			The signed and directed paths used in items~1 and~2 have integral indicator vectors, so the resulting columns are integral.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	The same path argument describes the integral boundaries.
	
	\begin{lemma}[Integral incidence splittings and primitive transported boundaries]
		\label{lem:lattice}
		\leavevmode
		\begin{enumerate}
			\item \emph{Integral splitting.}
			For a finite directed multigraph, $D_G^{\mathbb Z}$ consists of exactly the integral vectors with sum zero on each weak component, and the incidence sequence
			\[
			0\longrightarrow Z_G^{\mathbb Z}\longrightarrow X_G^{\mathbb Z}
			\xrightarrow{B_G}D_G^{\mathbb Z}\longrightarrow0
			\]
			splits over $\mathbb Z$.
			
			\item \emph{Primitive transported boundaries.}
			For a vertex-induced $P$ with $P D_A^{\mathbb Z}\subseteq D_B^{\mathbb Z}$, $Q=P|_{D_A^{\mathbb	Z}}$ has primitive image in $D_B^{\mathbb Z}$, and $K_0^{\mathbb Z}=\ker Q$ is a direct summand of $D_A^{\mathbb Z}$.
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Integral splitting.}
			Signed paths in a spanning forest lift a basis of the integral zero-sum vectors to integral edge vectors.
			This proves the image description and gives an integral right inverse.
			
			\item \emph{Primitive transported boundaries.}
			Form the auxiliary graph on $V_B$ with one edge from $p(s(e))$ to $p(t(e))$ for every $e\in	E_A$.
			Its integral incidence image is exactly $P D_A^{\mathbb Z}$.
			By the preceding description it is primitive in $\mathbb Z^{V_B}$, hence also in $D_B^{\mathbb Z}$.
			Since the image of $Q$ is free, lift a basis to obtain a splitting $D_A^{\mathbb Z}=K_0^{\mathbb Z}\oplus L_0$, with $Q|_{L_0}$ an
			isomorphism onto the image.
			This also follows from total unimodularity of incidence matrices~\cite[Chapter~19]{gp14-schrijver}.
			All statements allow rank zero.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	A walk substitution gives an integral nonnegative column by counting traversals.
	A general nonnegative pour may split flow over routes or add circulations, including
	circulations disjoint from every such walk. This extra freedom matters in
	Figure~\ref{fig:puzzle}. Corollary~\ref{cor:pathimage} identifies exactly the columns that arise from walks.
	
	For a single edge let $s,t$ be its assigned ends and let $M$ be its mask.
	Write $\mathcal F$ for the nonnegative columns supported on $M$ with
	boundary $\mathbf e_t-\mathbf e_s$. The flow decomposition
	theorem~\cite{g51-flows} gives
	\begin{equation}\label{eq:paths}
		\mathcal F=\operatorname{conv}\{\chi_P:P\text{ joins }s\text{ to }t\text{ in }M\}
		+\operatorname{cone}\{\chi_C:C\text{ is a directed cycle in }M\}.
	\end{equation}
	Here $\chi$ denotes an edge indicator. Paths and cycles can be taken
	simple. For $s=t$ use the zero path, and for an acyclic mask use the
	cone $\{0\}$.
	
	The extreme points of $\mathcal F$ are exactly the simple path
	indicators, including the zero vector for coincident ends. Indeed, if a path indicator is a convex combination of feasible columns,
	nonnegativity makes every term of positive weight vanish off that path, and
	on the path the boundary condition fixes its values. Conversely, a column with a nonzero circulation part is the
	midpoint of its path mixture and that mixture plus twice the circulation.
	A mixture involving distinct path indicators cannot be extreme either.
	Fixing the amount can introduce new extreme points (Corollary~\ref{cor:observed}).

	\subsection{Amount at the receiver and total amount}
	\label{sec:amount}
	
	Fix positive edge weights $a\in X_A$ and $b\in X_B$. A transfer $T$ is
	\emph{amount-preserving} if the receiver gains exactly the weighted amount
	of the portion poured. Thus, for all $y,z$,
	\begin{equation}\label{eq:volume}
		b^\top(y+Tz)-b^\top y=a^\top z
		\qquad\Longleftrightarrow\qquad b^\top T=a^\top ,
	\end{equation}
	The equivalence follows by testing basis edges. Composition preserves this
	law when both stages use the same intermediate weights.
	
	The two updates in~\eqref{eq:portion} give the same gain at $B$ but differ
	in their effects on the total amount $M(x,y)=a^\top x+b^\top y$ and the
	combined boundary $D(x,y)=PB_Ax+B_By$. By~\eqref{eq:law} and~\eqref{eq:volume},
	\begin{equation}\label{eq:balances}
		\begin{array}{c|cc}
			\text{Update} & \Delta M & \Delta D\\ \hline
			\mathcal P^{\rm keep}_{p,T} & a^\top z & PB_Az\\
			\mathcal P^{\rm draw}_{p,T} & 0 & 0
		\end{array}
	\end{equation}
	For nonnegative data, pouring from the original models a transfer between
	vessels. In~\eqref{eq:working-copy}, give the working copy $A'$ the same
	weights as $A$. Copying adds $a^\top z$ to the total, which the subsequent
	pour conserves.
	
	For an example with existing contents, transfer two parallel edges along
	the paths $u\to r\to v$ and $u\to s\to v$. In path order the increment is
	$(x_1,x_1,x_2,x_2)^\top$. With $a=(1,1)^\top$ and $b=\tfrac12\ones$ the
	map preserves amount. For $x=(2,3)^\top$ and $y=(1,0,0,1)^\top$ the
	receiver holds $(3,2,3,4)^\top$, of amount six. Figure~\ref{fig:fill}
	shows the source-preserving application.
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,pt/.style={circle,draw,fill=white,minimum size=5mm,inner sep=0pt},ed/.style={->,semithick},every node/.style={font=\small}]
			\foreach \off/\xa/\xb/\ya/\yb/\yc/\yd/\tagg in {0/2/3/1/0/0/1/Before,8.55/2/3/3/2/3/4/After}{
				\begin{scope}[xshift=\off cm]
					\node[pt] (u) at (0,0) {$u$}; \node[pt] (v) at (1.8,0) {$v$};
					\draw[ed] (u) to[bend left=41] node[above]{$\xa$} (v);
					\draw[ed] (u) to[bend right=41] node[below]{$\xb$} (v);
					\node[pt] (x) at (2.75,0) {$u$};\node[pt] (z) at (5.55,0) {$v$};
					\node[pt] (r) at (4.15,1.0) {$r$};\node[pt] (s) at (4.15,-1.0) {$s$};
					\draw[ed,accent] (x)--node[above left]{$\ya$}(r);
					\draw[ed,accent] (r)--node[above right]{$\yb$}(z);
					\draw[ed,accent] (x)--node[below left]{$\yc$}(s);
					\draw[ed,accent] (s)--node[below right]{$\yd$}(z);
					\node at (.9,-1.64) {$A$};\node at (4.15,-1.64) {$B$};
					\node at (2.75,1.65) {\textit{\tagg}};
			\end{scope}}
			\draw[->,thick] (6.12,0)--node[above] {pour} (7.98,0);
		\end{tikzpicture}
		\caption{Pouring a working copy into a nonempty receiver. The amount in
			$A$ stays at five and the amount in $B$ rises from one to six. Pouring the
			original would empty $A$ and give $B$ the same four edge values.}
		\label{fig:fill}
	\end{figure}
	
	\begin{proposition}[Feasible amounts]\label{prop:volume}
		Consider a nonnegative column with assigned ends joined by a directed path in its
		mask. Give each allowed edge $f$ length $b_f$. If the mask contains a directed
		cycle, the possible column amounts form $[d_{\min},\infty)$, where $d_{\min}$ is
		the shortest path length. Otherwise they form $[d_{\min},d_{\max}]$, using the
		longest path length as well. For coincident ends the trivial path has length zero.
		In particular, with unit weights on both graphs and distinct assigned ends,
		an amount-preserving column can have positive entries only on direct edges with those ends.
	\end{proposition}
	
	\begin{proof}
		By~\eqref{eq:paths}, a positive-length cycle can add any nonnegative amount. In an
		acyclic mask mixing shortest and longest paths realizes the whole interval.
		With distinct ends each path uses at least one edge. Unit total permits only
		one-edge paths and no extra circulation.
	\end{proof}
	
	In particular an unrestricted change of route and conservation of the unweighted
	sum can conflict. In what follows the basic law is~\eqref{eq:law}. We explicitly
	identify the results that also apply with~\eqref{eq:volume}.
	
	\begin{proposition}[Nonnegative and signed feasibility under an amount law]\label{prop:amount-feasible}
		Fix an assignment $p$, masks $M_e$ and positive weights $a,b$. For each
		source edge $e$ let $s,t$ be its assigned ends, let $B_{M_e}$ retain the
		incidence columns of the edges of $M_e$, and let $b^{M_e}$ be the
		restriction of $b$ to these edges. The columns of an amount-preserving
		pour can be chosen independently, and the following hold.
		\begin{enumerate}
			\item \emph{Nonnegative pours.} A nonnegative amount-preserving pour
			exists if and only if, for every $e$, the vertex $t$ is reachable from
			$s$ in $M_e$ and $a_e$ lies in the set of feasible amounts of
			Proposition~\ref{prop:volume}.
			
			\item \emph{Signed pours.} A signed amount-preserving pour exists if and
			only if, for every $e$, the vertices $s,t$ lie in one weak component of
			$M_e$ and either $b^{M_e}\notin\operatorname{im}B_{M_e}^\top$, or
			$b^{M_e}=B_{M_e}^\top\phi$ and $a_e=\phi_t-\phi_s$.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		The incidence law, the masks and the amount law $b^\top T=a^\top$
		each impose separate conditions on the columns, so the columns are
		independent and both items reduce to a single column $e$.
		\begin{enumerate}
			\item \emph{Nonnegative pours.} By Proposition~\ref{th:g51-connect}, item~2, a nonnegative column
			exists exactly when $t$ is reachable from $s$ in $M_e$, and by
			Proposition~\ref{prop:volume} its possible amounts form the stated set.
			
			\item \emph{Signed pours.} The signed columns with the required boundary and support are
			$v+z$, where $v$ is a fixed signed path in $M_e$ from $s$ to $t$, which
			exists by Proposition~\ref{th:g51-connect}, item~1, and $z$ ranges over
			$\ker B_{M_e}$. If $b^{M_e}$ is not orthogonal to $\ker B_{M_e}$, then
			$b^\top(v+z)$ takes every real value. Otherwise
			$b^{M_e}\in(\ker B_{M_e})^\perp=\operatorname{im}B_{M_e}^\top$, and
			$b^\top(v+z)=\phi^\top B_{M_e}v=\phi_t-\phi_s$ for every $z$.\qedhere
		\end{enumerate}
	\end{proof}
	
	When the weights are differences of a potential, the second alternative
	forces the assigned ends to keep their potential difference. This is the
	mechanism behind level preservation for weighted routes
	in~\eqref{eq:levels}.
	
	\subsection{Closure under composition}\label{sec:closure}
	
	To treat a chain of admissible pours as a single admissible pour, the
	restrictions must be \emph{closed under composition}. Writing $\mathcal P(A,B)$
	for the admissible pours from $A$ to $B$, this means
	\[
	(p,T)\in\mathcal P(A,H),\quad(q,U)\in\mathcal P(H,B)
	\quad\Longrightarrow\quad(q\circ p,UT)\in\mathcal P(A,B).
	\]
	With identities included, these pours form a category by the associativity
	of~\eqref{eq:composition}.
	
	Signed and nonnegative pours are each closed under composition. Integrality,
	injectivity of vertex assignments and preservation of fixed graph weights
	also survive composition. Indeed, for consistent intermediate weights,
	\[
	c^\top U=b^\top,\qquad b^\top T=a^\top
	\quad\Longrightarrow\quad c^\top UT=a^\top.
	\]
	
	Arbitrary masks may prevent closure. Let $L_{AB}(e)$ denote the allowed
	output edges for $e$. A sufficient condition for closure is
	\[
	\bigcup_{g\in L_{AH}(e)}L_{HB}(g)\subseteq L_{AB}(e),
	\]
	since every nonzero entry of $UT$ requires at least one pair of allowed entries.
	On three one-loop graphs allow the two identity matrices at the adjacent
	steps and forbid the sole entry at the endpoints. One can still study
	that prescribed chain, but composition no longer stays in the family.
	
	For a fixed first transfer $T$, the attainable products $UT$ form a
	closed set under the following real linear constraints on $U$.
	For fixed graphs and a fixed second assignment, the incidence equations,
	masks, weak sign inequalities and linear amount laws define a polyhedron.
	The image of this polyhedron under the linear map $U\mapsto UT$ is
	again polyhedral by elimination of the entries of $U$~\cite{gp14-schrijver}.
	Taking the finite union over allowed second assignments preserves
	closedness. Thus, for fixed $T$, zero distance to the attainable products
	implies attainment.
	
	Closedness can fail when both transfers vary. Take identity assignments
	on two vertices $u,v$ and impose nonnegativity without an amount law.
	Let $A$ have one edge $u\to v$, let $H$ have two such edges $h_1,h_2$,
	and let $B$ have two such edges $b_1,b_2$ and a loop $c$ at $u$.
	Allow both edges of $H$ at the first stage. In the second stage use
	the masks $\{b_1\}$ for $h_1$ and $\{b_2,c\}$ for $h_2$.
	In the displayed edge orders the incidence equations give precisely
	\[
	T_x=\begin{pmatrix}1-x\\x\end{pmatrix},\qquad
	U_y=\begin{pmatrix}1&0\\0&1\\0&y\end{pmatrix},\qquad
	U_yT_x=\begin{pmatrix}1-x\\x\\xy\end{pmatrix}
	\qquad(0\le x\le1,\ y\ge0).
	\]
	Taking $x=1/n$ and $y=n$ gives products converging to $(1,0,1)^\top$.
	A zero second coordinate forces $x=0$ and hence $xy=0$, so no
	admissible pair attains the limit.

	\subsection{Circulations and walk substitutions}\label{sec:puzzle}
	
	A circulation can store information without changing net inflows, even on
	edges inaccessible to a walk between the assigned endpoints.
	Corollary~\ref{cor:pathimage} characterizes when a single walk realizes
	a nonnegative integral column.
	
	In Figure~\ref{fig:puzzle}, let $A$ have two parallel edges from $u$ to $v$.
	We impose only the incidence law, fixing $u,v$ throughout and $w$ from $H$
	to $B$. With edge orders $(uv,wv,ww)$ and $(uv,uw,wv)$, where $uv$ denotes
	$u\to v$, consider the direct transfers
	\begin{equation}\label{eq:puzzle}
		T x=(x_1+x_2,0,x_2)^\top,\qquad Sx=(x_1,x_2,x_2)^\top .
	\end{equation}
	Both are injective and nonnegative. They retain $x_2$ separately through the
	loop at $w$ in $H$ and the route through $w$ in $B$, respectively.
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,pt/.style={circle,draw=ink,fill=white,minimum size=6mm,inner sep=0pt},e/.style={->,line width=1.05pt},every node/.style={font=\small}]
			\node[pt] (au) at (0,0) {$u$};\node[pt] (av) at (2.55,0) {$v$};
			\draw[e] (au) to[bend left=37] node[above]{$x_1$} (av);
			\draw[e,accent] (au) to[bend right=37] node[below]{$x_2$} (av);
			\node at (1.25,-1.22) {Source $A$};
			\draw[->,thick] (3.22,0)--node[above]{$T$}(4.62,0);
			\begin{scope}[xshift=5.32cm]
				\node[pt] (mu) at (0,0) {$u$};\node[pt] (mv) at (2.55,0) {$v$};\node[pt] (mw) at (1.28,1.46) {$w$};
				\draw[e] (mu)--node[below]{$x_1+x_2$}(mv);
				\draw[e] (mw)--node[right]{$0$}(mv);
				\draw[e,accent] (mw) to[out=145,in=35,looseness=6] node[above]{$x_2$}(mw);
				\node at (1.28,-1.22){Intermediate $H$};
			\end{scope}
			\draw[->,thick] (8.54,0)--node[above]{$U$}(9.94,0);
			\begin{scope}[xshift=10.65cm]
				\node[pt] (bu) at (0,0) {$u$};\node[pt] (bv) at (2.55,0) {$v$};\node[pt] (bw) at (1.28,1.46) {$w$};
				\draw[e] (bu)--(bv);\draw[e,accent] (bu)--(bw);\draw[e,accent] (bw)--(bv);
				\node at (1.28,-1.22){Receiver $B$};
			\end{scope}
		\end{tikzpicture}
		\caption{A direct pour from $A$ into either $H$ or $B$ can retain both input values.
			A signed second pour $U$ from $H$ to $B$ can preserve both values, but a nonnegative one cannot. The loop at $w$ is
			inaccessible to a walk from $u$ to $v$ in $H$.}
		\label{fig:puzzle}
	\end{figure}
	
	For the signed transfer in Figure~\ref{fig:puzzle}, send $uv$ and $wv$ to the corresponding edges
	and send the loop to
	$-\mathbf e_{uv}+\mathbf e_{uw}+\mathbf e_{wv}$. This vector has zero boundary and
	$UT=S$. No nonnegative product can retain both values, even if both maps
	may be redesigned. Each source edge must have a first-stage column of the form
	$(1,0,a)^\top$ with $a\ge0$. Every nonnegative second map must kill the loop because
	$B$ is acyclic. The two columns of the product therefore coincide. Their common
	boundary is nonzero, so every product has rank one. All three graphs have cycle
	dimension one.
	
	\paragraph{Realization by a single walk.}
	A path homomorphism assigns a directed walk to each source edge,
	with endpoints prescribed by the vertex map. Its edge matrix counts
	traversals, including repetitions. In~\eqref{eq:paths}, an integral
	nonnegative column decomposes into one path and a sum of directed
	cycles with integer multiplicities. Indeed, subtract a simple path
	from its positive support when the endpoints differ, then peel off
	unit cycles from the remaining integral circulation.
	
	\begin{corollary}[Recognition of walk substitutions]\label{cor:pathimage}
		A nonnegative integral incidence morphism $(p,T)$ is induced by a path homomorphism if and only if, in
		each column, the support of $T\mathbf e_e$ together with the assigned endpoints is weakly connected. A
		zero column is allowed exactly for coincident endpoints.
	\end{corollary}
	
	\begin{proof}
		The edges traversed by a walk, together with its endpoints, form a weakly connected subgraph. Conversely
		replace each edge by the number of directed copies specified by the column. Its imbalance is exactly
		final minus initial. The directed Euler-trail criterion~\cite{bang-jensen-gutin} gives a trail using
		every copy. For distinct endpoints add an edge from final to initial, find an Euler circuit and cut at
		the added edge. For coincident endpoints take the circuit starting at that endpoint, or the trivial path
		for a zero column. Projecting copies to their original edges gives the required walk. Make the choices
		independently by column.
	\end{proof}
	
	The second column of $T$ in Figure~\ref{fig:puzzle} has disconnected support. It preserves the boundary by storing
	a separate circulation. Corollary~\ref{cor:pathimage} explains why this column cannot arise from a
	walk.
	
	\begin{proposition}[Form, existence and integrality of head--tail morphisms]\label{prop:headtail}
		Let $S_G,H_G:X_G\to \RR^{V_G}$ send each basis edge to its tail and head, respectively, so $B_G=H_G-S_G$.
		\begin{enumerate}
			\item \emph{Form.} For a vertex assignment $p$, a nonnegative map satisfying $S_BT=PS_A$ and $H_BT=PH_A$ is exactly
			a column-stochastic map whose column at $e$ is supported on destination edges from $p(s(e))$ to
			$p(t(e))$.
			\item \emph{Existence.} Such a map exists if and only if every prescribed ordered edge class is nonempty, including when the two endpoints coincide.
			\item \emph{Integral maps.} The integral nonnegative maps in this class are precisely linearizations of edge-to-edge graph homomorphisms over $p$, including a choice of image for each labeled edge.
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}\leavevmode
		\begin{enumerate}
			\item \emph{Form.} Nonnegativity and the two one-hot marginal constraints force all column mass to have the
			prescribed tail and head and force its total to be one. Conversely these conditions imply the
			marginal constraints.
			\item \emph{Existence.} The prescribed column support admits a probability vector exactly when it is nonempty, including for loops.
			\item \emph{Integral maps.} Integral nonnegative entries with sum one give a single edge choice. Composition preserves both
			identities, and their difference is the incidence equation. In particular, loops can no longer be
			transferred between distinct assigned vertices.\qedhere
		\end{enumerate}
	\end{proof}
	
	\subsection{Classes of pours, spill and notation}
	\label{sec:classes}
	
	Restricting the admissible pours can increase the minimum information loss,
	which we call \emph{spill}.
	
	\begin{definition}[Classes of pours]
		\label{def:classes}
		A \textbf{class of pours} from $A$ to $B$ consists of the pairs $(p,T)$
		satisfying the incidence law~\eqref{eq:law}, subject to four independent choices.
		\begin{enumerate}
			\item \emph{Coefficients.}
			The entries of $T$ are real, nonnegative, integral, or nonnegative and integral.
			
			\item \emph{Supports.}
			Each column $T\mathbf e_e$ is supported in a prescribed mask $M_e$ (Section~\ref{sec:masks}).
			
			\item \emph{Amount.}
			$b^\top T=a^\top$ for fixed positive weights $a,b$ (Section~\ref{sec:amount}).
			
			\item \emph{Assignments.}
			The assignment $p$ is prescribed or may be chosen, possibly subject to injectivity.
		\end{enumerate}
		Unless stated otherwise, pours are signed, with unrestricted supports,
		no amount law and a prescribed assignment.
	\end{definition}
	
	\begin{definition}[Spill]
		\label{def:spill}
		For a class $\mathcal P$ and a feasible assignment $p$, the \textbf{spill}
		of $B$ at $p$ is $\min\{\dim\ker T:(p,T)\in\mathcal P(A,B)\}$.
		We write $\spill_B(p)$ for signed pours and $\spill_B^+(p)$ for nonnegative pours, both without masks or amount laws.
	\end{definition}
	
	For a chain we minimize the nullity of the product over all admissible factors (Sections~\ref{sec:prefix} and~\ref{sec:block}).
	
	\begin{table}[htbp]
		\centering
		\caption{Basic notation and where it is defined.}\label{tab:notation}
		\small
		\renewcommand{\arraystretch}{1.12}
		\begin{tabular}{@{}p{.27\linewidth}p{.47\linewidth}p{.19\linewidth}@{}}
			\toprule
			Symbol & Meaning & Defined in\\
			\midrule
			$V_G,E_G,s,t$ & vertices, edges, tail and head & Section~\ref{sec:states}\\
			$X_G,X_G^+,X_G^{\ZZ}$ & real, nonnegative and integral edge states & Section~\ref{sec:states}\\
			$B_G,D_G,Z_G,\beta_G$ & incidence matrix, boundaries, cycle space, cycle dimension & \eqref{eq:beta}\\
			$R(x,y)$ & response of a receiver & Definition~\ref{def:pour}\\
			$(p,T)$, $P$ & pour, transfer map, assignment matrix & \eqref{eq:law}\\
			$\mathcal P^{\rm draw},\mathcal P^{\rm keep}$ & source-depleting and source-preserving updates & \eqref{eq:portion}\\
			$p_*A$ & glued source on $V_B$ & \eqref{eq:glue}\\
			$M_e$, $\mathcal F$ & mask and feasible nonnegative columns & \eqref{eq:paths}\\
			$a,b$ & edge weights of an amount law & \eqref{eq:volume}\\
			$\mathcal P(A,B)$ & admissible class & Definition~\ref{def:classes}\\
			$\spill_B(p)$, $\spill_B^+(p)$ & least signed and nonnegative loss & Definition~\ref{def:spill}\\
			$K=\ker(PB_A)$ & cycle space of the glued source & Section~\ref{sec:kernel}\\
			$t$, $s$ & observed record and desired task & \eqref{eq:fiber}\\
			$\mathcal A_G$ & boundary-fixed automorphisms & Definition~\ref{def:arrow-equivalence}\\
			continuation $(q,U)$ & second pour with $q\circ p=r$, $UT=S$ & Definition~\ref{def:continue}\\
			$Q_i,K_i,U_i$ & boundary maps, their kernels, prefix products & Section~\ref{sec:prefix}\\
			$\Lambda(F)$, $\Gamma$ & internal levels and route compatibility graph & \eqref{eq:matching}\\
			$h$, $d_M$ & codimension of the image and kernel dimension of a first route matrix $M$ & \eqref{eq:two-defects}\\
			$\delta,\varepsilon_{\rm det}$ & one-sided Le Cam deficiency and deterministic error & \eqref{eq:compare-errors}\\
			$\mathcal M,\sim_{\mathcal M},\Lambda_{\mathcal M},W_{\mathcal M}$ & masks, generated equivalence, relation lattice and real span & Definition~\ref{def:homology}\\
			$d$, $\vartheta(d)$ & projected rank and uniform integral threshold & Section~\ref{sub:rigid}\\
			\bottomrule
		\end{tabular}
	\end{table}

	\clearpage
	\section{Information loss and observation}
	\label{sec:information}
	
	The kernel of a transfer records exactly which input differences are lost. For a fixed feasible assignment $p$, Theorem~\ref{th:lossy} characterizes all attainable kernels of unrestricted signed pours and gives the spill
	\[
	\spill_B(p)=(\beta_{p_*A}-\beta_B)_+.
	\]
	
	We compare records by recoverable tasks and further pours
	(Proposition~\ref{prop:profile} and Lemma~\ref{lem:comparison}) and
	derive optimal recovery errors for linear observables
	(Corollary~\ref{cor:observable}).
	
	We minimize signed spill over assignments (Theorem~\ref{th:best}) and
	prove that deciding whether any assignment meets a given loss bound is
	NP-complete for both signed and nonnegative pours
	(Theorems~\ref{th:npc} and~\ref{th:tree}). We also determine the minimum
	number of intermediate edges (Proposition~\ref{prop:core}) and extend the
	loss formula to unknown backgrounds and partially depleted sources
	(Theorem~\ref{th:resident} and Corollary~\ref{cor:joint}).
	
	\subsection{A record, an observer and a task}\label{sec:fiber}
	
	For an input $x\in\mathcal X$, an observer receives a record $t(x)$ and
	seeks to recover $s(x)$. Typically, $t(x)=Tx$. A known resident state
	can be subtracted, while an unknown one changes the record.
	
	We say that $t$ \emph{preserves the distinctions required by $s$} if
	\begin{equation}\label{eq:fiber}
		t(x)=t(x')\quad\Longrightarrow\quad s(x)=s(x').
	\end{equation}
	This condition is necessary and sufficient for a decoder $D$ satisfying
	$Dt=s$, since $D(t(x))=s(x)$ is then well defined. For metric outputs,
	the triangle inequality bounds the worst-case decoding error below by
	half the diameter of the desired outputs on each fiber. Both statements
	hold for arbitrary maps $t,s$.
	
	Recovering the full input requires injectivity. Recovering its total amount
	is weaker. In Figure~\ref{fig:opening}, the two-stage pour preserves the
	sum but loses the individual values. For linear $T,S$, condition~\eqref{eq:fiber}
	becomes
	\[
	\ker T\subseteq\ker S.
	\]
	This remains true on the full nonnegative orthant, since every vector is
	the difference of two nonnegative vectors.
	
	\subsection{Comparison by the tasks still available}\label{sec:profile}
	
	Requiring the decoder to be an admissible pour restricts the tasks that can be recovered from a record.
	
	Let $\mathcal P$ be a class containing identities and closed under
	composition (Section~\ref{sec:closure}). Lower-case Greek letters denote
	complete pours, including their vertex assignments. For $\tau=(p,T):A\to H$,
	the tasks still attainable at $B$ form the set
	\[
	\mathcal C_B(\tau)=\{\,\upsilon\circ\tau:\upsilon\in\mathcal P(H,B)\,\}
	\subseteq\mathcal P(A,B).
	\]
	We call $\tau$ \emph{universal for continuation} if
	\[
	\mathcal C_B(\tau)=\mathcal P(A,B)\qquad\text{for every }B.
	\]
	
	\begin{proposition}[Comparison, universality and mutual simulation]\label{prop:profile}
		Let $\tau:A\to H$ and $\tau':A\to H'$ belong to the same class.
		\begin{enumerate}
			\item \emph{Comparison.} $\mathcal C_B(\tau')\subseteq\mathcal C_B(\tau)$
			for every $B$ if and only if $\tau'=\nu\circ\tau$ for some allowed
			$\nu:H\to H'$.
			\item \emph{Universality.} $\tau$ is universal if and only if it has an
			allowed left inverse.
			\item \emph{Mutual simulation.} $\mathcal C_B(\tau)=\mathcal C_B(\tau')$
			for every $B$ if and only if each of $\tau,\tau'$ is obtained from the
			other by an allowed further pour.
		\end{enumerate}
	\end{proposition}

	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Comparison.} If the inclusion holds, take $B=H'$. Then
			$\tau'=\mathrm{id}_{H'}\circ\tau'\in\mathcal C_{H'}(\tau')\subseteq
			\mathcal C_{H'}(\tau)$, so $\tau'=\nu\circ\tau$ for an allowed $\nu$.
			Conversely, if $\tau'=\nu\circ\tau$, then
			$\upsilon\circ\tau'=(\upsilon\circ\nu)\circ\tau$ for every allowed
			$\upsilon$, and $\upsilon\circ\nu$ is allowed by closure under
			composition.
			\item \emph{Universality.} Since identities are allowed, $\mathcal C_B(\mathrm{id}_A)=
			\mathcal P(A,B)$. Universality is therefore the inclusion of item~1 with
			$\tau'=\mathrm{id}_A$, that is, $\mathrm{id}_A=\nu\circ\tau$.
			\item \emph{Mutual simulation.} Apply item~1 in both directions.\qedhere
		\end{enumerate}
	\end{proof}
	
	This order by factorization is related to comparison of
	channels by post-processing~\cite{blackwell,rauh}. Because the comparison ranges over all tasks, including the source
	identity, universality requires a left inverse. A smaller family of tasks
	need not. In particular, an injective edge map alone need not be
	universal. On two parallel edges with identity vertex assignment the map
	\[
	T=\begin{pmatrix}1&1/2\\0&1/2\end{pmatrix}
	\quad\text{preserves unit weights, but}\quad
	T^{-1}=\begin{pmatrix}1&-1\\0&2\end{pmatrix}.
	\]
	Its only linear left inverse has a negative entry. An unrestricted linear decoder
	can recover all inputs, yet a nonnegative return is impossible.
	
	\subsection{Comparison by a further pour}
	
	Until we turn to directed recovery, we assume signed pours without masks
	or amount constraints unless stated otherwise.
	
	For a compatible and feasible vertex assignment, the kernel criterion of
	Section~\ref{sec:fiber} also determines whether a further pour can produce
	$Sx$ from $Tx$.
	
	\begin{lemma}[Comparison]\label{lem:comparison}
		Let $(p,T):A\to B$ and $(r,S):A\to C$ be pours. Fix $q:V_B\to V_C$ with
		$qp=r$ and $QD_B\subseteq D_C$. There exists a signed pour $(q,U)$ with $UT=S$
		if and only if $\ker T\subseteq\ker S$.
	\end{lemma}
	\begin{proof}
		The inclusion is necessary. Conversely, $U_0(Tx)=Sx$ is well defined on
		$\operatorname{im} T$, and
		$B_CU_0(Tx)=QPB_Ax=QB_BTx$. Feasibility supplies a reference lift $U_*$ over $q$.
		The difference $U_0-U_*$ on $\operatorname{im}T$ takes values in $Z_C$. Extend
		it linearly to $X_B$ with values in $Z_C$ and add the extension to $U_*$.
	\end{proof}
	
	In particular, two pours into the same graph over the same assignment simulate
	one another by further signed pours fixing all target vertices exactly when their
	kernels coincide. In Figure~\ref{fig:opening}, however, an injective direct transfer
	to $H$ and the direct transfer $S$ to $B$ have identical kernels, yet
	no nonnegative transfer over the displayed assignment implements $S$ on that image.
	
	\subsection{Attainable kernels and the least loss}\label{sec:kernel}
	
	Fix a feasible assignment $p$ and let $K=\ker(PB_A)=Z_{p_*A}$. By the
	incidence law, every transfer maps $K$ into $Z_B$, and only vectors in
	$K$ can be lost.
	
	Since $B_A$ maps $K$ onto $\ker(P|_{D_A})$ with kernel $Z_A$,
	\begin{equation}\label{eq:origins}
		\dim K=\beta_A+\dim\ker(P|_{D_A}).
	\end{equation}
	Thus, lossless recovery requires the cycle space of $B$ to accommodate
	both the original cycles of $A$ and the boundary differences erased by $p$.
	
	\begin{theorem}[Attainable kernels, signed spill and edges to add]\label{th:lossy}
		Fix a feasible assignment $p$ and allow unrestricted supports.
		\begin{enumerate}
			\item \emph{Attainable kernels.} A subspace $L\le X_A$ is the kernel of
			a signed pour over $p$ exactly when
			\begin{equation}\label{eq:kernel}
				L\subseteq K,\qquad \dim(K/L)\le\beta_B .
			\end{equation}
			\item \emph{Signed spill.} Writing $a_+=\max(a,0)$,
			\begin{equation}\label{eq:spill}
				\boxed{\spill_B(p)=\min_{B_BT=PB_A}\dim\ker T=(\beta_{p_*A}-\beta_B)_+} .
			\end{equation}
			\item \emph{Edges to add.} $\spill_B(p)$ is the fewest edges that must
			be added to $B$ on its present vertices, loops allowed, to permit an
			injective signed pour over $p$.
		\end{enumerate}
	\end{theorem}
	\begin{proof}\leavevmode
		\begin{enumerate}
			\item \emph{Attainable kernels.} Every lift maps $K$ into $Z_B$, and any input killed by the lift
			belongs to $K$. This proves necessity. For sufficiency, choose
			$J:K\to Z_B$ with kernel $L$ and a complement $H$ of $K$ in $X_A$. Let
			$R_B:D_B\to X_B$ be a right inverse of $B_B$. Set
			\[
			T(k+h)=Jk+R_BPB_Ah,\qquad k\in K,\ h\in H.
			\]
			The boundary identity holds. Applying $B_B$ to a zero output first
			forces $h=0$, then $k\in L$.
			\item \emph{Signed spill.} By item~1 the least kernel dimension is $(\dim K-\beta_B)_+$, and
			$\dim K=\beta_{p_*A}$ since $K=Z_{p_*A}$.
			\item \emph{Edges to add.} Adding edges leaves $K$ unchanged and keeps $p$ feasible. Each
			added edge raises $\beta_B$ by at most one, so by item~2 at least
			$\spill_B(p)$ edges are needed. Adding $\spill_B(p)$ loops raises
			$\beta_B$ by exactly that number, and item~2 then gives zero
			spill.\qedhere
		\end{enumerate}
	\end{proof}
	
	\paragraph{What the free cycle coordinates can store.}
	Every signed lift has the form $R_BPB_A+N$ for an arbitrary linear
	map $N:X_A\to Z_B$, since two lifts differ by a map into $Z_B$.
	Any prescribed map $Z_A\to Z_B$ extends to such an $N$. Thus one
	can preserve all source cycles exactly when $\beta_A\le\beta_B$,
	even if the full edge state cannot be recovered. In contrast, choosing
	$R_B$ with image orthogonal to $Z_B$ and setting $N=0$ minimizes
	$\|Tx\|_2$ for each $x$ by orthogonality. Equivalently, for the Moore--Penrose inverse,
	$T_{\min}=B_B^\dagger PB_A$. This formula gives $K\subseteq\ker T_{\min}$,
	and applying $B_B$ gives the reverse inclusion.
	
	If $L$ in~\eqref{eq:kernel} has a rational basis, the lift with kernel
	$L$ can be chosen integral. Indeed, split the edge lattice along
	$K\cap X_A^{\ZZ}$ and embed
	$(K\cap X_A^{\ZZ})/(L\cap X_A^{\ZZ})$ in $Z_B^{\ZZ}$.
	The quotient is free of rank $\dim(K/L)$, and a spanning forest gives
	an integral $R_B$. These choices implement the preceding construction
	on lattices, as detailed for chains in Section~\ref{sec:integral}.
	
	\paragraph{A larger source poured into a triangle.}
	In Figure~\ref{fig:lossy} take the source edges $12,23,34,41,13$,
	a directed target triangle $12,23,31$,
	and send $4$ to $1$ while fixing the other vertices. Then $\dim K=3$ and
	$\beta_B=1$. The transfer
	\[
	Tx=(x_1+x_5,x_2+x_5,x_3)^\top
	\]
	attains spill two. Its kernel is spanned by $\mathbf e_4$ and
	$\mathbf e_5-\mathbf e_1-\mathbf e_2$. One lost distinction is the value on the
	edge whose ends coincide after gluing. The other is the difference between
	a direct edge and its two-edge replacement.
	
	\begin{figure}[!htb]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
			pt/.style={circle,draw=ink,fill=white,inner sep=1pt,minimum size=5.5mm},
			ar/.style={->,semithick,draw=ink},hi/.style={->,thick,draw=accent},every node/.style={font=\small}]
			\foreach \a/\x/\y in {1/0/0,2/2/0,3/2/2,4/0/2}{\node[pt] (a\a) at (\x,\y) {$\a$};}
			\draw[ar] (a1)--node[below]{$x_1$}(a2);
			\draw[ar] (a2)--node[right]{$x_2$}(a3);
			\draw[ar] (a3)--node[above]{$x_3$}(a4);
			\draw[hi] (a4)--node[left]{$x_4$}(a1);
			\draw[hi] (a1)--node[above left=-2pt]{$x_5$}(a3);
			\draw[hi] (3.05,1.2)--node[above]{glue}(4.45,1.2);
			\foreach \a/\x/\y in {1/5.7/0,2/7.7/0,3/7.7/2}{\node[pt] (g\a) at (\x,\y) {$\a$};}
			\draw[ar] (g1)--node[below]{$x_1$}(g2);
			\draw[ar] (g2)--node[right]{$x_2$}(g3);
			\draw[ar] (g3) to[bend right=41] node[above left=-2pt]{$x_3$}(g1);
			\draw[hi] (g1)--node[below right=-2pt]{$x_5$}(g3);
			\draw[hi] (g1.145) .. controls +(-1,.65) and +(-1,-.65) .. node[left]{$x_4$}(g1.215);
			\draw[hi] (8.7,1.2)--node[above]{reroute}(10.4,1.2);
			\foreach \a/\x/\y in {1/10.8/0,2/12.9/0,3/12.9/2}{\node[pt] (b\a) at (\x,\y) {$\a$};}
			\draw[ar] (b1)--node[below]{$x_1+x_5$}(b2);
			\draw[ar] (b2)--node[right]{$x_2+x_5$}(b3);
			\draw[ar] (b3)--node[above left=-2pt]{$x_3$}(b1);
			\node at (1,-.96) {$A\quad(\beta_A=2)$};
			\node at (6.7,-.96) {$p_*A\quad(\beta_{p_*A}=3)$};
			\node at (11.85,-.96) {$B\quad(\beta_B=1)$};
		\end{tikzpicture}
		\caption{Gluing keeps all five edge values and turns $41$ into a loop.
			The displayed transfer drops the loop and sends the diagonal along $12,23$.
			The boundary has rank two. Of the three cycle dimensions of $p_*A$, the
			triangle can retain only one. The minimum loss is fixed, but its kernel
			depends on the transfer.}
		\label{fig:lossy}
	\end{figure}
	
	\subsection{Recovering observables and comparing optimal choices}
	
	Two pours with the same minimum loss may preserve different observables.
	
	For a fixed transfer $T$, a linear observable $M:X_A\to\RR^d$ admits a
	linear decoder $D:X_B\to\RR^d$ satisfying $DT=M$ exactly when
	$\ker T\subseteq\ker M$ (Section~\ref{sec:fiber}). When both $T$ and $D$
	can be chosen, Corollary~\ref{cor:observable} characterizes exact recovery
	and gives the minimum approximation errors.
	
	\begin{corollary}[Observable recovery]\label{cor:observable}
		Fix $p$ with $PD_A\subseteq D_B$ and put $K=\ker(PB_A)$.
		Let $T$ range over all signed lifts of $p$ without masks or amount laws.
		Some such $T$ and linear decoder $D$ satisfy $DT=M$ exactly when
		$\operatorname{rank}(M|_K)\le\beta_B$. More generally, for Euclidean norms,
		\[
		\min_{T,D}\|M-DT\|_{2\to2}=\sigma_{\beta_B+1}(M|_K),\qquad
		\min_{T,D}\|M-DT\|_F^2=\sum_{j>\beta_B}\sigma_j(M|_K)^2,
		\]
		where singular values are ordered decreasingly and padded by zeros.
	\end{corollary}
	\begin{proof}
		On $K$ every $DT$ has rank at most $\beta_B$. Restriction cannot
		increase either norm, so both lower bounds follow from
		singular-value approximation~\cite{v29-eckart,g51-mirsky}. Take $L$ spanned by
		the right singular vectors of the restriction after the first $\beta_B$, using
		a full orthonormal basis of $K$. Theorem~\ref{th:lossy} realizes this kernel.
		Then $M(I-\Pi_L)$ factors through $T$, where $\Pi_L$ is the orthogonal projection
		onto $L$. The error map $M\Pi_L$ has exactly the discarded singular
		values, padded by zeros. This gives both minima with the same pair.
	\end{proof}
	
	\paragraph{Equal spill can leave incompatible records.}
	Pour three parallel edges $u\to v$ into one such edge and a loop.
	The outputs $(x_1+x_2+x_3,x_1)$ and $(x_1+x_2+x_3,x_2)$ both minimize loss.
	Their kernel lines differ, so neither output determines the other. More generally,
	when $0<\beta_B<\dim K$, every $(\dim K-\beta_B)$-dimensional subspace of $K$
	can be the kernel of an optimal pour. No single signed pour into $B$ over $p$ can simulate all these optima,
	since the intersection of these subspaces is zero and zero spill is impossible.
	
	\subsection{Choosing the vertex assignment}\label{sec:choice}
	
	Given explicit graphs $A,B$, we now minimize information loss over both
	the vertex assignment $p$ and the transfer $T$, without masks or amount laws.
	
	Since $\beta_{p_*A}=|E_A|-\operatorname{rank}(PB_A)$, Theorem~\ref{th:lossy}
	shows that any feasible assignment maximizing $\operatorname{rank}(PB_A)$
	minimizes signed spill.
	
	\Needspace{5\baselineskip}
	\begin{theorem}[Least spill over all assignments]\label{th:best}
		Let $V_A,V_B\ne\varnothing$. Let $A_1,\ldots,A_k$ and $B_1,\ldots,B_l$ be the weak components, with
		$r_i=|V_{A_i}|-1$ and $s_j=|V_{B_j}|-1$. Put
		\[
		\rho(A,B)=\max_{\varphi:\{1,\ldots,k\}\to\{1,\ldots,l\}}\ \sum_{j=1}^{l}\min\Bigl\{s_j,\sum_{\varphi(i)=j}r_i\Bigr\}.
		\]
		Then the least spill over all feasible assignments is
		\[
		\min_p\spill_B(p)=\max\{0,\ |E_A|-\beta_B-\rho(A,B)\}.
		\]
		If $A$ and $B$ are weakly connected, this equals
		\[
		\begin{cases}
			\max\{0,\ |E_A|-|E_B|\}, & |V_A|\ge|V_B|,\\
			\max\{0,\ \beta_A-\beta_B\}, & |V_A|\le|V_B|.
		\end{cases}
		\]
	\end{theorem}
	\begin{proof}
		A feasible $p$ induces a map $\varphi$ of components. The part of $p_*A$ inside $B_j$ has rank at most $s_j$.
		Its rank is also at most $\sum_{\varphi(i)=j}r_i$, since gluing cannot raise the rank of any $A_i$. Hence
		$\operatorname{rank}(PB_A)\le\rho(A,B)$.
		
		Conversely fix $\varphi$. A component $B_j$ with no assigned source component contributes
		zero. Otherwise let $m=\min\{s_j,\sum_{\varphi(i)=j}r_i\}$. Choose integers
		$0\le m_i\le r_i$ summing to $m$ over $\varphi(i)=j$. Choose a common vertex $b$ of $B_j$ and
		pairwise disjoint sets $X_i\subseteq V_{B_j}\setminus\{b\}$ of sizes $m_i$, possible since
		$m\le s_j$. Map $V_{A_i}$ onto $\{b\}\cup X_i$. Each image is connected and all contain $b$.
		Their union has $m+1$ vertices and rank $m$. Summing over $j$ attains the proposed value for
		$\varphi$, and maximizing gives the formula.
		
		In the connected case $\rho(A,B)=\min\{|V_B|-1,|V_A|-1\}$. If $|V_A|\ge|V_B|$, then
		$\beta_B+|V_B|-1=|E_B|$. If $|V_A|\le|V_B|$, then $|E_A|-|V_A|+1=\beta_A$.
	\end{proof}
	
	\begin{theorem}[Hardness of the best signed assignment]\label{th:npc}
		Given explicit graphs $A$, $B$ and an integer $k\ge0$, deciding whether some feasible $p$ satisfies
		$\spill_B(p)\le k$ is NP-complete. This remains true for $k=0$ and disjoint unions of directed paths.
	\end{theorem}
	\begin{proof}
		To verify an assignment, check that the assigned ends of every source edge
		lie in a common weak component of $B$, then compute $\beta_{p_*A}$ and
		$\beta_B$ by counting components. For
		hardness use \textsc{3-Partition}~\cite[Theorem~4.4 and Problem~SP15]{gp4-gj}, which is NP-complete in the strong sense. An
		instance consists of positive integers $a_1,\ldots,a_{3m}$ with sum $mN$ and $N/4<a_i<N/2$. We ask for a
		partition into $m$ classes, each of sum $N$. The bounds force three elements in each class. Let $A$ be the
		disjoint union of directed paths with $a_i$ edges, and $B$ the disjoint union of $m$ directed paths with $N$
		edges. The numbers are bounded by a polynomial in $m$ on a class of instances for which the problem stays
		NP-complete, so the graphs have polynomial size. Here $\beta_B=0$ and $|E_A|=mN$. By Theorem~\ref{th:best},
		zero spill is possible if and only if $\rho(A,B)=mN$. Since the $r_i=a_i$ and the $s_j=N$ both have total
		$mN$, this holds if and only if some $\varphi$ gives every $j$ the sum exactly $N$.
	\end{proof}
	
	\paragraph{Approximating the rank and the spill.}
	The objective for $\rho(A,B)$ is maximum budgeted allocation
	\cite{budgeted} with every recipient valuing item $i$ at $r_i$
	and recipient $j$ having budget $s_j$. If all budgets are equal
	to $s>0$, schedule the positive lengths $r_i$ on $l$ identical machines,
	starting at time zero without idle time between jobs. The work
	completed by time $s$, including the part of a job crossing $s$,
	is precisely the allocation value. Conversely, removing idle time
	cannot decrease early work. The approximation scheme of Gy\"orgyi
	and Kis~\cite[preprint, Theorem~3 and Corollary~2]{earlywork}, with no binding limit
	on the number of jobs per machine, gives for each fixed $0<\varepsilon<1$
	a polynomial-time allocation of value at least $(1-\varepsilon)\rho(A,B)$.
	Zero lengths can be assigned arbitrarily. For $s=0$ the optimum is zero.
	
	Realize the allocation by Theorem~\ref{th:best}. If $\widehat\rho$
	is the resulting rank, $\widehat S$ the signed spill of this assignment
	and $S_*$ the least signed spill, the positive-part formula gives
	\[
	0\le\widehat S-S_*\le \rho(A,B)-\widehat\rho\le\varepsilon\rho(A,B).
	\]
	A polynomial-time finite-factor approximation for spill valid also
	at zero would decide the NP-complete zero-spill problem, even for
	equal budgets, by Theorem~\ref{th:npc} and its reduction.
	
	\paragraph{Forest receivers.}
	Let $A$ be nonempty and weakly connected, and let the underlying
	undirected multigraph of $B$ be a forest. For every feasible pour,
	signed or nonnegative,
	\begin{equation}\label{eq:forest-receiver}
		\ker T=\ker(PB_A),\qquad
		\dim\ker T=\beta_A+|V_A|-|p(V_A)|.
	\end{equation}
	Indeed, $B_B$ is injective and $B_BT=PB_A$. The glued graph is
	connected on $p(V_A)$, so $\operatorname{rank}(PB_A)=|p(V_A)|-1$.
	Subtract from $|E_A|$ to obtain the formula. When both graphs are out-trees, $T$ is
	therefore injective exactly when $p$ is. An injective $p$ is feasible
	for a nonnegative pour precisely when every child maps to a proper
	descendant of its parent's image. Compare weakly injective embeddings
	of tree patterns with descendant edges~\cite[Section~4.1]{michaliszyn}.
	Here the trees are unlabeled, and the following reduction makes
	them equal in size.
	
	\begin{theorem}[Hardness of nonnegative assignment on trees]\label{th:tree}
		Given explicit graphs $A,B$ and an integer $k\ge0$, deciding whether some $p$ admits a nonnegative pour with kernel of dimension at most $k$ is NP-complete. This remains true for $k=0$ and weakly
		connected out-trees $A,B$ with equal numbers of edges, for which the least signed spill is zero.
	\end{theorem}
	\begin{proof}
		Proposition~\ref{th:g51-connect} checks feasibility and Theorem~\ref{th:rado} verifies the loss bound for a given $p$ in polynomial time. For hardness take an instance of
		\textsc{3-Partition} as in Theorem~\ref{th:npc}, with $m\ge2$. Let $A$ consist of directed paths with $a_i$
		edges that leave a common root, and let $B$ consist of $m$ directed paths, called branches, with $N$ edges
		that leave a common root. Both graphs have $mN$ edges and $mN+1$ vertices, so the least signed spill is zero by
		Theorem~\ref{th:best}. By~\eqref{eq:forest-receiver}, an injective
		nonnegative transfer exists exactly when a feasible bijection of vertices does.
		
		Such a bijection sends root to root, since the image of the source
		root reaches every vertex. After the first step, each source arm
		stays in one branch, at strictly increasing depths. Each branch
		has $N$ nonroot vertices, all used exactly once, so the lengths
		of the arms assigned to it sum to $N$.
		
		Conversely, given such a partition, map the roots together and divide
		the nonroot vertices of each branch into consecutive blocks of the
		assigned lengths. Map each arm's nonroot vertices to its block in
		increasing depth. Every edge maps to a nonempty directed path, so
		the bijection is feasible. Paths for different arms may overlap.
	\end{proof}
	
	\subsection{Irreducibility with respect to intermediate edges}\label{sec:core}
	
	A factorization of $(p,T):A\to B$ through $K$ is \emph{edge-minimal} if it minimizes $|E_K|$ over all factorizations of the same pair in the prescribed class, with $K$ free to vary.
	
	\begin{proposition}[Smallest signed realization]\label{prop:core}
		Allow all finite directed multigraphs and signed pours without masks or
		amount laws. The minimum of $|E_K|$ is $\operatorname{rank}T$. One can
		choose the first stage surjective on vertices and states, and the second
		injective on vertices and states.
	\end{proposition}
	\begin{proof}
		Put $W=\operatorname{im}T$, $r=\dim W$ and $s=\dim B_BW$. The inequality
		$|E_K|\ge r$ follows from the rank of a product. On the vertex set $p(V_A)$
		draw the edges of $A$ with their endpoints relabeled by $p$. Select a
		spanning forest in the underlying undirected graph, keeping its edge
		orientations. Its incidence columns form a basis of
		$\operatorname{im}(PB_A)=B_BW$ in the coordinates of $B$.
		Add $r-s$ loops at any vertex to obtain $K$. Write $a$ for the assignment
		onto $V_K$, $j$ for inclusion, and $P_a,P_j$ for their matrices.
		
		For each forest edge take a lift of its boundary in $W$ under $B_B$.
		For the loop columns take a basis of $W\cap Z_B$. These vectors form a
		basis of $W$, as is seen by taking boundaries of a dependence first.
		They define an isomorphism $J:X_K\to W$ with $B_BJ=P_jB_K$.
		Set $E=J^{-1}T$ using the inverse on $W$. Then $JE=T$, and canceling
		$P_j$ in $P_jB_KE=B_BT=P_jP_aB_A$ gives the first incidence law.
		The construction also covers $r=0$.
	\end{proof}
	
	The intermediate space represents $X_A/\ker T$ for this one composite.
	The minimum depends on the class of pours. On four parallel edges with
	identity assignment consider the nonnegative matrix
	\[
	T=\tfrac12\begin{pmatrix}
		1&1&0&0\\0&1&1&0\\0&0&1&1\\1&0&0&1
	\end{pmatrix}.
	\]
	It has rank three by the alternating column relation and a triangular
	minor. Every nonnegative rank-one summand has rectangular support inside
	the positive entries. Each such rectangle contains at most two entries,
	so covering eight requires at least four summands~\cite{fiorini}.
	A nonnegative factorization through $m$ edges gives $m$ rank-one or zero
	summands. Factoring through the identity attains four.
	
	\subsection{A receiver that already holds a state}\label{sec:resident}
	
	Suppose the initial state in~\eqref{eq:fill} is $y=y_0+r$, where $y_0$ and
	the subspace $R\le X_B$ are known, but $r\in R$ is unknown. Subtracting
	$y_0$ leaves $Tx+r$.
	
	Two inputs $x,x'$ can produce the same observation exactly when
	$T(x-x')\in R$. Thus the information available about $x$ is precisely
	$\pi_R Tx$, where $\pi_R:X_B\to X_B/R$ is the quotient map.
	
	\begin{theorem}[Loss in the presence of an unknown background]\label{th:resident}
		Fix $p$ with $PD_A\subseteq D_B$ and a subspace $R\le X_B$.
		Let $T$ range over all signed lifts of $p$ without masks or amount laws. Put
		\[
		K_R=\{x:PB_Ax\in B_BR\},\qquad b_R=\beta_B-\dim(Z_B\cap R).
		\]
		The attainable kernels of $\pi_R T$ are exactly the subspaces $L\le K_R$ with
		$\dim(K_R/L)\le b_R$. In particular,
		\begin{equation}\label{eq:resident}
			\min_T\dim\ker(\pi_R T)=(\dim K_R-b_R)_+ .
		\end{equation}
	\end{theorem}
	\begin{proof}
		The induced boundary $\overline B:X_B/R\to D_B/(B_BR)$ sends $[z]$ to $[B_Bz]$.
		Its kernel $(Z_B+R)/R$ has dimension $b_R$. Since $PD_A\subseteq D_B$,
		the map $x\mapsto PB_Ax+B_BR$ takes values in $D_B/(B_BR)$ and has
		kernel $K_R$. Applying the argument of Theorem~\ref{th:lossy} to these
		two maps gives exactly the stated kernels for lifts into the quotient.
		It remains to realize each quotient lift $\overline T$ by a genuine pour.
		By Proposition~\ref{th:g51-connect}, choose a signed lift $T_*$ of $p$.
		The difference $\overline T-\pi_R T_*$
		takes values in $(Z_B+R)/R$. Lift this difference linearly through the surjection
		$Z_B\to (Z_B+R)/R$ and add the result to $T_*$. The added map has zero boundary.
	\end{proof}
	
	An unknown circulation in the receiver reduces the available cycle dimension.
	For instance, if the loop value in $H$ in Figure~\ref{fig:puzzle} was unknown
	before the pour, take $R=Z_H$. Then $b_R=0$, and the least loss increases from
	zero to one. When $R=X_B$ every increment is ambiguous and the loss is $|E_A|$.
	Thus knowing only the final mixture can be insufficient even for an injective $T$.
	
	\subsection{Residual states and partial depletion}\label{sec:split}
	
	Draw a fixed fraction $\lambda_e\in[0,1]$ from each source edge and put
	$\Lambda=\operatorname{diag}(\lambda_e)$. An observer with access to both
	graphs sees
	\begin{equation}\label{eq:split-fill}
		S_\Lambda(x,y)=\big((I-\Lambda)x,\ y+T\Lambda x\big).
	\end{equation}
	The residual state determines $x_e$ whenever $\lambda_e<1$. Thus any
	ambiguity in $x$ lies in $J=\ker(I-\Lambda)$, the subspace supported
	on fully depleted edges.
	
	We work over the reals. Boundary compatibility requires only a linear map
	on imbalances, which need not arise from a vertex assignment.
	
	\begin{proposition}[Residual observation and boundary compatibility]\label{prop:split}
		Let $(p,T):A\to B$ be a pour and write
		$\mathcal B=\operatorname{diag}(B_A,B_B)$.
		\begin{enumerate}
			\item \emph{Residual observation.} On $X_A\times(y_0+R)$, the
			differences invisible in the two outputs of $S_\Lambda$ are exactly
			\begin{equation}\label{eq:joint}
				\ker(S_\Lambda|_{X_A\oplus R})
				=\{(u,-Tu):u\in J\cap\ker(\pi_R T)\}.
			\end{equation}
			\item \emph{Boundary compatibility.} There is a linear map $L$ on the
			vertex space of $A\sqcup B$ with $\mathcal B S_\Lambda=L\mathcal B$ if
			and only if $\Lambda Z_A\subseteq Z_A$. Equivalently, the fractions are
			constant on each simple cycle of the underlying undirected multigraph
			of $A$, including cycles formed by two parallel edges.
		\end{enumerate}
	\end{proposition}
	\begin{proof}\leavevmode
		\begin{enumerate}
			\item \emph{Residual observation.} An invisible difference $(u,r)$ satisfies $(I-\Lambda)u=0$ and
			$r=-T\Lambda u=-Tu\in R$. These conditions are also sufficient.
			\item \emph{Boundary compatibility.} Apply the boundary identity to $(u,0)$ with $u\in Z_A$. Its first
			component gives $B_A\Lambda u=0$. Conversely, invariance of $Z_A$
			makes $C(B_Ax)=B_A\Lambda x$ well defined on $D_A$. Extend $C$ linearly
			to the vertex space of $A$. Then $B_BT=PB_A$ gives
			\[
			L=\begin{pmatrix}I-C&0\\ PC&I\end{pmatrix},
			\qquad \mathcal B S_\Lambda=L\mathcal B .
			\]
			For a signed simple cycle in the underlying multigraph, the
			circulation space supported on its edges is one-dimensional.
			Thus invariance forces all its edges to have the same fraction.
			Conversely these cycles span $Z_A$, so this condition suffices.
			Loops and bridges impose no restriction on other fractions.
			Compare the stabilizer description in~\cite[preprint, Proposition~2.11]{randri}
			and the circuits of the graphic matroid~\cite[Chapter~39]{schrijver}.\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{corollary}[Least loss with a residual source and one transfer for all fractions]\label{cor:joint}
		Fix a feasible assignment $p$ and a background space $y_0+R$. Allow
		all signed lifts of $p$, without masks or amount constraints.
		\begin{enumerate}
			\item \emph{Least loss with a residual source.} The smallest dimension
			of the source ambiguity under joint observation is
			\begin{equation}\label{eq:joint-min}
				\min_T\dim\big(J\cap\ker(\pi_R T)\big)
				=\big(\dim(J\cap K_R)-b_R\big)_+ .
			\end{equation}
			\item \emph{One transfer for all fractions.} For this $p$ and $R$, a
			single integral signed transfer attains the minimum~\eqref{eq:joint-min}
			simultaneously for \emph{every} choice of the fractions.
		\end{enumerate}
	\end{corollary}

	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Least loss with a residual source.} Let $E_1=\{e:\lambda_e=1\}$, so $J$ is the coordinate subspace on
			$E_1$. Define $H_R x=PB_Ax+B_BR$ in $D_B/(B_BR)$ and put
			$r(E_1)=\operatorname{rank}(H_R|_J)$. Then $\ker H_R=K_R$.
			Write every signed lift as $T_*+CW$, where $T_*$ is an integral lift
			from Proposition~\ref{th:g51-connect}, the columns of $C$ are signed
			fundamental cycles giving a basis of $Z_B$, and $W$ is free.
			In fixed bases the restriction $(\pi_R T)|_J$ is $M+DX$ with
			$M=(\pi_R T_*)|_J$, $D=\pi_R C$ and $X$ the free columns of $W$
			indexed by $E_1$. The maximal-rank identity of Tian and Cheng
			\cite[Theorem~2.4, (2.9)]{tiancheng} gives
			\begin{equation}\label{eq:higgs}
				\max_X\operatorname{rank}(M+DX)
				=\min\{|E_1|,\operatorname{rank}[\,M\ D\,]\}
				=\min\{|E_1|,r(E_1)+b_R\}.
			\end{equation}
			Indeed, the induced boundary $\overline B$ of Theorem~\ref{th:resident} has kernel $\operatorname{im}D$ and sends the columns of $M$ to those of $H_R|_J$. Rank--nullity on $\operatorname{im}[\,M\ D\,]$ gives the second equality. To attain the bound, leave $M$ unchanged on a complement of $\ker(H_R|_J)$ and use $DX$ to prescribe any maximal-rank map from the kernel to $\operatorname{im}D$. The two resulting images intersect trivially. Subtraction from $|E_1|$ gives~\eqref{eq:joint-min}.
			
			\item \emph{One transfer for all fractions.} There are only finitely many possible sets $E_1$. For each choose
			a minor of the maximum attainable order in item~1 whose determinant is
			nonzero for some $W$, taking the constant $1$ at rank zero. Their
			product is a nonzero polynomial in the entries of $W$. It cannot vanish
			on the entire integer grid, by induction on the number of variables or
			by~\cite[Theorem~1.2]{alon}. One integer evaluation therefore realizes
			all these ranks simultaneously, and $T_*+CW$ is then
			integral.\qedhere
		\end{enumerate}
	\end{proof}
	
	\paragraph{The rank function and its realization.}
	Equation~\eqref{eq:higgs} is the rank function of the Higgs lift of
	the column matroid of $H_R$ toward the free matroid on $E_A$, of index
	$\min\{b_R,|E_A|-r(E_A)\}$~\cite[eq.~(2) in the preprint]{bonin}.
	With a known background, $R=0$ and $H_R=PB_A$. If $p_*A[E_1]$ denotes
	the glued source with only the fully depleted edges retained, the
	least joint loss becomes
	\[
	(\beta_{p_*A[E_1]}-\beta_B)_+ .
	\]
	Pouring a working copy leaves every original coordinate visible, just as in the case $J=0$. A complete draw gives
	$E_1=E_A$ and recovers the receiver-only bound~\eqref{eq:resident}.
	
	\Needspace{7\baselineskip}
	\subsection{Stability near complete depletion}\label{sec:stability}
	
	With the initial receiver state known, subtract it from~\eqref{eq:split-fill}.
	For a source with at least one edge, the squared minimum singular value of the resulting observation in Euclidean norms is
	\[
	s_\Lambda(T)=\min_{\|x\|_2=1}
	\bigl(\|(I-\Lambda)x\|_2^2+\|T\Lambda x\|_2^2\bigr).
	\]
	When $s_\Lambda(T)>0$, the inverse on the range has norm $1/\sqrt{s_\Lambda(T)}$.
	Thus exact recovery can become unstable even before it fails.
	
	\begin{proposition}[The two routes in Figure~\ref{fig:opening}]\label{prop:stable-opening}
		Use the assignments of~\eqref{eq:opening} and the original weights $1/3$ on $P$ and $1/2$ on $Q$.
		For $\Lambda=\operatorname{diag}(1,\lambda)$, $0\le\lambda\le1$, the maximum over direct nonnegative amount-preserving transfers is
		\[
		\max_S s_\Lambda(S)=\min\{2,(1-\lambda)^2+3\lambda^2\}.
		\]
		Sending the first edge along $Q$ and the second along $P$ attains it.
		Through $H$ we have $s_\Lambda(UT)\sim(1-\lambda)^2/2$ as $\lambda\uparrow1$.
	\end{proposition}
	\begin{proof}
		By acyclicity the two direct columns have the form
		$a\chi_P+(1-a)\chi_Q$ and $b\chi_P+(1-b)\chi_Q$, respectively, for $a,b\in[0,1]$. The second column has squared norm $3b^2+2(1-b)^2\le3$. Testing the second coordinate vector gives the second upper bound.
		
		To prove the first bound test the input $x=(\lambda b,-a)^\top$, which cancels the contribution along $P$. For $x\ne0$ the squared output norm is
		\[
		(1-\lambda)^2a^2+2\lambda^2(b-a)^2
		\le 2\lambda^2 b^2+\big((1-\lambda)^2+2\lambda^2\big)a^2
		\le 2\|x\|^2.
		\]
		If this test vector is zero then $a=0$ and the first coordinate vector suffices. Choosing $a=0,b=1$ gives orthogonal observation columns with squared norms $2$ and $(1-\lambda)^2+3\lambda^2$, proving optimality.
		
		Through $H$, both full columns are $\chi_P$. The observation Gram matrix is
		\[
		\begin{pmatrix}
			3&3\lambda\\
			3\lambda&3\lambda^2+(1-\lambda)^2
		\end{pmatrix}.
		\]
		Its determinant is $3(1-\lambda)^2$ and its larger eigenvalue tends to six. Their quotient gives the asymptotic formula.
	\end{proof}
	
	Through $H$ the residual $u=(1-\lambda)x_2$ and the received sum $t=x_1+\lambda x_2$ give
	$x_2=u/(1-\lambda)$ and $x_1=t-\lambda u/(1-\lambda)$ for $\lambda<1$.
	An error in $u$ affects both coordinates, explaining the factor $\sqrt2$ in the asymptotic joint amplification $\sqrt2/(1-\lambda)$.
	
	\begin{theorem}[Stable recovery and disjoint paths]\label{th:stable-paths}
		Let the source be a nonempty disjoint union of directed edges with prescribed terminal pairs in a layered acyclic receiver. Each receiver edge advances one layer. Each pair admits a path and its terminals are $L\ge1$ layers apart. Give source edges weight $L$ and receiver edges weight one. Take no masks and a common rational draw fraction $0<\lambda\le1$.
		
		For nonnegative amount-preserving transfers,
		\[
		s_{\lambda I}(T)\le s_*=(1-\lambda)^2+\lambda^2L .
		\]
		Equality is attainable exactly when the prescribed pairs admit mutually edge-disjoint paths. Otherwise $s_{\lambda I}(T)\le s_*-\lambda^2/2$ for every $T$.
		For each fixed such $\lambda$, deciding attainment of $s_*$ is NP-complete.
	\end{theorem}
	\begin{proof}
		By~\eqref{eq:paths} each column $p$ is a probability mixture of length-$L$ paths. Its mass on each successive layer of edges is one, so $\|p\|_2^2\le L$.
		Testing coordinate vectors in
		\[
		s_{\lambda I}(T)=(1-\lambda)^2+\lambda^2\lambda_{\min}(T^\top T)
		\]
		gives the bound. Equality forces every column to be a path indicator and $T^\top T-LI$ to be positive semidefinite with zero diagonal, hence zero. Orthogonality means edge disjointness, which also suffices.
		
		\emph{Gap.} Suppose $\lambda_{\min}(T^\top T)>L-1/2$. For each column $p$, the deficit $D_p=L-\|p\|_2^2<1/2$ is the sum of the nonnegative layer deficits. In each layer the largest mass is at least the sum of the squared masses, hence exceeds $1/2$. Two consecutive edges of mass above $1/2$ must meet, since their events in the same path mixture intersect. These edges form a path for the prescribed pair.
		
		If two such paths share an edge with masses $a,b>1/2$ in columns $p,q$, the remaining masses in that layer have squared sums at most $(1-a)^2,(1-b)^2$. Hence $D_p\ge2a(1-a)$ and $D_q\ge2b(1-b)$. Testing the normalized difference of the corresponding coordinate vectors gives a Rayleigh quotient at most
		\[
		L-(D_p+D_q)/2-ab
		\le L-a(1-a)-b(1-b)-ab\le L-3/4 .
		\]
		Indeed, the penalty is separately concave and its minimum on $[1/2,1]^2$ occurs at a corner. This contradicts the eigenvalue hypothesis and proves the gap.
		
		\emph{Complexity.} Path lists certify equality. Reduce from \textsc{3-SAT} with nonempty clauses~\cite{gp4-gj}.
		Give each variable its own source and sink joined by two internally disjoint tracks labeled true and false.
		Place a distinct occurrence edge on the track that makes each literal false. Use distinct internal tails and heads, with private connectors before, between and after the occurrence edges on each track. Give empty tracks private paths.
		Each clause has a private source feeding the tails of its occurrence edges and a private sink reached from their heads. Each tail has just one outgoing edge, and no sink has an exit.
		
		A variable path must follow one track throughout. A clause path must start its track traversal on an occurrence edge left free by the corresponding variable path, so that literal is true. Conversely a satisfying assignment routes each clause through one true occurrence, using its private entrance and exit. The chosen paths are edge-disjoint. 
		
		The digraph is acyclic. Place sources in layer zero, sinks in layer $L$ and internal vertices in topological order between them. Private subdivision into single-layer arcs preserves routing in polynomial size. Assign one disjoint source edge to each terminal pair. All routes have length $L$, so the amount law holds. Here $L$ may grow while $\lambda$ is fixed.
	\end{proof}
	
	\section{Recovery by a return pour}
	\label{sec:return}
	
	Injectivity of $T$ guarantees a linear left inverse. A return pour must also reverse the vertex assignment on the source vertices and satisfy the incidence law on every receiving edge.
	
	We first determine what a calibrated transfer reveals about the source
	graph. Theorem~\ref{th:lossless} characterizes signed returns and two-sided
	inverses through injectivity, weak components and cycle dimensions.
	Theorem~\ref{th:contract} characterizes nonnegative recovery through
	distinct representative edges and directed paths within the fibers of
	the reverse assignment.
	
	Deciding whether nonnegative recovery is possible is NP-complete when
	the vertex assignments are free (Theorem~\ref{cor:ham}) and remains so
	for prescribed assignments when the number of source loops is unbounded
	(Theorem~\ref{cor:fixed-recovery}).
	
	\subsection{Reading the source structure}
	\label{sec:structure}
	
	Calibration gives the responses to labeled unit inputs and hence
	determines $T$. By~\eqref{eq:law},
	\[
	B_BT=B_{p_*A}.
	\]
	Each nonzero column of $B_BT$ identifies the assigned tail and head.
	A zero column of $B_BT$ indicates coincident assigned endpoints.
	The corresponding column of $T$ can be a nonzero circulation.
	
	If $p$ is known and injective, choose a left inverse $q$ on vertices. Then
	\begin{equation}\label{eq:source}
		QB_BT=B_A .
	\end{equation}
	Thus $B,p,T$ determine all labeled nonloop edges, their multiplicities
	and the loop labels. Loop locations remain undetermined because moving
	a loop leaves $B_A$ unchanged.
	
	A single observation $Tx$ need not suffice. For example, when two input
	values coincide, interchanging their assigned endpoints and transfer
	columns leaves the output unchanged.
	
	\paragraph{Observing only active edges.}
	Suppose $T,x,y$ are nonnegative and the unknown $y$ is supported on $J\subseteq E_B$.
	After deleting rows in $J$, the monomial submatrix
	test for a nonnegative left inverse~\cite[Remark~2.1]{silva} requires
	a row positive only in column $e$ for each source edge $e$.
	This same test decides whether $\operatorname{supp}(y+Tx)$ determines $\operatorname{supp}x$.
	Activity of such a row $a$ tells us whether
	$x_e>0$.
	If its numerical reading is available, division by $T_{ae}$
	also recovers $x_e$.
	Without such a row for $e$, turning off $e$ in a strictly positive input leaves the output support unchanged when $y$ is positive throughout $J$.
	
	In Figure~\ref{fig:puzzle} the first pour has full column rank, yet its first input has no such exclusive receiving edge. With empty background, $(0,1)$ and $(1,1)$ give the same output support.
	A return pour must also respect	the direction and locations of the edges it uses.
	
	\subsection{Decoding, retractions and isomorphisms}
	\label{sec:recovery}
	
	A linear decoder $U$ recovers $x$ from $Tx$ exactly when $UT=I_{X_A}$.
	A \emph{return pour}, or \emph{retraction}, of $(p,T):A\to B$ is a pair
	$(q,U):B\to A$ satisfying
	\begin{equation}\label{eq:ret}
		qp=\mathrm{id}_{V_A},\qquad B_AU=QB_B,\qquad UT=I_{X_A}.
	\end{equation}
	A two-sided inverse additionally requires $pq=\mathrm{id}_{V_B}$ and
	$TU=I_{X_B}$.
	
	Given known initial contents $y$, the return reconstructs $x=U((y+Tx)-y)$
	in a fresh copy of $A$. Pouring back into a source still holding $x$ would
	give $2x$. Undoing the source-preserving update requires subtracting $Tx$
	from the receiver (Section~\ref{sec:updates}).
	
	\begin{theorem}[Signed return pours and two-sided inverses]
		\label{th:lossless}
		\leavevmode
		\begin{enumerate}
			\item \emph{Prescribed reverse assignment.} For a given signed pour
			$(p,T)$ and a given $q$ with $qp=\mathrm{id}$, a signed return over $q$
			exists precisely when $T$ is injective and $QD_B\subseteq D_A$.
			
			\item \emph{Chosen reverse assignment.} For fixed $p$, some reverse
			assignment $q$ with $qp=\mathrm{id}$ and some signed forward and return
			pours over $p$ and $q$ exist precisely when
			\begin{enumerate}[label=(\alph*)]
				\item $p$ is injective,
				
				\item $u,v$ lie in the same weak component of $A$ if and only if
				$p(u),p(v)$ lie in the same weak component of $B$, and
				
				\item $\beta_B\ge\beta_A$.
			\end{enumerate}
			
			\item \emph{Two-sided inverse.}
			For fixed $p$, some signed pour over $p$ has a two-sided inverse exactly when $p$ is bijective, condition~(b) holds and $\beta_A=\beta_B$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Prescribed reverse assignment.}
			A reverse lift over $q$ exists only if $QD_B\subseteq D_A$, by
			Proposition~\ref{th:g51-connect}, item~1. Under this condition Lemma~\ref{lem:comparison}, with the identity as the desired endpoint, gives a return exactly when $\ker T\subseteq\ker I=0$.
			
			\item \emph{Chosen reverse assignment.}
			The equation $qp=\mathrm{id}$ forces~(a), and $UT=I$ forces $T$ to be injective, so $T$ embeds $Z_A$ in $Z_B$ and~(c) holds.
			By Proposition~\ref{th:g51-connect}, item~1, the forward pour maps weak components of $A$ into weak components of $B$ and the return maps weak
			components of $B$ into those of $A$.
			Since $qp=\mathrm{id}$, this gives~(b).
			Conversely, injectivity of $p$ gives $\ker(PB_A)=Z_A$, so by~(c) and Theorem~\ref{th:lossy}, item~1, there is an injective $T$.
			Define $q$ by inverting $p$ on its image. By~(b), every weak component
			of $B$ meeting this image meets the image of a unique component of $A$.
			Map its other vertices to any vertex of that component, and map each
			unused component to one arbitrary vertex of $A$. This gives
			$QD_B\subseteq D_A$, and item~1 supplies the return.
			
			\item \emph{Two-sided inverse.}
			A two-sided inverse is a return with $pq=\mathrm{id}$ and
			$TU=I$, so item~2 applied in both directions gives bijectivity of $p$,
			condition~(b) and $\beta_A=\beta_B$. Conversely these conditions give
			$|V_A|=|V_B|$, equal numbers of weak components and equal cycle
			dimensions, hence $|E_A|=|E_B|$ by~\eqref{eq:beta}. The injective $T$
			of item~2 is therefore bijective. Its inverse $U$ satisfies
			$B_AU=QB_B$ with $Q=P^{-1}$, since $B_BT=PB_A$.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	An edge collapsed to a loop can keep its entire scalar value, although no vertex map can undo the collapse. Conversely, reading the nonloop incidences
	by~\eqref{eq:source} does not guarantee recovery of all the values.
	
	\paragraph{A triangle poured into a four-cycle.}
	Let $A$ be the directed triangle with edges $1\to2$, $2\to3$, $3\to1$, and let $B$ be the directed
	four-cycle with edges $1\to2$, $2\to3$, $3\to4$, $4\to1$, in these orders. Put $p(i)=i$. The conditions of
	Theorem~\ref{th:lossless} hold, with $\beta_A=\beta_B=1$. Send the edge $3\to1$ to the path $3\to4\to1$, and
	let $q$ fix $1,2,3$ and send $4$ to $1$. The corresponding edge maps are
	\[
	T=\begin{pmatrix}1&0&0\\0&1&0\\0&0&1\\0&0&1\end{pmatrix},\qquad
	U=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&0\end{pmatrix}.
	\]
	They satisfy $B_BT=PB_A$, $B_AU=QB_B$ and $UT=I_3$. Both matrices are nonnegative and integral. The sum of the
	coordinates of the increment is $x_1+x_2+2x_3$. Giving each subdivided
	segment weight $1/2$ and the other edges unit weight makes the forward
	transfer amount-preserving. The return recovers the input on the forward
	image. It need not preserve amount on arbitrary states of the four-cycle.
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
			pt/.style={circle,draw=ink,fill=white,inner sep=2pt,minimum size=6mm},
			edge/.style={->,semithick,draw=ink},every node/.style={font=\small}]
			\node[pt] (a1) at (0,0) {$1$};
			\node[pt] (a2) at (2.1,0) {$2$};
			\node[pt] (a3) at (1.05,1.8) {$3$};
			\draw[edge] (a1) --node[below] {$x_1$} (a2);
			\draw[edge] (a2) --node[right] {$x_2$} (a3);
			\draw[->,thick,accent] (a3) --node[left] {$x_3$} (a1);
			\node at (1.05,-.85) {$A$};
			\draw[->,thick,accent] (3.35,1.1) --node[above] {$T$} (5.15,1.1);
			\draw[->,thick,accent] (5.15,.7) --node[below] {$U$} (3.35,.7);
			\node[pt] (b1) at (6.4,0) {$1$};
			\node[pt] (b2) at (8.4,0) {$2$};
			\node[pt] (b3) at (8.4,1.8) {$3$};
			\node[pt] (b4) at (6.4,1.8) {$4$};
			\draw[edge] (b1) --node[below] {$x_1$} (b2);
			\draw[edge] (b2) --node[right] {$x_2$} (b3);
			\draw[->,thick,accent] (b3) --node[above] {$x_3$} (b4);
			\draw[->,thick,accent] (b4) --node[left] {$x_3$} (b1);
			\node at (7.4,-.85) {$B$};
		\end{tikzpicture}
		\caption{Lossless pouring between different graphs. The edge $3\to1$ of the triangle becomes the path
			$3\to4\to1$ of the four-cycle, and $U$ recovers every state of $A$.}
		\label{fig:triangle-square}
	\end{figure}
	
	\subsection{Directed recovery by representative edges}
	
	We seek nonnegative forward and return transfers $T,U$ without masks or
	amount constraints. Since no terms in $UT$ can cancel, $UT=I$ requires a
	distinct representative edge in $B$ for each edge of $A$.
	
	For a reverse assignment $q:V_B\to V_A$, let the \emph{region} $B[v]$ be
	the subgraph induced by $q^{-1}(v)$, which need not be connected. Write
	$\ell_A$ for the number of loops in $A$.
	
	\begin{theorem}[Directed recovery]
		\label{th:contract}
		Let $p:V_A\to V_B$ and $q:V_B\to V_A$ satisfy $qp=\mathrm{id}$.
		There are nonnegative pours $(p,T):A\to B$ and $(q,U):B\to A$ with $UT=\mathrm{id}$ if and only if the following conditions hold simultaneously.
		\begin{enumerate}
			\item For every edge $x\to y$ of $B$, there is a directed path in $A$ from $q(x)$ to $q(y)$, possibly of length zero.
			
			\item There is a set $D$ of $\ell_A$ distinct edges internal to regions such that for every	$x\to y$ in $D$, the vertex $y$ reaches $x$ inside that region without using any edge of $D$.
			The matching of $D$ to the loops of $A$ need not respect loop locations.
			
			\item For the same $D$, there are distinct edges $a_e$ of $B$, one for each nonloop edge $e:s\to t$ of $A$, such that $a_e$ runs from some $x\in q^{-1}(s)$ to some $y\in q^{-1}(t)$, $p(s)$ reaches $x$ inside $B[s]$ without using $D$, and $y$ reaches $p(t)$ inside $B[t]$ without using $D$.
		\end{enumerate}
		Then $T$ and $U$ can be chosen integral.
		For given $p$, $q$ and $D$ the conditions are decidable in polynomial time.
		If $A$ is loopless, then $D=\varnothing$.
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Sufficiency.}
			Match the loops of $A$ with the edges of $D$.
			For a loop $e$ matched with $d:x\to y$, let	$T\mathbf e_e$ be the vector of $d$ and a path from $y$ to $x$ as in item~2, and let $U$ send $d$ to $\mathbf e_e$.
			For a nonloop edge $e:s\to t$ let $T\mathbf e_e$ be the vector of the path from $p(s)$ to $x$, the edge $a_e$ and the path from $y$ to $p(t)$ in item~3, and let $U$ send $a_e$ to $\mathbf e_e$.
			Let $U$ send all other edges inside regions to zero, and every other edge $x\to y$ to the vector of a directed path in $A$ from $q(x)$ to
			$q(y)$, which exists by item~1.
			The boundary equations hold column by column, and $UT\mathbf e_e=\mathbf e_e$ for every $e$.
			Both maps are integral.
			
			\item \emph{Necessity.}
			Item~1 is necessary for the existence of $U$.
			Fix $e:s\to t$ in $A$.
			Since $UT\mathbf	e_e=\mathbf e_e$ and all entries are nonnegative, each edge $a:x\to y$ in the support of $T\mathbf e_e$ satisfies $U\mathbf e_a=\kappa_a\mathbf e_e$ with $\kappa_a\ge0$.
			Taking boundaries gives
			\[
			\mathbf e_{q(y)}-\mathbf e_{q(x)}=\kappa_a(\mathbf e_t-\mathbf e_s).
			\]
			
			Let $e$ be a loop.
			Then $q(x)=q(y)$ for all these edges, and $\kappa_a>0$ for at least one of them.
			Since $T\mathbf e_e$ is a nonnegative circulation, a directed cycle in its support contains an edge $d_e$ with $\kappa_{d_e}>0$.
			The cycle stays in one region.
			Let $D$ be the set of the chosen edges $d_e$.
			They are distinct, since their images under $U$ are positive multiples of different basis vectors.
			For the same reason	the cycle through $d_e$ contains no other element of $D$, which proves item~2.
			
			Let $e$ be a nonloop.
			Then either $\kappa_a=0$ and $q(x)=q(y)$, or $\kappa_a=1$, $q(x)=s$ and $q(y)=t$.
			The	support of $T\mathbf e_e$ contains a directed path from $p(s)$ to $p(t)$.
			Each of its edges stays in one region or crosses from $q^{-1}(s)$ to $q^{-1}(t)$, so it crosses exactly once, at an edge $a_e$.
			Before the crossing it stays in $B[s]$ and afterwards in $B[t]$. These inner edges have $\kappa_a=0$, so they are not in $D$.
			Since $U\mathbf e_{a_e}=\mathbf e_e$, the edges $a_e$ are distinct.
			
			\item \emph{Decision.}
			For each ordered pair $s\ne t$, count the eligible edges from $B[s]$ to $B[t]$ using forward and reverse searches in the regions after deleting $D$.
			Each edge is eligible for at most one pair.
			The count must be at least the number of edges of $A$ from $s$
			to $t$.
			This tests item~3, and graph searches also test items~1 and~2.
		\end{enumerate}
	\end{proof}
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
			pt/.style={circle,draw=ink,fill=white,inner sep=1.5pt,minimum size=5.5mm},
			sm/.style={circle,draw=ink,fill=ink!12,inner sep=0pt,minimum size=3mm},
			edge/.style={->,semithick,draw=ink},every node/.style={font=\small}]
			\node[pt] (a1) at (0,0) {$1$};\node[pt] (a2) at (2.2,0) {$2$};\node[pt] (a3) at (1.1,1.7) {$3$};
			\draw[->,thick,accent] (a1)--node[below]{$x_1$}(a2);
			\draw[->,thick,accent] (a2)--node[right]{$x_2$}(a3);
			\draw[->,thick,accent] (a3)--node[left]{$x_3$}(a1);
			\node at (1.1,-1.25) {$A$};
			\draw[->,thick,ink] (3.2,1)--node[above]{$T$}(4.5,1);
			\draw[->,thick,ink] (4.5,.6)--node[below]{$U$}(3.2,.6);
			\begin{scope}[xshift=5.6cm]
				\draw[dashed,ink!60,fill=ink!4] (.45,0) ellipse (.95 and .5);
				\draw[dashed,ink!60,fill=ink!4] (3.95,0) ellipse (.95 and .5);
				\draw[dashed,ink!60,fill=ink!4] (2.2,2) ellipse (.95 and .5);
				\node[pt] (b1) at (0,0) {$1$};\node[sm] (c1) at (.95,0) {};
				\node[pt] (b2) at (4.4,0) {$2$};\node[sm] (c2) at (3.45,0) {};
				\node[pt] (b3) at (2.65,2) {$3$};\node[sm] (c3) at (1.7,2) {};
				\draw[edge] (b1)--(c1);\draw[edge] (c2)--(b2);\draw[edge] (b3)--(c3);
				\draw[->,line width=1.8pt,black] (c1)--node[below]{$x_1$}(c2);
				\draw[->,line width=1.8pt,black] (b2)--node[right]{$x_2$}(b3);
				\draw[->,line width=1.8pt,black] (c3)--node[left]{$x_3$}(b1);
				\node at (2.2,-1.25) {$B$};
			\end{scope}
		\end{tikzpicture}
		\caption{Directed recovery. Dashed ellipses indicate the regions $q^{-1}(v)$. The three heavy edges crossing the ellipses represent the edges of $A$.}
		\label{fig:contract}
	\end{figure}
	
	Figure~\ref{fig:contract} shows a recovery with two vertices in each region.
	In Figure~\ref{fig:triangle-square}, the only nonsingleton region is $q^{-1}(1)=\{1,4\}$.
	When both assignments are identities, the regions are singletons and the conditions reduce to the one-intermediate case of Theorem~\ref{th:gp-positive}.
	
	\paragraph{Comparison with directed minors.}
	For simple loopless graphs, compare condition~3 of Theorem~\ref{th:contract}
	with the branch sets of Kreutzer and Tazari~\cite[preprint, Definition~3.1]{kreutzer}.
	Within each region every incoming representative head reaches $p(v)$,
	which reaches every outgoing representative tail. Thus every such head
	can reach every such tail. Condition~1 also tests edges of $B$ unused
	by the representatives. For example, a directed two-cycle contains
	a single directed edge as a subgraph, hence as a directed minor.
	But a pour from the one-edge graph to the two-cycle cannot have a
	nonnegative return pour with $qp=\mathrm{id}$ and $UT=\mathrm{id}$.
	The assignments would be bijections, so one of the two edges would
	require a path in the missing reverse direction.
	
	\subsection{Loops and the complexity of directed recovery}
	
	For prescribed $p,q$, Theorem~\ref{th:contract} gives a polynomial-time
	test when $A$ is loopless. Source loops introduce the additional choice
	of internal representative edges.
	
	The complexity results below concern the existence of both nonnegative
	maps $T,U$. For a given rational $T$ and reverse assignment $q$, the
	constraints on $U$ are linear.
	
	\begin{theorem}[Hardness of finding a directed recovery]\label{cor:ham}
		Deciding whether some $p$ and $q$ admit nonnegative recovery is NP-complete, even if $A$ is a directed cycle
		and $|V_A|=|V_B|$.
	\end{theorem}
	\begin{proof}
		A certificate consists of $p,q,D$, by Theorem~\ref{th:contract}. Given a loopless digraph
		$B$ on $n\ge3$ vertices, take $A$ to be the directed cycle on $n$ vertices. We reduce from
		directed Hamiltonian cycle~\cite{gp4-gj}. Since $qp=\mathrm{id}$, both assignments are bijections and
		all regions are single vertices. Item~1 of Theorem~\ref{th:contract} holds because $A$ is strongly connected,
		and item~3 says that $p$ maps $A$ onto a Hamiltonian cycle of $B$.
	\end{proof}
	
	\begin{theorem}[Directed recovery with prescribed vertex maps]\label{cor:fixed-recovery}
		Given explicit finite directed multigraphs $A,B$ and vertex maps $p,q$ with
		$qp=\mathrm{id}_{V_A}$, deciding whether there exist nonnegative incidence maps $T$ over $p$ and $U$ over $q$
		with $UT=\mathrm{id}$ is NP-complete. This holds even when $B$ has
		no loops, only one region has more than one vertex, and for each nonloop
		edge $s\to t$ of $A$ exactly one edge of $B$ runs from $q^{-1}(s)$ to $q^{-1}(t)$.
	\end{theorem}
	\begin{proof}
		A certificate lists the edges of $D$. By Theorem~\ref{th:contract}, the verifier
		can check all three conditions in polynomial time given $p,q,D$.
		
		Reduce from directed Hamiltonian cycle~\cite{gp4-gj}. Let $H=(X,F)$ be a
		loopless digraph with $X=\{x_1,\ldots,x_n\}$, $n\ge3$, and $m=|F|$.
		We may assume $m\ge n$. If $m<n$, replace this negative instance by the
		three-vertex digraph with arcs $1\to2$, $2\to1$, $2\to3$, which also has no Hamiltonian cycle.
		
		Let $A$ have a central vertex $r$, leaves $v_1,\ldots,v_n$, both arcs
		between $r$ and each $v_i$, and $m-n$ loops at $r$. Obtain $B$ from $H$
		by adding a new vertex $y_i$ and both arcs between $x_i$ and $y_i$ for
		each $i$. Prescribe
		\[
		p(r)=x_1,\qquad p(v_i)=y_i,\qquad
		q(x_i)=r,\qquad q(y_i)=v_i.
		\]
		These maps satisfy $qp=\mathrm{id}_{V_A}$. Condition~1 of
		Theorem~\ref{th:contract} holds since every arc of $F$ collapses and
		every other arc maps to an arc of $A$.
		
		The region of $r$ is $H$, and all other regions consist of isolated vertices
		in their induced subgraphs. The internal edges are exactly $F$, so $D\subseteq F$ and
		$|D|=m-n$. For $r\to v_i$ the only possible representative is $x_i\to y_i$,
		and for $v_i\to r$ it is $y_i\to x_i$. Thus condition~3 requires precisely
		that $x_1$ reach each $x_i$ and each $x_i$ reach $x_1$ in $(X,F\setminus D)$.
		These paths give strong connectivity by concatenation through $x_1$. Conversely,
		strong connectivity supplies all these paths as well as a return path for every arc
		of $D$, as required by condition~2.
		
		Thus the reduction encodes the classical minimum strongly connected
		spanning subgraph problem at its lower bound of $n$ arcs
		(compare~\cite{kry}). The encoding uses the prescribed representatives
		to force reachability to and from $x_1$.
		
		The remaining graph has $n$ vertices and $m-(m-n)=n$ arcs. Each vertex
		has at least one incoming and one outgoing arc. Equality of both degree sums to $n$
		forces every indegree and outdegree to be one. Strong connectivity then forces
		the resulting disjoint union of cycles to be a single directed Hamiltonian cycle. Conversely, retaining just the arcs of
		any such cycle and taking all other arcs of $F$ as $D$ meets both conditions.
		The construction uses $O(n+m)$ vertices and arcs and is polynomial in the input size.
	\end{proof}
	
	\paragraph{Dependence on the loop count.}
	For prescribed $p,q$ with $qp=\mathrm{id}$, the main choice in Theorem~\ref{th:contract} is which edges to reserve for the loops of $A$. After testing item~1, we can check each candidate set $D$ in polynomial time. If $B$ has $a$ edges internal to the regions, there are $\binom{a}{\ell_A}$ candidates, with none when $\ell_A>a$. This gives a polynomial-time algorithm for any fixed bound on $\ell_A$, including the loopless case.
	
	\section{Chains of pours}
	\label{sec:chain}
	
	In a chain $G_0\to\cdots\to G_m$, each stage receives only its predecessor's output. Once a prefix identifies two inputs, every subsequent stage assigns them the same output.
	
	For unrestricted signed pours with fixed feasible assignments,
	Theorem~\ref{th:flags} characterizes all attainable sequences of prefix
	kernels. The least loss at stage $j$ is the largest spill from $G_0$
	directly to any $G_i$, $1\le i\le j$, under the cumulative assignments.
	One chain attains all these minima simultaneously.
	
	Using Lemma~\ref{lem:comparison}, we determine the least error after a
	fixed first pour. We characterize exact and integral factorizations and
	show that continuous encoders cannot improve the optimal uniform error
	(Sections~\ref{sec:fixed}--\ref{sec:frobenius}).
	
	For nonnegative pours, Theorem~\ref{th:rado} gives a Rado-type formula
	for the least loss and a polynomial-time algorithm. We also treat
	terminal observations, amount laws and convex constraints, quantify the
	cost of nonnegativity through the receiver's condensation
	(Theorem~\ref{th:gap}) and characterize nonnegative identity factorization
	(Theorem~\ref{th:gp-positive}).
	
	\subsection{What the second graph must implement}
	\label{sec:fixed}
	
	\begin{definition}[Continuation]
		\label{def:continue}
		Fix a first pour $(p,T):A\to H$ and a desired direct pour $(r,S):A\to B$.
		A \textbf{continuation} is an admissible pour $(q,U):H\to B$ satisfying
		\begin{equation}\label{eq:continue}
			q\circ p=r,\qquad UT=S.
		\end{equation}
		The same pair must work for every input $x$, using only $Tx$ and
		the fixed problem data.
	\end{definition}
	
	Continuation requires two conditions. First, $Tx$ must determine $Sx$,
	equivalently $\ker T\subseteq\ker S$ by~\eqref{eq:fiber}. Second, the
	rule $Tx\mapsto Sx$ must extend to an admissible pour on all of $H$
	over a compatible $q$. Even unused edges of $H$ require admissible images.
	
	Changing $H$ can remove this second obstruction without changing the
	information carried by $Tx$.
	
	\begin{theorem}[Exact error after a fixed signed pour in unitarily invariant norms]
		\label{th:fixed-error}
		Assume signed pours with no masks or amount laws. Fix $q$ with
		$qp=r$ and $QD_H\subseteq D_B$. For $K=\ker T$ let $\Pi_K$ be orthogonal
		projection onto $K$. For every unitarily invariant matrix norm $\|\cdot\|$,
		\begin{equation}\label{eq:fixed-error}
			\min_{B_BU=QB_H}\|S-UT\|
			=\|S\Pi_K\|.
		\end{equation}
		A single $U$ attains the minimum for all these norms. In particular, an exact continuation over $q$ exists exactly when $K\subseteq\ker S$.
	\end{theorem}
	
	\begin{proof}
		Write $E=S-UT$. Then $E\Pi_K=S\Pi_K$. Since $2\Pi_K-I$ is orthogonal, $E\Pi_K$ is the average of $E$ and $E(2\Pi_K-I)$. The triangle inequality and invariance under right multiplication by orthogonal matrices give $\|S\Pi_K\|\le\|E\|$. Set
		$S'=S(I-\Pi_K)$. Since $B_BS\Pi_K=QB_HT\Pi_K=0$, the map $S'$ has
		the same boundary as $S$. It kills $K$, so Lemma~\ref{lem:comparison}
		gives a signed pour $U$ over $q$ with $UT=S'$. Its error is $S\Pi_K$.
	\end{proof}
	
	The hypothesis on $QD_H$ concerns the whole intermediate graph, including every direction outside $\operatorname{im}T$.
	For example, let $A$ be one edge and let $H$ add a disjoint second edge.
	Let $B$ contain the first edge and an isolated vertex. Retain the first edge in both $T$ and $S$.
	If $q$ fixes its ends and maps the two ends of the second edge into different weak components of $B$, the data determine $Sx$ perfectly, yet no pour over that $q$ exists.
	
	\paragraph{Additional measurements for linear recovery.}
	Allow an unrestricted linear decoder to read $(Tx,Lx)$. The minimum number of scalar measurements in $Lx$ needed to compute $Sx$ is $\operatorname{rank}(S|_K)$.
	Necessity follows from $\ker(L|_K)\subseteq\ker(S|_K)$. Conversely take a basis of the row space of $S|_K$ and extend its functionals to $X_A$.
	The resulting combined record passes the kernel test.
	
	\subsection{Locating loss along a chain}
	\label{sec:prefix}
	
	Consider a chain $G_0\to\cdots\to G_m$, $m\ge1$, with fixed feasible
	vertex assignments $p_i:V_{G_{i-1}}\to V_{G_i}$. We initially consider
	signed pours without masks, amount constraints or auxiliary records.
	
	Use $X_i,B_i,Z_i,D_i,\beta_i$ for the corresponding graph data and write
	\[
	Q_i=P_i\cdots P_1B_0,\quad K_i=\ker Q_i,\quad
	U_i=T_i\cdots T_1,\quad U_0=I .
	\]
	Each $K_i$ is the cycle space of the source glued by the cumulative vertex
	assignment. These spaces are nested since $Q_{i+1}=P_{i+1}Q_i$.
	
	The new loss at stage $i$ depends only on the incoming image. Since
	$U_{i-1}$ maps $\ker U_i$ onto $\operatorname{im}U_{i-1}\cap\ker T_i$
	with kernel $\ker U_{i-1}$,
	\begin{equation}\label{eq:newloss}
		\dim\ker U_i-\dim\ker U_{i-1}
		=\dim(\operatorname{im}U_{i-1}\cap\ker T_i).
	\end{equation}
	Thus a transfer with large nullity can still preserve the entire incoming record.
	
	\subsection{Simultaneous realization of prefix kernels}
	
	For individually attainable prefix kernels, nesting is the only additional
	condition for simultaneous realization.
	
	\begin{theorem}[Prefix kernels and least prefix losses]\label{th:flags}
		\leavevmode
		\begin{enumerate}
			\item \emph{Prefix kernels.} The subspaces $N_i\le X_0$ occur as
			$\ker U_i$ of one sequence of signed pours if and only if
			\begin{equation}\label{eq:flags}
				0=N_0\subseteq N_1\subseteq\cdots\subseteq N_m,\quad
				N_i\subseteq K_i,\quad \dim(K_i/N_i)\le\beta_i
				\qquad(1\le i\le m).
			\end{equation}
			\item \emph{Least prefix losses.} For every $1\le j\le m$,
			\begin{equation}\label{eq:chain}
				\min_{T_1,\ldots,T_j}\dim\ker U_j
				=\max_{1\le i\le j}(\dim K_i-\beta_i)_+ ,
			\end{equation}
			and one choice of factors attains all these minima simultaneously.
		\end{enumerate}
	\end{theorem}
	\begin{proof}\leavevmode
		\begin{enumerate}
			\item \emph{Prefix kernels.} Kernel inclusion follows from composition, and
			Theorem~\ref{th:lossy}, item~1, applied to each cumulative assignment
			gives the other conditions. Conversely, choose a lift $U_i$ of $Q_i$
			with kernel $N_i$ for every $i$. Lemma~\ref{lem:comparison} applied to
			consecutive lifts and $p_i$ gives $T_iU_{i-1}=U_i$. This constructs one
			sequence with the prescribed kernels.
			\item \emph{Least prefix losses.} By item~1, each $\dim N_j$ must dominate every earlier deficit.
			Begin with $N_0=0$. At step $i$ enlarge $N_{i-1}$ inside $K_i$ to
			dimension $\max\{\dim N_{i-1},\dim K_i-\beta_i\}$. Nesting makes this
			possible, and item~1 gives the requisite factors.\qedhere
		\end{enumerate}
	\end{proof}
	
	The running maximum in~\eqref{eq:chain} is necessary.
	The following dimensions distinguish the deficit for a direct transfer
	over each cumulative assignment from the loss after passing through
	all previous graphs.
	\[
	\begin{array}{l@{\qquad}ccc}
		\toprule
		\text{Stage }i &1&2&3\\
		\midrule
		\dim K_i &3&4&5\\
		\beta_i &2&1&3\\
		(\dim K_i-\beta_i)_+ &1&3&2\\
		\min\dim\ker U_i &1&3&3\\
		\bottomrule
	\end{array}
	\]
	For a realization, start with a five-edge path. Identify the first
	four vertices, then the first five, then all six, retaining the path
	on the distinct vertices and adding two, one and three
	loops, respectively. The extra cycle space at the last stage cannot recover the
	distinctions lost at the second.
	
	For a smaller example, start with the path $u\to v\to w$ and identify $u$ with $v$.
	Let the intermediate graph consist of the single remaining edge, and obtain the final graph by adding a loop at the identified vertex.
	Then $\dim K_1=\dim K_2=1$, while $\beta_1=0$ and $\beta_2=1$.
	A direct pour can send the first value to the loop and the second to the remaining edge.
	In the chain, the first edge must map to zero at the intermediate stage, so the new loop comes too late to retain its value.
	
	\begin{corollary}[Unknown contents at the last stage]\label{cor:resident-chain}
		For the final receiver $G_m$, set $K_R=Q_m^{-1}(B_mR)$ and
		$b_R=\beta_m-\dim(Z_m\cap R)$. The minimum nullity of $\pi_R U_m$ is
		\[
		\max\left\{(\dim K_R-b_R)_+,\ \max_{1\le i<m}(\dim K_i-\beta_i)_+\right\},
		\]
		where the maximum over no intermediate stages is zero.
	\end{corollary}
	\begin{proof}
		Each term is necessary. Choose optimal prefix kernels through stage $m-1$ as
		above. Extend $N_{m-1}$ inside $K_R$ to a subspace $L$ of the displayed dimension.
		We need a genuine final lift with quotient kernel $L$ that vanishes on $N_{m-1}$.
		Choose a quotient lift as in Theorem~\ref{th:resident} and realize it by a lift
		$U_m$. On $N_{m-1}\subseteq K_m$ its values lie in $R\cap Z_m$. Subtract an
		extension of this restriction with image in $R\cap Z_m$. The quotient is unchanged,
		and Lemma~\ref{lem:comparison} now supplies the last factor.
	\end{proof}
	
	\subsection{Realizing a prescribed endpoint}
	
	A prescribed transfer such as $S$ in~\eqref{eq:opening} imposes more than a rank requirement. At each stage the prefix kernel must be contained in the kernel of the target.
	
	\begin{theorem}[Exact factorization]\label{th:gp-multistage}
		Assume the prescribed vertex assignment at each stage is feasible.
		A linear map $T:X_0\to X_m$ with $B_mT=Q_m$ factors as $T_m\cdots T_1$
		over the given assignments exactly when
		\begin{equation}\label{eq:gp-multi-rank}
			\operatorname{rank}(T|_{K_i})\le\beta_i \qquad(1\le i<m).
		\end{equation}
	\end{theorem}
	\begin{proof}
		The partial product $U_i$ carries $K_i$ into $Z_i$, proving necessity. For the
		converse put $N_i=K_i\cap\ker T$ for $i<m$, $N_m=\ker T$ and $N_0=0$
		(with the intersection rule used only for $1\le i<m$). The bounds give
		\eqref{eq:flags}. In its proof choose $U_m=T$ itself.
	\end{proof}
	
	For a closed chain with identity composite assignment, each prefix assignment is injective because it has a left inverse. Hence $K_i=Z_0$. The identity transfer factors precisely when every adjacent assignment is signed-feasible and $\beta_i\ge\beta_0$ at every intermediate stage, even if the vertex sets differ.
	
	\paragraph{Relation to time-varying linear systems.}
	For $m\ge2$, decompose $K_{m-1}$ into the orthogonal increments
	$K_i\ominus K_{i-1}$, taking $K_0=\{0\}$ here. Feed the increments
	in order to a system with a single final output $Tx$. At the cut
	after increment $i$ the map from past inputs to future output is
	$T|_{K_i}$. Its rank is the least state dimension at that cut by
	the realization theorem of van der Veen and Dewilde~\cite[Theorem~1.1]{veendewilde}.
	In the graph problem these past inputs have zero transported boundary
	at stage $i$, so their state must fit in the cycle space of $G_i$.
	Theorem~\ref{th:gp-multistage} also enforces the boundary equations
	on the remaining inputs.
	
	\subsection{Integral transfers with a prescribed endpoint}
	\label{sec:integral}
	
	Under the hypotheses of Theorem~\ref{th:gp-multistage}, every integral
	endpoint that factors over $\RR$ also factors over $\ZZ$ with the same
	vertex assignments. The construction uses the integral incidence splitting of Lemma~\ref{lem:lattice}.
	
	Using the notation of Section~\ref{sec:states} for each $G_i$, put
	$K_i^{\ZZ}=K_i\cap X_0^{\ZZ}$. A subspace is \emph{rational} if it has
	a basis of rational vectors.
	
	\begin{theorem}[Integral factorization: criterion, prefix kernels and primitive images]\label{th:gp3-intfactor}
		Fix vertex assignments $p_1,\ldots,p_m$ such that each adjacent
		pair admits a signed pour over its assignment.
		Impose no masks or amount constraints, and let $T:X_0^{\ZZ}\to X_m^{\ZZ}$ be integral with $B_mT=Q_m$.
		\begin{enumerate}
			\item \emph{Criterion.}
			$T$ has integral signed factors over these assignments if and only if
			\begin{equation}\label{eq:int-rank}
				\operatorname{rank}_{\ZZ}T(K_i^{\ZZ})\le\beta_i
				\qquad (1\le i<m).
			\end{equation}
			These are precisely the real conditions~\eqref{eq:gp-multi-rank}.
			
			\item \emph{Prefix kernels.}
			Among integral factorizations of $T$, the kernels of the prefix products over $\RR$ are exactly the rational subspaces $N_i$ satisfying~\eqref{eq:flags} and $N_m=\ker T$.
			
			\item \emph{Primitive images.}
			Each such sequence can be realized with	$U_i(X_0^{\ZZ})$ primitive in $X_i^{\ZZ}$ for every $i<m$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Necessity in items~1 and~2.}
			Integer matrices have rational kernels and $K_i^{\ZZ}$ spans $K_i$,
			so necessity in items~1 and~2 follows from Theorems~\ref{th:flags} and~\ref{th:gp-multistage}.
			
			\item \emph{Reduction of item~1 to item~2.}
			Under~\eqref{eq:int-rank}, $N_i=K_i\cap\ker T$ for $1\le i\le m$ gives one admissible rational sequence, so item~1 follows from item~2.
			We realize any such	sequence with primitive intermediate images, thereby proving sufficiency in item~2 as well as item~3.
			
			\item \emph{Sufficiency in item~2 and item~3.}
			\emph{Boundary images.}
			By Lemma~\ref{lem:lattice}, item~1, $B_i$ has an integral right inverse	$R_i$ on $D_i^{\ZZ}$, and adjacent feasibility gives
			$P_iD_{i-1}^{\ZZ}\subseteq D_i^{\ZZ}$.
			Item~2 of the same lemma, applied to the composite assignment from $G_0$ to $G_i$ with matrix $P_i\cdots P_1$, shows that $Q_iX_0^{\ZZ}$ is primitive in $D_i^{\ZZ}$.
			
			\item \emph{Intermediate images.}
			For $1\le i<m$ put $N_i^{\ZZ}=N_i\cap X_0^{\ZZ}$ and split
			$X_0^{\ZZ}=K_i^{\ZZ}\oplus H_i$.
			Such a complement exists since $Q_iX_0^{\ZZ}$ is free.
			The quotient $K_i^{\ZZ}/N_i^{\ZZ}$ is free because $N_i^{\ZZ}$ is the intersection with a real subspace.
			Its rank is $\dim(K_i/N_i)\le\beta_i$ by rationality.
			Embed it by a map $j_i$	onto a direct summand of $Z_i^{\ZZ}$ by using part of a basis.
			Set
			\[
			U_i(k+h)=j_i([k])+R_iQ_i h,\qquad k\in K_i^{\ZZ},\quad h\in H_i .
			\]
			Then $B_iU_i=Q_i$ and $\ker U_i=N_i^{\ZZ}$ on the lattice.
			In $X_i^{\ZZ}=Z_i^{\ZZ}\oplus R_iD_i^{\ZZ}$ the two terms range
			independently over direct summands of the two parts.
			Thus the whole image is primitive.
			
			\item \emph{Stage maps.}
			Set $U_0=I$ and $U_m=T$.
			By nesting, the rule $U_{i-1}x\mapsto U_ix$	is well defined on the preceding image.
			Its boundary there is $P_i B_{i-1}U_{i-1}x$.
			On an integral complement of that image set $T_i=R_iP_iB_{i-1}$, and on the image use the rule above.
			Together these give an integral map with $B_iT_i=P_i B_{i-1}$ and
			$T_i U_{i-1}=U_i$.
			This proves the factorization.
			The final image of $T$ need not be primitive since it is never used as an extension domain.\qedhere
		\end{enumerate}
	\end{proof}
	
	\paragraph{Why adjacent feasibility matters.}
	Let $G_0=G_2$ consist of $u\to v$ and an isolated vertex $w$. Obtain $G_1$ by adding $v\to w$ and take identity vertex assignments. All three cycle spaces vanish, so the identity endpoint meets every rank test. The edge $v\to w$ has no signed image in $G_2$, since its ends lie in different weak components. Thus the last stage is infeasible.
	
	\paragraph{Why the vertex assignments matter.}
	The proof works for split exact sequences of finite-rank free abelian
	groups $0\to Z_i^{\ZZ}\to X_i^{\ZZ}\xrightarrow{B_i}D_i^{\ZZ}\to0$
	and integral boundary maps $P_i:D_{i-1}^{\ZZ}\to D_i^{\ZZ}$ whenever
	each intermediate $Q_iX_0^{\ZZ}$ is primitive in $D_i^{\ZZ}$.
	Without that condition ranks alone can miss a divisibility obstruction.
	Take $X_0^{\ZZ}=X_1^{\ZZ}=\ZZ$ with identity boundaries and
	$X_2^{\ZZ}=\ZZ^2$ with $B_2(b,z)=b$. Choose $P_1=2$, $P_2=1$ and
	$Tx=(2x,x)$. Here $K_1=0$, yet the forced first factor $x\mapsto2x$
	would require the second to send $2$ to $(2,1)$. This is impossible
	over $\ZZ$. The map $P_1$ in this example is outside the class of
	vertex assignments.
	
	\subsection{Optimal approximation and continuous encoders}
	
	Theorem~\ref{th:error} determines the least uniform error on the Euclidean unit ball when approximating a prescribed endpoint. Under the same boundary constraints, continuous nonlinear encoders cannot improve on linear pours, even if the final decoder may be discontinuous.
	
	Let $m\ge2$ and equip the edge spaces with Euclidean norms. Write
	$\mathcal S$ for the signed linear products over the prescribed chain.
	For comparison, allow arbitrary maps $F_i:X_{i-1}\to X_i$ satisfying
	\[
	B_iF_i(z)=P_iB_{i-1}z\qquad\text{for all }z\in X_{i-1}.
	\]
	Each stage receives only the preceding edge state. The cumulative maps
	$F_i\circ\cdots\circ F_1$ must be continuous for $i<m$, while the final
	decoder may be discontinuous.
	
	\begin{theorem}[Uniform error]\label{th:error}
		For feasible stage assignments and a linear $T$ with $B_mT=Q_m$,
		\begin{align}
			\min_{S\in\mathcal S}\|T-S\|_{2\to2}
			&=\min_{F_1,\ldots,F_m}\ \sup_{\|x\|_2\le1}
			\|Tx-(F_m\circ\cdots\circ F_1)(x)\|_2 \notag\\
			&=\max_{1\le i<m}\sigma_{\beta_i+1}(T|_{K_i}). \label{eq:error}
		\end{align}
	\end{theorem}
	
	\begin{proof}
		For linear factors each restriction $S|_{K_i}$ has rank at most $\beta_i$
		by Theorem~\ref{th:gp-multistage}.
		Singular-value approximation gives the individual lower bounds.
		Put $a=\max_{1\le i<m}\sigma_{\beta_i+1}(T|_{K_i})$.
		To attain them at their common maximum use the quadratic form
		\[
		q(x)=\|Tx\|_2^2-a^2\|x\|_2^2 .
		\]
		The positive index of $q|_{K_i}$ is at most $\beta_i$.
		
		For background on maximal semidefinite subspaces, see Bogn\'ar~\cite{gp14-bognar}.
		We give the finite-dimensional extension argument here to include degenerate forms.
		In suitable coordinates the restricted form is
		$q(u,v,w)=\|u\|_2^2-\|v\|_2^2$, where $w$ ranges over the radical.
		On a nonpositive subspace $L$ we have $\|u\|_2\le\|v\|_2$.
		Applying this inequality to differences shows that $v$ determines $u$ uniquely on $L$.
		Thus $u=Cv$ on $L$ for a linear contraction $C$ defined on the projection of $L$ onto the $v$-space.
		Extend $C$ by zero on the orthogonal complement of that projection.
		The subspace of all $(Cv,v,w)$, with $v$ and $w$ arbitrary, is nonpositive, contains $L$, and has codimension equal to the dimension of the $u$-space, the positive index.
		
		Start with $N_0=0$.
		Having chosen $N_{i-1}$ nonpositive, extend it inside $K_i$ to a nonpositive subspace $N_i$ of dimension at least $\dim K_i-\beta_i$.
		This is possible because the same form is restricted to nested spaces.
		Let $N=N_{m-1}$ and $S=T(I-\Pi_N)$ for the Euclidean orthogonal projector
		$\Pi_N$.
		Since $N\subseteq K_m$, we have $B_mS=Q_m$.
		Also $S$ kills $N_i$ for every $i<m$, so the rank tests of Theorem~\ref{th:gp-multistage} hold.
		This product satisfies
		\[
		\|(T-S)x\|_2=\|T\Pi_N x\|_2\le a\|\Pi_N x\|_2\le a\|x\|_2 .
		\]
		
		For the lower bound with continuous encoders, fix $i<m$ with
		$s_i=\sigma_{\beta_i+1}(T|_{K_i})>0$. In $K_i$ take the unit sphere of
		the span of the leading $\beta_i+1$ right singular vectors of the restriction.
		The cumulative encoder at $i$ maps this sphere continuously into
		$Z_i\simeq\RR^{\beta_i}$ by the boundary law. The Borsuk--Ulam
		theorem~\cite{gp14-borsuk} gives antipodal points $x,-x$ with the same
		intermediate state, also immediate when $\beta_i=0$. Both produce the same
		final output $v$, because no other record is passed. The larger error is
		at least $\|Tx\|_2\ge s_i$ by the triangle inequality applied to $Tx$ and
		$-Tx$. Taking the maximum gives the lower bound. The linear construction
		attains it.
	\end{proof}
	
	The linear part of Theorem~\ref{th:error} is related to the Hankel-norm
	approximation problem studied by Dewilde and van der Veen~\cite{veendewilde,dewildeveen}.
	Under the preceding interpretation, the largest block norm is the
	operator norm on $K_{m-1}$ because the domains are nested. Our construction
	leaves $T$ unchanged on $K_{m-1}^\perp$ and attains the limiting tolerance
	while preserving the boundary on the whole space.
	
	\begin{theorem}[Continuous recovery and incidence homeomorphisms]\label{th:cont-inj}
		Let $A,B$ be finite directed multigraphs and let $p$ satisfy $PD_A\subseteq D_B$. Consider continuous maps
		$F:X_A\to X_B$ with $B_BF(x)=PB_Ax$ for all $x$.
		\begin{enumerate}
			\item \emph{Continuous injections.} An injective such map exists if and only if $\spill_B(p)=0$, and then a linear one exists.
			
			\item \emph{Incidence homeomorphisms.} If $p$ is bijective, a homeomorphism $F$ whose inverse satisfies the corresponding boundary identity over
			$p^{-1}$ exists if and only if $p$ matches the weak components and $\beta_A=\beta_B$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}\leavevmode
		\begin{enumerate}
			\item \emph{Continuous injections.} Every such $F$ maps $K=\ker(PB_A)$ into $Z_B$. If $\dim K>\beta_B$, the antipodal argument in the proof of
			Theorem~\ref{th:error}, applied to a sphere in $K$, gives two points with the same image. If
			$\dim K\le\beta_B$, Theorem~\ref{th:lossy} gives an injective linear map.
			\item \emph{Incidence homeomorphisms.} The two boundary identities force $p$ to match the weak components. Restricting $F$ and its inverse to the
			cycle spaces and applying item 1 in both directions gives $\beta_A=\beta_B$. Theorem~\ref{th:lossless}
			proves sufficiency.\qedhere
		\end{enumerate}
	\end{proof}
	
	\subsection{Other norms and the Frobenius error}
	\label{sec:frobenius}
	
	The largest stagewise lower bound gives the exact operator-norm error
	(Theorem~\ref{th:error}). For the Frobenius norm, the corresponding bound
	may be strict.
	
	For $m\ge2$, restriction to $K_i$ cannot increase the Frobenius norm.
	Thus~\eqref{eq:gp-multi-rank} and singular-value approximation give
	\[
	\min_{S\in\mathcal S}\|T-S\|_F^2
	\ \ge\ \max_{1\le i<m}\ \sum_{j>\beta_i}\sigma_j(T|_{K_i})^2 .
	\]
	If all intermediate kernels coincide with $K$, truncate $T|_K$ to rank at
	most $r=\min_{1\le i<m}\beta_i$ and leave $T$ unchanged on $K^\perp$.
	Since $T(K)\subseteq Z_m$, this preserves the boundary, satisfies every
	rank constraint and attains equality.
	
	\emph{Unequal kernels.} Take a four-edge directed path, then collapse its first two edges to obtain a
	two-edge path, then collapse all vertices to a one-loop graph, and terminate at a one-vertex four-loop
	graph. Here $K_1=\operatorname{span}(\mathbf e_1,\mathbf e_2)$, $K_2=\RR^4$, $\beta_1=0$, $\beta_2=1$. For
	$T=\operatorname{diag}(2,2,1,1)$ the squared lower bound is $\max(8,6)=8$, while every feasible product
	annihilates $K_1$ and has rank at most one. The first two coordinates contribute $8$ and the last two at
	least $1$, attained by $S=\operatorname{diag}(0,0,1,0)$ via the rank criterion. Thus the squared optimum
	is $9$.
	
	For an identity endpoint on a closed chain with identity assignments and feasible stages, all $K_i$ equal $Z_0$. If $r<\beta_0$, the optimal operator and Frobenius errors are $1$ and $\sqrt{\beta_0-r}$, respectively. A directed triangle sent through a spanning tree and back has both errors equal to one.
	
	The Frobenius problem for unequal kernels has an equivalent geometric form.
	
	\begin{proposition}[Reduction to nested subspaces]\label{prop:schubert}
		Under the hypotheses of Theorem~\ref{th:gp-multistage} with $m\ge2$, put
		\[
		d_0=0,\qquad d_i=\max\{d_{i-1},\dim K_i-\beta_i\}\quad(1\le i<m).
		\]
		For every unitarily invariant norm,
		\[
		\min_{S\in\mathcal S}\|T-S\|=\min_N\|T\Pi_N\|,
		\]
		where $N$ ranges over the $d_{m-1}$-dimensional subspaces of $K_{m-1}$ with
		$\dim(N\cap K_i)\ge d_i$ for all $1\le i<m$, and $\Pi_N$ denotes orthogonal projection onto $N$.
	\end{proposition}
	
	\begin{proof}
		For a product $S$, the spaces $K_i\cap\ker S$ are nested. By Theorem~\ref{th:gp-multistage} each has dimension at least $\dim K_i-\beta_i$, hence at least $d_i$. Starting with $N_0=0$, extend $N_{i-1}$ to a $d_i$-dimensional subspace $N_i$ of $K_i\cap\ker S$. Then $N=N_{m-1}$ is admissible and
		\[
		\|T\Pi_N\|=\|(T-S)\Pi_N\|\le\|T-S\|.
		\]
		Conversely, for any admissible $N$ set $S=T(I-\Pi_N)$. Since $N\subseteq K_m$, $B_m S=Q_m$. The map kills $N\cap K_i$, so its restriction to $K_i$ has rank at most $\dim K_i-d_i\le\beta_i$ for $i<m$. Thus $S$ factors and has error $\|T\Pi_N\|$. The intersection conditions are closed rank conditions on a compact Grassmannian, so the minimum is attained.
	\end{proof}
	
	Theorem~\ref{th:error} evaluates the operator-norm minimum. The intersection conditions define a Schubert variety of subspaces $N$. The squared Frobenius objective $\operatorname{tr}(\Pi_N T^\top T)$ is linear in the orthogonal projector $\Pi_N$. If $d_{m-1}=0$, the only candidate is $N=0$.
	
	\begin{proposition}[Frobenius error for invariant subspaces]\label{prop:flag-cost}
		Under Proposition~\ref{prop:schubert} put $K_0=0$, $K=K_{m-1}$ and $B=\Pi_K T^\top T|_K$.
		Suppose $B K_i\subseteq K_i$ for every intermediate $i$.
		Diagonalize $B$ on each increment $K_i\ominus K_{i-1}$, pricing each orthonormal eigenvector by its eigenvalue. At stage $i$ select the $d_i-d_{i-1}$ cheapest unselected vectors available in $K_i$. Their total price over all stages is the minimum squared Frobenius error.
		For rational data the minimum error can be approximated to prescribed additive accuracy in polynomial bit time.
	\end{proposition}
	\begin{proof}
		Self-adjointness makes the increments invariant. For a feasible $N$, the diagonal entries $p_j$ of $\Pi_N$ in this eigenbasis lie in $[0,1]$ and sum to $d_{m-1}$. The prefix sum through $K_i$ is $\operatorname{tr}(\Pi_N\Pi_{K_i})\ge\dim(N\cap K_i)\ge d_i$. The squared cost is $\sum_j\lambda_j p_j$. The relaxation with just these prefix bounds, total and box constraints is integral. In cumulative-sum variables these are integer difference bounds, with a totally unimodular constraint matrix. A binary solution gives a feasible coordinate subspace. At each stage an optimal selection can be made to contain the greedy choices by swapping out a weakly costlier selected vector in that prefix, keeping the earlier choices. This preserves all prefix quotas.
		
		On a rational basis matrix $V$ of an increment, use the pencil
		$V^\top T^\top TV-\mu V^\top V$. Exact rational inertia tests count the eigenvalues below a trial price $\mu$. Bisect on $[0,\|T\|_F^2]$.
		Approximating every price within $\varepsilon/(2\max\{1,d_{m-1}\})$ changes the cost of any selection by at most $\varepsilon/2$, so minimizing with these prices gives squared cost within $\varepsilon$ of optimal. Rational elimination and the bisection points have polynomial bit length. For norm error $\delta$ take $\varepsilon=\delta^2/4$ and round the square root within $\delta/2$.
	\end{proof}
	
	\paragraph{Why invariance matters.}
	Start with a directed three-edge path. Collapse its first two edges to a vertex, retaining the last arc and adding one loop. Next collapse to a single vertex with one loop, then take a single vertex with four loops. Thus $K_1=\operatorname{span}\{\mathbf e_1,\mathbf e_2\}$, $K_2=\RR^3$ and $(d_1,d_2)=(1,2)$.
	Let $T$ have columns $(1,0,0,0)^\top$, $(0,1,1,0)^\top$, $(1,0,0,2)^\top$.
	Ignoring cross terms between increments gives squared cost $1+2=3$, whereas the admissible span of $\mathbf e_2$ and $\mathbf e_1-\mathbf e_3/4$ costs $2+13/17<3$.
	
	\subsection{Nonnegative chains with a free endpoint}
	\label{sec:nonneg}
	
	Using the notation of Section~\ref{sec:prefix}, we minimize
	$\dim\ker U_m$ over nonnegative transfers $T_i$, leaving the product
	$U_m=T_m\cdots T_1$ unspecified.
	
	Unless stated otherwise, the vertex assignments and edge masks $M_{i,e}$
	are fixed and satisfy the directed feasibility criterion of
	Proposition~\ref{th:g51-connect}. Each column must represent a nonnegative
	flow within its mask. The columns can be chosen independently, whereas
	prescribing the endpoint couples these choices across stages.
	
	\paragraph{Feasible columns from paths and circulations.}
	\label{sec:columns}
	
	For $j=(i,e)$, let $\mathcal F_j$ be the feasible set in~\eqref{eq:paths} with
	\[
	s=p_i(s(e)),\qquad t=p_i(t(e)),\qquad M=M_{i,e}.
	\]
	Extend vectors on each mask by zero to the full edge space.
	
	\begin{lemma}[Small families of realizable columns]
		\label{lem:family}
		In polynomial time one can construct a nonempty finite set
		$\mathcal W_j\subseteq\mathcal F_j$ with the same affine hull as $\mathcal F_j$.
		Every member is the indicator of a simple path or that indicator plus the
		indicator of one simple directed cycle.
		In particular its entries lie in $\{0,1,2\}$.
	\end{lemma}
	
	\begin{proof}
		Let $J$ be the union of all feasible supports.
		For an allowed edge $a=(u,v)$, with $\leadsto$ denoting reachability in $M$,
		\begin{equation}\label{eq:allowed-edge}
			a\in J\ \Longleftrightarrow\
			(s\leadsto u\text{ and }v\leadsto t)\ \text{ or }\ v\leadsto u .
		\end{equation}
		The first alternative gives a walk through $a$.
		The second gives a cycle that can be added to a feasible path.
		Necessity follows from~\eqref{eq:paths}.
		If $J$ is empty take $\mathcal W_j=\{0\}$, using the empty path. Otherwise choose one integral witness per attainable edge using these searches, and average them to obtain $w$ positive
		on $J$.
		Then
		\begin{equation}\label{eq:affine}
			\operatorname{aff}\mathcal F_j=w+V,\qquad V=Z_i\cap\RR^J.
		\end{equation}
		Differences belong to $V$, and sufficiently small perturbations of $w$ in $V$	remain feasible.
		
		Take a fundamental cycle basis $d_1,\ldots,d_r$ of the signed cycle space on $J$, with entries in $\{0,1,-1\}$, using a spanning forest of its underlying multigraph.
		With $\varepsilon=\tfrac12\min_{a\in J}w_a$, the vectors $w$ and
		$w+\varepsilon d_k$ are feasible and affinely span~\eqref{eq:affine}.
		Decompose these $r+1$ vectors by~\eqref{eq:paths}.
		Collect every resulting path indicator, including zero when appropriate. Choose one such path $P_0$ and, for every cycle appearing in the decompositions, add $\chi_{P_0}+\chi_C$ to the collection.
		Its affine hull contains all the decomposed vectors, since each cycle vector is a difference of two members.
		All members are feasible.
		The witnesses use walks of polynomial length and the subsequent decompositions can use the common denominator $2|J|$.
		There are only polynomially many paths and cycles in this construction.
	\end{proof}
	
	\subsection{An exact test for the whole chain}
	\label{sec:block}
	
	In Figure~\ref{fig:opening}, direct pours to $H$ and $B$ can each have
	rank two, yet every nonnegative product through $H$ has rank one.
	
	To test the whole chain, define the block map
	$\mathcal L_T:\bigoplus_{i=0}^{m-1}X_i\to\bigoplus_{i=1}^m X_i$ by
	\begin{equation}\label{eq:block}
		\mathcal L_T(x_0,\ldots,x_{m-1})
		=(T_1x_0-x_1,\ldots,T_{m-1}x_{m-2}-x_{m-1},T_mx_{m-1}).
	\end{equation}
	For $m=1$, $\mathcal L_T=T_1$. For $m=2$, its matrix is
	\[
	\begin{pmatrix}T_1&-I\\0&T_2\end{pmatrix}.
	\]
	The block map has the same nullity as $T_m\cdots T_1$, while its columns
	can be chosen independently.
	
	Let $\mathcal J=\{(i,e):1\le i\le m,\ e\in E_{G_{i-1}}\}$, and let
	$\iota_i$ insert $X_i$ into the $i$th output block. Define
	\begin{equation}\label{eq:aug}
		b_{i,e}=\begin{cases}0&i=1,\\ -\iota_{i-1}\mathbf e_e&i>1,\end{cases}
		\qquad
		Y_{i,e}=\operatorname{span}\{b_{i,e}+\iota_i y:y\in\mathcal F_{i,e}\}.
	\end{equation}
	The fixed entry $-1$ in each intermediate column enforces consistency
	between consecutive edge states.
	
	\begin{theorem}[Multistage nonnegative spill: formula and algorithm]
		\label{th:rado}
		Use the fixed feasible masks and assignments of Section~\ref{sec:nonneg}.
		\begin{enumerate}
			\item \emph{Formula.}
			The least nullity of the product is
			\begin{equation}\label{eq:rado}
				\boxed{\displaystyle
					\min_{T_1,\ldots,T_m}\dim\ker(T_m\cdots T_1)=
					\max_{F\subseteq\mathcal J}
					\left\{|F|-\dim\sum_{j\in F}Y_j\right\}.}
			\end{equation}
			
			\item \emph{Algorithm.}
			For explicit graphs, assignments and masks, a deterministic polynomial-time algorithm computes the minimum and constructs integral factors attaining it.
			Each column of these factors consists of a simple path, possibly of length zero, plus at most one simple directed cycle in its own mask.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Formula.}
			Projection onto $x_0$ is a linear isomorphism
			\[
			\ker\mathcal L_T \ \cong\ \ker(T_m\cdots T_1).
			\]
			The first $m-1$ block equations uniquely reconstruct the intermediate
			states from $x_0$.
			The last equation requires the final output to vanish.
			This argument also works for zero-dimensional edge spaces.
			
			Put $n=|\mathcal J|$.
			For any $F$ the corresponding columns of $\mathcal L_T$ have rank at most $\dim\sum_{j\in F}Y_j$.
			The other columns add at most $n-|F|$ to the rank, proving the lower bound.
			For	the converse use the finite labeled sets
			\[
			\mathcal A_j=\{b_{i,e}+\iota_i y:y\in\mathcal W_j\},\qquad j=(i,e),
			\]
			from Lemma~\ref{lem:family}.
			The affine hull assertion implies $\operatorname{span}\mathcal A_j=Y_j$, including the fixed coordinate.
			Let $d$ be the maximum in~\eqref{eq:rado}.
			Perfect's partial transversal form of Rado's theorem~\cite{rado,perfect} gives independent representatives for $n-d$ labels.
			Fill the remaining labels arbitrarily from their nonempty sets.
			The resulting feasible matrix attains rank $n-d$.
			
			\item \emph{Algorithm.}
			Use labeled copies even if two vectors are identical. On the
			disjoint union of the $\mathcal A_j$, intersect the linear matroid of
			their vectors with the partition matroid allowing at most one member
			per label~\cite[Chapter~41]{schrijver}. A maximum common independent
			set has size $n-d$ by item~1. Fill the remaining labels as in item~1
			and read off the flow parts. The ground set has polynomial size and
			rational rank tests use polynomial bit complexity. Every chosen column
			comes from $\mathcal W_j$, so by Lemma~\ref{lem:family} it is integral
			and has the stated form.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{corollary}[Simultaneous optimality on all intervals]\label{cor:interval}
		Under the hypotheses of Theorem~\ref{th:rado}, one can construct in deterministic polynomial time a single chain of rational nonnegative pours such that
		\[
		\operatorname{rank}(T_b\cdots T_a)
		=\max_{S_a,\ldots,S_b}\operatorname{rank}(S_b\cdots S_a)
		\qquad(1\le a\le b\le m),
		\]
		where each $S_i$ obeys its own stage constraints. The same assertion holds for independent feasible rational positive amount laws.
	\end{corollary}
	\begin{proof}
		For each interval, obtain an optimal tuple from Theorem~\ref{th:rado} or, with amount laws, Corollary~\ref{cor:observed} below. Extend it to the whole chain by arbitrary feasible stages from a fixed feasible tuple. This uses independence across stages.
		Start from the fixed feasible rational tuple and process the intervals in any order. Given the current tuple $T$ and the next witness $S$, interpolate each factor by $(1-t)T_i+tS_i$ for $0\le t\le1$. All constraints are convex.
		For each previously processed interval choose a maximal-rank minor nonzero at $t=0$ and for the new interval choose one nonzero at $t=1$. Use the constant one for rank zero.
		A minor of order $r$ on an interval of length $s$ has degree at most $rs$.
		Put $p=\max_{0\le i\le m}\max\{1,\dim X_i\}$. The product of the chosen minors is nonzero and has degree at most
		\[
		D=p\sum_{s=1}^m s(m-s+1)=p\,m(m+1)(m+2)/6 .
		\]
		At least one of the $D+1$ points $j/D$, $0\le j\le D$, preserves all these ranks. Exact rank tests find such a point.
		A common denominator for the starting tuple and all interval witnesses has polynomial bit length, since there are polynomially many entries. Each interpolation multiplies the common denominator by at most $D$, and all entries remain bounded by the largest witness entry. Matrix products and rank tests therefore have polynomial bit cost.
	\end{proof}
	
	\paragraph{Why simultaneous optimality can require fractions.}
	Take four graphs on the same two vertices with $2,3,3,2$ parallel edges, respectively, all directed from $u$ to $v$. Use identity assignments. Choose masks given by the positions that are nonzero for some parameter value in
	\[
	T=\begin{pmatrix}1&0\\0&1\\0&0\end{pmatrix},\qquad
	U(t)=\begin{pmatrix}t&0&0\\1-t&0&1\\0&1&0\end{pmatrix},\qquad
	V=\begin{pmatrix}1&0&1\\0&1&0\end{pmatrix},
	\qquad 0\le t\le1 .
	\]
	The first column of $U$ may use either of the first two rows or both. Incidence forces each column sum to equal one, so these are all feasible factors. Since
	$\det U(t)=-t$ and $\det(VU(t)T)=t-1$, the two ranks are simultaneously maximal exactly when $0<t<1$. Then $T,V,U(t)T,VU(t)$ all have rank two. Each interval alone has an integral optimizer at $t=0$ or $t=1$, but every chain optimizing all intervals uses a fractional entry. The example also preserves unit edge weights.
	\paragraph{Why affine hulls suffice.}
	For $i>1$ taking the linear span of a feasible set before augmentation
	can give the wrong space in~\eqref{eq:aug}.
	For instance, a	singleton $\{y\}$ with $y\ne0$ gives one augmented line. Allowing all scalar multiples before augmentation gives two dimensions. Equation~\eqref{eq:affine} retains exactly the needed information.
	
	The rank bound for the affine hulls also follows from the zero submatrix
	criterion~\cite[Theorem~3]{bhz}.
	Lemma~\ref{lem:family} ensures attainment by actual flows with small integral coefficients.
	
	\paragraph{A certificate for the loop example.}
	In Figure~\ref{fig:puzzle} consider the two labels at the first stage and the
	label of the loop at the second.
	The first two spaces together span the $uv$	and $ww$ coordinates of $H$.
	The loop column of the block map is $(-\mathbf e_{ww},0)$, already in this span.
	These three labels have defect one.
	This certifies the loss without choosing the factors.
	
	\paragraph{Sharpness of the entry bound.}
	Take two parallel source edges $u\to v$, with the identity assignment to a
	receiver consisting of $uv$ and $vu$.
	Feasible columns have form $(1+a,a)^\top$ with $a\ge0$.
	The only binary column is $(1,0)^\top$, while $(1,0)^\top$ and $(2,1)^\top$ together give an injection.
	Thus an optimal integral matrix can require the entry two.
	
	\paragraph{Comparing the chain with direct pours.}
	In Theorem~\ref{th:rado} we can compute the defect of a chosen label set one receiver at a time. Write $E_i=E_{G_i}$, let $T_i^0$ be any reference transfer formed from one permitted path per input, and write $X_i[F]$ for vectors supported on $F$. The empty path is allowed for coincident ends.
	
	For each input $e$ of stage $i$, let $V_{i,e}$ be the span of differences of its permitted path vectors and the indicators of all directed cycles in its mask. By~\eqref{eq:paths}, this is the direction space of the column's affine hull. These spaces can also be obtained without listing paths by Lemma~\ref{lem:family}.
	
	\begin{proposition}[When direct spills suffice]\label{prop:route-test}
		Choose arbitrary subsets $F_i\subseteq E_{i-1}$ for $1\le i\le m$, and $F_{m+1}=\varnothing$. Starting with $J_0=X_0[F_1]$, form
		\[
		W_i=T_i^0 J_{i-1}+\sum_{e\in F_i}V_{i,e},\qquad
		J_i=W_i\cap X_i[F_{i+1}],\qquad
		b_i=\dim W_i-\dim J_i .
		\]
		The minimum chain loss is
		\[
		\ell^+=\max_{F_1,\ldots,F_m}\left(|F_1|-\sum_{i=1}^m b_i\right).
		\]
		Consequently, if $D$ is the largest of the direct nonnegative spills from $G_0$ to the successive receivers under the composite assignments, then with unrestricted masks
		\[
		\ell^+=D\quad\Longleftrightarrow\quad
		\sum_i b_i\ge |F_1|-D\quad\text{for every choice of the }F_i .
		\]
		The test is independent of the reference paths.
	\end{proposition}
	
	\begin{proof} In~\eqref{eq:rado} take the subset of column labels represented by the $F_i$. After the first stage their span in block one is $W_1$. Inductively the span through stage $i$ has intersection $W_i$ with its last block, viewing that block as a coordinate subspace. To add stage $i+1$, first adjoin its direction spaces for the selected labels, supported in the new block. Linear combinations of its selected reference columns have the form
		$(-v,T_{i+1}^0 v)$ for $v\in X_i[F_{i+1}]$, using the last two blocks.
		
		The previous coordinates cancel precisely when $v\in J_i$. Thus the intersection with the new last block is $W_{i+1}$. In the projection onto all earlier blocks the new span has gained $|F_{i+1}|-\dim J_i$ dimensions. Its full dimension has therefore increased by
		$|F_{i+1}|-\dim J_i+\dim W_{i+1}$. Telescoping gives final dimension $\sum_{i=2}^m |F_i|+\sum_i b_i$, since $J_m=0$. Subtract this from $\sum_i|F_i|$ and apply Theorem~\ref{th:rado}. Changing the reference on $J_{i-1}$ changes its image only by vectors already included in $\sum_{e\in F_i}V_{i,e}$.
		
		Every prefix is a feasible direct pour when masks are unrestricted. Its nullity is at least the direct spill and at most the full product nullity. Hence $D\le\ell^+$, giving the criterion.
	\end{proof}
	A violating family of subsets certifies strict inequality. Enumerating all families can still take exponential time.
	
	\subsection{Observation at the receiver and preservation of amount}
	\label{sec:variations}
	
	A linear observation modifies only the last block of~\eqref{eq:block},
	while amount laws restrict each column independently. Both preserve
	the applicability of~\eqref{eq:rado}.
	
	\begin{corollary}[Terminal observations, amount laws and sparse optimal columns]\label{cor:observed}
		\leavevmode
		\begin{enumerate}
			\item \emph{Terminal observations.}
			For a fixed linear observation $L:X_m\to W$ the formula~\eqref{eq:rado} computes the least nullity of
			$LT_m\cdots T_1$ if its last block uses $W$ in place of $X_m$ and
			$\iota_m Ly$ in place of $\iota_m y$.
			Integral factors attaining the optimum still exist, and the construction takes polynomial time for an explicitly given rational observation matrix. This includes a quotient by a rational subspace of unknown terminal contents.
			
			\item \emph{Amount laws.}
			One may also impose a positive weighted	amount law~\eqref{eq:volume} at each stage, provided every column is	feasible.
			Using the constrained column sets in~\eqref{eq:aug} again
			gives~\eqref{eq:rado}, with or without the observation of item~1.
			For	rational data an optimal rational family can then be constructed in polynomial time.
			Integrality need not hold with the amount laws.
			
			\item \emph{Sparse optimal columns.}
			Under these amount laws, one chain maximizing $\operatorname{rank}(LT_m\cdots T_1)$ can be chosen with the following properties simultaneously for every column, and the
			construction of item~2 attains them.
			\begin{enumerate}[label=(\alph*)]
				\item Its support has cycle rank at most one in the underlying
				undirected multigraph, counting loops and parallel edges.
				
				\item It is a convex combination of at most two simple directed path indicators, or one such indicator plus a nonnegative multiple of one simple directed cycle indicator.
				Use the zero path for coincident ends.
			\end{enumerate}
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Terminal observations.}
			The last block equation becomes $LT_mx_{m-1}=0$.
			The kernel isomorphism, the affine spanning argument and the matroid construction in the proof of Theorem~\ref{th:rado} are unchanged.
			
			\item \emph{Amount laws.}
			The proof of Theorem~\ref{th:rado} uses only that the column sets
			are nonempty and vary independently, and that each has a finite family
			of members with the same affine hull.
			Write a typical constrained	column set on its mask $M$ as
			\[
			F_a=\{y\ge0:B_My=\mathbf e_t-\mathbf e_s,\ b^\top y=a\},
			\qquad b>0,
			\]
			where $B_M$ retains the allowed incidence columns.
			Each $F_a$ is a	nonempty polytope, bounded by positivity of $b$.
			The vertices of $F_a$ affinely span it. For rational data, start with one feasible vertex and compute equations for the affine hull of the vertices selected so far. Maximize and minimize the left side of each equation over $F_a$. If an equation fails, add a violating optimal vertex.
			These linear programs have vertices of polynomial encoding
			size~\cite{gp14-schrijver}.
			One can select a vertex on an optimal face by successively minimizing coordinates there.
			Each enlargement increases the affine dimension.
			Use these vertex families for matroid intersection as in Theorem~\ref{th:rado}, filling unused labels from the same families.
			Keep the original flow vertex with each labeled	block column, even when distinct vertices give the same observed column under $L$.
			The failure of integrality is shown by the example after this proof.
			
			\item \emph{Sparse optimal columns.}
			Using all vertices for real data, or the spanning families of item~2 for rational data, gives an optimum consisting entirely of vertices. Fix such a vertex $y$ of $F_a$ with support $S$.
			\begin{enumerate}
				\item [(a)] The precise vertex test is
				\begin{equation}\label{eq:sparse-column}
					y\text{ is extreme in }F_a
					\quad\Longleftrightarrow\quad
					\ker B_S\cap\ker b_S^\top=\{0\}.
				\end{equation}
				Indeed, a nonzero direction in the intersection permits small
				perturbations of both signs on $S$.
				Conversely, any nontrivial midpoint representation gives such a direction by subtraction, since nonnegativity forces both terms to vanish off $S$.
				Thus $\dim\ker B_S\le1$, which is the support bound.
				
				\item [(b)] Decompose $y$ by~\eqref{eq:paths}.
				Every term of positive weight is supported on $S$.
				Differences of path indicators lie in $\ker B_S$, so by~(a) the path indicators lie in an affine space of dimension at most one.
				A line contains at most two binary vectors, by projection onto a nonconstant coordinate.
				If a cycle occurs, its indicator spans $\ker B_S$, and every cycle in the decomposition has the same indicator.
				Two distinct simple paths with the same ends each contain an edge missing from the other.
				Their difference has both signs and	cannot be a multiple of that cycle indicator.
				Hence only one path is used in this case.
			\end{enumerate}
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\paragraph{Relation to constrained flows.}
	The single-column cycle bound is a basic feasible solution property.
	Xiao, Thulasiraman and Xue~\cite[Lemmas~2 and~3, Fig.~2]{xiao}
	give the corresponding cycle and nonzero signed delay conditions
	for bases of a delay-constrained routing relaxation. Here the amount
	is an equality. The block argument lets us impose the support bound
	at every stage while preserving the optimal observed rank.
	
	\paragraph{Sharpness and independence.}
	Consider a direct edge and a two-edge route with the same ends. Give all three edges weight one. Amount $3/2$ forces half of each path, attaining both
	bounds and precluding integrality. With a direct edge and a disjoint
	loop, both of unit weight, the same amount forces the path plus half
	the loop. For unit amounts and unit weights, distinct ends instead
	force direct edges by Proposition~\ref{prop:volume}. Extra capacities
	can invalidate the conclusion. A unit flow on three parallel edges of unit weight
	with capacity $1/3$ each must use all three, giving cycle rank two.
	
	\paragraph{Several column equations.}
	More generally, replace $b^\top y=a$ by $Dy=c$ in each column,
	keeping the column sets nonempty, bounded and independent.
	Put $h=\operatorname{rank}(D|_{\ker B_M})$ for that column.
	At a vertex $D$ is injective on $\ker B_S$ by the same perturbation
	test, so the support has cycle rank at most $h$. At most $h+1$ path
	and cycle terms together suffice. Indeed the augmented vectors
	$(\chi_P,1)$ and $(\chi_C,0)$ on $S$ span at most $1+\dim\ker B_S$
	dimensions, by subtracting one fixed augmented path from every other
	one. In a conic representation of $(y,1)$, a dependence among active
	vectors allows a coefficient to be reduced to zero while keeping all
	coefficients nonnegative. Repeat until independent. Both bounds are
	attained on $h+1$ parallel edges by fixing the first $h$ shares
	to $1/(h+1)$ in a unit flow.
	
	\begin{corollary}[Integral transfers attain the least loss]\label{cor:integral-spill}
		Fix feasible assignments along a chain, possibly of length one.
		\begin{enumerate}
			\item \emph{Signed pours.} Without masks or amount laws, integral
			factors attain the minima~\eqref{eq:chain} simultaneously at every
			stage. In particular integral transfers attain $\spill_B(p)$.
			\item \emph{Nonnegative pours.} With independent feasible masks and no
			amount laws, integral factors attain the minimum~\eqref{eq:rado}. In
			particular integral transfers attain $\spill_B^+(p)$.
			\item \emph{Amount laws.} With amount laws an integral pour need not
			exist.
		\end{enumerate}
	\end{corollary}
	\begin{proof}\leavevmode
		\begin{enumerate}
			\item \emph{Signed pours.} The cumulative boundaries $Q_i$ are integral, so each $K_i$ has a
			rational basis. In the proof of Theorem~\ref{th:flags}, item~2, each
			enlargement of $N_{i-1}$ inside $K_i$ can use rational vectors, so the
			optimal $N_i$ can be chosen rational. The composite assignment from
			$G_0$ to $G_m$ is feasible, and the integral construction following
			Theorem~\ref{th:lossy} gives an integral lift $U_m$ of $Q_m$ with kernel
			$N_m$. Theorem~\ref{th:gp3-intfactor}, items~2 and~3, applied to
			$T=U_m$ realizes the whole sequence $(N_i)$ with integral factors.
			\item \emph{Nonnegative pours.} Theorem~\ref{th:rado}, item~2, constructs integral factors
			attaining the minimum.
			\item \emph{Amount laws.} In the paragraph on sharpness and independence after
			Corollary~\ref{cor:observed}, the amount $3/2$ forces the entries
			$1/2$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\subsection{Shared capacities and other convex restrictions}
	
	Shared capacity constraints $Tw\le c$ couple the columns, so~\eqref{eq:rado}
	may underestimate the least loss. For convex restrictions, the block
	matrix~\eqref{eq:block} reduces the problem to maximizing rank over the
	affine hull of the feasible set.
	
	\begin{proposition}[Coupled convex constraints: generic attainment and randomized computation]\label{prop:convex}
		Fix the assignments. Let $\mathcal T$ be a nonempty convex set of
		tuples of stage maps satisfying the incidence equations.
		\begin{enumerate}
			\item \emph{Generic attainment.} The least nullity of the product over
			$\mathcal T$ equals the least nullity over $\operatorname{aff}\mathcal T$
			and is attained on a relatively open dense subset of $\mathcal T$.
			\item \emph{Randomized computation.} For explicit rational linear
			inequalities, the value can be computed in randomized polynomial time
			with one-sided error, together with a feasible tuple realizing the reported value.
		\end{enumerate}
	\end{proposition}
	\begin{proof}\leavevmode
		\begin{enumerate}
			\item \emph{Generic attainment.} The nullity of the product equals that of $\mathcal L_T$, whose
			entries are affine in the tuple. Let $r$ be its largest rank on the
			affine hull. If $r=0$, every tuple is optimal. Otherwise an $r$-rowed
			minor attaining nonzero determinant somewhere on the hull is a nonzero
			polynomial in affine coordinates. Its nonvanishing set is open and
			dense there. Intersect with the relative interior of $\mathcal T$,
			which is open in the hull and dense in $\mathcal T$.
			\item \emph{Randomized computation.} Find a feasible rational tuple by linear programming~\cite{gp14-schrijver}. For each defining inequality maximize $t$ subject to feasibility, $0\le t\le1$ and slack at least $t$ in that inequality. A zero optimum identifies a forced equality. For each positive optimum retain a rational witness of polynomial bit length. Their average makes every unforced inequality strict, so the forced equalities together with the given equations define the affine hull. Compute rational affine coordinates by elimination.
			Let $N$ be the number of columns of $\mathcal L_T$. If $N=0$, return nullity zero and the feasible tuple. Otherwise set
			$D=2^{\lceil\log_2(2N)\rceil}$. Sample each free coordinate
			independently and uniformly from $\{1,\ldots,D\}$ using $\log_2 D$
			bits. Since the entries of $\mathcal L_T$ are affine in the free
			coordinates, the chosen nonzero $r\times r$ minor is a polynomial
			of total degree at most $r$ (use the constant $1$ for $r=0$). By the Schwartz--Zippel
			lemma~\cite{schwartz}, it vanishes with probability at most $r/D$.
			Thus the sampled rank equals $r$ with
			probability at least $1/2$ and never exceeds it.
			To produce feasible factors, let $T^0$ be the relative interior point obtained by averaging the slack witnesses (use any feasible point if all inequalities are tight).
			For a sampled affine tuple $S$, put $T(t)=(1-t)T^0+tS$.
			For each inequality with positive slack $a$ at $T^0$ and negative slack $-b$ at $S$, impose $t\le a/(a+b)$. The minimum of these bounds and $1$ is a positive rational $\eta$.
			The tuple is feasible on $[0,\eta]$. A minor witnessing the sampled rank at $t=1$ has degree at most $N$, so at one of the $N+1$ points $j\eta/N$, $0\le j\le N$, the rank is at least the sampled rank.
			Keep a feasible tuple of largest block rank $r'$ over all points and independent trials. Its product has nullity $N-r'$ by the kernel isomorphism. The slack ratios, interpolation points and rank tests have polynomial bit cost. The reported nullity is attained, and the probability that it exceeds the optimum after $k$ trials is at most $2^{-k}$.\qedhere
			
		\end{enumerate}
	\end{proof}
	
	\begin{corollary}[Testing a prescribed nonnegative kernel]\label{cor:kernel-test}
		Fix an assignment and masks for a single pour $A\to B$.
		For a subspace $K\subseteq\ker(PB_A)$, let $\mathcal P_K$ be the polyhedron of admissible nonnegative transfers annihilating $K$. Put $r=|E_A|-\dim K$.
		The kernel $K$ is attainable exactly when $\mathcal P_K$ is nonempty and some minor of order $r$ is nonzero as a polynomial on $\operatorname{aff}\mathcal P_K$.
		For rational input, including a rational basis of $K$, a randomized polynomial-time test returns a rational witness on acceptance. It never accepts an unattainable kernel and misses an attainable one with probability at most $2^{-k}$ after $k$ trials.
	\end{corollary}
	\begin{proof}
		Impose $Tv=0$ on each basis vector of $K$. For rational input, linear programming tests feasibility.
		If $r>|E_B|$, reject since $T$ has only $|E_B|$ rows. Every feasible matrix has rank at most $r$, with equality precisely for kernel $K$. Proposition~\ref{prop:convex} with one stage gives the criterion and the feasible samples. Accept only a sample of rank $r$. For $r=0$ use the empty minor.
	\end{proof}
	
	\begin{proposition}[Deterministic optimization with rank-one directions]\label{prop:rank-one}
		In Proposition~\ref{prop:convex}(2), assume the feasible tuples are given by explicit rational linear constraints.
		Suppose the direction space of the affine hull of their block matrices has a supplied polynomial-size spanning family of rational rank-one matrices of polynomial bit length.
		Then one can test feasibility and, when feasible, construct a minimum-nullity tuple deterministically in polynomial bit time. The same condition after imposing $TK=0$ gives a deterministic test in Corollary~\ref{cor:kernel-test}.
	\end{proposition}
	\begin{proof}
		Use Proposition~\ref{prop:convex} to test feasibility, find forced equalities and obtain a rational relative interior point with block matrix $A$. Select a basis of size $s$ from the supplied directions and lift it to the affine hull of the tuples. Factor each direction $D=u_jv_j^\top=D_{:,b}D_{a,:}/D_{ab}$ using any $D_{ab}\ne0$. The affine family is $A+U\operatorname{diag}(t)V^\top$. The identity
		\[
		\operatorname{rank}\begin{pmatrix}A& U\operatorname{diag}(t)\\-V^\top&I_s\end{pmatrix}
		=s+\operatorname{rank}\bigl(A+U\operatorname{diag}(t)V^\top\bigr)
		\]
		follows by eliminating the lower right identity. Each of the last $s$ columns varies independently on an affine line. Each minor is multiaffine in $t$. By interpolation in one variable at a time, a nonzero minor cannot vanish on the entire Boolean cube. Hence a maximum rank is attained with every $t_j\in\{0,1\}$. Give the fixed columns one candidate each and the varying columns their two endpoint candidates. Linear and partition matroid intersection, as in Theorem~\ref{th:rado}, selects a largest independent partial transversal~\cite[Chapter~41]{schrijver}. Fill the remaining labels arbitrarily. This maximizes rank on the affine hull.
		
		Lift the chosen point to a tuple $S$. As in Proposition~\ref{prop:convex}, a positive rational initial segment from the relative interior tuple toward $S$ stays feasible. A witnessing minor of the original block matrix is nonzero at $S$, and its degree on this line is at most its number $N$ of columns. If the reference already equals $S$, it is optimal. Otherwise at least one of $N+1$ distinct rational points on that segment attains the affine optimum. Rational elimination, the slack ratios and these grid points have polynomial bit length. For Corollary~\ref{cor:kernel-test} first enforce $TK=0$ and test for rank $|E_A|-\dim K$.
	\end{proof}
	
	\paragraph{A checkable case for prescribed kernels.} For each input $e$ delete every receiving coordinate forced to zero by the feasible polyhedron, and let $V_e$ be the signed cycle space on its remaining edges, extended by zero. The directions are precisely the matrices with $D_e\in V_e$ and $DK=0$, since all remaining entries are positive at a relative interior point. If the $V_e$ are nested, extend bases successively to a common basis $u_j$ of their sum. Write $D=\sum_j u_j v_j^\top$. Each $v_j$ vanishes at columns whose spaces omit $u_j$, and must annihilate $K$. For each $j$ a basis for this linear system gives rank-one generators by taking one coefficient row at a time. This also works for any supplied rational basis of polynomial bit length in which each $V_e$ is a coordinate subspace.
	
	\paragraph{A checkable case for capacity constraints.} Assume independent stage polyhedra with incidence, nonnegativity, masks and one box constraint $Tw\le c-y$ per stage. After deleting forced zeros, if all column cycle spaces at a stage coincide with $V$, the remaining direction constraints are $D_e\in V$ and $Dw\in V_0$, where $V_0$ is the subspace of $V$ zero on the always-tight capacity rows. Extend a basis of $V_0$ to one of $V$. For basis vectors outside $V_0$ require $v_j^\top w=0$. Other coefficient rows are free. Each direction occupies one stage block, so rank one is preserved. Neither application assumes that arbitrary masks have such a basis.
	
	\paragraph{A limitation of both tests.}
	Take four parallel arcs on each side with matching endpoints. Allow column $i$ to use arcs $i,i+1$ cyclically. Let $T^0$ put half the mass on each allowed arc. Every direction has columns $D_i=a_i(\mathbf e_i-\mathbf e_{i+1})$.
	With $w=c=\ones$ and $y=0$, the column sums force all row bounds tight. Hence $D\ones=0$ and all $a_i$ are equal.
	Alternatively, drop capacities and impose $Tk=0$ for $k=(1,-1,1,-1)^\top$.
	Then $T^0k=0$ and $Dk=0$ forces all $a_i k_i$ equal.
	In either case small perturbations of both signs are feasible at $T^0$, and every nonzero direction has rank three since the four cyclic differences span the zero-sum space.
	
	\subsection{The cost of nonnegativity}\label{sec:gap}
	
	We compare the least signed and nonnegative losses for the same vertex assignments, with the entire final increment observed and no masks or amount constraints.
	
	Let
	\[
	C_G=\operatorname{span}(Z_G\cap X_G^+),\qquad \gamma_G=\dim C_G .
	\]
	The \emph{condensation} $\widehat G$ contracts each strongly connected
	component of $G$, deleting internal edges and retaining multiplicities.
	Although acyclic, $\widehat G$ may have positive signed cycle dimension.
	
	By circulation decomposition~\cite{g51-flows}, directed cycles span $C_G$
	and lie within strongly connected components. In each component, summing
	directed cycles covering all edges gives a positive circulation. Small
	perturbations along signed cycles remain nonnegative, so $C_G$ contains
	the entire internal cycle space. Applying~\eqref{eq:beta} gives
	\begin{equation}\label{eq:condensation}
		\beta_G-\gamma_G=\beta_{\widehat G}.
	\end{equation}
	
	\begin{theorem}[Bounds for a directed chain]\label{th:bounds}
		For a nonnegatively feasible chain, let $\ell^+$ denote its least nonnegative
		loss and put $\gamma_i=\gamma_{G_i}$. Then
		\begin{equation}\label{eq:bounds}
			\max_{1\le i\le m}(\dim K_i-\beta_i)_+
			\ \le\ \ell^+\ \le\
			\max_{1\le i\le m}(\dim K_i-\gamma_i)_+ .
		\end{equation}
		In particular the signed formula holds if each receiving graph has a
		condensation whose underlying undirected multigraph is a forest.
	\end{theorem}
	\begin{proof}
		The left side is the signed optimum. For the upper bound, suppose a nonnegative
		prefix $U_{i-1}$ has been chosen with kernel $N$, initially zero. On $K_i$ its
		image $W=U_{i-1}(K_i)$ has dimension $\dim K_i-\dim N$, since $N\subseteq K_i$.
		Fix a feasible nonnegative $T_i^0$. Choose a basis $c_1,\ldots,c_{\gamma_i}$
		of $C_{G_i}$ from directed cycle indicators. We may add an arbitrary nonnegative
		combination of them to each column of $T_i^0$ independently, preserving feasibility.
		
		Allow the combination coefficients temporarily to have either sign. The perturbations
		then range over all maps $X_{i-1}\to C_{G_i}$. Choose a projection onto $C_{G_i}$.
		After projection, the restriction to $W$ can be any map $W\to C_{G_i}$, by
		extension from $W$. Hence rank at least $r=\min(\dim W,\gamma_i)$ is possible.
		For $r>0$ a corresponding minor is a nonzero polynomial in the coefficients,
		so it cannot vanish on the entire positive orthant. Thus nonnegative coefficients
		also attain rank at least $r$. The case $r=0$ is immediate.
		
		Since $\ker(T_iU_{i-1})\subseteq K_i$, its dimension is at most
		$\dim K_i-r=\max\{\dim N,\dim K_i-\gamma_i\}$. Induct on $i$ and apply
		identity~\eqref{eq:condensation}.
	\end{proof}
	
	\begin{theorem}[Worst loss forced by a receiving architecture]\label{th:gap}
		Fix a receiver $B$, and let $\spill_B^+$ be as in Definition~\ref{def:spill}.
		Over all sources $A$ and nonnegatively feasible assignments $p$,
		the largest difference between one-step nonnegative and signed spill is
		\begin{equation}\label{eq:gap}
			\max_{A,p}\bigl(\spill_B^+(p)-\spill_B(p)\bigr)=\beta_{\widehat B}.
		\end{equation}
		Thus the two optima agree for every feasible source and assignment exactly when
		the underlying multigraph of $\widehat B$ is a forest.
	\end{theorem}
	\begin{proof}
		For one stage~\eqref{eq:bounds} bounds the difference by $\beta_B-\gamma_B$.
		Take a source star with $\beta_B$ edges and send every vertex to one vertex
		of $B$. All transported boundaries vanish. Signed columns can form a basis
		of $Z_B$, whereas nonnegative columns have maximum rank $\gamma_B$, attained
		by directed cycle indicators and zero columns. The same extremum is possible
		with an injective vertex assignment if one takes a one-vertex source with
		$\beta_B$ loops instead of the star. When $\beta_B=0$ take an isolated
		vertex. Identity~\eqref{eq:condensation} gives equality.
	\end{proof}
	
	For example, an acyclically oriented diamond has $\beta_B=1$ and $\gamma_B=0$.
	It can separate two parallel edges whose assigned endpoints are the top and
	bottom of the diamond. It cannot separate even one nonzero input from zero
	when its two ends are identified. The worst case in~\eqref{eq:gap} is taken
	over assignments. It need not occur at a particular assignment.
	
	\paragraph{A prescribed product with no vertex choices.}
	Even with one vertex per graph the prescribed product can cause hardness.
	All edges are then loops and all incidence matrices vanish. For a rational
	nonnegative endpoint matrix and an intermediate graph with $k$ loops,
	two-stage nonnegative factorization is precisely the test for nonnegative
	rank at most $k$, which is NP-hard~\cite{vavasis}.
	
	\subsection{Nonnegative identity factorization through a chain}\label{sec:nonneg-identity}
	
	With identity vertex assignments, exact nonnegative recovery along a
	closed chain depends on directed reachability and edge multiplicities.
	
	Write $n_G(u,v)$ for the number of edges $u\to v$ with $u\ne v$, and
	$\ell_G$ for the total number of loops. Since all loops have zero
	boundary, their locations are immaterial.
	
	\begin{theorem}[Nonnegative identity factorization on a graph chain]
		\label{th:gp-positive}
		Let $G_0=A,G_1,\ldots,G_m=A$ be finite directed multigraphs on the same labeled vertex set, with all vertex assignments the identity.
		A factorization of the identity by nonnegative linear edge maps
		$T_i$ with $B_iT_i=B_{i-1}$ exists if and only if both of the following conditions hold.
		\begin{enumerate}
			\item The directed reachability relation of each $G_{i-1}$ is contained in that of $G_i$ (and hence all these reachability relations are equal).
			
			\item For each intermediate graph $G_i$, $n_{G_i}(u,v)\ge n_A(u,v)$ for every ordered pair of distinct vertices, and $\ell_{G_i}\ge\ell_A$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item The adjacent reachability conditions are necessary by Proposition~\ref{th:g51-connect}.
			
			\item For each intermediate graph $M$, the prefix and suffix products give nonnegative maps $U:A\to M$ and $V:M\to A$ on edge spaces with $VU=\mathrm{id}$.
			Apply Theorem~\ref{th:contract} with identity assignments. Each region is a singleton, so the edges of $D$ are loops and each $a_e$ has the ordered endpoints of $e$.
			Distinctness gives both multiplicity bounds.
		\end{enumerate}
		Conversely, in each intermediate graph select a distinct representative edge for every source edge with matching ordered endpoints for nonloops and arbitrary loop positions for loops.
		In $G_0$ and $G_m$ use the original edges as representatives. Define $T_i$ on each selected edge of $G_{i-1}$ by the
		corresponding selected edge of $G_i$.
		This preserves its boundary.
		For any remaining edge choose a directed path in $G_i$ with the same endpoints, possible by reachability containment.
		A remaining loop may be sent to zero.
		These columns define a nonnegative boundary-conservative map.
		The representatives are followed through the entire chain and return to the original edges, proving exact identity recovery.
	\end{proof}
	
	The representative-edge and directed-path columns in the preceding construction are integral.
	The identity factorization criterion therefore also characterizes nonnegative integral identity factorization.
	For example, let $A$ be the directed triangle $1\to2\to3\to1$ and
	$M$ its reverse, with the identity vertex assignments.
	Both are strongly connected with cycle dimension one.
	The identity factors through $M$ in the signed model by Theorem~\ref{th:gp-multistage}.
	Theorem~\ref{th:gp-positive} excludes a nonnegative factorization, since $M$ contains none of the ordered edges of $A$.
	
	\Needspace{10\baselineskip}
	\section{Weighted routes}
	\label{sec:routes}
	
	The forced merging in Figure~\ref{fig:opening} extends to arbitrarily many inputs (Theorem~\ref{th:routes}). The rank depends on which receiving routes preserve the cumulative weights along each intermediate path.
	
	A \emph{route} is a directed path between the terminals. We call an
	intermediate route a \emph{branch}. Within each family, routes share
	neither internal vertices nor edges. Unless stated otherwise, pours are
	nonnegative, and we use the flow decomposition~\eqref{eq:paths}.
	
	Under amount preservation, cumulative weights determine the compatibility
	graph $\Gamma$. With free vertex assignments, Theorem~\ref{th:matching}
	gives the maximum feasible rank
	\[
	\min\{n,\nu(\Gamma)\},
	\]
	where $n$ is the number of input edges and $\nu(\Gamma)$ the matching
	number. Theorem~\ref{th:route-factor} characterizes exact factorization.
	
	For injective assignments, feasibility is polynomial-time with one
	internal vertex per branch and NP-complete with two, through a reduction
	to list edge coloring (Theorem~\ref{th:route-injective} and
	Corollary~\ref{cor:route-complexity}). Theorem~\ref{th:interaction}
	explains how nonnegativity, amount preservation and injectivity interact.
	
	\subsection{Forced merging through an intermediate graph}
	\label{sec:forced}
	
	In Figure~\ref{fig:opening} the vertex assignments are fixed. There are acyclic graphs on which suitable weights force every nonnegative amount-preserving two-stage pour to retain only the sum of the inputs even when both assignments are free.
	
	\begin{theorem}[Forced merging of all inputs]\label{th:routes}
		For every $k\ge2$ there are acyclic directed multigraphs $A,H,B$ of cycle
		dimension $k-1$ with positive edge weights, $k$ unit-weight source edges
		and a directed path $P$ in $B$, with the following properties.
		\begin{enumerate}
			\item \emph{Direct pours.}
			Direct nonnegative pours $A\to H$ and $A\to B$ can each preserve amount and have rank $k$.
			
			\item \emph{Prescribed assignments.}
			For prescribed injective vertex assignments $A\to H\to B$, each
			stage admits a nonnegative pour.
			Every pair of nonnegative transfers	$T,U$ over these assignments automatically preserves amount and satisfies
			\begin{equation}\label{eq:forced}
				UTx=(x_1+\cdots+x_k)\chi_P.
			\end{equation}
			
			\item \emph{Free assignments.}
			The weights can be chosen so that~\eqref{eq:forced} still holds
			for every pair of amount-preserving nonnegative pours when both vertex
			assignments are free, even without requiring injectivity.
		\end{enumerate}
		In both cases the two-stage spill is $k-1$.
		No support masks are imposed.
	\end{theorem}
	
	\begin{proof}
		\emph{Construction.}
		Take $A$ to consist of $k$ parallel edges $u\to v$.
		Let $H$ consist of the $k$ branches $H_i=(u,r_i,v)$.
		In $B$ take the path $P=(u,r_1,\ldots,r_k,v)$ and the $k-1$ further branches $Q_j=(u,z_j,v)$.
		All indicated internal vertices are distinct.
		Each graph has $k$ internally disjoint, edge-disjoint routes from $u$ to $v$ and no other edges.
		Thus~\eqref{eq:beta} gives cycle dimension $k-1$. Use vertex inclusions
		as the prescribed assignments.
		
		Choose $0<\theta<1$.
		Define a common potential on the vertices by
		\[
		\phi(u)=0,\qquad \phi(v)=1,\qquad
		\phi(r_i)=i/(k+1),\qquad \phi(z_j)=\theta .
		\]
		Give each graph $G$ the positive weights $w_G=B_G^\top\phi_G$, where
		$\phi_G$ is the restriction to $G$.
		For a transfer $L:G\to G'$ over	a vertex inclusion with matrix $J$, we have
		\[
		w_{G'}^\top L=\phi_{G'}^\top B_{G'}L
		=\phi_{G'}^\top J B_G=\phi_G^\top B_G=w_G^\top .
		\]
		In particular the amount law is automatic.
		
		\begin{enumerate}
			\item \emph{Direct pours.}
			The matrices $C$ with columns $\chi_{H_i}$ and $D$ with columns $\chi_P,\chi_{Q_1},\ldots,\chi_{Q_{k-1}}$ give direct pours of rank $k$ by disjoint supports.
			
			\item \emph{Prescribed assignments.}
			For any nonnegative first transfer, the two values on each branch of an individual column agree by balance at $r_i$.
			The branch values sum to one.
			Thus $T=CM$ with $M\ge0$ and $\ones^\top M=\ones^\top$.
			The two edges of $H_i$ have unique directed paths between their respective endpoints in $B$, a prefix and a suffix of $P$.
			By acyclicity and~\eqref{eq:paths} this forces the entire second map $U$, and the indicated paths realize it.
			Consequently
			\[
			UC=\chi_P\ones^\top,\qquad UT=\chi_P\ones^\top M=\chi_P\ones^\top .
			\]
			The product has kernel $\{x:\ones^\top x=0\}$, giving the asserted spill.
			
			\item \emph{Free assignments.}
			For free assignments, choose $\theta\notin\{i/(k+1):1\le i\le k\}$,
			for instance $\theta=1/(k+2)$.
			For any amount-preserving transfer $L:G\to G'$ over an assignment $p$ with matrix $J$ we have
			\begin{equation}\label{eq:levels}
				B_G^\top(J^\top\phi_{G'}-\phi_G)=
				L^\top w_{G'}-w_G=0.
			\end{equation}
			The potential difference $\phi_{G'}\circ p-\phi_G$ is constant by weak
			connectivity.
			Its value at $u$ is nonnegative and its value at $v$ is
			nonpositive, so it vanishes.
			The extrema fix $u,v$ and each level $i/(k+1)$ occurs only at $r_i$ in $B$.
			Thus both assignments must be the prescribed inclusions.
			This proves the last assertion.
		\end{enumerate}
	\end{proof}
	
	For comparison, draw a fraction $\lambda_e$ from each original edge and
	observe the remaining source and the final receiver with known initial
	contents.
	If $d$ edges are fully depleted, the joint loss is $(d-1)_+$.
	Indeed, by Proposition~\ref{prop:split} the invisible differences are
	supported on those $d$ edges and sum to zero.
	For parallel edges, unequal fractions
	fail the cycle test in that proposition.
	They still define legitimate input portions before transfer.
	
	\paragraph{Where the loss occurs.}
	The rank of $U$ itself is $k+1$. Its prefixes together with the whole
	path span the $k+1$ edge coordinates of $P$ by successive differences.
	The restriction of $U$ to the space spanned by the branches of $H$ has
	rank one. If signed entries are allowed, add $D\mathbf e_i-\chi_P$ to
	the column of $U$ for $u\to r_i$ for each $i$. These vectors have zero
	boundary and zero weighted amount. The resulting signed transfer
	$\widetilde U$ satisfies $\widetilde U C=D$. These integral signed factors of $D$ also preserve amount, an extra
	requirement beyond Theorem~\ref{th:gp3-intfactor}.
	
	\paragraph{Why the conditions matter.}
	With free assignments and no amount law, keep $r_1$ fixed and send
	$r_i$ to $z_{i-1}$ for $2\le i\le k$, fixing $u,v$.
	The branches can now use $k$ distinct routes.
	Under amount preservation, a second route becomes available only if it contains the required internal levels.
	
	\subsection{Matching weighted routes with free vertex assignments}
	\label{sec:matching}
	
	Fix distinct terminals $u,v$. Let $A$ consist of $n$ parallel unit-weight
	edges $u\to v$, $H$ of $m$ branches $H_i$, and $B$ of $b$ receiving
	routes $B_j$, where $n,m,b\ge1$. Each branch has at least two edges.
	All edge weights are positive, and each route has total weight one.
	
	The \emph{level} of a vertex is its cumulative weight from $u$.
	By~\eqref{eq:levels}, amount preservation forces vertices to retain their
	levels. Write $\Lambda(F)$ for the internal levels of a route $F$.
	For example, weights $(1/3,1/6,1/2)$ give $\Lambda(F)=\{1/3,1/2\}$.
	
	Define the bipartite \emph{compatibility graph} $\Gamma$ by
	\begin{equation}\label{eq:matching}
		H_i\sim B_j\quad\Longleftrightarrow\quad
		\Lambda(H_i)\subseteq\Lambda(B_j).
	\end{equation}
	Let $\nu(\Gamma)$ be its matching number and put
	\[
	C=[\chi_{H_1}\ \cdots\ \chi_{H_m}],\qquad
	D=[\chi_{B_1}\ \cdots\ \chi_{B_b}].
	\]
	For a choice $f$ of receiving route for each branch, define
	$R_f\mathbf e_i=\mathbf e_{f(i)}$.
	
	\begin{theorem}[Route choices, maximum rank and injective assignments]\label{th:matching}
		Allow arbitrary vertex assignments and nonnegative, amount-preserving
		pours without masks.
		The largest direct ranks from $A$ to $H$ and $B$ are $\min(n,m)$ and $\min(n,b)$, respectively.
		\begin{enumerate}
			\item \emph{Route choices.}
			The two-stage transfers are exactly
			\begin{equation}\label{eq:route-form}
				UT=DR_f M,\qquad H_i\sim B_{f(i)}\ \text{for every }i,\quad
				M\ge0,\quad \ones^\top M=\ones^\top .
			\end{equation}
			Here $M$ is an $m\times n$ matrix and $R_f$ is a $b\times m$ matrix. Thus a transfer exists exactly when every $H_i$ has a neighbor.
			
			\item \emph{Maximum rank.}
			If every $H_i$ has a neighbor, put $s=\min\{n,\nu(\Gamma)\}$. Then
			\begin{equation}\label{eq:matching-rank}
				\max_{p,q,T,U}\operatorname{rank}(UT)=s,
				\qquad \min_{p,q,T,U}\dim\ker(UT)=n-s.
			\end{equation}
			
			\item \emph{Injective assignments.}
			Join two branches when they share an internal level, and give each branch its neighbors in $\Gamma$ as a list of colors. Injective vertex assignments exist exactly when this graph has a proper list coloring. From any such coloring, the optima in item~2 can be attained by choosing $M$ and making at most $\nu(\Gamma)$ changes of branch destinations.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Route choices.}
			By~\eqref{eq:levels}, the terminal extrema force the potential shift
			to vanish.
			The terminals are fixed and all levels are preserved.
			Internal balance gives exactly the first maps $T=CM$ with $M$
			column-stochastic.
			The matrices $C,D$ have full column rank by disjoint supports. Sending as many inputs as possible to distinct routes and the rest to any route attains the two direct ranks.
			
			Along $H_i$ the assigned vertices have strictly increasing levels and
			successive images must be joined by directed paths.
			At least one image is internal.
			All internal images lie on a single route $B_{f(i)}$ since paths cannot switch branches internally.
			Each consecutive pair has a unique connecting path, so \eqref{eq:paths} and acyclicity force its indicator as the column of $U$.
			These segments partition $B_{f(i)}$, giving $UC=DR_f$.
			Conversely, place each internal vertex at its level	on any compatible route.
			The segments then have the required boundaries and weights.
			These independent choices prove~\eqref{eq:route-form}.
			
			\item \emph{Maximum rank.}
			Call $B_j$ occupied if $j\in\operatorname{im}f$, even if $M$ sends no
			input there.
			Since $D$ has independent columns, a fixed $f$ gives maximum rank $\min\{n,|\operatorname{im} f|\}$. Choose that many inputs and send each through a branch with a distinct destination, assigning any remaining inputs arbitrarily.
			Maximizing the number of distinct values selected from lists is a classical matching problem~\cite{beldiceanu,bessiere}.
			One representative per occupied route yields a matching.
			Conversely, take a maximum matching	and assign each unmatched $H_i$ any neighbor.
			
			\item \emph{Injective assignments.}
			Two distinct internal vertices have the same image exactly when they have the same level and their branches use the same destination. Levels increase strictly along each branch, and distinct receiving routes share only the terminals. This proves the coloring test.
			Fix a matching. Starting from a proper list coloring, count the matched branches assigned to their matched destinations. Whenever a matched destination is unoccupied, move its matched branch there. The new color is available and unused, so the coloring stays proper. The old destination may become vacant, but the number of agreements increases by one. Thus after at most as many moves as there are matching edges, every matched destination is occupied.
			
			Applying this to a maximum matching proves~\eqref{eq:matching-rank}. This argument adapts the recoloring step in the proof of Noel, Reed and	Wu~\cite[Proposition~1.13 in the accepted version]{noel}.
		\end{enumerate}
	\end{proof}
	
	\begin{figure}[!htb]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,pt/.style={circle,draw=ink,fill=white,minimum size=6.7mm,inner sep=0pt},every node/.style={font=\small},sel/.style={line width=1.55pt,draw=accent},plain/.style={line width=.75pt,draw=ink!55}]
			\foreach \shift/\thetaVal/\num in {0/{1/5}/1,7.65/{1/2}/2}{
				\begin{scope}[xshift=\shift cm]
					\node at (2.15,1.58) {$\theta=\thetaVal\qquad\nu(\Gamma)=\num$};
					\foreach \i/\h/\v in {1/1/1,2/0/2,3/-1/3}{
						\node[pt] (h\i) at (0,\h) {$H_{\i}$};
						\node[anchor=east] at (-.40,\h) {$\v/4$};}
					\node[pt] (b1) at (3.45,1) {$P$};
					\node[pt] (b2) at (3.45,0) {$Q_1$};
					\node[pt] (b3) at (3.45,-1) {$Q_2$};
					\node[anchor=west] at (3.85,1) {$1/4,2/4,3/4$};
					\node[anchor=west] at (3.85,0) {$\thetaVal$};
					\node[anchor=west] at (3.85,-1) {$\thetaVal$};
					\draw[plain] (h2)--(b1);\draw[plain] (h3)--(b1);
					\draw[sel] (h1)--(b1);
					\ifnum\num=2
					\draw[plain] (h2)--(b3);\draw[sel] (h2)--(b2);
					\fi
				\end{scope}
			}
		\end{tikzpicture}
		\caption{Changing the common level raises the maximum rank from one to two.
			Internal levels appear beside each route. Heavy lines form a maximum
			matching in each compatibility graph.}\label{fig:matching}
	\end{figure}
	In Figure~\ref{fig:matching} only $P$ contains $1/4$ and $3/4$.
	For $\theta=1/5$ all branches must use $P$. For $\theta=1/2$ the
	middle branch can use either $Q_j$ as well. Both optima are attained
	with injective assignments.
	
	\paragraph{Hall deficiency as a certificate of loss.}
	For the square case $n=m=b=k$, the rank formula has a direct certificate.
	For a set $I$ of intermediate routes let $N_\Gamma(I)$ be its receiving
	neighbors. In the feasible case Theorem~\ref{th:matching} and Hall's
	theorem~\cite{hall} give
	\begin{equation}\label{eq:route-deficiency}
		\min_{p,q,T,U}\dim\ker(UT)
		=\max_{I\subseteq\{H_1,\ldots,H_k\}}\bigl(|I|-|N_\Gamma(I)|\bigr).
	\end{equation}
	If the maximum is $d$, every matching misses at least $d$ left vertices.
	Adding $d$ universal right vertices gives Hall's condition.
	A matching saturating the left side retains at least $k-d$ pairs when
	they are removed. In Figure~\ref{fig:matching}, all three branches
	witness deficiency two on the left. On the right $\{H_1,H_3\}$ has
	only $P$ available, certifying loss one.
	
	\paragraph{Every bipartite pattern can occur.}
	Give $H_i$ level $i/(k+1)$ and include it on $B_j$ exactly for the
	desired pairs $ij$. Use successive differences from $0$ to $1$ as weights.
	
	\paragraph{A restriction forced by the graph alone.}
	Give $H$ the branches $(u,r_i,s_i,v)$ and let $B$ consist of the long
	path $(u,r_1,s_1,\ldots,r_k,s_k,v)$ and $k-1$ two-edge routes. With
	injective assignments fixing the terminals, each branch needs two
	distinct internal images in order. Hence all branches must use the long
	path, even without weights. The inclusions are feasible. Positive weights
	preserving the amount can again be obtained by giving the long path
	equally spaced levels from zero to one, retaining these levels in $H$
	and giving the short routes' internal vertices level $1/2$.
	
	\subsection{Factorization of prescribed direct pours}\label{sec:weighted-factor}
	
	Retain the setting of Theorem~\ref{th:matching}, with at least one
	internal vertex on each branch. Vertex assignments are either unrestricted
	at both stages or injective at both stages.
	
	Fix a direct pour $S:A\to B$ whose vertex assignment fixes $u,v$.
	Internal balance gives $S=DY$ for a unique column-stochastic $b\times n$
	matrix $Y$. The receiving routes used by $S$ form the set
	\[
	J(Y)=\{B_j:Y_{ji}>0\text{ for some }i\}.
	\]
	
	\begin{theorem}[Exact factorization of a weighted route transfer]\label{th:route-factor}
		Let $S=DY$ be a direct nonnegative amount-preserving pour.
		
		Let $\mathcal C$ denote the following test for the chosen class. For unrestricted assignments every branch must have a neighbor. For injective assignments the list coloring of Theorem~\ref{th:matching} must exist. Then
		\begin{equation}\label{eq:route-factor}
			S=UT\ \text{in the chosen class}
			\quad\Longleftrightarrow\quad
			\mathcal C\ \text{holds and }\Gamma\ \text{has a matching covering }J(Y).
		\end{equation}
		Thus when the coloring exists both classes realize exactly the same products.
	\end{theorem}
	\begin{proof}
		Any factorization passes $\mathcal C$ and gives $DY=DR_fM$ by~\eqref{eq:route-form}. Cancel $D$
		to get $Y=R_f M$. Each nonzero row $j$ requires some $i$ with
		$f(i)=j$. These preimages are disjoint, so selecting one for each such
		$j$ gives a matching covering $J(Y)$.
		
		Conversely, assume $\mathcal C$ and fix a matching covering $J(Y)$. For unrestricted assignments, use the matching and assign each unmatched branch any neighbor. For injective assignments, start with a proper list coloring and apply the agreement argument of Theorem~\ref{th:matching}, item~3. In either case the final choice $f$ occupies all of $J(Y)$. For each $B_j\in J(Y)$ choose an
		index $i_j$ with $f(i_j)=j$. Set row $i_j$ of $M$ equal to row $j$ of
		$Y$, and set the other rows to zero. The indices $i_j$ are distinct, so
		$M$ is column-stochastic and $R_f M=Y$. Taking $T=CM$ and the segment
		map $U$ for $f$ gives $UT=S$.
		
	\end{proof}
	
	\paragraph{Relation to earlier criteria.}
	For fixed $f$, there exists a column-stochastic matrix $M$ satisfying $Y=R_f M$ if and only if each column of $Y$ lies in the convex hull of the columns of $R_f$. This is Nasser's input-degradation
	criterion~\cite[Proposition~1 in the preprint]{nasser} applied to the
	deterministic channel $R_f$, whose columns are coordinate vectors.
	Here we may choose $M$. In Section~\ref{sec:fixedroutes} the first transfer is prescribed. Assume that a two-stage pour exists
	in the chosen assignment class. As $f$ and $M$ vary in that class,
	the possible sets $J(Y)$ are precisely the nonempty independent sets of
	the transversal matroid on the receiving routes presented by the lists
	$N_\Gamma(\{H_i\})$~\cite[Section~1]{edmonds}.
	Indeed, for any nonempty matchable set, take each column of $Y$ uniform
	on that set. Theorem~\ref{th:route-factor} gives a factorization and
	also proves the converse. If some $H_i$ has no neighbor, no product
	exists, even when row $i$ of $M$ is zero.
	
	\paragraph{Two direct pours of rank one.}
	In the right panel of Figure~\ref{fig:matching}, sending every input
	along $P$ factors through $H$. Sending half of every input along $Q_1$
	and half along $Q_2$ also has rank one. It cannot factor, since both
	$Q_1$ and $Q_2$ have the same sole neighbor $H_2$. A rank bound alone
	cannot decide exact factorization.
	
	\paragraph{Why internal vertices matter.}
	Replace $H_2$ in that example by one unit edge $u\to v$. The edge can
	split equally between $Q_1$ and $Q_2$, realizing the second direct pour
	by sending all inputs through $H_2$. No matching covers both short routes.
	More generally, a one-edge branch allows an arbitrary probability column
	in place of the corresponding column of $R_f$. The rank and feasibility
	conclusions of Theorem~\ref{th:matching} still hold with empty level
	sets. Each nonzero minor of the route matrix has a nonzero determinant
	term, hence a matching of its order. Choosing a single route for each
	such branch still attains the bound and involves no internal vertex
	collisions.
	
	\subsection{Injective pouring and list edge coloring}\label{sec:injectivity}
	
	Take $n=m=b=k$ in Theorem~\ref{th:matching} and allow the first transfer
	to vary. Its vertex assignment fixes both terminals and is automatically
	injective. We therefore examine the injectivity of $q:V_H\to V_B$.
	
	For each internal level $a$, put
	\[
	m_H(a)=\#\{i:a\in\Lambda(H_i)\},\qquad
	\mathcal R(a)=\{j:a\in\Lambda(B_j)\}.
	\]
	Branches sharing an internal level must use distinct receiving routes,
	although edge images may overlap. With two internal levels per branch,
	the list coloring problem~\cite{ert} becomes a list edge coloring problem,
	with levels as vertices, branches as edges and receiving routes as colors.
	
	\begin{theorem}[Injective pouring: level counts and edge coloring]\label{th:route-injective}
		For nonnegative amount-preserving pours without masks, the following
		characterizations hold.
		\begin{enumerate}
			\item \emph{One internal vertex: level counts.}
			If each $H_i$ has one internal vertex, an injective assignment
			exists exactly when
			\begin{equation}\label{eq:levelcounts}
				m_H(a)\le |\mathcal R(a)|\qquad\text{for every internal level }a .
			\end{equation}
			
			\item \emph{Two internal vertices: edge coloring.}
			If each $H_i$ has two internal vertices, form the undirected
			multigraph $F_H$ on the internal levels of $H$, with one labeled edge
			$e_i=a_i b_i$ for each $\Lambda(H_i)=\{a_i,b_i\}$.
			Injective assignments are in bijection with proper edge colorings of
			$F_H$ satisfying
			\begin{equation}\label{eq:route-lists}
				f(e_i)\in\mathcal R(a_i)\cap\mathcal R(b_i).
			\end{equation}
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{One internal vertex: level counts.}
			There is exactly one vertex at level $a$ on each route indexed by
			$\mathcal R(a)$.
			With one level per branch, assign distinct images independently at each level.
			This proves item~1.
			
			\item \emph{Two internal vertices: edge coloring.}
			With two levels the two images must lie on one route, so its index
			is an allowed color in~\eqref{eq:route-lists}.
			Two distinct branches have colliding images exactly when their edges share an endpoint and receive the same color.
			Conversely, a proper coloring places both vertices of each branch uniquely at their prescribed levels.
			The segment	construction in Theorem~\ref{th:matching} realizes the pour.
			These operations are inverse, including for parallel edges of $F_H$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\paragraph{The scheduling interpretation.}
	In Schauz's model of tournament scheduling with known absences, a match must be assigned a round available to both players.
	Set $c(a)=\{1,\ldots,k\}\setminus\mathcal R(a)$, the rounds missed by
	player $a$.
	The list in~\eqref{eq:route-lists} is exactly the complement
	of $c(a_i)\cup c(b_i)$~\cite[Section~2, equations (3)--(6) in the preprint]{schauz}.
	In a pour, weights determine which routes are available and nonnegative
	flow forces both images onto one route.
	
	\subsection{Complexity of injective pouring}
	\label{sec:route-complexity}
	
	A second internal vertex couples the route choices at two distinct levels.
	
	\begin{corollary}[Complexity of injective feasibility with one and with two internal vertices]
		\label{cor:route-complexity}
		In Theorem~\ref{th:route-injective} take explicit graphs, positive rational weights encoded in binary and variable $k$.
		\begin{enumerate}
			\item \emph{One internal vertex.} With one internal vertex per
			intermediate branch, deciding injective feasibility takes polynomial
			time.
			
			\item \emph{Two internal vertices.} With exactly two it is NP-complete, even if all branches have the same three choices and equality holds in~\eqref{eq:levelcounts} at every level.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{One internal vertex.}
			The partial sums have polynomial bit length. Sorting and counting
			test~\eqref{eq:levelcounts}, which suffices by
			Theorem~\ref{th:route-injective}, item~1.
			
			\item \emph{Two internal vertices.}
			The list of route indices is a certificate verifiable in
			polynomial time.
			For hardness apply Holyer's NP-completeness theorem for
			$3$-edge-colorability of cubic graphs~\cite{holyer}.
			Given a nonempty simple cubic graph $F$ on $1,\ldots,n$, set $k=|E(F)|=3n/2$ and $t_a=a/(n+1)$.
			Keep the $k$ parallel unit edges of $A$.
			For each edge $ab$ of $F$, $a<b$, build a separate branch in $H$ with levels $0,t_a,t_b,1$.
			In $B$ give the first three routes all $n$ internal	levels in order.
			The other $k-3$ routes are single edges $u\to v$.
			Use	successive level differences as weights.
			There are $O(n)$ vertices and edges and $O(\log n)$ bits per weight.
			
			Thus $F_H$ is $F$ with $a$ relabeled $t_a$.
			Each level occurs three	times on each side, and every list is $\{1,2,3\}$.
			By Theorem~\ref{th:route-injective}, item~2, injective feasibility is
			precisely proper $3$-edge-colorability of $F$.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{figure}[!htb]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
			\foreach \shift/\step/\name/\col in {0/1/Pentagonal prism/teal,7.65/2/Petersen graph/amber}{
				\begin{scope}[xshift=\shift cm]
					\foreach \i in {0,...,4}{
						\coordinate (a\i) at (90-72*\i:1.48);
						\coordinate (b\i) at (90-72*\i:.79);}
					\foreach \i in {0,...,4}{
						\pgfmathtruncatemacro{\j}{mod(\i+1,5)}
						\pgfmathtruncatemacro{\l}{mod(\i+\step,5)}
						\draw[ink,semithick] (a\i)--(a\j);
						\draw[muted,semithick] (a\i)--(b\i);
						\draw[\col,thick] (b\i)--(b\l);}
					\foreach \i in {0,...,4}{
						\fill[ink] (a\i) circle(2.4pt);
						\fill[\col] (b\i) circle(2.4pt);
						\node[font=\small] at (90-72*\i:1.84) {$a_{\i}$};}
					\node[font=\small\sffamily\bfseries] at (0,-2.07) {\name};
			\end{scope}}
		\end{tikzpicture}
		\caption{Two auxiliary cubic graphs $F$ in the construction of
			Corollary~\ref{cor:route-complexity}. The inner vertex adjacent by a spoke to $a_i$ is $b_i$. Only the prism admits a proper three-edge-coloring. Both give the same route compatibility graph and level counts.}
		\label{fig:cubic}
	\end{figure}
	
	\paragraph{What the matching graph omits.}
	Apply the construction to the two graphs in Figure~\ref{fig:cubic}
	with the same numbering of their vertices.
	The unweighted architectures and the weights of $B$ are identical.
	In each instance $\Gamma$ is $K_{15,3}$ together with twelve isolated receiving routes.
	Both permit	unrestricted rank three.
	Only the pairing of internal levels in $H$ changes.
	
	For the prism, alternate two colors along the Hamiltonian cycle
	$a_0a_1a_2a_3a_4b_4b_3b_2b_1b_0a_0$ and use the third on the remaining
	edges.
	The Petersen graph has no proper three-edge-coloring \cite{petersen}.
	Thus only the prism admits injective assignments.
	
	\paragraph{A rank-one target.}
	Send every input along $B_1$.
	A matching always covers this route.
	By Theorem~\ref{th:route-factor} this direct pour factors injectively
	exactly when an injective assignment exists.
	Hence even this rank-one
	factorization problem is NP-complete, with a proper coloring as certificate.
	
	\Needspace{7\baselineskip}
	
	\subsection{Nonnegativity, amount preservation and injectivity}
	\label{sec:interaction}
	
	With two internal vertices per branch, we examine how the following
	three constraints on the second pour $(q,U):H\to B$ interact.
	\[
	\underbrace{U\ge0}_{\text{nonnegativity}}\qquad
	\underbrace{w_B^\top U=w_H^\top}_{\text{amount preservation}}\qquad
	\underbrace{q\text{ injective}}_{\text{distinct vertex images}} .
	\]
	The assignment $q$ may vary, while the incidence law $B_BU=QB_H$ always
	holds. Write $\ell_j=|\Lambda(B_j)|$.
	
	For the cubic family of Corollary~\ref{cor:route-complexity}, fix the
	first and direct pours
	\begin{equation}\label{eq:mean-pours}
		T_*=\bar c\,\ones^\top,\qquad S_*=\bar d\,\ones^\top,\qquad
		\bar c=\frac1k\sum_{i=1}^k\chi_{H_i},\quad
		\bar d=\frac13\sum_{j=1}^3\chi_{B_j}.
	\end{equation}
	
	Both are nonnegative and amount-preserving. They distribute each input
	equally among the $k$ intermediate branches and the three long receiving
	routes, respectively.
	
	\begin{theorem}[Interaction of three pouring constraints]\label{th:interaction}
		With two internal vertices per branch of $H$ as in
		Theorem~\ref{th:route-injective}, the following hold.
		\begin{enumerate}
			\item \emph{One requirement omitted.}
			When no product is prescribed, the following tests decide existence of a second pour.
			\begin{center}
				\small\normalfont
				\renewcommand{\arraystretch}{1.18}
				\begin{tabular*}{.94\linewidth}{@{}p{.38\linewidth}@{}p{.56\linewidth}@{}}
					\toprule
					Requirement omitted & Necessary and sufficient condition\\
					\midrule
					Vertex injectivity & Every $H_i$ has a neighbor in $\Gamma$\\
					Amount preservation & $\sum_{j=1}^k\lfloor\ell_j/2\rfloor\ge k$\\
					Nonnegativity & $m_H(a)\le|\mathcal R(a)|$ at every level $a$\\
					\bottomrule
				\end{tabular*}
			\end{center}
			All three tests take polynomial time for rational data.
			
			\item \emph{Two requirements and a common target.}
			On every instance of the cubic construction, each pair of requirements
			admits a second pour satisfying the same prescribed equation
			\begin{equation}\label{eq:same-target}
				UT_*=S_* .
			\end{equation}
			
			\item \emph{All three requirements.}
			On the same cubic family, every second pour meeting all three
			requirements automatically satisfies~\eqref{eq:same-target}.
			Deciding its existence on this family is NP-complete even if a rational solution for each pair is supplied.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{One requirement omitted.}
			Without vertex injectivity the first test is Theorem~\ref{th:matching}.
			
			Without amount preservation the four images along $H_i$ are distinct
			and successively reachable by Proposition~\ref{th:g51-connect}.
			Each internal image has a strict predecessor and successor, so neither is a terminal of $B$.
			They lie in order on a common route.
			At most	$\lfloor\ell_j/2\rfloor$ disjoint pairs fit on route $j$. Conversely, pair consecutive internal vertices on each route starting with the first.
			Use any $k$ disjoint pairs, one per branch.
			Fix the terminals and take the three successive path segments as the edge columns.
			
			Without nonnegativity,~\eqref{eq:levels} still forces level preservation.
			Conversely, the counts allow distinct images at each level.
			Fix the	terminals.
			Set $r_u=0$, let $r_z$ be the prefix indicator from $u$ to
			each internal $z$ of $B$, and take $r_v$ to be any convex combination
			of complete route indicators.
			For every $z$,
			\[
			B_Br_z=\mathbf e_z-\mathbf e_u,\qquad w_B^\top r_z=\phi_B(z).
			\]
			Thus for each edge $xy$ of $H$ the signed column
			\begin{equation}\label{eq:prefix-difference}
				U\mathbf e_{xy}=r_{q(y)}-r_{q(x)}
			\end{equation}
			has the required boundary and amount even across different routes.
			All three tests use only counts and comparisons of rational levels.
			
			\item \emph{Two requirements and a common target.}
			On the cubic family, $n$ is even and $k/3=n/2$.
			By \eqref{eq:mean-pours}, the required equation amounts to
			$k^{-1}\sum_i U\chi_{H_i}=\bar d$.
			We construct three solutions.
			\begin{enumerate}
				\item Without vertex injectivity, assign any $n/2$ branches to each
				long route, respecting their levels. Each long route contains every level.
				
				\item Without amount preservation, partition the $n$ internal vertices
				on each long route into $n/2$ consecutive pairs and use them all.
				In both cases exactly $n/2$ branches traverse each long route in full.
				
				\item Without nonnegativity, each level has three occurrences in both
				graphs.
				Match them bijectively and set $r_v=\bar d$ in \eqref{eq:prefix-difference}.
				Telescoping gives $U\chi_{H_i}=\bar d$ for every branch.
			\end{enumerate}
			
			\item \emph{All three requirements.}
			Under all three requirements, Theorem~\ref{th:route-injective} gives a proper $3$-edge-coloring of $F$.
			Every vertex meets every color once, so each color class is a perfect matching of size $n/2$.
			Thus every feasible $U$	gives the required average.
			Conversely, a proper coloring gives such a $U$ by the segment construction.
			Corollary~\ref{cor:route-complexity} now gives NP-hardness.
			The three constructions above give polynomial-size rational
			witnesses in polynomial time, so the reduction can supply them too.
			A coloring certifies feasibility, and rational arithmetic suffices to
			verify the supplied solutions.
		\end{enumerate}
	\end{proof}
	
	\paragraph{Consequences for the two cubic graphs.}
	For both graphs in Figure~\ref{fig:cubic}, each pair of constraints
	permits the increment $\bar d\,\ones^\top x$ for every input $x$.
	Only the prism admits a single pour meeting all three.
	Holyer's theorem supplies the hardness.
	The comparison fixes both graph architectures, the first map and the entire requested product while varying the constraints on the second pour.
	A prescribed product under all three constraints thus encodes the full edge-coloring problem, while under each pair of constraints it is attained on the whole family.
	
	\section{Continuation, error and repair after a prescribed first transfer}
	\label{sec:fixedroutes}
	
	In Theorem~\ref{th:route-factor} the first transfer is free. Prescribing it fixes the contribution of each intermediate path to the target. A path carrying zero flow still requires an admissible destination.
	
	Theorem~\ref{th:partition} characterizes continuations as labeled
	partitions satisfying level and vector-sum constraints. We count
	continuations in time exponential only in $h=m-\operatorname{rank}M$
	(Theorem~\ref{th:count}), although deciding existence remains NP-complete
	even without information loss (Proposition~\ref{prop:hard-fixed}).
	
	When exact continuation fails, we bound the deterministic error for
	equivalent records (Lemma~\ref{lem:sharp} and Proposition~\ref{prop:extreme})
	and identify compulsory path replacements (Criterion~\ref{crit:least}
	and Proposition~\ref{prop:packing}). We relate residual error and repair
	size to weighted and unweighted vertex cover (Corollary~\ref{cor:repair-error}
	and Theorem~\ref{th:uniformity}) and determine minimum repairs for
	Blackwell-equivalent records (Theorem~\ref{th:repair-dp}).
	
	\Needspace{5\baselineskip}
	\subsection{The partition criterion}
	\label{sec:prescribed-routes}
	
	Retain the weighted route setting of Section~\ref{sec:matching}, with
	$n$ unit-weight source edges, $m$ intermediate branches and $b$ receiving
	routes, where $n,m,b\ge1$. Each branch has at least one internal vertex.
	
	All pours are nonnegative and amount-preserving, without masks. The first
	and direct assignments fix the terminals. Write $\Lambda_i=\Lambda(H_i)$
	and $\Delta_j=\Lambda(B_j)$.
	
	With the route indicator matrices $C,D$, the prescribed first and direct
	transfers are
	\begin{equation}\label{eq:fixed-data}
		\begin{gathered}
			T=CM,\qquad S=DY,\qquad
			M\in\RR_+^{m\times n},\quad Y\in\RR_+^{b\times n},\\
			\ones^\top M=\ones^\top Y=\ones^\top .
		\end{gathered}
	\end{equation}
	Internal balance makes the flow constant along each route, and the unit
	boundary gives the column sums. Both $C$ and $D$ have full column rank by
	disjoint edge supports. Write $[m]=\{1,\ldots,m\}$.
	
	\begin{theorem}[Continuation by a partition of the routes]\label{th:partition}
		Under~\eqref{eq:fixed-data}, continuations are in bijection with labeled
		partitions $(I_1,\ldots,I_b)$ of $[m]$, allowing empty parts, such that
		\begin{equation}\label{eq:rows}
			\Lambda_i\subseteq\Delta_j\ (i\in I_j),\qquad
			\sum_{i\in I_j}M_{i,:}=Y_{j,:}\quad(j\in[b]).
		\end{equation}
		If vertex assignments must be injective, impose in addition
		$\Lambda_i\cap\Lambda_{i'}=\varnothing$ for distinct $i,i'\in I_j$.
	\end{theorem}
	
	\begin{proof}
		Theorem~\ref{th:matching} gives the destination map $f$ and the unique edge images for each choice of destinations. The list coloring test is exactly the disjointness condition for injectivity.
		Since $D$ has independent columns, $DR_fM=DY$ reduces to $R_fM=Y$. Its row equations are~\eqref{eq:rows} with $I_j=f^{-1}(j)$. Each branch needs a destination because $U$ acts on the full edge space, including branches with a zero row in $M$.
		
	\end{proof}
	
	This is a vector partition problem~\cite{onn} with destination lists and, under injectivity, a proper coloring constraint~\cite{bentz}. The internal vertex on each branch forces its load to travel as a unit.
	
	\begin{figure}[!htb]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,line width=.8pt,every node/.style={font=\small}]
			\foreach \off/\name in {0/A,5.1/H,10.2/B}{
				\begin{scope}[xshift=\off cm]
					\node[font=\bfseries\sffamily,text=ink] at (1.7,1.62) {\name};
					\fill[ink] (0,0) circle(2.1pt) (3.4,0) circle(2.1pt);
					\node[below=2pt] at (0,0){$u$};
					\node[below=2pt] at (3.4,0){$v$};
			\end{scope}}
			\draw[->,teal,thick] (0,0) to[bend left=36] node[above] {$x_1$} (3.4,0);
			\draw[->,amber,thick] (0,0) to[bend right=36] node[below] {$x_2$} (3.4,0);
			\foreach \sg/\clr/\num in {1/teal/1,-1/amber/2}{
				\draw[->,\clr,thick] (5.1,0)--(6.8,\sg*.68);
				\draw[->,\clr,thick] (6.8,\sg*.68)--(8.5,0);
				\fill[\clr] (6.8,\sg*.68) circle(2pt);
				\node at (6.8,\sg*.97){$\num/3$};
				\draw[->,\clr,thick] (10.2,0)--(11.25,\sg*.68);
				\draw[->,\clr,thick] (11.25,\sg*.68)--(12.55,\sg*.68);
				\draw[->,\clr,thick] (12.55,\sg*.68)--(13.6,0);
				\fill[\clr] (11.25,\sg*.68) circle(2pt) (12.55,\sg*.68) circle(2pt);
				\node at (11.25,\sg*.97){$1/3$};\node at (12.55,\sg*.97){$2/3$};}
			\draw[->,muted] (3.67,0)--node[above] {$T$}(4.83,0);
			\draw[->,muted] (8.77,0)--node[above] {$U$}(9.93,0);
		\end{tikzpicture}
		\caption{Two possible first pours use the same three architectures.
			Labels at internal vertices give cumulative weights. Every branch of $H$ can use either route of $B$, but the values carried by that branch must stay together.}
		\label{fig:samekernel}
	\end{figure}
	
	\paragraph{Equal kernels, different continuations.}
	In Figure~\ref{fig:samekernel} compare
	\[
	M_1=Y=\begin{pmatrix}1/2&1/2\\1/2&1/2\end{pmatrix},\qquad
	M_2=\begin{pmatrix}1/3&1/3\\2/3&2/3\end{pmatrix}.
	\]
	Both first pours erase precisely $(t,-t)$.
	The desired output depends only	on $s=x_1+x_2$, which either record determines.
	With $M_1$ either bijection	of the two routes works.
	With $M_2$ the possible shares of $s$ on the first receiving route are $0,1/3,2/3,1$.
	None equals $1/2$.
	Thus the continuation counts are two and zero, with or without injectivity.
	For $x=(2,4)$ the target is $(3,3)$ and the least absolute error in	the first coordinate for $M_2$ is one.
	On inputs of total one, the minimum total variation distance of route shares is $1/6$.
	Here the two intermediate images are different rays.
	Example~\ref{prop:same-records} gives a separation even when the images coincide.
	
	\subsection{Counting continuations by eliminating independent rows}\label{sec:algorithm}
	
	Once the rows outside a row basis of $M$ are assigned to receiving
	routes,~\eqref{eq:rows} uniquely determines the remaining assignments,
	if feasible.
	
	Let $\rho=\operatorname{rank}M$. Distinguish the two dimensions
	\begin{equation}\label{eq:two-defects}
		\begin{aligned}
			d_M&=\dim\ker M=n-\rho
			&&\text{lost input dimensions},\\
			h&=\dim\ker M^\top=m-\rho
			&&\text{codimension of the image in route space}.
		\end{aligned}
	\end{equation}
	The counting bound is exponential only in $h$. Since $h-d_M=m-n$, these
	dimensions coincide exactly when $m=n$. All intermediate branches may
	carry traffic even when $h>0$.
	
	Since $C,D$ have independent columns, the information criterion~\eqref{eq:fiber}
	reduces to $\ker M\subseteq\ker Y$. Thus $d_M$ measures how much information
	is lost, while $\ker M$ determines which tasks remain recoverable.
	
	\paragraph{Degrees of freedom in the second transfer.}
	Suppose the kernel test passes. Before we impose signs or route
	restrictions, $WM=Y$ fixes the linear map $W$ on $\operatorname{im}M$.
	Its real solution space is affine of dimension $bh$, or $(b-1)h$ if
	unit column sums are required.
	
	Indeed, extend the rule $Mx\mapsto Yx$ linearly to obtain one solution
	$W_0$. Each of the $b$ rows of a difference of solutions can be chosen
	freely in the left null space of $M$. Since $M$ and $Y$ are
	column-stochastic,
	\[
	(\ones_m^\top-\ones_b^\top W_0)M=0 .
	\]
	Adding the row in parentheses to the first row of $W_0$ enforces unit
	column sums. The first $b-1$ difference rows then remain free and the
	last is minus their sum.
	
	\paragraph{From linear choices to route assignments.}
	Theorem~\ref{th:partition} requires each column of $W$ to be a coordinate
	vector.
	The same $h$ lets us reduce the discrete partition problem to the indices outside a row basis.
	The reduction uses equality of the vector totals and applies beyond this graph model.
	
	\begin{lemma}[Reduction to the rows outside a basis]
		\label{lem:reduce}
		Let $v_1,\ldots,v_m$ and $w_1,\ldots,w_b$ be rational vectors of equal
		length with $\sum_i v_i=\sum_j w_j$.
		For each $j$ impose a test $A_j(I)$
		depending only on its own part.
		Select a maximal independent
		subfamily $(v_i)_{i\in P}$ and let $F=[m]\setminus P$.
		There are families
		$\mathcal F_j\subseteq 2^F$ such that restriction to $F$ is a bijection
		between the following sets.
		\begin{enumerate}
			\item Labeled partitions $(I_j)$ of $[m]$ with
			$\sum_{i\in I_j}v_i=w_j$ and $A_j(I_j)$ true for every $j$.
			
			\item Labeled partitions $(W_j)$ of $F$ with $W_j\in\mathcal F_j$
			for every $j$.
		\end{enumerate}
		If the local tests have polynomial cost, each membership query and
		the corresponding reconstruction have polynomial bit cost.
	\end{lemma}
	
	\begin{proof}
		For a proposed $W\subseteq F$ and label $j$ solve
		\begin{equation}\label{eq:reconstruct}
			\sum_{i\in P} a_i v_i=w_j-\sum_{i\in W}v_i .
		\end{equation}
		Independence gives at most one solution.
		Reject inconsistency and every
		solution having a coefficient outside $\{0,1\}$.
		Otherwise set
		$I_j(W)=W\cup\{i\in P:a_i=1\}$.
		Accept $W$ into $\mathcal F_j$ precisely
		when $A_j(I_j(W))$ holds.
		This procedure reconstructs each part of any
		valid partition from its intersection with $F$, proving injectivity.
		
		The converse requires checking that the independently reconstructed
		parts cover the basis indices exactly once.
		Suppose $(W_j)$ partitions
		$F$ and every part was accepted.
		Let $c_i$ be the number of reconstructed
		parts containing $i$.
		Summing their equations and using equality of the
		totals gives
		\[
		0=\sum_i(c_i-1)v_i=\sum_{i\in P}(c_i-1)v_i ,
		\]
		since $c_i=1$ on $F$.
		Independence gives $c_i=1$ also on $P$.
		This proves surjectivity.
		Zero vectors can only be in $F$, where coverage	is imposed directly.
		The argument allows empty parts throughout.
		For the bit bound, clear denominators and use exact linear elimination.
		All required sums have polynomial bit length and the relevant determinants
		have polynomial bit length by the determinant bound on integer matrices.
		One may use fraction-free elimination or ratios of minors.
	\end{proof}
	
	The reduction leaves only the indices outside the basis to partition. Inclusion--exclusion enforces coverage of those indices, and the total degree detects repeated use.
	
	\begin{theorem}[Counting, deciding and constructing prescribed continuations]
		\label{th:count}
		Take explicit graphs with rational weights and rational
		data~\eqref{eq:fixed-data} of total binary length $L$, with or without
		vertex injectivity.
		\begin{enumerate}
			\item \emph{Counting.}
			The exact number of continuations can be computed in
			\[
			2^{\,m-\operatorname{rank}M}\operatorname{poly}(L)
			\]
			bit operations and at most this much space.
			
			\item \emph{Deciding and constructing.}
			The same bound applies to deciding existence and producing one continuation when it exists.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Counting}.
			Apply Lemma~\ref{lem:reduce} with $v_i=M_{i,:}$ and $w_j=Y_{j,:}$.
			The column sums give the required equality of totals.
			The local tests	check level containment and, if required, pairwise disjointness on	the entire reconstructed part.
			They take polynomial time by exact comparison of rational partial sums.
			The remaining ground set has size $h$.
			
			Use the labeled partition method of Bj\"orklund, Husfeldt and
			Koivisto~\cite[Section~3.3, Theorem~3]{bhk} with a separate indicator
			function for each family.
			For $Z\subseteq F$ define
			\[
			p_{j,Z}(z)=\sum_{\substack{W\in\mathcal F_j\\W\subseteq Z}} z^{|W|}.
			\]
			The count is
			\begin{equation}\label{eq:count}
				[z^h]\sum_{Z\subseteq F}(-1)^{h-|Z|}
				\prod_{j=1}^b p_{j,Z}(z).
			\end{equation}
			
			Inclusion--exclusion enforces coverage of $F$ and the degree $h$
			enforces disjointness.
			Empty parts are permitted even when $h=0$.
			The following implementation counts assignments separately even if
			they agree on the reached states.
			
			\begin{center}
				\begin{minipage}{.962\linewidth}
					\small
					\hrule\medskip
					\textbf{Algorithm 1. Counting continuations of a prescribed pour}\par
					\smallskip
					\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
						\item Apply Gauss--Jordan elimination to $[M^\top\mid Y^\top]$, reducing the left block to reduced row echelon form and applying the same row operations to the right block.
						Use only left pivots.
						If a zero left row has a nonzero right entry, return zero.
						Call the reduced blocks $A,D'$ and the ordered pivot columns	$p_1,\ldots,p_\rho$.
						Set $F=[m]\setminus\{p_1,\ldots,p_\rho\}$, $h=|F|$.
						
						\item Initialize $P[Z]\gets 1$ for every $Z\subseteq F$.
						All polynomial operations are modulo $z^{h+1}$.
						
						\item For each destination $j=1,\ldots,b$ do the following.
						\begin{enumerate}[label=(\alph*),leftmargin=1.95em,itemsep=2pt]
							\item For each $W\subseteq F$ put $G[W]\gets 0$ and compute $a_t=D'_{tj}-\sum_{i\in W}A_{ti}$ for $1\le t\le\rho$.
							If all $a_t$ are binary, form $I=W\cup\{p_t:a_t=1\}$. If $I$ passes the level and collision tests at $j$, set $G[W]\gets z^{|W|}$.
							
							\item For each $i\in F$ and then each $Z\subseteq F$ containing $i$,	set $G[Z]\gets G[Z]+G[Z\setminus\{i\}]$.
							
							\item For all $Z\subseteq F$ set $P[Z]\gets P[Z]G[Z]$.
						\end{enumerate}
						\item Return $\sum_{Z\subseteq F}(-1)^{h-|Z|}[z^h]P[Z]$.
					\end{enumerate}
					\medskip\hrule
				\end{minipage}
			\end{center}
			
			The subset transform in the loop over subsets containing a fixed $i$ computes all $p_{j,Z}$ in $O(h2^h)$
			polynomial additions per label.
			Truncation at degree $h$ preserves the desired coefficient.
			Each partial product has coefficients at most $2^{bh}$, so the signed sums need $O(bh+h+1)$ bits.
			This proves the	bit bound for the counting stage.
			The initial rational elimination also takes polynomial bit complexity.
			After clearing denominators, the pivot solutions are ratios of minors of the integer system, whose bit lengths are polynomial in $L$.
			One may use fraction-free elimination to compute them.
			
			\item \emph{Deciding and constructing}.
			A positive count certifies existence.
			To produce a witness, visit each branch and try each permitted destination, retaining a choice with a positive count under all restrictions made so far.
			Each such restriction is a local test on the reconstructed parts, also for a basis branch.
			At most $mb$ calls suffice.
			Convert the resulting choices to vertex images and edge columns by Theorem~\ref{th:partition}.
		\end{enumerate}
	\end{proof}
	
	\paragraph{A calculation with one free index.}
	Take three distinct internal levels, one per $H_i$, and give both receiving paths all three levels.
	Let
	\[
	M=\tfrac12\begin{pmatrix}1&0\\0&1\\1&1\end{pmatrix},\qquad
	Y=\tfrac12\begin{pmatrix}1&1\\1&1\end{pmatrix}.
	\]
	For $P=\{1,2\}$ and $F=\{3\}$, either label reconstructs $\{1,2\}$ from $\varnothing$ and $\{3\}$ from $\{3\}$.
	The count is $[z]((1+z)^2-1)=2$.
	If the first two branches share a level, the reconstruction from $\varnothing$ fails the injectivity test even though the empty free part itself has no collision.
	The injective count drops to zero while the unrestricted count stays two.
	
	The saving over direct labeled partition~\cite{bhk} comes from applying
	Lemma~\ref{lem:reduce} to~\eqref{eq:rows} before counting. This reduces
	$m$ indices to $h$.
	
	\Needspace{6\baselineskip}
	\subsection{Hardness with no loss of input information}
	\label{sec:separation}
	
	Theorem~\ref{th:count} gives a polynomial-time algorithm for $h=O(\log L)$.
	There is at most one continuation when $h=0$ and at most $b$ when $h=1$.
	For invertible $M$, it suffices to check whether $YM^{-1}$ has coordinate
	columns satisfying the graph constraints.
	
	Even when the first transfer loses no information ($d_M=0$), the
	parameter $h=m-n$ can be arbitrarily large.
	
	\begin{proposition}[Hardness with a single source edge]
		\label{prop:hard-fixed}
		Assume explicit graphs and binary-encoded rational weights and route
		matrices $M,Y$ as in Theorem~\ref{th:count}.
		Deciding whether the
		partition in Theorem~\ref{th:partition} exists is NP-complete even for
		$n=1$, complete compatibility and pairwise disjoint internal level sets
		of the intermediate branches.
		In the instances constructed in the
		reduction, both stages are separately feasible and the desired product
		can be achieved by redesigning the first stage.
		The statement holds for either choice of the injectivity requirement.
	\end{proposition}
	
	\begin{proof}
		A route choice is a polynomial certificate by~\eqref{eq:rows}.
		Under the stated compatibility and disjointness assumptions, every
		route choice is admissible even with vertex injectivity. For $n=1$,
		redesigning the first stage permits the target exactly when
		$|\operatorname{supp}Y_{:,1}|\le m$. Indeed, each intermediate branch
		can serve only one destination by Theorem~\ref{th:partition}.
		Conversely, assign a distinct branch to each positive target entry
		and send that amount through it. Give all remaining branches zero
		mass and assign them arbitrary destinations.
		
		Use the uniform aggregation construction of Cicalese, Gargano and
		Vaccaro~\cite[preprint, proof of Lemma~1]{cgv}. Take a \textsc{3-Partition} instance~\cite{gp4-gj}
		with $3s$ integers $a_i$ of total $sD_0$ and $D_0/4<a_i<D_0/2$.
		Set $m=3s$, $b=s$ and for one input column put
		\[
		M_{i,1}=a_i/(sD_0),\qquad Y_{j,1}=1/s.
		\]
		Give $H_i$ the sole internal level $i/(m+1)$ and each $B_j$ all $m$
		levels. Successive differences give the positive weights. The graphs
		have polynomial size. Every choice of destinations is compatible and
		injective on vertices. The desired product is feasible with a redesigned
		first stage by sending $1/s$ through one distinct branch per destination
		and zero on the remaining branches.
		
		For the prescribed $M$, each part must sum to $D_0$ in the original
		integer units. The strict bounds force exactly three items in every
		part. Thus a continuation exists exactly for yes instances of
		\textsc{3-Partition}. Here $M$ has rank one, $d_M=0$ and $h=3s-1$.
	\end{proof}
	
	One intermediate path gives $h=0$ and $d_M=n-1$ for arbitrarily large $n$.
	In that case continuation requires exactly that all columns of $Y$ equal the same $\mathbf e_j$ with $\Lambda_1\subseteq\Delta_j$. Proposition~\ref{prop:hard-fixed} isolates the difficulty of the product equation.
	Section~\ref{sec:route-complexity} isolates the difficulty of injectivity.
	
	\paragraph{Minimum error over admissible route assignments.}
	In Section~\ref{sec:frobenius} we compared signed products with a prescribed linear map. Here the first pour is fixed, and one admissible route assignment must approximate the target on every unit input. We measure error in total variation on route shares.
	Keep $M,Y$ fixed. Let $\mathcal A$ consist of all destination functions
	passing the level and any required injectivity tests, before imposing
	$R_fM=Y$. Assume $\mathcal A\ne\varnothing$. Let $w_B$ be the receiver's
	edge weights and put $\|z\|_{1,w_B}=\sum_e w_{B,e}|z_e|$.
	On nonnegative inputs of unit amount the best worst-case discrepancy is
	\begin{equation}\label{eq:route-error}
		\min_{f\in\mathcal A}\ \max_{\substack{x\ge0\\\ones^\top x=1}}
		\tfrac12\|D(Y-R_fM)x\|_{1,w_B}
		=\min_{f\in\mathcal A}\ \max_{1\le t\le n}
		\tfrac12\|Y_{:,t}-(R_fM)_{:,t}\|_1 .
	\end{equation}
	Indeed $\|Dz\|_{1,w_B}=\|z\|_1$ by disjoint supports and unit route
	weights. For fixed $f$ the error vector at $x$ is a convex combination
	of its values at the coordinate inputs. The triangle inequality bounds
	its norm by the largest of their norms, and that value is attained by
	a coordinate input. The right side is therefore the least possible
	maximum total variation distance between desired and received route
	shares. One choice of $f$ must serve all columns.
	
	For the two choices of first pour in Figure~\ref{fig:samekernel} this gives zero
	and $1/6$, although both pass the fiber test. In the reduction of
	Proposition~\ref{prop:hard-fixed}, an infeasible instance has discrepancy
	at least $1/(sD_0)$. Each route error is a multiple of this unit, and
	a nonzero error vector with zero sum has both a positive and a negative
	entry. This distance is defined even when there is no exact continuation.
	The counting algorithm of Theorem~\ref{th:count} decides whether the distance vanishes.
	
	\subsection{Deterministic approximation of equivalent records}
	\label{sec:same-records}
	
	The first pours in Figure~\ref{fig:samekernel} have different image rays. Even records with the same attainable states can admit different continuations. To isolate the effect of deterministic routing, we first minimize the error over all destination functions, without level constraints.
	
	\paragraph{Two kinds of post-processing.}
	Use columns for inputs and rows for output labels. Two column-stochastic
	matrices are \emph{Blackwell equivalent} if $Y=WM$ and $M=VY$ for
	column-stochastic $W,V$~\cite{blackwell,torgersen}. With $b=m$ set
	\begin{equation}\label{eq:compare-errors}
		\begin{aligned}
			E(W)&=\max_{t\in[n]}\tfrac12\|Y_{:,t}-(WM)_{:,t}\|_1,\\
			\delta(M,Y)&=\min_{W\ge0,\ \ones^\top W=\ones^\top}E(W),
			& \varepsilon_{\rm det}(M,Y)&=\min_{f:[m]\to[m]}E(R_f).
		\end{aligned}
	\end{equation}
	The first minimum is the one-sided Le Cam deficiency~\cite{lecam}
	in the channel convention of Raginsky~\cite[Eq.~(3)]{raginsky}.
	The second permits only deterministic functions of the route label.
	This distinction also appears in the comparison of deterministic pooling
	and randomized garbling~\cite{chenwaggoner}. Both matrices act linearly
	on the whole vector of amounts. The column $W_{:,i}$ may
	divide a unit among destinations. A column of $R_f$ sends it all to one.
	
	Write $\varepsilon(M,Y)$ for the graph error in~\eqref{eq:route-error}.
	By Theorem~\ref{th:partition} this equals $\varepsilon_{\rm det}$ if every
	intermediate route is compatible with every receiving route and, when
	vertex injectivity is required, the internal level sets $\Lambda_i$ are
	pairwise disjoint.
	
	\paragraph{The unrestricted bound can fail for the graph.}
	Let $H$ and $B$ each have two paths with sole internal levels $1/3$
	and $2/3$, in that order. Take $M=I_2$ and let $Y$ exchange the two
	coordinates. These channels are equivalent and $h=0$. The deterministic
	error is zero, but only the identity preserves levels. The graph error
	is one. We next analyze the minimum over all label functions.
	
	\begin{lemma}[Deterministic approximation of equivalent records]\label{lem:sharp}
		Let $M,Y$ be Blackwell-equivalent $m\times n$ column-stochastic matrices.
		Put $\rho=\operatorname{rank}M$ and $h=m-\rho$. Let $r$ count the
		distinct normalizations of nonzero rows of $M$ to unit sum. Then
		\begin{equation}\label{eq:sharp-gap}
			\delta(M,Y)=0,\qquad
			\varepsilon_{\rm det}(M,Y)\le \frac{m-r}{m-r+1}\le \frac{h}{h+1}.
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		Group nonzero rows by normalization. Each group $g$ has the same
		aggregate row $z_g$ in both matrices. This is the finite Blackwell-measure
		criterion~\cite[Proposition~2]{nasser-dmc} with uniform prior. Its
		support size $r$ can exceed the ordinary matrix rank $\rho$.
		
		The following direct argument also identifies the possible transfers.
		Write each nonzero row as $a_i p_i$ with $a_i>0$ and $\|p_i\|_1=1$.
		Under stochastic post-processing each nonzero output row normalizes
		to a convex combination of its contributing $p_i$, with weights
		proportional to the amounts transferred. Hence $\sum_i a_i\|p_i\|_2^2$
		cannot increase. Processing in both directions forces equality.
		Strict convexity implies that every positive contribution to a nonzero
		output row has its normalization. Thus every exact stochastic map
		preserves groups and their aggregate rows.
		
		Let $I_g,J_g$ be the row indices of $g$ in $M,Y$, respectively.
		Write $Y_{j,:}=\beta_j z_g$ on $J_g$ and let
		$b_g=\max_{j\in J_g}\beta_j$. Send all of $I_g$ to any maximizing
		index, assigning zero rows arbitrarily. The error on column $t$ is
		\begin{equation}\label{eq:group-cost}
			\sum_g z_g(t)(1-b_g),\qquad
			\sum_g z_g(t)=1,\qquad b_g\ge 1/|J_g|.
		\end{equation}
		Indeed the mass retained at the selected position is $b_g z_g(t)$.
		Each $|J_g|\le m-r+1$ and the $r$ normalized rows span the row
		space. This proves both inequalities. Equivalence gives $\delta=0$.
	\end{proof}
	
	\begin{proposition}[Equality in the continuation bound]\label{prop:extreme}
		Under the hypotheses of Lemma~\ref{lem:sharp}, let $h>0$ and $q=h+1$. Then
		\begin{equation}\label{eq:witness}
			\varepsilon_{\rm det}(M,Y)=1-\frac1q
			\quad\Longleftrightarrow\quad
			\exists\,t,i,J:\ M_{:,t}=\mathbf e_i,\quad
			Y_{:,t}=\frac1q\sum_{j\in J}\mathbf e_j,\quad |J|=q .
		\end{equation}
		Here $t\in[n]$, $i\in[m]$ and $J\subseteq[m]$. At equality the pair $(i,J)$ is
		unique, although several inputs may witness it. The group containing
		$i$ has $I_g=\{i\}$ and $J_g=J$. Each other group has one target row.
	\end{proposition}
	
	\begin{proof}
		A witness forces every deterministic output on $t$ to be a point mass.
		Its distance from the required uniform distribution is at least $1-1/q$.
		Lemma~\ref{lem:sharp} supplies the upper bound.
		
		Conversely, suppose the optimum equals $1-1/q$. The assignment in~\eqref{eq:group-cost}
		must attain that same bound on some column $t$.
		Every group active there must have $b_g=1/q$, hence exactly $q$ equal
		target rows. One such group uses $q$ rows, and the other $r-1$ groups
		use at least one each. Since $q+r-1\ge m$, all $m$ rows are accounted for.
		Thus $r=\rho$, the large group is unique, and $z_g(t)=1$ for this group.
		Its target indices form $J$.
		
		If $I_g$ had two or more rows, divide it into two nonempty sets.
		Their aggregate rows are $a z_g$ and $(1-a)z_g$ for a fixed $0<a<1$.
		Send them to two distinct members of $J$ and realize every other group
		exactly. Within $g$ the fraction of mass common to output and target is
		\[
		\min(a,1/q)+\min(1-a,1/q)>1/q .
		\]
		Thus one assignment gives error strictly below $1-1/q$ on \emph{every}
		column, since $z_g(t')\le1$ for all $t'$. This contradicts optimality.
		Hence $I_g=\{i\}$ and $M_{:,t}=\mathbf e_i$. Any witness must use this
		same large group, proving uniqueness.
	\end{proof}
	
	\paragraph{Sharpness with one input.}
	Taking $M=\mathbf e_1$ and $Y=\ones_m/m$ gives equivalent channels by the
	singleton-input case~\cite[Corollary~2]{nasser-dmc}.
	Here $h=m-1$.
	Every deterministic output is a point mass, so its error is $1-1/m$.
	The next subsection determines which change of paths makes the required split feasible for all inputs at once.
	
	\subsection{Exact continuation by path replacement}
	\label{sec:repair}
	
	Replacing an intermediate path by a single edge allows its load to split
	among receiving routes without changing the information retained by the
	first pour.
	
	Use the setting of Theorem~\ref{th:partition} with $b=m$. For
	$F\subseteq[m]$, form $H^F$ by replacing each $H_\ell$, $\ell\in F$,
	with a labeled unit edge $u\to v$ and removing its internal vertices.
	All other paths and the receiver remain unchanged. Keeping $M$ fixed gives
	\[
	T^F=C^F M,\qquad \ker T^F=\ker M,
	\]
	where $C^F$ is the new path indicator matrix.
	
	For the target $S=DY$, let $\varepsilon_F$ denote the least worst-case
	error in~\eqref{eq:route-error}, taking $+\infty$ if no second pour is
	admissible. Each retained path requires a coordinate column of $W$,
	while a replacement edge admits any probability column $w$, since $Dw$
	satisfies the boundary and amount laws. Internal balance gives the converse.
	
	The level argument of Theorem~\ref{th:partition} still fixes the terminals.
	Thus $\varepsilon_F$ minimizes $E(W)$ over these column choices, subject
	to the compatibility and collision constraints on retained paths.
	
	\begin{corollary}[Single-path restoration]\label{th:repair}
		In the setting above, suppose every intermediate path is compatible with
		every receiving path. For injective vertex assignments assume the $\Lambda_i$
		are pairwise disjoint. Let $M,Y$ be Blackwell equivalent, $h>0$, and
		$\varepsilon_\varnothing=h/(h+1)$. For the unique route $i$ of
		Proposition~\ref{prop:extreme}, every replacement set satisfies
		\begin{equation}\label{eq:repair}
			\varepsilon_F=
			\begin{cases}
				0 & i\in F,\\
				h/(h+1) & i\notin F .
			\end{cases}
		\end{equation}
		In particular $\{i\}$ is the unique inclusion-minimal repair among
		these path replacements.
	\end{corollary}
	
	\begin{proof}
		The assumptions give $\varepsilon_\varnothing=\varepsilon_{\rm det}$.
		Fix a witness $(t,i,J)$ in~\eqref{eq:witness}. If $i\notin F$, input
		$\mathbf e_t$ still puts one unit on an indivisible path. This forces
		the same lower bound even if all other paths have been replaced.
		Every original route assignment is still available, so the error stays
		at the bound.
		
		If $i\in F$, assign the replacement edge $e_i^F$ the following average
		of receiving path indicators.
		\begin{equation}\label{eq:repair-column}
			U^F_{:,e_i^F}=\frac1q\sum_{j\in J}\chi_{B_j},\qquad q=h+1 .
		\end{equation}
		The whole target row at each $j\in J$ is $M_{i,:}/q$, by the group
		description in Proposition~\ref{prop:extreme}. For every other group
		send all its paths to its unique target label. Assign zero rows
		arbitrarily. Retained paths use the segments of Theorem~\ref{th:partition}.
		Replacement edges may also use single destinations. Disjoint internal
		levels prevent collisions when required. These choices define an
		admissible second pour with $U^F C^F M=DY$ on the entire input space.
	\end{proof}
	
	In $k$-splittable flow, each demand may use at most $k$ paths~\cite{martens}. Here a retained path uses one destination and its replacement may use any number. An unavailable destination can therefore force replacement even when the load need never split.
	\subsection{Compulsory paths and unequal splits}
	\label{sec:leastrepair}
	
	When the shares are unequal, replacing every compulsory path need not restore exact continuation.
	
	Fix the graphs, route matrices and injectivity requirements. A
	\textbf{repair} is a set of paths whose replacement, as in
	Section~\ref{sec:repair}, permits exact continuation. Write
	\[
	\mathcal R=\{F\subseteq[m]:H^F\text{ admits an exact continuation}\},
	\qquad Z=\{\ell:M_{\ell,:}=0\}.
	\]
	Path $\ell$ is \textbf{active} if $\ell\notin Z$. Its compatibility list
	$L_\ell=\{j:\Lambda_\ell\subseteq\Delta_j\}$ may be empty.
	
	The family $\mathcal R$ is upward closed. Each additional replacement can
	reproduce the original route column without creating vertex collisions.
	If $WM=Y$ has a stochastic solution, replacing every path gives a repair.
	Throughout, stochastic means column-stochastic.
	
	When a repair exists, a path is \textbf{compulsory} if every repair
	replaces it. A \textbf{least} repair is contained in every repair,
	an \textbf{inclusion-minimal} repair has no proper subset that works,
	and a \textbf{minimum} repair uses the fewest replacements. A least repair,
	when it exists, is the unique minimum.
	
	For $F\notin\mathcal R$, the residual error $\varepsilon_F$ may be infinite.
	
	\begin{criterion}[Forced labels, compulsory replacements and the least repair for a split of maximal support]
		\label{crit:least}
		Let $M,Y$ be Blackwell-equivalent $m\times n$ route matrices with
		$h=m-\operatorname{rank}M>0$.
		For some input $t$ suppose
		\[
		M_{:,t}=\mathbf e_i,\qquad p=Y_{:,t},\qquad
		J=\operatorname{supp}p,\qquad |J|=h+1,
		\]
		where the positive shares of $p$ may differ.
		\begin{enumerate}
			\item \emph{Forced labels.}
			For every $\ell\notin Z\cup\{i\}$, exactly one row of $Y$ is positively proportional to $M_{\ell,:}$.
			Denote its index by $j(\ell)$.
			
			\item \emph{Compulsory replacements.}
			Even with injectivity and shared levels,
			\begin{equation}\label{eq:forced-set}
				F_*:=\bigcap_{F\in\mathcal R} F
				=\{i\}\cup\{\ell\notin Z\cup\{i\}:j(\ell)\notin L_\ell\}
				\cup\{\ell\in Z:L_\ell=\varnothing\}.
			\end{equation}
			
			\item \emph{Least repair.}
			If injectivity is not required or the internal level sets are pairwise disjoint, $F_*$ is the least repair and
			\[
			F\in\mathcal R\quad\Longleftrightarrow\quad F_*\subseteq F.
			\]
		\end{enumerate}
	\end{criterion}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Forced labels.}
			Group the nonzero rows by normalization as in Lemma~\ref{lem:sharp}. Every exact stochastic map preserves the groups.
			Only row $i$ of $M$ is positive at $t$, so it is alone in its group.
			The target rows of this group are precisely those indexed by $J$. There are at least $\rho=\operatorname{rank}M$ groups since their aggregates span the row space.
			Each other group needs a target row.
			Only $m-|J|=\rho-1$ positions remain, so each gets exactly one.
			This count also proves that a pure input in $M$ can reach at most $h+1$ labels in $Y$.
			Consequently $WM=Y$ forces $W_{:,i}=p$ and
			$W_{:,\ell}=\mathbf e_{j(\ell)}$ on every other active path.
			
			\item \emph{Compulsory replacements.}
			Zero rows impose no product constraint.
			A retained path must use a single listed label by Theorem~\ref{th:partition}.
			By item~1 this forces all three terms of~\eqref{eq:forced-set} into every repair.
			Conversely, retain any one path outside the displayed union.
			Use its forced label if active and any listed label otherwise.
			Replace all other paths, giving	their edges the required stochastic columns, arbitrary on zero rows.
			This works even with injectivity, since only one path is retained.
			Hence every path outside the union is avoided by some repair.
			
			\item \emph{Least repair.}
			Retain all paths outside $F_*$ simultaneously with the labels of
			item~2. Without injectivity, or with pairwise disjoint level sets, no
			collision can occur, so $F_*\in\mathcal R$.
			Since $\mathcal R$ is upward closed, $F\in\mathcal R$ exactly when $F_*\subseteq F$.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	For unequal shares the replacement column in~\eqref{eq:repair-column} becomes $\sum_{j\in J}p_j\chi_{B_j}$.
	
	\paragraph{Deterministic error for unequal shares.}
	Suppose the hypotheses of Criterion~\ref{crit:least} hold.
	Even if the graph has restricted lists, the unrestricted deterministic
	error is
	\[
	\varepsilon_{\rm det}(M,Y)=1-\max_{j\in J}p_j .
	\]
	Input $t$ supplies this lower bound since it must go to one label.
	For the upper bound take any exact stochastic solution, round column $i$
	to a maximizing label and give the zero rows arbitrary single labels.
	All other active columns are already deterministic. On input $t'$ the
	error is $M_{i,t'}(1-\max_j p_j)$, at most the claimed value.
	With complete lists and no collisions, the same argument gives
	$\varepsilon_F=1-\max_jp_j$ if $i\notin F$, and zero otherwise.
	Thus the shares affect the error even when the compulsory set stays fixed.
	
	\paragraph{A split and a missing destination.}
	Let $m=b=3$, $\Lambda_\ell=\{\ell/4\}$, $\Delta_1=\{1/4,1/2\}$,
	$\Delta_2=\{1/4\}$ and $\Delta_3=\{3/4\}$. For $1/2\le a<1$ take
	\[
	M=\begin{pmatrix}1&0\\0&1/2\\0&1/2\end{pmatrix},\qquad
	Y_a=\begin{pmatrix}a&0\\1-a&0\\0&1\end{pmatrix},\qquad
	W_a=\begin{pmatrix}a&0&0\\1-a&0&0\\0&1&1\end{pmatrix}.
	\]
	The columns of each record have disjoint supports, so either record
	identifies the input label and can simulate the other. Here $h=1$.
	The first input fixes the first column of $W_a$. The second requires
	the mean of the other two columns to equal $\mathbf e_3$, fixing both.
	Hence $W_a$ is the only stochastic solution.
	
	Path $H_1$ can reach both destinations it needs, but it cannot split.
	Path $H_2$ must use $B_3$, which lacks level $1/2$. Path $H_3$ already
	reaches $B_3$. Thus $F_*=\{1,2\}$ is the least repair for every $a$.
	In each row below the same second pour attains both individual minima.
	
	\begin{center}
		\small
		\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lccc@{}}
			\toprule
			Paths replaced & Error on $\mathbf e_1$ & Error on $\mathbf e_2$ & Worst error\\
			\midrule
			None       & $1-a$ & $1/2$ & $1/2$\\
			$H_1$ only & $0$ & $1/2$ & $1/2$\\
			$H_2$ only & $1-a$ & $0$ & $1-a$\\
			$H_1$ and $H_2$ & $0$ & $0$ & $0$\\
			\bottomrule
		\end{tabular*}
	\end{center}
	A retained $H_1$ does best by choosing $B_1$. A retained $H_2$ must
	send its half to $B_1$. Replacing $H_3$ as well changes no entry.
	With unrestricted labels, $\varepsilon_{\rm det}=1-a$. At $a=4/5$
	this is $1/5$, strictly below $h/(h+1)=1/2$. Adding level $1/2$ to
	$B_3$ reduces the least repair to $\{1\}$ with $M,Y_a$ unchanged.
	
	\paragraph{Why an unused path may have to change.}
	Return to the original levels. Keep $Y_a$, put
	$M=[\mathbf e_1,\mathbf e_3]$ and remove $1/2$ from $B_1$.
	Now $M_{2,:}=0$ and $L_2=\varnothing$. Although the product places
	no demand on column two, the second pour acts on the entire edge
	space. The internal vertex of $H_2$ has no legal image. Again
	$F_*=\{1,2\}$, now by the first and third terms of~\eqref{eq:forced-set}.
	
	\paragraph{Maximal graph error without a split.}
	In the first example change only the target to $Y=[\mathbf e_1,\mathbf e_3]$.
	The records remain equivalent.
	The unrestricted label assignment $(1,3,3)$ realizes the target,
	but the graph error is $1/2=h/(h+1)$ because $H_2$ must use $B_1$.
	No path needs to split.
	Replacing $H_2$ alone suffices.
	
	\subsection{Conflicts among retained paths}
	\label{sec:conflicts}
	
	Under the hypotheses of Criterion~\ref{crit:least}, each path in $P=[m]\setminus F_*$ can be retained individually. Injectivity can prevent simultaneous retention when paths share an internal level.
	
	Define the \emph{conflict graph} $G$ on $P$ by joining distinct paths
	$\ell,k$ whenever $\Lambda_\ell\cap\Lambda_k\ne\varnothing$. Injectivity
	requires adjacent paths to receive distinct labels. Their admissible
	label lists are
	\[
	A_\ell=\begin{cases}
		\{j(\ell)\} & \ell\in P\setminus Z,\\
		L_\ell & \ell\in P\cap Z.
	\end{cases}
	\]
	All lists are nonempty. Let $\alpha_A(G)$ be the maximum number of
	vertices inducing a subgraph with a proper coloring satisfying
	$f(\ell)\in A_\ell$.
	
	\begin{proposition}[The family of repairs: criterion, least, minimum and inclusion-minimal repairs]
		\label{prop:repair-family}
		Assume the hypotheses of Criterion~\ref{crit:least} with injective
		assignments.
		\begin{enumerate}
			\item \emph{Criterion.}
			\begin{equation}\label{eq:repair-family}
				F\in\mathcal R\quad\Longleftrightarrow\quad F_*\subseteq F
				\ \text{ and }\ G[P\setminus F]\ \text{admits a proper coloring from }A.
			\end{equation}
			\item \emph{Least repair.} A least repair exists exactly when $G$ itself
			admits such a coloring, in which case it is $F_*$.
			\item \emph{Minimum repairs.} The minimum repair size is
			$m-\alpha_A(G)$.
			\item \emph{Inclusion-minimal repairs.} Inclusion-minimal repairs are
			the complements in $[m]$ of inclusion-maximal sets of vertices that can
			be colored from their lists.
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		By Criterion~\ref{crit:least}, every repair contains $F_*$ and each retained path must use its list $A_\ell$. Theorem~\ref{th:partition} makes the collision test precisely proper coloring on the retained vertices. Conversely such a coloring determines the retained segments, and the prescribed stochastic columns on the replaced paths complete the product. Replaced zero rows may use any probability column.
		
		Thus complementation in $[m]$ reverses inclusion and pairs repairs with colorable subsets of $P$. A least repair exists precisely when $P$ itself is colorable, since the intersection of all repairs is $F_*$. A largest colorable subset gives minimum size $m-\alpha_A(G)$, and maximal colorable subsets give exactly the inclusion-minimal repairs.
	\end{proof}
	
	This optimization is a partial list coloring problem~\cite{partial-color}.
	When every $A_\ell$ is a singleton, delete from $G$ the edges whose
	endpoints require different labels. Call the remaining graph $K$.
	An extra replacement must meet each edge of $K$, and this suffices.
	Writing $\tau(K)$ for the minimum vertex cover size gives
	\begin{equation}\label{eq:cover}
		\mathcal R=\{F_*\cup D:D\subseteq P\text{ is a vertex cover of }K\},
		\qquad \min_{F\in\mathcal R}|F|=|F_*|+\tau(K).
	\end{equation}
	In particular a least repair exists here exactly when $K$ has no edges.
	If even one conflict survives, each endpoint can be retained separately,
	but every repair has to replace at least one of them.
	
	\paragraph{Two individually avoidable replacements.}
	Give $H_2,H_3$ in the example with $Y_a$ the same level $1/2$,
	keep $H_1$ at $1/4$, and give every $B_j$ both levels.
	Then $F_*=\{1\}$ and $K$ consists of the edge $23$. The two
	inclusion-minimal repairs are $\{1,2\}$ and $\{1,3\}$. Neither extra
	replacement is compulsory, yet one is necessary.
	
	\paragraph{A conflict invisible in every pair.}
	Let $m=4$, $M=\mathbf e_1$, $Y=\ones_4/4$. Put $H_1$ at level $1/4$
	and the other three paths at $1/2$. Only $B_1,B_2$ have level $1/2$.
	Here $F_*=\{1\}$ and three unused paths form a triangle with lists
	$\{1,2\}$. Every pair admits a coloring, whereas the triangle requires three colors. Thus simultaneous retention depends on the entire conflict graph.
	
	\subsection{Realizing conflict graphs by varying edge weights}
	\label{sec:realize}
	
	Varying only the intermediate edge weights can realize any simple
	conflict graph $K$ in~\eqref{eq:cover}, while keeping the underlying
	graphs and transfers $T,S$ fixed.
	
	\begin{proposition}[Realizing every vertex cover family]
		\label{prop:cover-realize}
		For each $s\ge2$ there are fixed underlying graphs, fixed $T,S$ and
		complete destination lists with the following property.
		For every simple graph $K$ on $\{2,\ldots,s+1\}$, positive rational weights on $H$ can be chosen so that the injective repairs are exactly
		$\{1\}\cup D$ for vertex covers $D$ of $K$.
		The source has two edges and the route matrices have rank two.
	\end{proposition}
	
	\begin{proof}
		Set $m=b=s+1$ and $V=\{2,\ldots,s+1\}$.
		Fix probability vectors $p$	and $q$ with positive entries on $[s]$ and $V$, respectively.
		Extend $p$ by $p_{s+1}=0$ and put
		\[
		M=\left[\,\mathbf e_1,\ \sum_{i\in V}q_i\mathbf e_i\,\right],
		\qquad Y=[\,p,\ \mathbf e_{s+1}\,].
		\]
		Both records reveal the input label. Here $h=s-1$.
		Exact continuation requires $H_1$ to split and, since $q_i>0$, every other path to send its entire share to $B_{s+1}$.
		
		We use the classical set intersection representation of graphs
		\cite{intersection} with sets of equal size~\cite[Section~2]{uniformsets}.
		To vary only the weights, reserve one level for $H_1$ and two distinct
		levels $a_{k\ell},b_{k\ell}$ for each pair $2\le k<\ell\le s+1$.
		Take all $N=1+2\binom{s}{2}$ levels distinct, at multiples of $1/(N+1)$ strictly between zero and one.
		Every $B_j$	has all $N$ levels.
		Give $H_1$ only its reserved level.
		For each pair, give $H_k$ level $a_{k\ell}$ and give $H_\ell$ that same level if $k\ell$ is an edge, or $b_{k\ell}$ otherwise.
		
		Each intermediate path other than $H_1$ has $s-1$ internal vertices.
		Sort its levels and take successive differences including the endpoints $0,1$ as edge weights.
		Two such paths share a level exactly on edges of $K$.
		The	path indicators $C,D$ stay fixed, so $T=CM$ and $S=DY$ do too.
		Now~\eqref{eq:cover} gives the assertion.
	\end{proof}
	
	\begin{figure}[!htb]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
			\node[font=\small\sffamily\bfseries] at (3.5,.89){Internal levels in eighths};
			\node[font=\small\sffamily\bfseries] at (11.05,.89){Conflicts on $B_4$};
			\foreach \x in {1,...,7}{
				\node[font=\footnotesize,text=muted] at (.88*\x,.39){\x};
				\draw[muted!27,line width=.42pt](.88*\x,.15)--(.88*\x,-1.77);}
			\foreach \y/\k in {0/1,-.55/2,-1.1/3,-1.65/4}{
				\node[anchor=east] at (-.20,\y){$H_{\k}$};
				\draw[->,muted,line width=.83pt](0,\y)--(7.04,\y);}
			\draw[amber,thick] (1.76,-.55)--(1.76,-1.10) (5.28,-1.1)--(5.28,-1.65);
			\foreach \x/\y in {2/-.55,2/-1.10,6/-1.10,6/-1.65}
			\fill[amber] (.88*\x,\y) circle (2.65pt);
			\foreach \x/\y in {1/0,4/-.55,5/-1.65}
			\fill[teal] (.88*\x,\y) circle (2.65pt);
			\draw[amber,thick] (9.1,-.42)--node[above,font=\footnotesize]{$2/8$}
			(11.05,-.42)--node[above,font=\footnotesize]{$6/8$}(13,-.42);
			\foreach \x/\k in {9.1/2,11.05/3,13/4}
			\node[circle,draw=teal,fill=white,inner sep=3pt] at (\x,-.42){$H_{\k}$};
			\node at (11.05,-1.45){Minimal covers $\{3\}$ and $\{2,4\}$};
		\end{tikzpicture}
		\caption{For $s=3$, the bars join equal levels on paths required to use
			$B_4$. The unique minimum repair is $\{1,3\}$. Another inclusion-minimal repair is $\{1,2,4\}$. Their intersection $\{1\}$ fails, so no least repair exists.}
		\label{fig:collision}
	\end{figure}
	
	\paragraph{What varies in this construction.}
	For fixed $s,p,q$, changing $K$ changes only the intermediate edge
	weights. The shares $q_i$ describe the first pour and are independent
	of the weights that determine shared levels. The rule
	$H_k\mapsto B_k$ remains admissible, though its
	edge images can change. A replacement preserves $M$ and gives the new
	edge map $T^F=C^F M$. Unlike the disjoint levels in
	Corollary~\ref{th:repair}, the overlaps in $K$ can obstruct continuation
	even after replacing $H_1$.
	
	\begin{corollary}[Weighted continuation error and architectural repair]\label{cor:repair-error}
		Use the construction of Proposition~\ref{prop:cover-realize} with
		injective vertex assignments and conflict graph $K$ on $V=\{2,\ldots,s+1\}$.
		Let the first target column $p$ have support $[s]$. The second input
		has arbitrary shares $q_i>0$ on $V$ with $\sum_{i\in V}q_i=1$ and
		target $\mathbf e_{s+1}$. Put $q(D)=\sum_{i\in D}q_i$ for $D\subseteq V$.
		For each induced subgraph $G$ of $K$ define the minimum cover weight by
		\[
		\tau_q(G)=\min\{q(D):D\subseteq V(G)\text{ is a vertex cover of }G\},
		\]
		keeping the original shares on $G$ without renormalizing, and write
		$\tau(G)$ for the minimum cover size.
		\begin{enumerate}
			\item \emph{Continuation error.} For every replacement set
			$F\subseteq[s+1]$ the optimal error of Section~\ref{sec:repair} is
			\[
			\varepsilon_F=\max\left\{
			\mathbf 1_{\{1\notin F\}}\bigl(1-\|p\|_\infty\bigr),\
			\tau_q\bigl(K[V\setminus F]\bigr)
			\right\}.
			\]
			
			\item \emph{Architectural repair.} For every such $q$ the exact repair
			family is
			\[
			\mathcal R=\{\{1\}\cup D : D\subseteq V\text{ is a vertex cover of }K\}.
			\]
			In particular, $H_1$ is the only compulsory path and
			\[
			\varepsilon_{\{1\}}=\tau_q(K),\qquad
			r_{\min}:=\min_{F\in\mathcal R}|F|=1+\tau(K).
			\]
			
			\item \emph{Uniform first target.} For uniform $p$ on $[s]$, the initial
			error is $1-1/s$ for every $K$ and every such $q$. At fixed $p,q$ with
			$p$ uniform, varying only the intermediate edge weights realizes all
			minimum repair sizes from $1$ to $s$.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Continuation error.} On the first input a retained $H_1$ must choose a single
			destination. Its best total variation error is
			\[
			\min_{j\in[s+1]}\tfrac12\|p-\mathbf e_j\|_1
			=\min_{j\in[s+1]}(1-p_j)=1-\|p\|_\infty.
			\]
			Replacing $H_1$ permits the exact split $p$.
			
			For the second input the target is $\mathbf e_{s+1}$, so the error is
			the mass sent away from $B_{s+1}$. Let $D$ consist of the retained
			optional paths sent elsewhere. If an edge of $K[V\setminus F]$ missed
			$D$, both endpoints would use $B_{s+1}$ at a shared level, violating
			injectivity. Thus $D$ is a cover. Its paths are indivisible by
			Theorem~\ref{th:partition}, so they contribute $q(D)$ to the error.
			Any mass diverted by replacement edges can only increase it.
			
			Conversely, assign the paths of a minimum-weight cover distinct
			destinations in $[s]$. All lists are complete. The other retained
			optional paths form an independent set and can use $B_{s+1}$ together.
			Send every replaced optional path there as well. The private level of
			$H_1$ lets the same pour attain the first optimum.
			Equation~\eqref{eq:route-error} gives the maximum of the two errors on
			the unit simplex.
			
			\item \emph{Architectural repair.} Since $q_i>0$, the weighted term of item~1 vanishes exactly when
			the residual graph has no edges. Since $p$ has at least two positive
			entries, the first term vanishes exactly when $1\in F$. This gives the
			family, as in~\eqref{eq:cover}. Each $i\in V$ can be retained because
			$V\setminus\{i\}$ is a cover. Item~1 with $F=\{1\}$ gives
			$\varepsilon_{\{1\}}$, and minimizing the number of replacements gives
			$1+\tau(K)$.
			
			\item \emph{Uniform first target.} Omitting a vertex of largest share gives a cover of weight
			$1-\|q\|_\infty\le 1-1/s$. For uniform $p$ the first term of item~1 at
			$F=\varnothing$ equals $1-1/s$, so $\varepsilon_\varnothing=1-1/s$. A
			clique on $r$ vertices and $s-r$ isolated vertices has cover number
			$r-1$, so item~2 gives $r_{\min}=r$ for each $1\le r\le s$, and
			Proposition~\ref{prop:cover-realize} realizes these graphs by edge
			weights alone.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\paragraph{Relation to classical vertex cover.}
	The lower bound uses the monochromatic-edge observation of
	Garnero et al.~\cite[preprint, Observation~1]{garnero}. Their
	recoloring construction uses fresh colors. Here the destinations
	are fixed. The complete lists provide enough distinct alternatives
	for the cover, and the private level prevents a collision with $H_1$.
	The point target converts diverted shares into total variation error.
	
	\paragraph{What the error measures.}
	After replacing $H_1$, we can measure an exact repair either by how many
	more paths it replaces or by how much of the second input they carry.
	For any $F$ containing $1$, Corollary~\ref{cor:repair-error} gives
	\[
	\varepsilon_F
	=\min_{\substack{R\in\mathcal R\\ F\subseteq R}}q(R\setminus F).
	\]
	Indeed, $R\setminus F$ ranges over the covers of $K[V\setminus F]$.
	Thus the error is the least mass carried by the additional paths
	that one can replace to achieve exact continuation. A minimum-weight
	cover can contain more paths than a smallest cover. For example,
	on a three-vertex path with center share $3/5$ and leaf shares $1/5$
	each, the two leaves minimize weight and the center minimizes size.
	
	\paragraph{When the first path shares levels.}
	Corollary~\ref{cor:repair-error} remains valid if $H_1$ shares internal
	levels with the optional paths. Keep the complete lists and all other
	hypotheses. If $H_1$ is retained, choose $j\in[s]$ maximizing $p_j$.
	A minimum-weight cover of the residual graph uses at most $s-1$
	vertices. Indeed, if any vertices remain, omitting one of them from
	the full set still gives a cover of strictly smaller weight. Assign
	the cover distinct labels in $[s]\setminus\{j\}$ and send all other
	optional paths to $B_{s+1}$. The lower bounds are unchanged. A replaced
	$H_1$ has no internal vertices to cause collisions.
	
	\paragraph{Uniform shares.}
	If $q_i=1/s$ on $V$, then $\tau_q(G)=\tau(G)/s$ on every induced
	subgraph, including those with fewer than $s$ vertices, and
	Corollary~\ref{cor:repair-error} gives
	\begin{equation}\label{eq:repair-cost}
		\varepsilon_{\{1\}}=\frac{\tau(K)}{s},\qquad
		r_{\min}=1+\tau(K)=1+s\varepsilon_{\{1\}}.
	\end{equation}
	
	The identity for the count in~\eqref{eq:repair-cost} need not hold
	when the shares are unequal. Equation~\eqref{eq:uniformity} below
	quantifies the largest possible discrepancy.
	
	\paragraph{Three conflict graphs.}
	Take $s=3$ and both $p$ and $q$ uniform. Figure~\ref{fig:collision}
	gives the middle row. In the triangle, replacing $H_1$ is necessary
	even though it leaves the error unchanged.
	
	\begin{center}
		\small
		\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lccc@{}}
			\toprule
			Conflict graph $K$ & Initial error & Error after replacing $H_1$ & $r_{\min}$\\
			\midrule
			Edgeless graph & $2/3$ & $0$ & $1$\\
			Three-vertex path & $2/3$ & $1/3$ & $2$\\
			Triangle & $2/3$ & $2/3$ & $3$\\
			\bottomrule
		\end{tabular*}
	\end{center}
	
	\paragraph{Complexity consequence.}
	In the unit path model with rational data and injective assignments,
	deciding whether at most $r$ replacements suffice is NP-complete.
	Guess replacements and retained
	labels, check levels and collisions, then test linear feasibility for
	the remaining columns~\cite{gp14-schrijver}. Hardness follows directly
	from Vertex Cover~\cite[GT1]{gp4-gj}. The uniform construction uses
	$O(s^3)$ edges with $O(\log s)$-bit weights. By~\eqref{eq:repair-cost},
	$r_{\min}\le k+1$ and $\varepsilon_{\{1\}}\le k/s$ are each equivalent
	to $\tau(K)\le k$. Computing the error after this prescribed replacement
	is therefore NP-hard even when the initial optimum is known.
	
	\begin{proposition}[Small repairs without zero rows]\label{prop:fpt-repair}
		Under the hypotheses of Criterion~\ref{crit:least} with injective
		assignments, suppose that $M$ has no zero rows. For explicit graphs and
		rational data of total binary length $L$, one can decide whether some
		repair replaces at most $r$ paths, and construct one if it exists, in
		$2^{r}\operatorname{poly}(L)$ bit operations.
	\end{proposition}
	
	\begin{proof}
		Since $Z=\varnothing$, every list $A_\ell$ with $\ell\in P$ is the
		singleton $\{j(\ell)\}$, so~\eqref{eq:cover} applies and the least size
		of a repair is $|F_*|+\tau(K)$. The input $t$ and path $i$ of the
		criterion are found by scanning the columns of $M$ and $Y$. Each index
		$j(\ell)$ is found by comparing normalized rows, each list $L_\ell$ by
		comparing rational partial sums, and then $F_*$ by~\eqref{eq:forced-set}.
		The graph $K$ joins two paths of $P$ that share a level and have the same
		required label. All of this uses exact rational arithmetic of polynomial
		bit cost. If $k=r-|F_*|<0$ the answer is negative. Otherwise branch on
		the two endpoints of an uncovered edge of $K$ to depth at most $k$. This
		decides whether $\tau(K)\le k$ and finds a cover in at most $2^{k}$
		leaves. Proposition~\ref{prop:repair-family} converts the cover into
		vertex images and edge columns.
	\end{proof}
	
	The preceding algorithm uses the replacement budget $r$ as its parameter. With zero rows, the injective decision problem is NP-complete even for $r=1$. For membership in NP, a certificate gives the replaced paths and the destinations of the retained paths. After the list and collision checks, feasibility of the remaining stochastic columns subject to $WM=Y$ is a rational linear program.
	
	Take $n=1$, $M=\mathbf e_1$ and $Y=\ones_m/m$
	with $m\ge4$. These records are equivalent by the singleton-input case
	in Section~\ref{sec:same-records}, $h=m-1$, $J=[m]$, and every path other
	than $H_1$ is a zero row. Give $H_1$ a private level and give the other
	paths levels whose intersections realize an arbitrary graph $K$ on
	$\{2,\ldots,m\}$, as in Proposition~\ref{prop:cover-realize}. Let every
	$B_j$ contain the level of $H_1$, and let only $B_1,B_2,B_3$ contain the
	other levels. Then $F_*=\{1\}$ and every list $A_\ell$ with $\ell\ne1$ is
	$\{1,2,3\}$. By Proposition~\ref{prop:repair-family}, the single
	replacement $F_*$ is a repair exactly when $K$ is $3$-colorable. Deciding
	whether a single replacement ($r=1$) suffices is therefore NP-complete, by graph
	$3$-colorability~\cite[GT4]{gp4-gj}, already for one input.
	
	\subsection{A sharp bound for unequal shares}
	
	For uniform shares, the residual error equals the minimum fraction of optional paths requiring replacement, by~\eqref{eq:repair-cost}. For unequal shares, the error depends on the minimum weight of a vertex cover, whereas the replacement fraction depends on its minimum cardinality.
	
	\begin{theorem}[Quantitative uniformity]\label{th:uniformity}
		Fix $s,p,q$ as in Corollary~\ref{cor:repair-error}, and write $u_V$
		for the uniform distribution on $V$.
		After replacing $H_1$, compare the remaining error with the smallest fraction of the $s$ optional paths whose replacement suffices for exact continuation.
		Over all simple graphs $K$ on $V$, the largest absolute difference is
		\begin{equation}\label{eq:uniformity}
			\begin{aligned}
				\max_K\left|\varepsilon_{\{1\}}(K)-\frac{r_{\min}(K)-1}{s}\right|
				&=\max_K\left|\tau_q(K)-\frac{\tau(K)}{s}\right|\\
				&=d_{\mathrm{TV}}(q,u_V)
				=\frac12\sum_{i\in V}\left|q_i-\frac1s\right|.
			\end{aligned}
		\end{equation}
		Only the intermediate edge weights need to vary.
		The original maps $T,S$ stay fixed.
	\end{theorem}
	
	\begin{proof}
		Corollary~\ref{cor:repair-error} gives the first equality. For the
		upper bound, the event characterization of total variation
		\cite[Section~4.1]{lpw} gives
		\[
		\left|q(D)-|D|/s\right|\le d_{\mathrm{TV}}(q,u_V)
		\qquad(D\subseteq V).
		\]
		For each $K$ the two costs are minimized over the same covers. Applying
		this inequality first to a cover of least weight and then to one of
		least size bounds the difference of the minima in both directions.
		
		For equality put $L=\{i\in V:q_i<1/s\}$. If $L$ is empty then $q=u_V$.
		Otherwise choose $j\in V\setminus L$, which exists since $q(V)=1$.
		Make $L\cup\{j\}$ a clique and leave all other vertices isolated.
		Every cover omits at most one clique vertex. Since $q_j>q_i$ for all
		$i\in L$, omitting $j$ minimizes weight. Thus $L$ itself minimizes
		both size and weight, giving
		\[
		\frac{\tau(K)}s-\tau_q(K)
		=\frac{|L|}{s}-q(L)
		=\sum_{i\in L}\left(\frac1s-q_i\right)
		=d_{\mathrm{TV}}(q,u_V).
		\]
		Proposition~\ref{prop:cover-realize} realizes this graph for any choice
		of $j\notin L$.
	\end{proof}
	
	\paragraph{Uniformity criterion.}
	Consequently, $r_{\min}(K)=1+s\varepsilon_{\{1\}}(K)$ for
	\emph{every} $K$ if and only if $q=u_V$. For an individual $K$ the
	absolute error in using $s\varepsilon_{\{1\}}(K)$ to estimate the
	additional count is at most $s\,d_{\mathrm{TV}}(q,u_V)$. This bound is sharp.
	
	\paragraph{A clique attaining the bound.}
	Take $(q_2,q_3,q_4,q_5)=(1,2,4,5)/12$. The two shares below $1/4$
	have a combined deficit of $3/12$.
	Choose $j=5$.
	
	\begin{center}
		\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
			light/.style={circle,minimum size=7.4mm,inner sep=0pt,fill=teal!9,draw=teal,line width=1.1pt},
			rest/.style={circle,minimum size=7.4mm,inner sep=0pt,draw=muted,fill=white}]
			\node[font=\small\sffamily\bfseries] at (3.1,2.63) {Route shares in twelfths};
			\node[font=\small\sffamily\bfseries] at (11.05,2.63) {Conflict graph};
			\foreach \i/\x/\h/\col in {2/0.8/1/teal,3/2.2/2/teal,4/3.6/4/muted,5/5/5/muted}{
				\fill[\col!76] (\x-.36,0) rectangle (\x+.36,.36*\h);
				\node[above,inner sep=2pt,text=\col] at (\x,.36*\h) {$\h$};
				\node[below=2pt] at (\x,0) {$H_{\i}$};}
			\draw[muted!75,thin] (.12,0)--(5.68,0);
			\draw[amber,dashed,line width=.9pt] (.12,1.08)--(5.68,1.08);
			\node[anchor=west,text=amber,font=\footnotesize] at (5.68,1.08) {$1/4$};
			\draw[muted!35,thin] (7.32,-.36)--(7.32,2.22);
			\draw[muted,line width=.95pt] (8.7,.18)--(10.11,1.84)--(11.52,.18)--cycle;
			\node[light] at (8.7,.18) {$H_2$};
			\node[light] at (11.52,.18) {$H_3$};
			\node[rest] at (10.11,1.84) {$H_5$};
			\node[rest] at (13.44,.18) {$H_4$};
			\node[text=teal,font=\footnotesize] at (10.11,-.56) {Cover $\{2,3\}$};
		\end{tikzpicture}
	\end{center}
	\noindent
	On the triangle, the cover $\{2,3\}$ has normalized size $1/2$ and
	weight $1/4$. Scaling the error by $s$ gives one additional replacement, while
	two are needed. The complete graph gives a smaller gap of
	\mbox{$3/4-(1-5/12)=1/6$}.
	
	\subsection{Neither error nor repair count determines the other}
	\label{sec:paired-examples}
	
	Both examples use Corollary~\ref{cor:repair-error} with uniform $p$ and
	injective vertex assignments.
	
	\paragraph{Same repairs, different errors.}
	Let $s=2$ and let $H_2,H_3$ share a level. For $q=(a,1-a)$, $0<a<1$,
	exact repair requires replacing $H_1$ and at least one other path.
	The initial error is $1/2$, while
	\[
	\varepsilon_{\{1\}}=\min\{a,1-a\}.
	\]
	Changing $q$ from $(1/2,1/2)$ to $(3/4,1/4)$ halves the residual error.
	Only the first transfer changes, with the architecture, target and
	repair family fixed.
	
	\paragraph{Same errors, different repair counts.}
	Let $s=3$ and $q=(1/2,1/4,1/4)$. Vary only the intermediate edge weights
	as in Proposition~\ref{prop:cover-realize}. The path
	\mbox{$H_3$--$H_2$--$H_4$} and the triangle both have minimum cover
	weight $1/2$, but their minimum cover sizes are one and two, respectively.
	
	With the same $T,S$, both give
	\[
	\varepsilon_\varnothing=2/3,\qquad \varepsilon_{\{1\}}=1/2,
	\]
	yet $r_{\min}=2$ for the path and $r_{\min}=3$ for the triangle.
	The normalized additional counts $1/3$ and $2/3$ both attain the sharp
	gap $1/6=d_{\rm TV}(q,u_V)$ in~\eqref{eq:uniformity}.
	
	\subsection{Compulsory repairs for general records}
	\label{sec:general-repair}
	
	We drop the distinguished input assumption of Criterion~\ref{crit:least}
	and allow $b\ne m$, retaining the unit path model with optional injectivity.
	Define
	\[
	\mathcal W=\{W\in\RR^{b\times m}_+:\ones^\top W=\ones^\top,\ WM=Y\}.
	\]
	If $\mathcal W=\varnothing$, no repair exists. Otherwise, path $\ell$ can
	be retained alone exactly when some $W\in\mathcal W$ satisfies
	$W_{:,\ell}=\mathbf e_j$ for some $j\in L_\ell$. Replacing all other
	paths realizes the remaining columns. For rational data, at most
	$\sum_\ell|L_\ell|$ additional linear feasibility tests identify all
	compulsory paths. Joint retention requires a \emph{common} $W$.
	
	\paragraph{Repair with a prescribed budget.}
	The rows of $M$ indexed by the replaced paths determine how much freedom remains after we choose the retained destinations. Recall $h=m-\operatorname{rank}M$ from~\eqref{eq:two-defects}.
	
	\begin{theorem}[Repair of arbitrary rational records]\label{th:general-budget}
		In the unit path model above, with or without injectivity, let $L$ be the total input bit length. For rational data and a budget $r\ge0$, the following bounds hold for deciding feasibility and constructing a repair.
		\begin{enumerate}
			\item For at most $r$ replacements, the bound is $2^{O(h+r)}b^h\operatorname{poly}(L)$ bit operations.
			\item If we require the rows of $M$ indexed by the replaced paths to be linearly independent, the bound is $2^{O(h+r)}\operatorname{poly}(L)$.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\emph{Arbitrary replacements.}
		Solve $WM=Y$ over the rationals by elimination, rejecting inconsistency. Write every solution as $W=W^0+ZH$, where the rows of the $h\times m$ matrix $H$ form a basis of the left kernel of $M$. Write $v_i$ for column $i$ of $H$. Maintain a list of independent $v_i$ forced to be retained with assigned labels and a list of forced replacements. As long as an undecided $v_i$ lies outside the span of the retained list, choose the first such $i$. Either replace it, charging one unit of budget, or retain it with one permitted label $j$, imposing $Zv_i=\mathbf e_j-W^0_{:,i}$. Prune impossible branches. Each retention increases the dimension by one. At most $r$ replacements and $h$ such retentions are possible, giving at most $2^{O(h+r)}b^h$ nodes.
		
		At a leaf every remaining undecided column of $W$ is fixed by linearity. Charge a replacement for each such column unless it is a coordinate vector with a permitted label. Reject if the budget is exceeded. For injectivity the remaining same-label conflicts must be covered by replacements. Branch on either endpoint of an uncovered conflict, protecting forced retentions and respecting the remaining budget. This gives at most $2^r$ leaves. Test the affine equations, nonnegativity and column sums by rational linear programming. Columns forced out earlier may still vary, and this single program tests their common completion. Every legal solution follows a branch. Conversely, replacement permits any probability column, so every accepted leaf gives a repair. Zero rows require no exception.
		
		\emph{Independent replacements.}
		For a replacement set $F$, the columns $v_i=H_{:,i}$ for $i\notin F$ span $\RR^h$ exactly when the rows $M_{i,:}$ for $i\in F$ are independent. Indeed, failure to span means some nonzero row combination of $H$ is supported entirely on $F$, precisely a dependence of those rows.
		
		Now record each retention only as membership in a basis $B$, leaving its label undecided. Pick the first index outside the current span that has not been forced out. Either keep it in $B$ or force its replacement. Omit over-budget children and reject if no further choice is possible before $|B|=h$. Stop when the span is full. There are at most $2^{h+r+1}$ nodes. Every repair in the stated class yields a branch ending in a retained basis. Zero rows cause no problem, since an independent replacement set cannot include one.
		
		\emph{Local scores.} For destination $j$ and $S\subseteq B$, require row $j$ on $B$ to be the indicator of $S$. As $H_{:,B}$ is invertible, this fixes the entire row $w_j$ of $W$ uniquely. Compute it by elimination, and discard choices with entries outside $[0,1]$. For every partition of $B$ among destinations the assembled rows automatically sum to the all-ones row. In fact $\mathbf1^\top W-\mathbf1^\top$ annihilates $M$ by column stochasticity of $M,Y$, and vanishes on $B$, so is zero.
		
		Index $i$ is eligible if $w_{ji}=1$, $j\in L_i$ and $i$ is not a forced replacement. Reject the choice if any $i\in S$ is ineligible. Without injectivity keep all eligible indices. With injectivity join eligible indices sharing an internal level and reject conflicts within $S$. Find a minimum vertex cover avoiding $S$ by branching on uncovered edges to depth $r$, deleting only endpoints outside $S$. Reject if no such cover exists within budget. The number left is the local score.
		
		\emph{Combining the scores.} Maximize the sum of local scores over labeled partitions of $B$ by subset dynamic programming. Start with score zero on the empty set and $-\infty$ elsewhere. For each next label $j$ and covered set $U\subseteq B$, maximize the previous score on $U\setminus S$ plus the score for $(j,S)$ over $S\subseteq U$. This takes $O(b3^h)$ additions and comparisons per branch.
		
		In any assembled feasible matrix, an entry one in a column excludes all other labels for that column. Hence local retained sets are disjoint and their union can be retained simultaneously. Replace every remaining column, including fractional columns, using its computed probability vector. Accept at total score at least $m-r$. Conversely every requested solution survives on its basis branch and achieves at least its retained count in the dynamic program. The rows indexed by the remaining replacements are independent because $B$ was kept. The branching, local tests and rational arithmetic give the claimed bound.
	\end{proof}
	
	The second bound applies to unrestricted repair whenever every set of at most $r$ rows is independent. In general the restriction matters. For example, let $m=b=2$, $M=(1,0)^\top$ and $Y=(1/2,1/2)^\top$. The first column of $W$ must split. Give the second path an internal level absent from both destinations. It too requires replacement, although its row is zero. Replacing both paths works.

	\paragraph{Blackwell-equivalent records.}
	The row groups of Lemma~\ref{lem:sharp}
	reduce joint retention to a finite assignment problem. Its strict
	convexity argument applies also when $m\ne b$, since it uses only
	column stochasticity in both directions.
	
	For each group $g$ of nonzero rows with common normalization and
	aggregate $z_g$, write
	\[
	\begin{gathered}
		M_{\ell,:}=\alpha_\ell z_g\quad(\ell\in I_g),\qquad
		Y_{j,:}=\beta_j z_g\quad(j\in J_g),\\
		\sum_{\ell\in I_g}\alpha_\ell=\sum_{j\in J_g}\beta_j=1.
	\end{gathered}
	\]
	Nonnegativity prevents nonzero rows from contributing to zero target
	rows. Let $Z$ index the zero rows of $M$ and define
	\[
	A_\ell=\begin{cases}
		\{j\in L_\ell\cap J_g:\alpha_\ell\le\beta_j\}&\ell\in I_g,\\
		L_\ell&\ell\in Z.
	\end{cases}
	\]
	
	\begin{proposition}[Simultaneous retention: compulsory paths, repairs and the least repair]\label{prop:packing}
		Let the route matrices be Blackwell equivalent.
		\begin{enumerate}
			\item \emph{Compulsory paths.} The compulsory paths are precisely those
			with $A_\ell=\varnothing$.
			\item \emph{Repairs.} A set $F$ is a repair if and only if the retained
			paths admit labels $f(\ell)\in A_\ell$ with
			\begin{equation}\label{eq:packing}
				\sum_{\substack{\ell\in I_g\setminus F\\ f(\ell)=j}}\alpha_\ell
				\le\beta_j\qquad (g,\ j\in J_g),
			\end{equation}
			and, when required, unequal labels on paths sharing an internal level.
			\item \emph{Least repair.} A least repair exists exactly when the
			conditions of item~2 hold with only the compulsory paths replaced.
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		\begin{enumerate}
			\item \emph{Compulsory paths.}
			Apply item~2, proved independently below, with every path except $\ell$ replaced.
			A single retained path causes no collision.
			If $\ell\in I_g$, the only nontrivial inequality
			in~\eqref{eq:packing} is $\alpha_\ell\le\beta_{f(\ell)}$, which holds
			for every $f(\ell)\in A_\ell$.
			If $\ell\in Z$, it occurs in no group, so all the sums in~\eqref{eq:packing} vanish and any label in $A_\ell=L_\ell$ works.
			In either case $\ell$ can be retained alone exactly when $A_\ell\ne\varnothing$.
			
			\item \emph{Repairs.}
			Each column of an exact stochastic map corresponding to a nonzero row of $M$ is supported within its group.
			Every retained path, including one with zero share, must select a single allowed label.
			This gives the lists and inequalities.
			For sufficiency subtract the left side from $\beta_j$ to obtain $r_j\ge0$.
			In group $g$, $\sum_{j\in J_g}r_j=\sum_{\ell\in I_g\cap F}\alpha_\ell=:a_g$.
			If $a_g>0$, give every replaced path in that group the probability
			column $(r_j/a_g)_{j\in J_g}$, zero elsewhere.
			If $a_g=0$ the group is	already complete.
			Replaced zero rows take any probability column.
			Theorem~\ref{th:partition} supplies the retained segments.
			
			\item \emph{Least repair.}
			A least repair is the intersection of all repairs.
			By item~1 this is the set of compulsory paths, and it is least exactly when it is itself a repair, that is, when item~2 holds for it.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	When Criterion~\ref{crit:least} applies, path $i$ has share one and
	every target share in its group is smaller.
	Every other group has a single destination of capacity one, so~\eqref{eq:packing} is automatic for its listed choices.
	This recovers Proposition~\ref{prop:repair-family}.
	
	\subsection{Minimum repair for Blackwell-equivalent records}
	\label{sec:minimum-repair}
	
	We use Proposition~\ref{prop:packing} to find the fewest path replacements
	needed for exact continuation.
	
	Each retained active path must use a destination in its own normalized
	row group. Paths with zero rows may have destinations in several groups
	and, under injectivity, may obstruct other assignments. Treating these
	paths separately allows us to count choices independently within each group.
	
	\begin{theorem}[Minimum repair for equivalent records]\label{th:repair-dp}
		In the route model of Proposition~\ref{prop:packing}, let the explicitly given rational data have total binary length $L$. Suppose the $m\times n$ and $b\times n$ records $M,Y$ are Blackwell equivalent. Put $h=m-\operatorname{rank}M$. With or without injectivity, one can construct a minimum repair and an exact continuation after repair in $2^h\operatorname{poly}(L)$ bit operations. Both records may contain zero rows.
	\end{theorem}
	
	\begin{proof}
		\emph{Local choices.}
		Write $Z,Z'$ for the zero row indices of $M,Y$, respectively. Let $q$ be the number of common normalized nonzero row groups, $z=|Z|$ and $k_g=|I_g|$. One representative from each group gives a spanning set of $q$ rows of $M$. Hence
		\[
		z+\sum_{g=1}^q(k_g-1)=m-q\le h,\qquad z+k_g\le h+1\quad(1\le g\le q).
		\]
		By Proposition~\ref{prop:packing}, the possible retained paths at $j$ belong to
		\[
		\mathcal D_j=\begin{cases}
			Z\cup I_g&j\in J_g,\\
			Z&j\in Z'.
		\end{cases}
		\]
		Call $S\subseteq \mathcal D_j$ admissible at $j$ if $j\in A_\ell$ for every $\ell\in S$ and, for $j\in J_g$, $\sum_{\ell\in S\cap I_g}\alpha_\ell\le\beta_j$. Under injectivity also require the sets $\Lambda_\ell$ for $\ell\in S$ to be pairwise disjoint. This last test includes zero rows. The empty set is admissible at every destination.
		
		\emph{Counting with restrictions.}
		Give each path $\ell$ an allowed label set $\mathcal B_\ell\subseteq A_\ell\cup\{*\}$, initially the entire set $A_\ell\cup\{*\}$. The label $*$ means replacement. Put $K=\{\ell:*\in \mathcal B_\ell\}$ and, for $U\subseteq[m]$, set
		\[
		P_j(U;x)=\sum_{\substack{S\subseteq U\cap \mathcal D_j\ \text{admissible at }j\\
				j\in \mathcal B_\ell\ \text{for all }\ell\in S}}x^{|S|}.
		\]
		For this family of restrictions define
		\[
		C(t)=[x^m]\sum_{U\subseteq[m]}(-1)^{m-|U|}
		(1+xt)^{|U\cap K|}\prod_{j=1}^b P_j(U;x).
		\]
		Expand the product by choosing a replacement set $F\subseteq U\cap K$ and one admissible set $S_j$ per destination. For fixed choices with union $V=F\cup\bigcup_j S_j$, their weight is $x^{|F|+\sum_j|S_j|}t^{|F|}$ and their total sign is
		\[
		\sum_{V\subseteq U\subseteq[m]}(-1)^{m-|U|}
		=\begin{cases}1&V=[m],\\0&V\ne[m].\end{cases}
		\]
		With full coverage, degree $m$ in $x$ is equivalent to disjointness, as in~\eqref{eq:count}. By Proposition~\ref{prop:packing}, $[t^r]C(t)$ therefore counts pairs consisting of a replacement set of size $r$ and a feasible labeling of all retained paths respecting the restrictions. Each pair counts once regardless of the number of stochastic completions.
		
		\emph{Separating the groups.}
		For fixed $A=U\cap Z$, each $P_j$ with $j\in J_g$ depends only on $A$ and $R=U\cap I_g$. Put
		\[
		H_g(A)=\sum_{R\subseteq I_g}(-1)^{k_g-|R|}
		(1+xt)^{|R\cap K|}\prod_{j\in J_g}P_j(A\cup R;x).
		\]
		Both $m-|U|$ and $|U\cap K|$ split additively over $Z,I_1,\ldots,I_q$. The sums over the $U\cap I_g$ are independent once $A$ is fixed, giving
		\[
		C(t)=[x^m]\sum_{A\subseteq Z}(-1)^{z-|A|}(1+xt)^{|A\cap K|}
		\prod_{j\in Z'}P_j(A;x)\prod_{g=1}^q H_g(A).
		\]
		
		\emph{Bit complexity.}
		For each $j$, initialize the entry for $S\subseteq \mathcal D_j$ to $x^{|S|}$ if $S$ passes the tests in $P_j$, and to zero otherwise. Apply the subset-sum update in the destination loop of Algorithm~1 to $\mathcal D_j$, working modulo $x^{m+1}$. This computes all values of $P_j$ in $O(|\mathcal D_j|2^{|\mathcal D_j|})$ polynomial additions. For $\mathcal D_j=\varnothing$ the sole entry is already correct. Each $H_g$ over all $A$ uses $2^{z+k_g}$ pairs $(A,R)$, and the outer sum has $2^z$ terms. Thus all tables and sums together require $2^h\operatorname{poly}(L)$ polynomial operations.
		
		Truncate both $x$- and $t$-degrees at $m$, since all exponents are nonnegative and at most $m$ paths can be replaced. Even before cancellation, each intermediate coefficient has absolute value at most $2^{m(b+2)}$. Expanding a partial product or sum gives at most $2^m$ choices of the available indices across the disjoint groups and $Z$, at most $2^m$ choices of replacements and at most $2^m$ subsets per destination. The subset sums used to build $P_j$ satisfy the same bound. Each coefficient therefore has polynomial bit length. With at most $(m+1)^2$ coefficients per polynomial, each addition or multiplication takes polynomially many bit operations. Row normalizations, shares, cumulative levels and capacity tests use sums and ratios of rational data of polynomial bit length. This proves the claimed bound for one evaluation, including $h=0$.
		
		\emph{Construction.}
		Initially $[t^m]C(t)=1$ since replacing all paths is feasible by Blackwell equivalence. Let $r$ be the least exponent with a positive coefficient. For each $\ell$ in turn, try replacing $\mathcal B_\ell$ by each of its singleton subsets, keeping earlier choices fixed. The resulting counts at $r$ sum to the current count because each labeling gives $\ell$ exactly one label. Keep a singleton with positive count. After at most $m(b+1)$ further evaluations the unique labeling specifies a minimum repair and all retained destinations.
		
		Use the residual shares in Proposition~\ref{prop:packing} for the replaced nonzero rows and, for example, $\mathbf e_1$ for every replaced zero row. These columns and the retained coordinate columns give a column-stochastic $W$ with $WM=Y$. Map each replacement edge to the corresponding column of $DW$ and use the segments of Theorem~\ref{th:partition} for each retained path. This realizes the required product $DWM=DY$ with polynomial output bit length.
	\end{proof}
	\paragraph{Competition without a vertex collision.}
	Take $M=(1/2,1/2)^\top$, $Y=(3/4,1/4)^\top$, with distinct internal
	levels and full lists. Both paths fit only the first destination.
	Each can be retained alone, but together their unit mass exceeds $3/4$.
	No path is compulsory and there is no least repair. Here the obstruction
	is the target share itself. Compare partitioning with split items
	\cite{bismuth} and weighted list coloring~\cite{bentz}.
	
	\subsection{Equal information, different continuations}
	\label{sec:equal-example}
	
	Two Blackwell-equivalent records can reach the same states, yet only
	one may admit an exact continuation to a given target.
	
	\begin{example}[Two first pours on the same graph]\label{prop:same-records}
		Take three unit source edges and $m=b=k+1$ for $k\ge2$. Give each $H_i$
		the sole internal level $i/(k+2)$ and each $B_j$ all $k+1$ levels.
		Edge weights are successive differences from zero to one. Every route
		assignment is possible, even with injective vertex maps. Write
		$s=x_1+x_3/2$, $t=x_2+x_3/2$ and $p=\ones_k/k$. Set
		\begin{equation}\label{eq:paired-records}
			M_1x=\binom{sp}{t},\quad M_2x=\binom{tp}{s},\quad Y=M_1,\qquad
			W=\begin{pmatrix}0_{k\times k}&p\\ \ones_k^\top&0\end{pmatrix}.
		\end{equation}
		Then $WM_1=M_2$ and $WM_2=M_1$. The two stochastic identities establish Blackwell equivalence
		directly. See~\cite{nasser-dmc} for its characterization and
		\cite{chengkim} for monotonicity of information measures. Both first pours
		$CM_1,CM_2$ have kernel $\operatorname{span}\{(1,1,-2)^\top\}$ and set of attainable
		edge states $\{C\binom{ap}{c}:a,c\ge0\}$, since $s,t$ can vary independently.
		Both matrices have rank two, hence $d_M=1$ and $h=k-1$.
		
		For $M_1$ every target row is nonzero, so a successful function must be
		a permutation. It fixes the last route and may permute the first $k$,
		giving $k!$ continuations by Theorem~\ref{th:partition}.
		For $M_2$ the input $\mathbf e_1$ places one unit on $H_{k+1}$ while the
		target divides it equally among the first $k$ receiving paths. Thus
		no continuation exists and the optimum error is $1-1/k$.
		Corollary~\ref{th:repair} identifies $H_{k+1}$ as the unique path whose
		replacement alone suffices. The resulting continuation implements $W$.
		Indeed $W$ is the only stochastic solution for $M_2$. Input $\mathbf e_1$
		fixes its last column, and input $\mathbf e_2$ forces the mean of its
		first $k$ columns to be $\mathbf e_{k+1}$, so they all equal that vector.
		
		For $k=2$ the levels are $1/4,1/2,3/4$. In full,
		\[
		M_1x=(s/2,s/2,t)^\top,\qquad M_2x=(t/2,t/2,s)^\top,\qquad
		W=\begin{pmatrix}0&0&1/2\\0&0&1/2\\1&1&0\end{pmatrix}.
		\]
		Both records therefore reach every $(a,a,c)^\top$ with $a,c\ge0$.
		For $M_1$ the identity and the exchange of the first two routes both work.
		For $M_2$ an optimal unsplit choice sends $H_3$ to $B_1$ or $B_2$ and
		$H_1,H_2$ to $B_3$. Its error on a nonnegative unit input is $s/2$, at most $1/2$.
		The two counts are $2$ and $0$, with errors $0$ and $1/2$.
	\end{example}
	
	\begin{figure}[!htb]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
			\node[font=\small\sffamily\bfseries,anchor=west] at (0,1.18){First pour};
			\node[font=\small\sffamily\bfseries] at (6.35,1.18){Intermediate paths};
			\node[font=\small\sffamily\bfseries] at (11.73,1.18){Receiving shares};
			\foreach \dy/\lab/\a/\b/\c/\out/\res in {
				0/{$M_1$ on $H$}/{1/2}/{1/2}/0/{(1/2,1/2,0)}/{Exact},
				-1.86/{$M_2$ on $H$}/0/0/1/{\mathbf e_1,\mathbf e_2\text{ or }\mathbf e_3}/{Error at least $1/2$},
				-3.72/{$M_2$ on $H^{\{3\}}$}/0/0/1/{(1/2,1/2,0)}/{Exact}}{
				\begin{scope}[yshift=\dy cm]
					\node[anchor=west] at (0,0){\lab};
					\draw[->,muted] (2.6,0)--(4.16,0);
					\draw[->,muted] (8.54,0)--(9.68,0);
					\foreach \hei/\num/\absc in {.58/\a/5.43,0/\b/6.42,-.58/\c/7.41}{
						\def\zeroGP{0}\edef\amtGP{\num}
						\ifx\amtGP\zeroGP \def\clr{muted!80}\else\def\clr{accent}\fi
						\draw[->,\clr,line width=1.12pt](4.35,0)--(5.08,\hei)--(7.76,\hei)--(8.39,0);
						\ifdim\dy pt<-3pt
						\ifdim\hei pt<0pt\else\fill[\clr] (\absc,\hei) circle(2pt);\fi
						\else \fill[\clr] (\absc,\hei) circle(2pt);\fi
						\node[above,text=\clr,inner sep=1.4pt,font=\footnotesize] at (6.0,\hei){$\num$};}
					\fill[ink] (4.35,0) circle(2pt) (8.39,0) circle(2pt);
					\node at (11.73,.19){$\out$};
					\ifdim\dy pt<-3pt\def\colorans{accent}\else
					\ifdim\dy pt<0pt\def\colorans{amber}\else\def\colorans{accent}\fi\fi
					\node[text=\colorans,font=\footnotesize\sffamily\bfseries] at (11.73,-.22){\res};
			\end{scope}}
		\end{tikzpicture}
		\caption{Example~\ref{prop:same-records} for $k=2$ and $x=\mathbf e_1$. Dots mark vertices. Each path label gives its amount. In the last row
			the third path becomes a single edge, which can send half its unit to each of the first two destinations.}
		\label{fig:repair}
	\end{figure}
	
	\addtocontents{toc}{\protect\needspace{3\baselineskip}}
	\Needspace{10\baselineskip}
	\section{Classification of graphs and transfers}
	\label{sec:classification}
	
	Section~\ref{sec:information} compares transfers by the tasks they preserve. Here two pours are equivalent if invertible changes of edge coordinates on the source and receiver transform one into the other while preserving net inflow at every vertex.
	
	We first characterize graph reachability and isomorphism (Proposition~\ref{th:equivalence} and Theorem~\ref{th:object-iso}).
	Theorem~\ref{th:snake} classifies lifts by their cycle and connecting maps and places them in an exact sequence.
	
	For a fixed vertex assignment, we classify signed pours by an integer and a subspace (Corollary~\ref{th:normal}), nonnegative pours by projected logarithmic orbit data (Theorem~\ref{th:positive-orbit}), and integral pours by Smith factors, a free part and a torsion orbit (Theorem~\ref{th:integral-orbit}).
	Corollary~\ref{th:inf-normal} extends the signed classification to arbitrary graphs.
	
	\Needspace{7\baselineskip}
	
	\subsection{Mutual reachability and isomorphism of graphs}

	Mutual reachability requires a pour in each direction. Isomorphism requires the two pours to be mutual inverses.
	
	\begin{proposition}[Signed and nonnegative reachability between graphs, and conserved quantities]\label{th:equivalence}
		Let $A,B$ have the same finite vertex set and take $P=\mathrm{id}$.
		\begin{enumerate}
			\item \emph{Signed reachability.}
			A signed pour $A\to B$ exists if and only if every weak component of
			$A$ is contained in a weak component of $B$.
			Mutual reachability is equality of their weak-component
			partitions.
			
			\item \emph{Nonnegative reachability.}
			A nonnegative pour $A\to B$ exists if and only if the reachability
			relation of $A$ is contained in that of $B$ (including reflexivity). Mutual reachability is equality	of their directed reachability relations.
			
			\item \emph{Conserved quantities.}
			On a single graph $G$, let $q:X_G\to X$ be a map into any set $X$.
			If $qT=q$ for every signed	incidence endomorphism $T$ fixing the vertices, then $q$ factors uniquely through $B_G:X_G\to D_G$.
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Signed reachability.}
			By Proposition~\ref{th:g51-connect}, concatenation of undirected paths gives exactly the component containment condition.
			Containment in both directions is equality of the partitions.
			
			\item \emph{Nonnegative reachability.}
			The same proposition and concatenation of directed paths give exactly reachability containment.
			Containment in both directions is equality of the relations.
			
			\item \emph{Conserved quantities.}
			Take a right inverse $R:D_G\to X_G$ of $B_G$.
			The projection $R B_G$ is an incidence endomorphism, so any invariant $q$ satisfies $q(f)=q(RB_G f)$.
			Conversely every function of $B_Gf$ is conserved.
			Uniqueness follows because $B_G$ is onto $D_G$.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{theorem}[Signed and nonnegative incidence isomorphisms, and complete invariants]
		\label{th:object-iso}
		Let $A,B$ be finite directed multigraphs, not necessarily on the same vertex set.
		\begin{enumerate}
			\item \emph{Signed isomorphisms.}
			A signed incidence isomorphism $(p,T)$ (a signed pour with a two-sided inverse) over a prescribed vertex assignment $p$ exists precisely when $p$ is bijective, it transports the weak-component partition of $A$ to that of $B$, and $\beta_A=\beta_B$.
			
			\item \emph{Nonnegative isomorphisms.}
			A nonnegative incidence isomorphism over $p$ exists precisely when $p$ is bijective and
			\[
			n_A(u,v)=n_B(p(u),p(v))\quad(u\ne v),\qquad \ell_A=\ell_B,
			\]
			where $n_G(u,v)$ counts edges from $u$ to $v$ and $\ell_G$ counts all loops, independently of location.
			In this class every isomorphism matches nonloop edges bijectively to edges with the transported ordered endpoints, with coefficient one. It matches loops bijectively to loops with arbitrary positive coefficients.
			If both it and its inverse are integral, the loop coefficients are
			also one.
			
			\item \emph{Complete invariants.}
			For the corresponding unrestricted choice of vertex bijection, the transported partition and cycle dimension in the signed case, and the ordered nonloop multiplicity matrix up to simultaneous vertex relabeling together with the total loop count in the nonnegative case, are complete object-isomorphism invariants.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Signed isomorphisms.}
			The signed assertion is the two-sided case of Theorem~\ref{th:lossless}.
			Equivalently, after relabeling vertices by $p$, the boundary images coincide
			and a splitting $X_G\simeq Z_G\oplus D_G$ reduces the remaining choice
			to an isomorphism of cycle spaces.
			
			\item \emph{Nonnegative isomorphisms.}
			A nonnegative isomorphism is an invertible matrix with $T\ge0$ and $T^{-1}\ge0$. In positive
			dimension it maps the extreme rays of the nonnegative orthant bijectively onto one another, as
			one sees by applying the inverse to any decomposition of an image ray. Thus it permutes and positively scales the basis
			vectors. The boundary equation forces each nonloop edge to match its ordered endpoints with
			coefficient one, so loops can only match loops. Conversely such permutations and positive loop scales give an
			incidence isomorphism. Integral loop scales with integral inverses must be one. In dimension zero
			the empty matrix gives the unique edge-space isomorphism.
			
			\item \emph{Complete invariants.}
			Taking the existence of an appropriate vertex relabeling gives the object classification.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	Ordinary graph isomorphism also preserves loop locations.
	For example, the edge $1\to2$ with a loop at $1$ is not ordinarily isomorphic to the same edge with a loop at $2$, but matching the loops gives a nonnegative incidence isomorphism fixing vertices.
	On loopless graphs the two notions agree.
	An incidence isomorphism must be bijective on vertices as well as edge states.
	
	\begin{corollary}[Implications and strictness of graph equivalences, and the role of fixed assignments]
		\label{cor:equivalence}
		Consider finite graphs on a common labeled vertex set with identity vertex assignments.
		\begin{enumerate}
			\item \emph{Chain of implications.}
			The implications are
			\begin{align*}
				\text{ordinary graph isomorphism fixing vertices}
				&\ \Longrightarrow\ \text{nonnegative incidence isomorphism}\\
				&\ \Longrightarrow\ \text{signed incidence isomorphism}\\
				&\ \Longrightarrow\ \text{mutual signed reachability}.
			\end{align*}
			Every implication is strict for the class allowing loops.
			
			\item \emph{Mutual nonnegative reachability.}
			Nonnegative incidence isomorphism also implies mutual nonnegative reachability, which implies	mutual signed reachability.
			Mutual nonnegative reachability and signed incidence isomorphism do not	imply each other.
			
			\item \emph{Free assignments.}
			If, instead, vertex assignments for reachability are allowed to be chosen independently and arbitrarily in each direction, all graphs with nonempty vertex sets are mutually reachable both by signed pours and by nonnegative pours.
			
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Chain of implications.}
			Inclusions of morphism classes and the existence of inverse pours give the implications.
			The	moved-loop example proves the first strictness.
			A directed triangle and its reverse have the same weak partition and cycle dimension but unequal ordered edge multiplicities.
			This proves the second strictness.
			A triangle and a spanning tree have the same weak partition but different cycle dimensions.
			
			\item \emph{Mutual nonnegative reachability.}
			A directed cycle of length at least three and its transitive closure have equal directed reachability but different cycle dimensions, while a single directed edge and its reverse have equal	signed isomorphism data but unequal directed reachability under the identity vertex assignment.
			These give the two failures of implication between the indicated equivalences.
			
			\item \emph{Free assignments.}
			For unrestricted vertex assignments, choose a constant map to any destination vertex and $T=0$.
			The transported boundary of every source edge vanishes.
			Use the same construction in the other direction.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\subsection{Signed pours}
	\label{sub:normal}
	
	Fix $A,B$ and $p$. The allowed coordinate changes preserve the boundary of every edge state.
	
	\begin{definition}[Boundary-fixed automorphisms and signed incidence equivalence]
		\label{def:arrow-equivalence}
		\leavevmode
		\begin{enumerate}
			\item \textbf{Boundary-fixed automorphisms.} For a finite graph $G$, the group of boundary-fixed linear automorphisms is
			\[
			\mathcal A_G=\{S\in\mathrm{GL}(X_G):B_G S=B_G\}.
			\]
			
			\item \textbf{Signed incidence equivalence.}
			Fix $A,B$ and $p$ with $P D_A\subseteq D_B$.
			Signed incidence maps $T,T'$ over this assignment are equivalent if $T'=S_B T S_A^{-1}$ for some $S_A\in\mathcal A_A$ and $S_B\in\mathcal A_B$.
		\end{enumerate}
	\end{definition}
	
	\begin{lemma}[Block form and structure of boundary-fixed automorphisms]
		\label{lem:aut}
		Choose a right inverse of $B_G:X_G\to D_G$ and identify $X_G$ with $Z_G\oplus D_G$, so $B_G(z,d)=d$ (viewed in $\RR^{V_G}$).
		\begin{enumerate}
			\item \emph{Block form.}
			The group $\mathcal A_G$ consists of the maps
			\[
			(z,d)\longmapsto (Az+Cd,d),\qquad A\in\mathrm{GL}(Z_G),\ C\in\operatorname{Hom}(D_G,Z_G).
			\]
			
			\item \emph{Group structure.}
			It is the semidirect product of the additive group $\operatorname{Hom}(D_G,Z_G)$ of shears by $\mathrm{GL}(Z_G)$.
			It is trivial if $Z_G=0$, for example for a tree.
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Block form.} The equation $B_GS=B_G$ fixes the second coordinate, which is the stated block form. Such a map is
			invertible exactly when $A$ is, with
			inverse $(z,d)\mapsto(A^{-1}(z-Cd),d)$.
			
			\item \emph{Group structure.} The composition law is $(A,C)(A',C')=(AA',AC'+C)$.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{theorem}[Classification, realization and exact sequence of lifts]\label{th:snake}
		Let $R$ be a principal ideal domain, for example a field or $\ZZ$. Consider split short exact
		sequences $0\to Z_i\to E_i\xrightarrow{B_i}D_i\to0$ of free $R$-modules, $i=A,B$, with a fixed map
		$Q:D_A\to D_B$ whose image is a direct summand. For a lift $T$ of $Q$ define the cycle map
		$A_T=T|_{Z_A}$ and
		\[
		\delta_T:\ker Q\longrightarrow \operatorname{coker}A_T,
		\qquad \delta_T(d)=[Tx]\quad(B_Ax=d).
		\]
		\begin{enumerate}
			\item \emph{Classification.}
			Two lifts $T,T'$ are equivalent under boundary-fixed module automorphisms if and only if there exist cycle automorphisms $S_A,S_B$ such that $S_BA_T=A_{T'}S_A$ and $\delta_{T'}=\bar S_B\delta_T$, where $\bar S_B$ is induced on cokernels.
			
			\item \emph{Realization.}
			Every pair $(A_T,\delta_T)$ of the indicated types is realizable by a lift.
			
			\item \emph{Exact sequence.}
			There is an exact sequence
			\begin{gather*}
				0\to\ker A_T\to\ker T\to\ker Q\xrightarrow{\delta_T}\operatorname{coker}A_T\\
				\to\operatorname{coker}T\to\operatorname{coker}Q\to0.
			\end{gather*}
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Classification.}
			Changing $x$ by a cycle changes $Tx$ by an element of $\operatorname{im}A_T$.
			Hence $\delta_T$ is well defined.
			In split coordinates, boundary-fixed automorphisms have the form
			$(z,d)\mapsto(Sz+Hd,d)$.
			Let $\widehat S_BT=T^\prime\widehat S_A$ with boundary-fixed
			automorphisms $\widehat S_A,\widehat S_B$.
			Restriction to $Z_A$ gives the first equation. Passing to the cokernels of the cycle maps on lifts of $\ker Q$ removes the shear terms and gives the second.
			
			For sufficiency, apply the given cycle automorphisms so that both cycle maps equal $A_T$.
			Write the lifts as $(z,d)\mapsto(A_Tz+Cd,Qd)$ and similarly with $C'$. On $\ker Q$, the difference $C'-C$ takes
			values in $\operatorname{im}A_T$. Lift this difference to $Z_A$ on a basis of $\ker Q$, and extend by
			zero on a complement (the quotient $D_A/\ker Q\cong\operatorname{im}Q$ is free). A source shear
			removes this difference. The remaining difference vanishes on $\ker Q$ and thus factors through
			$\operatorname{im}Q$. Extend that map to $D_B$ by zero on a complement and apply a target shear. This
			identifies the two lifts.
			
			\item \emph{Realization.}
			Lift an arbitrary connecting map on a basis of $\ker Q$ to $Z_B$, extend to $D_A$, and use the displayed block formula.
			
			\item \emph{Exact sequence.}
			This is the snake lemma~\cite{weibel} for the two split sequences. With the axiom of choice, the arguments hold in arbitrary rank.\qedhere
		\end{enumerate}
	\end{proof}
	
	In finite dimension over a field, one integer and one subspace remain, as the next corollary shows.
	Over $\ZZ$ the connecting map also has a torsion part, which Theorem~\ref{th:integral-orbit} describes.
	The images of graph transports are direct summands by
	Lemma~\ref{lem:lattice}.
	
	\begin{corollary}[Classification, attainable invariants and rank of signed pours]
		\label{th:normal}
		Fix finite directed multigraphs $A,B$ and a vertex assignment $p$ for which $P D_A\subseteq D_B$.
		Define $Q=P|_{D_A}:D_A\to D_B$ and $K_0=\ker Q$.
		For a signed incidence map $T$ over $p$, define
		\[
		r(T)=\dim T(Z_A),\qquad L(T)=B_A(\ker T)\subseteq K_0.
		\]
		\begin{enumerate}
			\item \emph{Classification.}
			Two such maps are equivalent in the sense of Definition~\ref{def:arrow-equivalence} if and only if they have the same integer $r$ and the same subspace $L\subseteq K_0$.
			
			\item \emph{Attainable invariants.}
			A pair $(r,L)$ occurs exactly when
			\begin{equation}\label{eq:normal-range}
				r\in\ZZ,\quad 0\le r\le\min(\beta_A,\beta_B),\quad L\le K_0,\quad
				\dim(K_0/L)\le\beta_B-r.
			\end{equation}
			
			\item \emph{Rank and nullity.}
			Their ranks and nullities are
			\begin{align}
				\operatorname{rank}T&=\operatorname{rank}Q+r+\dim(K_0/L),\label{eq:normal-rank}\\
				\dim\ker T&=\beta_A-r+\dim L.\label{eq:normal-nullity}
			\end{align}
			The rank of $T$ and the integer $r$ together need not classify $T$.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Classification.}
			By Theorem~\ref{th:snake}, the cycle map is classified by its rank $r$ and the connecting map by its kernel $L$ under the automorphism group of $Z_B/\operatorname{im}A_T$, since every automorphism of this quotient lifts to one of $Z_B$ that fixes $\operatorname{im}A_T$ pointwise.
			Two	maps on $K_0$ with kernel $L$ identify their images, and the identification extends to the quotient because the dimension is finite.
			Conversely, equivalent lifts have the same connecting-map kernel $L$.
			
			\item \emph{Attainable invariants.}
			Such a connecting map exists precisely when $K_0/L$ embeds in the quotient of dimension $\beta_B-r$, giving \eqref{eq:normal-range}.
			Realizability then follows from Theorem~\ref{th:snake}.
			
			\item \emph{Rank and nullity.}
			The boundary map $B_B$ sends $\operatorname{im}T$ onto $Q(D_A)$ with kernel $\operatorname{im}T\cap Z_B$.
			The quotient map $Z_B\to Z_B/\operatorname{im}A_T$ induces the short exact sequence
			\[
			0\longrightarrow \operatorname{im}A_T
			\longrightarrow \operatorname{im}T\cap Z_B
			\longrightarrow \operatorname{im}\delta_T
			\longrightarrow 0.
			\]
			Indeed, $Tx\in Z_B$ exactly when $B_Ax\in K_0$, in which case
			$[Tx]=\delta_T(B_Ax)$.
			Thus the intersection has dimension	$r+\dim(K_0/L)$, giving~\eqref{eq:normal-rank}.
			The kernel projects onto $L=\ker\delta_T$ with kernel $\ker A_T$, yielding \eqref{eq:normal-nullity}.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	The kernels in Theorem~\ref{th:lossy} give the possible ranks directly.
	They are the integers from $\operatorname{rank}Q$ to $\operatorname{rank}Q+\min\{\beta_B,\beta_A+\dim K_0\}$.
	In particular a surjective signed incidence map over $p$ exists if and only if $Q(D_A)=D_B$ and $\beta_B\le\beta_A+\dim K_0$.
	If $Q$ is injective, then $K_0=0$ and $r$ alone classifies the maps.
	
	In general the subspace $L$ is needed.
	Let $A$ be the tree with edges $1\to2$ and $1\to3$, let $B$ be a single vertex with one loop, and let $p$ be constant.
	The maps $T=(1\ \ 0)$ and $T'=(0\ \ 1)$ both have rank one and $r=0$.
	Since $B_A(\ker T)$ and $B_A(\ker T')$ are different lines, the two pours are not equivalent.
	
	\subsection{Nonnegative pours}
	\label{sub:positive}
	
	For nonnegative pours, we require $B_GS=B_G$ and $S,S^{-1}\geq 0$.
	By Theorem~\ref{th:object-iso}, the only allowed changes are permutations of parallel nonloop edges, arbitrary loop permutations and positive loop scalings.
	If both $S$ and $S^{-1}$ are integral, only permutations remain.
	
	\begin{definition}[Positive orbit data]
		\label{def:positive}
		Fix finite graphs $A,B$, a vertex assignment $p$, and a nonnegative incidence map $T$ over $p$.
		\begin{enumerate}
			\item \textbf{Support.}
			The support of $T$ is $\Omega(T)=\{(a,e):T_{ae}>0\}\subseteq E_B\times E_A$.
			
			\item \textbf{Logarithmic loop scalings.}
			For fixed support $\Omega$, define $D_\Omega$ on real vectors $u,v$ indexed by the destination and source loops, respectively, with values in $\RR^\Omega$ given by
			\[
			(D_\Omega(u,v))_{ae}=\begin{cases}u_a,&a\text{ a loop},\\0,&\text{otherwise}\end{cases}
			+\begin{cases}v_e,&e\text{ a loop},\\0,&\text{otherwise}.\end{cases}
			\]
			Let $\Pi_\Omega$ be the orthogonal projection in $\RR^\Omega$ onto $(\operatorname{im}D_\Omega)^\perp$ for the standard coordinate inner product.
			
			\item \textbf{Positive orbit data.}
			The labeled data of $T$ are
			\[
			\bigl(\Omega(T),\ \Pi_{\Omega(T)}(\log T|_{\Omega(T)})\bigr),
			\]
			with logarithms of the positive entries.
			The group of edge permutations described above acts by relabeling rows and columns.
		\end{enumerate}
	\end{definition}
	
	\begin{theorem}[Classification of nonnegative and of nonnegative integral pours]
		\label{th:positive-orbit}
		\leavevmode
		\begin{enumerate}
			\item \emph{Nonnegative pours.}
			Two nonnegative pours over $p$ are equivalent under boundary-fixed nonnegative automorphisms of $A$ and $B$ if and	only if their positive orbit data lie in the same orbit of the group of edge permutations.
			The lexicographically least	element of this finite orbit, for fixed orders of the edges, is therefore a complete invariant.
			
			\item \emph{Nonnegative integral pours.}
			Two nonnegative integral pours over $p$ are equivalent under nonnegative integral automorphisms with nonnegative integral inverses if and only if their matrices agree up to these permutations.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Nonnegative pours.}
			Theorem~\ref{th:object-iso} gives the allowed permutations and positive loop scalings. Only
			the permutations change the support. On a fixed support, scaling rows and columns adds an element of
			$\operatorname{im}D_\Omega$ to the log vector. The projection removes exactly this subspace. It also
			commutes with relabeling, since coordinate permutations are isometries carrying one scaling subspace
			onto the next.
			
			If the projected data agree after a permutation, the log difference belongs to
			$\operatorname{im}D_\Omega$. Exponentiating its loop parameters gives the required positive scales.
			These preserve incidence because the affected rows and columns belong to loops.
			
			\item \emph{Nonnegative integral pours.}
			The automorphisms have unit loop scalings, so only the permutations remain.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{corollary}[Invariants of loop scalings and a cross-ratio obstruction]
		\label{cor:positive-monomials}
		\leavevmode
		\begin{enumerate}
			\item \emph{Monomial invariants.} Two positive functions on a support $\Omega$ differ by loop scalings exactly when they agree in all quantities
			\[
			\prod_{(a,e)\in\Omega}T_{ae}^{w_{ae}},\qquad w\in\ker D_\Omega^\top.
			\]
			It suffices to take $w$ from an integral basis of $\ker D_\Omega^\top$.
			
			\item \emph{Cross ratios.} Fix an ordered pair of loop rows $a,b$ and an ordered pair of loop columns $e,f$.
			If all four entries are positive, the cross ratio
			$r=T_{ae}T_{bf}/(T_{af}T_{be})$ is invariant under positive loop scalings.
			For a positive two-by-two loop matrix, row and column permutations preserve the unordered pair $\{r,r^{-1}\}$.
			Positive maps of full rank between graphs with one vertex and two loops need not be equivalent.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Monomial invariants.} Taking logarithms turns the displayed products into the linear functionals $w^\top\log T$. Their common
			kernel is $\operatorname{im}D_\Omega$. Since $D_\Omega$ has integer entries, $\ker D_\Omega^\top$ has a rational basis. Clearing denominators gives a real basis of integral exponent vectors.
			
			\item \emph{Cross ratios.} For a loop two-by-two submatrix, the signs $(1,-1,-1,1)$ cancel each row and column scaling. The
			full-rank matrices with rows $(1,1),(1,2)$ and $(1,1),(1,3)$ have cross ratios $2$ and $3$.
			A permutation can only invert these ratios, so the two pours are not equivalent as nonnegative pours. As signed
			pours they are equivalent by Corollary~\ref{th:normal}.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	For diagonal equivalence and product invariants, see Engel and Schneider~\cite{engel}.
	Taking logarithms converts positive scaling factors into additive
	variables, as in the scaling argument of Saunders and
	Schneider~\cite[Section~1, p.~122]{saunders-schneider}. The remaining search includes graph isomorphism.
	
	\begin{corollary}[Complexity of nonnegative equivalence]
		\label{cor:arrow-complexity}
		Let finite directed multigraphs $A,B$, a vertex assignment $p$ and two nonnegative transfers $T,T'$ over $p$ be given explicitly. Deciding whether $T'=S_BT S_A^{-1}$ for boundary-fixed automorphisms is equivalent to isomorphism of finite simple undirected graphs under polynomial-time many-one reductions in each of the following settings.
		\begin{enumerate}
			\item The entries of $T,T'$ are binary-encoded rationals. Both automorphisms and their inverses are nonnegative real matrices.
			\item The entries of $T,T'$ are binary-encoded integers. Both automorphisms and their inverses are nonnegative integral matrices.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\emph{From graph isomorphism to equivalence.}
		If the numbers of vertices or edges differ, output the inequivalent pair $[0],[1]$ on a single vertex with one loop. Otherwise let the common counts be $v,e$. Use one-vertex graphs $A,B$ with $e,v$ loops, respectively, and the unique vertex map. Both incidence operators vanish, so the two unsigned vertex--edge incidence matrices are valid transfers. Their supports agree up to independent row and column permutations exactly when the graphs are isomorphic. Indeed, each column specifies an unordered pair of distinct vertices, and the rows include isolated vertices. Theorem~\ref{th:positive-orbit} permits all such permutations. Positive scalings preserve the support, and the support determines a binary matrix. This proves the reduction in both settings, including graphs with no edges.
		
		\emph{Exact colors for rational entries.}
		For the reverse reduction we encode the projected log coordinates of Theorem~\ref{th:positive-orbit} by rational vectors. Use a single list of generators for both matrices. Start with the distinct numerators and denominators greater than one of all positive entries. Whenever two distinct current integers $a,b$ have $d=\gcd(a,b)>1$, replace them by $d,a/d,b/d$, discarding ones and merging repetitions. Each old integer remains a product of current integers, allowing repeated factors. The product of the distinct integers decreases by a factor of at least $d$, since $d(a/d)(b/d)=ab/d$. Thus the number of steps is at most the total input bit length. The list grows by at most one per step, and no entry increases beyond the original maximum.
		
		The resulting integers $c_1,\ldots,c_s>1$ are pairwise coprime. Repeated exact division recovers the exponents of each original numerator and denominator in polynomial time, since each successful division at least halves the dividend. Taking differences gives
		\[
		T_{ae}=\prod_{i=1}^s c_i^{E_{(a,e),i}}\qquad ((a,e)\in\Omega(T)),
		\]
		and likewise for $T'$ with the same ordered generators. For each matrix separately use the rows of $\Pi_\Omega E$ as colors on its support $\Omega$. If $H$ is a maximal independent collection of columns of $D_\Omega$, written as a matrix, then
		\[
		\Pi_\Omega=I-H(H^\top H)^{-1}H^\top,
		\]
		with $\Pi_\Omega=I$ for rank zero. For $N=|\Omega|\ge1$ the Gram matrix has order at most $N$ and entries bounded by $N$. Its minors have $O(N\log(N+1))$ bits by the determinant bound. Exact elimination and matrix multiplication thus compute the colors in polynomial bit time. Empty supports require no colors.
		
		The scalar product of each color with $(\log c_i)_{i=1}^s$ is the projected log coordinate. This map is injective on $\mathbb Q^s$ because clearing denominators in a rational relation and exponentiating gives equal products of powers of disjoint sets of pairwise coprime integers greater than one. Both products must equal one. Hence equality of colors across the two supports is exactly equality of projected coordinates. When $s=0$, every positive entry equals one and the empty vector gives the common color.
		
		\emph{From colors to simple graphs.}
		In the integral setting take the positive entries themselves as colors, by Theorem~\ref{th:positive-orbit}(2). In either setting construct a vertex-colored simple graph for each matrix. Include a vertex for each row and each column, even if it is zero. Use disjoint palettes for rows, columns and entries, common to the two graphs. On each side give all loops one color and give each ordered pair of distinct endpoints its own color. For each positive position add one vertex of its entry color adjacent exactly to its row and column.
		
		Any color-preserving isomorphism induces permitted row and column permutations. The two neighbors of an entry vertex identify its position, so these permutations match the supports and their colors. Conversely, any permitted permutations matching those data extend uniquely to the entry vertices. Theorem~\ref{th:positive-orbit} therefore gives equivalence exactly when the colored graphs are isomorphic.
		
		If the orders differ, output a fixed nonisomorphic pair. If both graphs are empty, output a fixed isomorphic pair. Otherwise let their common order be $n$. Number the colors occurring in their union consecutively from one, comparing rational vectors exactly. Attach $i(n+1)$ new leaves to each vertex of color $i$ and forget the colors. The original vertices are precisely those of degree greater than one. Their old degrees were at most $n-1$, so the integer part of the new degree divided by $n+1$ recovers the color. Restriction thus recovers a colored isomorphism, and any colored isomorphism extends by matching the attached leaves. At most $2n$ colors occur, giving $O(n^3)$ vertices in each graph. This completes the polynomial-time reduction.
	\end{proof}
	
	\subsection{Integral pours}
	\label{sub:integral}
	
	Two integral signed pours may be equivalent over $\RR$ yet inequivalent over $\ZZ$.
	Integral equivalence requires boundary-fixed integral automorphisms with integral inverses.
	We use the notation of Section~\ref{sec:states}.
	
	\begin{theorem}[Classification of integral pours: Smith factors, free part and torsion orbit]
		\label{th:integral-orbit}
		Fix finite graphs and a feasible vertex assignment $p$.
		Choose integral incidence splittings as in Lemma~\ref{lem:lattice}, fixed bases of the cycle lattices, and a fixed ordered basis of $K_0^{\mathbb Z}$ of rank $k$.
		Write an integral pour as
		\[
		T(z,d)=(Az+Cd,Qd).
		\]
		The following data constitute a complete invariant under boundary-fixed integral equivalence.
		\begin{enumerate}
			\item \emph{Smith factors.}
			The nonzero Smith factors $d_1\mid d_2\mid\cdots\mid d_r$ of the cycle map $A$ (each $d_i>0$).
			
			\item \emph{Free part.}
			Put $A$ in Smith form, with target cycle lattice $\mathbb Z^r\oplus\mathbb Z^s$, $s=\beta_B-r$, and image $M=\operatorname{diag}(d_1,\ldots,d_r)\mathbb Z^r\oplus0$.
			Modulo $M$, the restriction	$C|_{K_0^{\mathbb Z}}$ is represented by a torsion matrix $a\in\prod_{i=1}^r(\mathbb Z/d_i\mathbb
			Z)^k$ and a free matrix $F\in\mathbb Z^{s\times k}$.
			The row lattice of $F$ in the fixed $\mathbb Z^k$ is invariant. Normalize $F$ to its row Hermite form $F_*$, including zero rows.
			
			\item \emph{Torsion orbit.}
			The orbit of $a$ under transformations acting through a finite residue quotient
			\begin{equation}\label{eq:torsion-action}
				a\longmapsto U a+V F_*\pmod{d_i\text{ in row }i},
			\end{equation}
			where $V\in\mathbb Z^{r\times s}$, $U\in\mathrm{GL}_r(\mathbb Z)$ and
			$U\operatorname{diag}(d_i)\mathbb Z^r=\operatorname{diag}(d_i)\mathbb Z^r$.
			The least residue matrix of this orbit in a fixed lexicographic order is a complete representative.
		\end{enumerate}
		For $r=0$ there is no torsion datum, and for $s=0$ the matrix $F$ has no rows.
		If the cycle image is primitive, all $d_i=1$ and the remaining data are the rank $r$ and the row lattice.
		The orbit in item~3 is computed by a finite enumeration, which can be exponential in the binary input length.
		For $r>0$ and $N=d_r>1$, let $U,V$ run through matrices modulo $N$ with $\det U\equiv\pm1\pmod N$ and $d_i\mid U_{ij}d_j$
		for all $i,j$.
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Smith factors.}
			The incidence splittings identify each boundary-fixed integral automorphism with
			$(z,d)\mapsto(Sz+Hd,d)$ for $S$ unimodular and $H$ integral, by the same block computation as
			Lemma~\ref{lem:aut}. Thus the allowed actions on $A$ are unimodular row and column operations.
			The classical Smith normal form~\cite{newman} gives item~1. Once $A$ is in this form, any target cycle change
			preserving its image $M$ can be compensated by a source cycle change. Since $A$ maps onto the free
			group $M$, split its domain as its kernel plus a copy of $M$.
			For a target change $U_0$ preserving $M$, let $S$ act as the identity
			on the kernel and as $U_0|_M$ on that copy. Then $AS=U_0A$,
			so $U_0AS^{-1}=A$. Conversely this equality forces $U_0M=M$.
			
			\item \emph{Free part.}
			Source shears add arbitrary maps with image in $M$ to $C$, since the surjection onto $M$ splits.
			Target shears add maps of the form $H Q$. Choose $D_A^{\ZZ}=K_0^{\ZZ}\oplus L_0$ as in Lemma~\ref{lem:lattice}. Then $Q$ identifies $L_0$ with
			a primitive sublattice of $D_B^{\mathbb Z}$. Thus a target shear can remove the entire restriction
			of $C$ to $L_0$, without changing its restriction to $K_0^{\mathbb Z}$. Conversely any difference on
			$L_0$ is removable in this way. The remaining datum is exactly the map $K_0^{\mathbb Z}\to\mathbb
			Z^{\beta_B}/M$, modulo target cycle automorphisms preserving $M$.
			
			Such automorphisms preserve the saturation $\mathbb Z^r\oplus0$ of $M$. In the Smith coordinates they are precisely block matrices
			\[
			\begin{pmatrix}U&V\\0&W\end{pmatrix},\quad
			U\in\mathrm{GL}_r(\mathbb Z),\quad W\in\mathrm{GL}_s(\mathbb Z),\quad U M=M,
			\]
			with arbitrary integral $V$ (the condition on $U$ refers to the first block). The induced action on
			$(a,F)$ is $(Ua+VF\bmod d_i,WF)$. The row lattice of $F$ is complete under left unimodular
			multiplication for a fixed number of rows. The rows give a surjection onto their free row lattice, and
			splitting this surjection identifies any two generating matrices with the same row lattice by an
			automorphism of their row-index lattice. Equivalently one can use row Hermite form.
			
			\item \emph{Torsion orbit.}
			Normalize $F$ with a block diagonal transformation having $U=I$ and $V=0$. This leaves $a$ unchanged, so the residual action after this normalization is exactly \eqref{eq:torsion-action}.
			This proves completeness for fixed coordinates.
			By Theorem~\ref{th:snake}, the intrinsic data are the cycle map together with the connecting map $\delta_T$, up to the compatible cycle automorphisms.
			The intrinsic orbit is independent of the splittings and cycle bases. The coordinates on $K_0^{\mathbb Z}$ must be common to both maps. If the basis of this domain changes by $P\in\mathrm{GL}_k(\ZZ)$, the matrices become $(aP,FP)$ before normalization. In particular, the embedded row lattice changes by right multiplication by $P$. The classification uses a fixed domain basis because boundary-fixed equivalence acts trivially on $K_0^{\mathbb Z}$.
			
			The congruences are necessary and depend only on residues modulo $N$.
			For sufficiency, the reduction map $\mathrm{SL}_r(\ZZ)\to\mathrm{SL}_r(\ZZ/N\ZZ)$
			is surjective for $r\ge2$ by Voight~\cite[Remark~28.2.9]{voight}.
			For $r=1$ both groups are trivial.
			Thus every residue matrix of determinant one lifts to an integral matrix of determinant one.
			A residue determinant $-1$ is handled by a sign-change diagonal.
			Since $d_i\mid N$, the lift has the	same residues modulo every $d_i$, so the divisibilities give $UM\subseteq M$.
			Both lattices have the same index, so they are equal.
			Entries of $V$ lift	directly.
			Thus the finite search gives exactly the required orbit.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{corollary}[Torsion data beyond real equivalence and Smith factors]
		\label{cor:torsion}
		\leavevmode
		\begin{enumerate}
			\item \emph{Real equivalence.} Integral pours that are equivalent over $\RR$ need not be integrally equivalent, even between graphs with one vertex and one loop.
			
			\item \emph{Smith factors and row lattice.} If the vertex assignment collapses a nonzero boundary, the Smith factors and the row lattice need not classify an
			integral pour.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Real equivalence.} The one-by-one matrices $(2)$ and $(3)$ both have real rank one but have distinct Smith factors.
			
			\item \emph{Smith factors and row lattice.} Let the source have vertices $u,v$, a loop at $u$ and an edge $u\to v$. Let the destination be
			one vertex with one loop, and use the constant vertex map. In the source basis consisting of the
			loop followed by the nonloop, take the two row matrices $(4\ \ 1)$ and $(4\ \ 2)$. They both have
			Smith cycle factor $4$ and no free quotient block. Their residues $1$ and $2$ in $\mathbb Z/4\mathbb
			Z$ do not agree up to sign, and the only automorphisms of the target cycle lattice are $\pm1$. Hence the pours are
			integrally inequivalent. Over $\RR$ their cycle rank is one and their erased-boundary subspace is
			all of $K_0$, so Corollary~\ref{th:normal} makes them equivalent.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	The Smith normal form~\cite{stanley} determines the torsion group. Classifying residues also requires the subgroup of its automorphisms induced by integral changes of coordinates.
	
	\Needspace{5\baselineskip}
	\begin{corollary}[Torsion automorphisms: determinant, induced automorphisms and index]
		\label{cor:unit}
		In the Smith coordinates of Theorem~\ref{th:integral-orbit}, let $r\ge1$ and	$F_{\mathrm{tor}}=\bigoplus_{i=1}^r\ZZ/d_i\ZZ$ with $d_1\mid\cdots\mid d_r$.
		\begin{enumerate}
			\item \emph{Determinant.}
			Every endomorphism $\alpha$ of $F_{\mathrm{tor}}$ is induced by an integral matrix $U$ with $d_i\mid U_{ij}d_j$ for all $i,j$.
			The residue $\det U\bmod d_1$ depends only on $\alpha$.
			This defines a surjective homomorphism
			$\det:\operatorname{Aut}(F_{\mathrm{tor}})\to(\ZZ/d_1\ZZ)^\times$.
			
			\item \emph{Induced automorphisms.}
			An automorphism $\alpha$ is induced by an integral cycle automorphism preserving the Smith image if and only if $\det\alpha\equiv\pm1\pmod{d_1}$.
			
			\item \emph{Index.}
			The induced automorphisms form a normal subgroup of index $|(\ZZ/d_1\ZZ)^\times/\{\pm1\}|$.
			In particular, every automorphism is induced exactly when $d_1\in\{1,2,3,4,6\}$.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Determinant.}
			Let $\epsilon_j$ generate the $j$th summand.
			Write $\alpha(\epsilon_j)=\sum_iU_{ij}\epsilon_i$.
			The relation $d_j\epsilon_j=0$ requires $d_i\mid U_{ij}d_j$, and conversely these divisibilities define an endomorphism.
			The
			entry $U_{ij}$ is determined modulo $d_i$, hence modulo $d_1$, so $\det U\bmod d_1$ depends only on $\alpha$.
			Products of such matrices satisfy the same divisibilities and induce the compositions.
			Thus the determinant is	multiplicative, and it is a unit on automorphisms.
			For $u$ prime to $d_1$, choose $U=\operatorname{diag}(u,1,\ldots,1)$.
			It induces an automorphism of determinant $u$, which proves surjectivity.
			
			\item \emph{Induced automorphisms.}
			A cycle automorphism $U\in\mathrm{GL}_r(\ZZ)$ preserving the Smith image has $\det U=\pm1$, which proves necessity.
			For sufficiency let $\det\alpha\equiv\varepsilon\pmod{d_1}$ with $\varepsilon\in\{1,-1\}$, and put $N=d_r$.
			If $N=1$, take the identity.
			Otherwise let $p$ be a prime divisor of $N$, and write $v=v_p(N)$ and
			$v_i=v_p(d_i)$.
			
			Use the Chinese remainder coordinates on each summand, with
			generator $1$ in each nontrivial factor.
			The $p$-primary part of	$\alpha$ is given by residues $u_{ij}$ modulo $p^{v_i}$ on the indices with $v_i>0$.
			Lift them to $\ZZ/p^v\ZZ$, use the identity on the remaining indices, and set the off-block entries to zero.
			The	resulting matrix $U_p$ satisfies the $p$-parts of the divisibilities.
			It is invertible modulo $p$, because $\alpha$ acts invertibly on the quotient of the $p$-primary group by its multiples of $p$.
			Hence $\det U_p$ is a unit.
			It is congruent to $\varepsilon$ modulo $p^{v_1}$.
			This is empty if $v_1=0$.
			If $v_1>0$, all indices belong to the block and it is the hypothesis on $\det\alpha$.
			Multiply the first row of $U_p$ by	$c=\varepsilon(\det U_p)^{-1}$.
			Since $c\equiv1\pmod{p^{v_1}}$, the first row is unchanged modulo $p^{v_1}$, so the same primary automorphism is induced.
			The determinant is now $\varepsilon$ modulo $p^v$.
			
			The Chinese remainder theorem combines these matrices into one matrix modulo $N$.
			It satisfies all the divisibilities, induces $\alpha$ and has determinant $\varepsilon$.
			The lifting argument in the proof of Theorem~\ref{th:integral-orbit} gives a unimodular integral matrix with the same residues that preserves the Smith image.
			
			\item \emph{Index.}
			By items~1 and~2 the induced automorphisms are the preimage of $\{\pm1\}$ under a surjective homomorphism to an abelian group.
			This gives normality and the index.
			The units modulo $d$ are all $\pm1$ exactly for	$d\in\{1,2,3,4,6\}$.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	This is the generating-tuple criterion of Diaconis and
	Graham~\cite{diaconisgraham} in its version allowing sign changes.
	In particular, Guyot~\cite[preprint, Corollary~D]{guyot} gives the criterion
	directly.
	Compare the tuple of standard generators with its image under $\alpha$.
	A unimodular change of generators realizing that image preserves the kernel of the presentation, precisely the Smith lattice.
	When $d_1=1$ the tuple has redundant entries and the unit group modulo one is taken to be trivial.
	The lifting argument above makes the residue search explicit.
	
	For example, consider the pours $(d\ \ a)$ with $d>0$ from a graph with one loop and one nonloop edge to a single loop, over the constant assignment.
	The residue $a$ matters up to sign modulo $d$, which gives $1+\lfloor d/2\rfloor$ classes.
	For $d=5$ there are three.
	With Smith factors $(1,5)$ instead, every unit modulo $5$ is induced, and only zero and nonzero residues are distinguished.
	
	\subsection{Extension to arbitrary graphs}
	\label{sub:inf}
	
	The existence and isomorphism criteria extend to infinite graphs, but the invariants $r,L$ of Corollary~\ref{th:normal} may no longer suffice to classify signed pours.
	
	For any directed multigraph $G$, we use the finite-support spaces
	\[
	X_G=\bigoplus_{e\in E_G}\RR,\qquad
	C_0(G)=\bigoplus_{v\in V_G}\RR.
	\]
	The algebraic dimension $\beta_G=\dim_{\RR}\ker B_G$ may be infinite. We assume the axiom of choice.
	
	\begin{corollary}[Existence and isomorphism for arbitrary graphs]
		\label{cor:infinite}
		Let $A,B$ be arbitrary directed multigraphs with finite-support chains.
		Weak components and reachability refer to finite walks, and cycle
		dimensions, edge multiplicities and loop counts are cardinals.
		\begin{enumerate}
			\item \emph{Existence.}
			Proposition~\ref{th:g51-connect} holds.
			
			\item \emph{Isomorphism.}
			Theorem~\ref{th:object-iso} holds.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Existence.}
			Each column has finite support.
			The component sums and the reachable-set argument in the proof of Proposition~\ref{th:g51-connect}
			therefore apply, and finite paths supply integral columns.
			
			\item \emph{Isomorphism.}
			For signed isomorphisms split the two boundary sequences and
			match bases of the images and of the cycle spaces.
			For nonnegative	isomorphisms, the extreme rays of the cone of nonnegative finite-support chains are the coordinate rays in every dimension.
			The rest of the proof of Theorem~\ref{th:object-iso} is unchanged.\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{corollary}[Complete invariants of signed pours in arbitrary dimension and their range]
		\label{th:inf-normal}
		Fix arbitrary directed multigraphs and a vertex assignment satisfying $P D_A\subseteq D_B$ on the
		finite-support spaces. Use the boundary-fixed linear automorphisms as in
		Definition~\ref{def:arrow-equivalence}, now without a dimension restriction. Put $Q=P|_{D_A}$,
		$K_0=\ker Q$, and for a signed incidence map $T$ over $p$ put
		\[
		M=T(Z_A),\quad L=B_A(\ker T),\quad r=\dim M,\quad
		n=\dim\ker(T|_{Z_A}),\quad h=\dim\bigl(Z_B/T(\ker(PB_A))\bigr).
		\]
		\begin{enumerate}
			\item \emph{Complete invariant.} The tuple $(r,n,L,h)$ is a complete invariant.
			\item \emph{Range.} The possible tuples are precisely those with $L$ a subspace of $K_0$ and $r,n,h$ cardinals satisfying
			\[
			\dim Z_A=r+n,\qquad \dim Z_B=r+\dim(K_0/L)+h.
			\]
			These are cardinal sums. In finite dimensions $r,L$ determine $n,h$, recovering Corollary~\ref{th:normal}.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\begin{enumerate}
			\item \emph{Complete invariant.} The connecting map $\delta_T$ in Theorem~\ref{th:snake} has kernel $L$ and image $T(\ker(PB_A))/M$. Consequently
			\[
			\dim(Z_B/M)=\dim(K_0/L)+h
			\]
			by splitting off that image. Thus the tuple gives the kernel, image and cokernel dimensions of the cycle map. These dimensions classify it by matching bases. After identifying two cycle maps, identify the two images of $\delta_T$ via the common quotient $K_0/L$. This isomorphism extends to the cycle cokernel because the complements both have dimension $h$. It lifts to an automorphism of $Z_B$ fixing $M$ pointwise. Theorem~\ref{th:snake} gives equivalence and, conversely, invariance of all four entries.
			\item \emph{Range.} The equations follow from these splittings. Conversely choose a cycle map of rank $r$ with kernel dimension $n$ and a complement to its image of dimension $\dim(K_0/L)+h$. Embed $K_0/L$ in that complement with codimension $h$ and compose with the quotient map on $K_0$. The realization in Theorem~\ref{th:snake} gives the desired lift.\qedhere
		\end{enumerate}
	\end{proof}
	
	On a graph with countably many loops, the identity, a shift omitting one basis edge, and a map erasing one
	edge and mapping the rest bijectively onto the basis have equal infinite image dimensions but different
	kernel or cokernel dimensions.
	
	\section{State reachability and capacity constraints}
	\label{sec:cuts}
	
	For a prescribed source state $f$, only edges with $f_e>0$ contribute to the increment $g=Tf$. The transfer must nevertheless assign an admissible column to every source edge.
	
	Under capacity constraints, Gale's cut criterion (Theorem~\ref{th:capacity}) decides feasibility for each prescribed boundary.
	A common transfer for an entire input box requires the stronger metric criterion of Theorem~\ref{th:multiflow}.
	
	Theorem~\ref{th:stateorder} characterizes one-step reachability between nonnegative real states on a common graph with fixed vertices by equal boundaries, directed path-metric inequalities and the condition $f=0\Rightarrow g=0$.
	
	We also characterize mutual reachability over the reals and integers (Corollary~\ref{th:state-mutual} and Theorem~\ref{th:int-state}) and determine the computational complexity of both reachability problems (Theorem~\ref{th:complexity}).
	
	\subsection{Cuts and coupled capacity constraints}

	A common transfer must route each source edge's demand separately while respecting shared capacities on the receiving edges.
	
	\begin{theorem}[Gale's feasibility theorem and a continuous section]
		\label{th:capacity}
		Write $\delta^-(U)$ for the edges entering $U$ from its complement. Let $B$ have finite nonnegative edge capacities $c_e$, and prescribe a vertex boundary vector $b\in \RR^{V_B}$ with total sum zero.
		\begin{enumerate}
			\item \emph{Gale's criterion}~\cite{gale}. A flow $0\le f\le c$ with $B_B f=b$
			exists if and only if every $U\subseteq V_B$ satisfies
			\begin{equation}\label{eq:cuts}
				b(U):=\sum_{v\in U}b_v\le\sum_{e\in\delta^-(U)}c_e.
			\end{equation}
			
			\item \emph{Fixed source and continuous section.} Consequently, for a fixed source state $x$, its prescribed boundary $P B_Ax$ is realized within the
			capacities precisely when these cut conditions hold. On the feasible boundary polytope
			$\mathcal B=B_B[0,c]$ there is a Lipschitz, piecewise-affine section $F:\mathcal B\to[0,c]$ of
			$B_B$. Hence pointwise feasibility of a family gives the continuous map $x\mapsto
			F(PB_Ax)$, which need not be linear.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}\leavevmode
		\begin{enumerate}
			\item \emph{Gale's criterion.} This is Gale's theorem~\cite{gale}, a form of the max-flow min-cut theorem~\cite{g51-flows,max-flow}.
			
			\item \emph{Fixed source and continuous section.} Triangulate the compact polytope $\mathcal B$ in its affine hull and choose a feasible lift at
			every triangulation vertex. Affine interpolation agrees on common faces and preserves both the box
			and the boundary. The finitely many affine pieces give a global Lipschitz bound by subdividing any
			segment in the convex domain. This also covers a singleton polytope.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\paragraph{More general boundary transports.}
	Gale's criterion also works if we temporarily replace a vertex
	assignment by a linear map $P:\RR^{V_A}\to\RR^{V_B}$ with
	$PD_A\subseteq D_B$. This includes convex mixtures of signed-feasible assignments.
	A nonnegative lift exists precisely when each $b=PB_A\mathbf e_e$
	satisfies $b(U)\le0$ for every $U$ with no incoming edge in $B$.
	Indeed the condition is necessary by summing net inflows. Conversely,
	give each receiving edge capacity $\|b\|_1$ for this column. Every cut
	with an entering edge passes automatically, so Theorem~\ref{th:capacity}
	supplies the column. The remaining question concerns vertex assignments.
	
	\paragraph{A common map for an input box.}
	A stronger condition asks for one nonnegative incidence map that respects the capacities for every source state
	in a box. It preserves each source edge's assigned boundary separately and the receiving edges share
	capacities. Aggregate cut tests can then be insufficient. The next theorem is the metric criterion of Onaga and
	Kakusho~\cite{onaga} and of Iri~\cite{iri}, often called the Japanese theorem. Iri also gives the directed form in equation~(4.5). For a related network design formulation see~\cite{costa}. We allow a separate support graph for each commodity, and we prove the corresponding duality below.
	
	\begin{theorem}[Masked multiflow feasibility via metric duality]
		\label{th:multiflow}
		For $w_e>0$ prescribe the source box $0\le x_e\le w_e$. Let
		$c_a\ge0$ be finite destination capacities. Require $T\ge0$, $B_BT=P B_A$ and $Tx\le c$ on the entire
		box. Allow a separate support subgraph $M_e$ for each source column. For every $e$ there must be a path
		from $p(s(e))$ to $p(t(e))$ in $M_e$ (with a trivial path allowed). Subject to that condition a single
		such map exists if and only if for every length vector $\lambda\in\RR_+^{E_B}$,
		\begin{equation}\label{eq:metric}
			\sum_{e\in E_A} w_e\,d_{\lambda,M_e}(p(s(e)),p(t(e)))\le\sum_{a\in E_B}c_a\lambda_a,
		\end{equation}
		where $d$ is the shortest directed path length in the indicated subgraph. Equivalently there are
		nonnegative path weights for each source edge, summing to $w_e$, whose total edge loads do not exceed
		$c$. Each resulting column can be chosen as its path flow divided by $w_e$.
	\end{theorem}
	
	\begin{proof}
		Nonnegativity makes the box constraint equivalent to $Tw\le c$. Each column multiplied by $w_e$ is a
		nonnegative flow with the single-pair prescribed boundary. By finite flow
		decomposition~\cite{g51-flows}, removing circulations gives simple path flows with the required value
		and no increased load (for coincident endpoints take the trivial path). Conversely path flows produce
		the required columns, even with the support masks. Let $\mathcal L$ be the compact convex set of total
		edge loads obtained by distributing each $w_e$ among its finitely many simple paths. Feasibility is
		$c\in\mathcal L+\RR_+^{E_B}$, a closed convex set. Otherwise separation of a point from a closed convex
		set yields a vector $\lambda$ with $\lambda^\top c<\inf_{l\in\mathcal L+\RR_+^{E_B}}\lambda^\top l$.
		Finiteness of the infimum requires $\lambda\ge0$. The independent path choices minimize the right side
		by shortest paths, giving exactly a violation of \eqref{eq:metric}. The converse follows by testing
		any feasible load.
	\end{proof}
	
	\begin{corollary}[A metric obstruction invisible to aggregate cuts]\label{cor:cutgap}
		Let the destination be a directed triangle with unit edge capacities. On the same vertex set take the
		three reverse edges as the source graph. Fix the identity vertex map and $w_e=1$. The ordinary directed commodity-cut inequalities
		all hold. For every vertex subset, the total demand starting inside and ending outside is no larger than
		the capacity leaving that subset. Nevertheless no single nonnegative incidence map serves the whole box.
	\end{corollary}
	
	\begin{proof}
		Each nonempty proper subset has one outgoing destination edge and one reverse source edge leaving it, so
		the inequalities hold. With all lengths one, every reverse demand has shortest length two. The left side
		of \eqref{eq:metric} is six while the right side is three. Theorem~\ref{th:multiflow} rules out a
		common map.
	\end{proof}
	
	For every $0\le x\le w$ there is a flow $0\le y\le c$ with
	$B_By=B_Ax$. Indeed, the net demand across each cut has magnitude
	at most one, so Theorem~\ref{th:capacity} applies. At $x=w$ the net
	boundary even vanishes, and $y=0$ works. Yet routing the three
	source edges separately at this state requires total load at least
	six, exceeding the total capacity of three.
	
	More generally, allowing a nonnegative incidence map $T_x$ for
	each $x$ in the box, with the same assignment and masks and
	$T_x x\le c$, is equivalent to requiring one common map.
	Take the map at the upper corner, since
	$T_w x\le T_w w\le c$ throughout the box.
	
	\subsection{Directed nonnegative state order via path metrics}
	\label{sub:stateorder}
	
	Without shared capacities, we can choose the columns of $T$ independently.
	
	\begin{proposition}[Cross-graph masked state reachability]
		\label{prop:cross}
		Let $A,B$ be finite directed multigraphs with vertex assignment $p$ and a permitted spanning subgraph
		$M_e\subseteq B$ for each source edge. Let $\mathcal P_e$ be the corresponding simple path vectors and
		$\mathcal C_e=\{z\ge0:B_Bz=0,\ \operatorname{supp}z\subseteq E(M_e)\}$. With no shared capacities, the
		receiving set of $f\ge0$ under all masked nonnegative incidence morphisms is empty if any $\mathcal P_e$
		is empty (use the zero-length path for coincident endpoints), even for an inactive column. Otherwise the
		receiving set is
		\[
		\mathcal R_{AB}(f)=\sum_{e:f_e>0}\bigl(f_e\operatorname{conv}\mathcal P_e+\mathcal C_e\bigr),
		\]
		where the sum is a Minkowski sum and an empty sum is $\{0\}$.
		Equivalently, when every column is feasible, $g\in\mathcal R_{AB}(f)$ if and only if
		\[
		\lambda^\top g\ \ge\ \sum_{e:f_e>0} f_e
		\min_{v\in\mathcal P_e}\lambda^\top v
		\]
		for every real edge cost vector $\lambda$ whose sum on each directed cycle of each active mask is nonnegative. In particular, individual edge costs may be negative.
	\end{proposition}
	
	\begin{proof}
		An infeasible column precludes a full incidence morphism by Proposition~\ref{th:g51-connect}. Otherwise
		apply \eqref{eq:paths} independently in the permitted subgraphs. The possible
		contribution of an active column is its column polyhedron multiplied by $f_e$. Positive scaling leaves
		its circulation cone unchanged. Inactive columns can be chosen independently by feasibility. Adding the
		contributions gives both inclusions.
		The sum is a nonempty closed polyhedron, being the sum of a polytope and finitely many polyhedral cones. A linear functional is bounded below on it exactly when it is nonnegative on every active circulation cone. By cycle decomposition this is precisely the stated cycle test. For such a functional the minimum separates over the active columns and equals the displayed sum. Strict separation of a point from a closed convex set proves sufficiency. If $f=0$, every real cost vector is allowed and the inequalities force $g=0$.
	\end{proof}
	For example, let a single source edge carry one unit and allow its image only on a direct edge $u\to v$ of $B$. Suppose $B$ also contains a directed cycle disjoint from that edge. Adding its indicator to the prescribed unit preserves the boundary and passes every nonnegative cost inequality. Cost $-1$ on a cycle edge and zero elsewhere separates this target from the receiving set. The active mask contains no cycle, so the signed cost is admissible.
	
	With a common graph, identity vertex assignment and unrestricted masks, the preceding set admits a path-metric description. It
	follows from Theorem~\ref{th:multiflow} by absorbing the residual
	circulation into an active source column.
	
	\begin{theorem}[One-step reachability by directed path metrics]\label{th:stateorder}
		Fix a finite directed multigraph $G$ and nonnegative states $f,g$. For a nonnegative edge length vector
		$\lambda$ let $d_\lambda(u,v)$ denote shortest directed path length (zero for $u=v$), and define
		\[
		H_f(\lambda)=\sum_{e\in E_G} f_e\,d_\lambda(s(e),t(e)).
		\]
		Every distance in this sum is finite because the corresponding edge exists. There is a nonnegative
		linear endomorphism $T$ with $B_GT=B_G$ and $Tf=g$ if and only if
		\[
		B_Gf=B_Gg,\qquad H_f(\lambda)\le H_g(\lambda)\quad(\lambda\ge0),\qquad f=0\ \Longrightarrow\ g=0.
		\]
		This is a polynomial-size linear feasibility problem in the entries of $T$ for rational data.
	\end{theorem}
	
	\begin{proof}
		Boundary preservation and the zero implication are necessary. For any $\lambda$, equip each edge $a$
		with the cost $d_\lambda(s(a),t(a))$. By the triangle inequality for directed shortest-path distances,
		the total such cost of any path joining the endpoints of $e$ is at least $d_\lambda(s(e),t(e))$.
		Nonnegative circulations have nonnegative cost. The column decomposition of
		\eqref{eq:paths} thus gives $H_{Tf}(\lambda)\ge H_f(\lambda)$ after multiplication by
		the input weights and summation.
		
		Conversely the case $f=0$ is settled by the zero condition. For $f\ne0$, restrict the source columns to
		the active edges and take their box widths to be the positive numbers $f_e$. Use destination capacities
		$g_a$. Since $d_\lambda(s(a),t(a))\le\lambda_a$, the assumed inequalities imply $H_f(\lambda)\le
		H_g(\lambda)\le\lambda^\top g$. All source endpoint paths exist. Theorem~\ref{th:multiflow}
		therefore supplies nonnegative columns with their prescribed boundaries and with $T_0 f\le g$. On
		inactive edges use identity columns, which do not affect this inequality. The residual $z=g-T_0f$ is a
		nonnegative circulation by the boundary equality. Add $z/f_e$ to any active column $e$. The resulting
		map preserves incidence and sends $f$ exactly to $g$.
	\end{proof}
	
	This is an application of multiflow duality with an additional
	boundary constraint. The use of a family of test functions has a
	parallel in Strassen's coupling theorem~\cite{strassen,armbruster}.
	Here the test functions are directed path distances, and the total
	mass on edges may change.
	
	\subsection{Mutual reachability}
	
	On a graph with fixed vertices and no capacities or masks, one-step reachability is a preorder.
	Mutual reachability requires a pour in each direction, whereas Section~\ref{sec:homology} allows arbitrary zigzags.
	
	On the acyclic triangle, a unit can move from $u\to w$ to $u\to v\to w$.
	This single step connects the states by a zigzag, but neither path edge admits an alternative route, so no return pour exists.
	
	\begin{corollary}[Mutual reachability over the nonnegative reals]
		\label{th:state-mutual}
		For a finite directed multigraph $G$ and $f\in\RR_+^{E_G}$ define
		\[
		\alpha_f(u,v)=\sum_{e:s(e)=u,\ t(e)=v} f_e\quad(u\ne v),\qquad
		\epsilon_f=\mathbf 1_{\{f=0\}}.
		\]
		Two nonnegative states $f,g$ are mutually reachable by nonnegative linear incidence endomorphisms fixing
		vertices if and only if $(\alpha_f,\epsilon_f)=(\alpha_g,\epsilon_g)$. Loop locations and positive loop
		weights do not occur in this invariant. The zero flag is redundant for loopless graphs. One-way
		nonnegative endomorphisms can change this invariant.
	\end{corollary}
	
	\begin{proof}
		By Theorem~\ref{th:stateorder}, mutual reachability is equivalent to equal boundaries, equal
		path-metric functions and equal zero flags. For lengths sufficiently close to the all-ones vector, the
		shortest path for distinct endpoints of an edge is a single edge of minimum length in that ordered
		class. Every path using intermediate vertices has at least two edges. Vary all lengths of one ordered
		class by the same sufficiently small amount, keeping the other lengths at one. Equality of the two
		path-metric functions then forces equality of that class's total. Conversely equality of all totals
		implies equality of boundaries and of the path-metric functions, because distances depend only on
		ordered endpoints and loops contribute zero. The zero flag supplies the last condition.
	\end{proof}
	
	\begin{theorem}[Mutual reachability over the nonnegative integers]
		\label{th:int-state}
		On the same graph restrict states to $\mathbb Z_+^{E_G}$ and endomorphisms to nonnegative integral
		matrices. Let $\mathcal M_f(u,v)$ be the multiset of strictly positive entries of $f$ on edges from $u$
		to $v$, for $u\ne v$. Let
		\[
		N_f=\Bigl\{\sum_{e\in E_G} k_e f_e:k_e\in\mathbb Z_+\Bigr\}\subseteq\mathbb Z_+
		\]
		be the additive monoid generated by all entries, including loops. Two nonnegative integral states are
		mutually reachable in this class if and only if all multisets $\mathcal M_f(u,v)$ and the monoid $N_f$
		agree with those of $g$. These data also decide the zero case, since $N_f=\{0\}$ exactly when $f=0$.
	\end{theorem}
	
	\begin{proof}
		By Corollary~\ref{th:state-mutual}, mutual reachability forces equal total nonloop mass. Each active
		nonloop column has nonloop mass at least one by the path decomposition, while active loop columns have
		nonnegative nonloop mass. Equality forces the former to have mass exactly one and the latter zero. An
		active nonloop column now has an integral nonloop part of mass one, so it sends its entire input weight
		to a single edge of the same ordered class. It can merge positive input entries but cannot split them
		across distinct nonloop edges. The number of positive entries within a class cannot increase. Mutual
		reachability forces the count to stay equal. Hence there is no merge of positive weights, and the
		multisets are unchanged. Every output coordinate is a nonnegative integral combination of input entries,
		giving $N_g\subseteq N_f$ for a forward map and equality for mutual reachability.
		
		Conversely match the positive nonloop entries of $f$ and $g$ bijectively within each ordered class,	using the corresponding single-edge columns. Use identity columns on inactive nonloop edges.
		Let loop columns have zero nonloop part. For every destination loop, its prescribed value in $g$
		belongs to $N_f$, so choose nonnegative integral coefficients of all source entries representing that
		value. Using them in its row does not affect the boundary equation, since loops have zero
		boundary. This constructs the
		required forward map. Interchange the roles to obtain the reverse. The argument also covers a graph
		consisting entirely of loops or having no edges.
	\end{proof}
	
	For example, parallel nonloop states with weights $(1,1)$ and $(2,0)$ have the same real aggregate
	invariant but different integral multisets. They are mutually reachable over the nonnegative reals, but
	not under nonnegative integral endomorphisms. On a graph with only loops the real mutual classes are zero
	and nonzero, whereas the integral mutual classes are distinguished by their finitely generated additive
	monoids. These results concern mutual reachability. Merging parallel
	nonloop entries preserves their real total but can change the integral
	multiset. Rerouting a positive shortcut along a longer simple path
	can change both invariants. Both operations contribute to generated
	equivalence.
	
	\subsection{Complexity of state reachability}
	\label{sub:complexity}
	
	A step is any nonnegative incidence endomorphism fixing every vertex.
	For integral states and transfers, fixing the graph bounds the number of integer variables independently of the state values.
	
	\begin{theorem}[Complexity of one-step and mutual reachability: real, integral and fixed-graph cases]
		\label{th:complexity}
		Let the input be an explicitly given directed multigraph $G$ and nonnegative states $f,g$, with entries encoded in binary.
		\begin{enumerate}
			\item \emph{Real case.}
			For rational states and real matrices, one-step and mutual reachability are decidable in polynomial time.
			
			\item \emph{Integral case.}
			For integral states and integral matrices, both problems are NP-complete.
			One-step reachability remains NP-complete for $0/1$ states.
			Mutual reachability is NP-complete even on a single vertex with a
			variable number of loops, and is polynomial-time decidable on loopless graphs.
			
			\item \emph{Fixed graph.}
			For each fixed finite graph, both problems are decidable in polynomial time in either coefficient regime.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Real case.}
			For $B=B_G$, the system $T\ge0$, $BT=B$, $Tf=g$ is a rational linear feasibility problem of polynomial size~\cite{gp14-schrijver}.
			For mutual reachability use it twice or compare the arrays and flags of Corollary~\ref{th:state-mutual}.
			
			\item \emph{Integral case.}
			\begin{enumerate}
				\item \emph{Membership in NP.}
				For the integral problems, if $f_e>0$ then $T_{ae}\le g_a/f_e\le
				g_a$.
				Inactive columns can be replaced by identity columns.
				Thus one or two matrices give polynomial-size certificates.
				
				\item \emph{One-step hardness.}
				Use the directed edge-disjoint paths problem with Eulerian supply--demand union of Marx~\cite[Theorem~3]{marx}.
				Write $S$ and $D$ for the supply and demand digraphs. The union $S+D$ is balanced at every vertex.
				A demand arc $uv$ calls for a supply path from $v$ to $u$.
				We may assume there is at least one demand, since the empty case is trivial.
				Add the reverse of every demand	arc to the supply graph as a distinct edge.
				Take $f$ to be the indicator of the added edges and $g$ the	indicator of the supply edges.
				For the incidence matrix $B$ of the augmented supply graph, balance gives $Bf=-B_D\ones=B_S\ones=Bg$ in the common vertex coordinates.
				
				For a feasible integral $T$, the active columns sum to $g$.
				Each is supported on supply edges and contains a unit path for its demand by flow decomposition, allowing a trivial path for coincident endpoints.
				Unit loads make these paths edge-disjoint.
				Conversely, use disjoint paths as the active columns.
				Their sum $h$ satisfies $0\le h\le g$ and $Bh=Bf$.
				The residual $g-h$ is a nonnegative integral circulation.
				Add it to any active column and use identity columns elsewhere.
				This gives $Tf=g$ exactly.
				
				\item \emph{Mutual hardness and loopless graphs.}
				On a vertex with $k+1$ loops take the states $(a_1,\ldots,a_k,0)$ and $(a_1,\ldots,a_k,N)$ for positive integers $a_i,N$.
				By Theorem~\ref{th:int-state}, mutual reachability holds exactly when $N$ belongs to the additive monoid generated by the $a_i$.
				This is unbounded subset sum~\cite{aggarwal}.
				
				We also reduce ordinary \textsc{Subset Sum}~\cite[Problem SP13]{gp4-gj} with positive integers $b_1,\ldots,b_n$ and target $L>0$ to this monoid test.
				Choose $q=1+\max\{n,L,n\max_i b_i\}$ and use the $2n$ generators and the target
				\[
				a_{i,\varepsilon}=q^{n+1}+q^i+\varepsilon b_i
				\quad(1\le i\le n,\ \varepsilon=0,1),\qquad
				N=nq^{n+1}+\sum_{i=1}^n q^i+L.
				\]
				A representation uses at most $n$ summands since $N<(n+1)q^{n+1}$.
				No digit can carry.
				Comparing digits forces exactly one choice for each $i$ and selected sum $L$.
				Conversely a subset summing to $L$ supplies	those choices.
				All numbers have polynomial bit length.
				On loopless graphs the ordered multisets in Theorem~\ref{th:int-state} already determine the monoid, so sorting suffices.
			\end{enumerate}
			
			\item \emph{Fixed graph.}
			For fixed $G$ the integral feasibility problem has $|E_G|^2$ integer variables.
			Lenstra's theorem~\cite{lenstra} gives polynomial time in the input length.
			Mutual reachability requires two tests.
		\end{enumerate}
	\end{proof}
	
	\Needspace{10\baselineskip}
	\section{Generated state equivalence and pouring homology}
	\label{sec:homology}
	
	Masked pours need not be closed under composition. The equivalence relation they generate connects states by finite zigzags of masked pours, each step traversed in either direction.
	
	Theorem~\ref{th:interior} characterizes real equivalence by support closure and a sum of cycle spaces determined by the masks.
	
	Pouring homology recovers the first homology of order complexes on comparison digraphs and realizes every finitely generated abelian group.
	Both torsion and masks can obstruct integral equivalence (Theorem~\ref{th:posets} and Corollaries~\ref{cor:realization}--\ref{cor:mask-congruence}).
	
	Without rigid catalysts, integral equivalence is a decidable additive congruence and reduces to lattice membership when all entries of both states are sufficiently large (Theorem~\ref{th:integral}).
	The worst-case uniform threshold is $\tfrac12\sqrt d+O(1)$, where $d$ is the projected rank (Sections~\ref{sub:sqrt-upper}--\ref{sub:separated}).
	Theorems~\ref{th:frozen} and~\ref{th:catalyst-dag} treat fixed catalyst values and acyclic dependencies, respectively.
	
	Section~\ref{sub:directed-homologies} compares pouring homology with other directed homologies.
	
	\subsection{Masked steps and relation spaces}

	Masks determine the allowed path replacements and cycle additions.
	
	\begin{definition}[Masks, admissible steps, generated equivalence, path--cycle relations and pouring homology]
		\label{def:homology}
		Let $G$ be a finite directed multigraph.
		\begin{enumerate}
			\item \textbf{Masks.}
			A mask family $\mathcal M=(M_e)_{e\in E_G}$ assigns to each source edge $e$ a subgraph $M_e$ of $G$ on the same vertices containing $e$.
			
			\item \textbf{Admissible steps.}
			An admissible step is $x\mapsto Tx$ with $T\ge0$, $B_GT=B_G$, and $T_{ae}=0$ for $a\notin E(M_e)$.
			
			\item \textbf{Generated equivalence.}
			Write $\sim_{\mathcal M}$ for the equivalence relation generated by these steps on $\RR_+^{E_G}$, allowing nonnegative intermediate states.
			The integral version restricts states and matrices to integral entries.
			
			\item \textbf{Path--cycle relations.}
			Let $\Lambda_{\mathcal M}$ be the subgroup of $\ZZ^{E_G}$ generated by
			\begin{align*}
				&\chi_\pi-\mathbf e_e &&(\pi\text{ a simple directed path in }M_e\text{ from }s(e)\text{ to }t(e)),\\
				&\chi_C &&(C\text{ a simple directed cycle in some }M_e).
			\end{align*}
			Here paths of length zero are used for coincident endpoints, and $\chi$ denotes edge traversal counts.
			Set $W_{\mathcal M}=\operatorname{span}_{\RR}\Lambda_{\mathcal M}\subseteq Z_G$.
			
			\item \textbf{Pouring homology.}
			For unrestricted masks $M_e=G$, write $\Lambda_G,W_G$ and define the first pouring homology (path-relation quotient) by
			\[
			H_1^{\rm pour}(G;\ZZ)=Z_G^{\ZZ}/\Lambda_G,\qquad
			H_1^{\rm pour}(G;\RR)=Z_G/W_G.
			\]
		\end{enumerate}
	\end{definition}
	
	\begin{proposition}[Composition of masked steps]
		\label{prop:mask-compose}
		Let $(a,e)\in\mathcal R$ if $T_{ae}>0$ for some admissible real step $T$. Integral steps define the same relation.
		The following are equivalent.
		The admissible real matrices form a monoid, the admissible integral matrices form a monoid,	and $\mathcal R$ is transitive.
	\end{proposition}
	
	\begin{proof}
		By the column decomposition, any positive entry of a feasible column belongs to an allowed path or cycle.
		That path, or the identity column plus that cycle, supplies an integral witness, with other columns taken from the identity.
		Hence both relations coincide.
		If $(a,b),(b,e)\in\mathcal R$, choose witnesses $U,T$ in the respective coefficient class.
		Closure gives $(UT)_{ae}\ge U_{ab}T_{be}>0$, proving transitivity. Conversely every positive product entry has a positive summand $U_{ab}T_{be}$ and thus lies in $\mathcal R$ by transitivity.
		Products preserve incidence, nonnegativity and integrality,	and the identity is admissible because each mask contains its own edge.
	\end{proof}
	
	\subsection{Real equivalence}
	\label{sec:petri}
	
	We reduce real equivalence to reachability in a reversible continuous Petri net with one place per edge.
	Firing amounts are positive real numbers~\cite{fraca-haddad,blondin}.
	The path--cycle relations give the transitions
	\[
	\mathbf e_e\rightleftarrows\chi_\pi,\qquad
	\mathbf e_e\rightleftarrows\mathbf e_e+\chi_C
	\]
	for all simple paths $\pi$ in $M_e$ from $s(e)$ to $t(e)$, possibly of length zero, and all simple cycles $C$ in $M_e$.
	A firing $a\to b$ of amount $\tau>0$ at $x$ requires $x\ge\tau a$ and produces $x+\tau(b-a)$.
	Its reverse	is legal at the resulting state.
	For a forward path firing replace column $e$ of the identity by $(1-\tau/x_e)\mathbf e_e+(\tau/x_e)\chi_\pi$.
	For a forward cycle firing use $\mathbf	e_e+(\tau/x_e)\chi_C$.
	These are admissible real steps.
	A reverse firing traverses the corresponding step backwards.
	
	Conversely, decompose the active columns of an admissible matrix by \eqref{eq:paths}.
	Add all cycle contributions first.
	For a cycle with coefficient $\lambda$ in column $e$, split $\lambda x_e$ into finitely many amounts of size at most the initial $x_e>0$.
	Each firing returns its catalyst, so these additions never decrease any coordinate.
	Next distribute the initial $x_e$ among its paths, using the empty path for a loop.
	Total path consumption at any coordinate is at most its initial mass.
	The	result is the image under the matrix.
	Hence real generated equivalence is the same as reachability in	this net.
	
	Integral steps also decompose into discrete firings, but a single firing need not be an integral step.
	On two parallel nonloop	edges a firing can take $(2,0)$ to $(1,1)$, whereas every integral matrix sends $(2,0)$ to an even vector.
	
	For $f\ge0$, let $S(f)$ be the least set containing $\operatorname{supp} f$ such that
	\[
	\operatorname{supp}a\subseteq S(f)\ \Longrightarrow\
	\operatorname{supp}b\subseteq S(f)
	\]
	for each orientation $a\to b$ of every transition.
	For a closed set $S$ put
	\[
	\Lambda_S=\operatorname{span}_{\ZZ}\{b-a:
	a\to b,\ \operatorname{supp}a\cup\operatorname{supp}b\subseteq S\},
	\qquad W_S=\operatorname{span}_{\RR}\Lambda_S .
	\]
	The support test includes the catalyst $e$ of a cycle transition.
	In particular, $\Lambda_{E_G}=\Lambda_{\mathcal M}$.
	
	For $e\in H\subseteq E_G$, let $J_e(H)$ be the union of supports of all $t\ge0$ with $B_Gt=B_G\mathbf e_e$ and $\operatorname{supp}t\subseteq E(M_e)\cap H$.
	A coordinate space indexed by a	subset of edges is extended by zero to the full edge set.
	These support sets determine the relation spaces without an explicit list of transitions.
	Over the reals we first compare the support closures, then test the difference in the common relation space.
	Over the integers the corresponding lattice condition is necessary but can fail to suffice.
	
	\begin{theorem}[Masked equivalence: real criterion, positive states, computation of relations and integral necessity]
		\label{th:interior}
		For the graph and masks of Definition~\ref{def:homology} the following hold.
		\begin{enumerate}
			\item \emph{Real criterion.}
			For real states $f,g\ge0$,
			\[
			f\sim_{\mathcal M}g
			\quad\Longleftrightarrow\quad
			S(f)=S(g)=S\ \text{ and }\ g-f\in W_S .
			\]
			
			\item \emph{Positive states.}
			For strictly positive states the test reduces to $g-f\in W_{\mathcal M}$ and a strictly positive
			zigzag suffices.
			
			\item \emph{Computation of relations.}
			For any closed $S$ one has
			\begin{equation}\label{eq:kernel-sum}
				\Lambda_S=\sum_{e\in S}\left(\ker_{\ZZ} B_G\cap\ZZ^{J_e(S)}\right),
				\qquad
				W_S=\sum_{e\in S}\left(\ker B_G\cap\RR^{J_e(S)}\right).
			\end{equation}
			For explicitly given masks and binary-encoded rational states, the closures, bases of both sums and the real equivalence test are computable in polynomial time.
			
			\item \emph{Integral necessity.}
			Integral generated equivalence implies equal closures $S$ and $g-f\in\Lambda_S$.
			These conditions need not suffice.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\emph{Items~1 and~2 (real criterion and positive states).}
		Every firing stays within the initial support closure. Reversibility gives equality of the closures, and
		each displacement lies in $W_S$.
		
		Conversely, if the current support is not closed, fire a transition that enlarges it, using a sufficiently
		small positive amount to keep each positive coordinate positive.
		At most $|E_G|$ enlargements reach the least closed support.
		Apply this to $f$ and $g$ to obtain $f',g'$ positive on $S$ and zero elsewhere.
		Their difference still belongs to $W_S$.
		If $S$ is empty both states are zero.
		Otherwise write
		\[
		g'-f'=\sum_j c_j(b_j-a_j),\qquad c_j\ge0,
		\]
		using reversals for negative coefficients.
		Put $\eta=\min_{e\in S}\min(f'_e,g'_e)>0$.
		Choose an integer $k>0$ with $\sum_j c_j\|a_j\|_\infty/k<\eta$.
		In each of $k$ rounds fire the listed transitions in order with amounts $c_j/k$, omitting zero amounts.
		Each round starts on the segment from $f'$ to $g'$, so total consumption in that round is strictly below the available mass on each active coordinate.
		Positivity on $S$ persists.
		After $k$ rounds reverse the enlargement sequence for $g$.
		Full support needs no enlargements, proving item~2 since $W_{\mathcal M}\subseteq Z_G$.
		
		\emph{Item~3, support closure.}
		For $a=(u,v)\in E(M_e)\cap H$, write $\leadsto$ for directed reachability in that restricted graph, including length zero.
		Then
		\begin{equation}\label{eq:maskedges}
			a\in J_e(H)\quad\Longleftrightarrow\quad
			\bigl(s(e)\leadsto u\ \text{and}\ v\leadsto t(e)\bigr)
			\ \text{or}\ v\leadsto u .
		\end{equation}
		This is~\eqref{eq:allowed-edge} on the restricted mask.
		Here $e\in H$, so the identity column at $e$ is feasible.
		Two graph searches and a strongly connected component computation therefore give $J_e(H)$.
		
		Start with $H=\operatorname{supp}f$.
		In each round form the union of $H$ with the following sets, using the old $H$ throughout.
		\begin{enumerate}
			\item Add $J_e(E_G)$ for every $e\in H$.
			
			\item Add each $e\in E_G$ for which $s(e)$ reaches $t(e)$ in the graph on $E(M_e)\cap H$.
			In particular a	loop qualifies even when $H$ is empty.
		\end{enumerate}
		The first rule gives all forward implications and the second gives the reverse path implications.
		A reverse cycle implication adds no edge.
		Thus stabilization returns precisely $S(f)$.
		
		\emph{Item~3, the integer sum.}
		For $e\in S$, each path difference and each cycle with catalyst $e$ supported within $S$ belongs to the	corresponding integral kernel on the right of~\eqref{eq:kernel-sum}.
		Indeed the path column or the identity column plus the cycle witnesses every required coordinate.
		This proves one inclusion.
		
		For the converse fix $J=J_e(S)$ and $z\in\ker_{\ZZ} B_G\cap\ZZ^J$.
		Sum one integral column witness for	every edge of $J$, obtaining $w$ positive on $J$ with $B_Gw=|J|B_G\mathbf e_e$.
		Choose an integer $N>0$	large enough that $Nw+z\ge0$.
		The two nonnegative integer vectors
		\[
		Nw+z,\qquad Nw
		\]
		are supported on $J$ and have the same boundary $kB_G\mathbf e_e$, where $k=N|J|$.
		If $e$ is a nonloop, each decomposes into $k$ unit paths from $s(e)$ to $t(e)$ and integral cycles.
		Subtracting $k\mathbf e_e$ from each gives a sum of allowed relations supported in $S$.
		If $e$ is a loop, both vectors already decompose into cycles with available catalyst $e$.
		In either case subtraction gives $z\in\Lambda_S$.
		
		\emph{Item~3, bases and complexity.}
		Take a spanning forest of the underlying undirected multigraph on $J_e(S)$ for each $e\in S$.
		A nonforest	edge and its signed return path in the forest give a fundamental cycle, with a single unit vector for a loop.
		Eliminating the nonforest coordinates leaves a circulation on a forest, hence zero.
		These vectors form a basis over both $\ZZ$ and $\RR$ for that summand.
		This proves the real equality in~\eqref{eq:kernel-sum} as well.
		
		With $n=|V_G|$ and $m=|E_G|$, there are at most $m+1$ rounds, each using at most $O(m)$ searches or	component computations.
		Including the final support tests costs $O((m+1)^2(n+m+1))$ elementary graph operations.
		Concatenate the fundamental cycles as columns.
		The resulting matrix has $m$ rows, at most $m^2$ columns and entries in $\{0,1,-1\}$.
		Its columns generate the sum and may be dependent.
		Rational elimination and integer normal forms give bases and membership tests in polynomial bit	complexity~\cite{gp14-schrijver,kb}.
		Empty sums are zero.
		
		\emph{Item~4 (integral necessity).}
		Every integral step is real, so closure is invariant.
		Each active integral column decomposes into one	path, possibly empty, and integer cycle multiples within $S$.
		Its catalyst is in $S$.
		Weighting by the initial integral coordinates gives a displacement in $\Lambda_S$.
		The same holds after reversals and addition. Corollary~\ref{cor:mask-congruence} gives the failure of sufficiency.
	\end{proof}
	
	Item~1 also follows from the characterization of continuous reachability by Fraca and Haddad~\cite[Theorem~20]{fraca-haddad}, applied to the finite net of all listed transitions.
	In a reversible net the	transitions supported in $S(f)$ can all be fired from $f$, and also backwards from any $g$ with $S(g)=S(f)$.
	Adding equal amounts of a transition and its reverse makes the firing vector positive on all of them.
	That net may be exponentially large.
	Item~3 avoids listing it.
	
	At full support, the relation lattice $\Lambda_{\mathcal M}$ is the cellular boundary lattice obtained by attaching two-cells along permitted path differences and cycles~\cite{hatcher}.
	
	\begin{corollary}[Masks that forbid rerouting, and their effect on equivalence]
		\label{cor:local}
		\leavevmode
		\begin{enumerate}
			\item \emph{Only the identity.}
			If $G$ is loopless and every $M_e$ contains only the edge $e$, the only admissible step is the identity.
			
			\item \emph{Effect of masks.}
			For the acyclic triangle $u\to v\to w$, $u\to w$ with unrestricted masks, $W_G=Z_G$ has dimension one.
			So there are distinct strictly positive states with the same boundary that are equivalent without masks and inequivalent with the masks of
			item~1.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Only the identity.}
			The matrix $T$ is diagonal, and the nonzero boundary of each edge forces its coefficient to be one.
			
			\item \emph{Effect of masks.}
			For the triangle the difference of the two-edge path and the shortcut spans the one-dimensional
			cycle space.
			Apply Theorem~\ref{th:interior}.
			For instance the states $(2,2,2)$ and $(3,3,1)$ in the order of the two path edges and the shortcut have the same boundary.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{corollary}[Generated equivalence for a forest condensation]
		\label{th:state-invariants}
		Suppose the underlying undirected multigraph of the condensation $\widehat G$ is a forest. Take unrestricted masks and the identity vertex assignment. The following conclusions hold both for nonnegative real states with nonnegative real steps and for nonnegative integral states with nonnegative integral steps.
		\begin{enumerate}
			\item If $G$ has a loop, two states are equivalent exactly when their boundaries agree.
			\item If $G$ is loopless, two states are equivalent exactly when their boundaries and zero flags agree.
			\item The quantities conserved by every step are precisely the functions of the boundary and, in the loopless case, the zero flag.
		\end{enumerate}
	\end{corollary}
	
	\begin{proof}
		Each step preserves the boundary. In a loopless graph every column has nonzero boundary, so a nonnegative step cannot send a nonzero state to zero. If there is a loop, its unit vector maps to zero by setting that column of the identity to zero. Thus, apart from the pair of zero states, it suffices to connect nonzero $f,g$ with equal boundaries.
		
		Let $J$ consist of the edges on directed cycles. These are precisely the edges internal to the strongly connected components. Summing the incidence equations $B_G z=0$ over each component shows that $z$ restricted to the other edges is a circulation on $\widehat G$. A forest has zero cycle space, so every $z\in Z_G$ is supported on $J$. If $J$ is empty, equal boundaries already give $f=g$.
		
		Choose a sum $c$ of simple directed cycle indicators covering $J$. Such a sum exists because the head of every internal edge can reach its tail within the component. From either nonzero state $x$, choose $e$ with $x_e>0$ and add $c$ to column $e$ of the identity. The resulting state $x'=x+x_ec$ is positive throughout $J$, even when $e$ lies outside $J$.
		
		For any state $y$ positive on $J$ and any nonnegative circulation $w$ in the same coefficient class, we claim that $y\sim y+w$. By flow decomposition it suffices to add a multiple of $\chi_C$ for a simple directed cycle $C$. Choose $a\in C$. Over the reals, add $(t/y_a)\chi_C$ to the identity column at $a$ to add $t\chi_C$. Over the integers put $b=y_a\ge1$. For $k\ge0$ integral let $S_k$ add $k\chi_C$ to column $a$ of the identity. Then
		\begin{equation}\label{eq:cycle-common}
			S_b y=y+b^2\chi_C=S_{b-1}(y+\chi_C).
		\end{equation}
		This realizes one unit by a zigzag, and iteration realizes every integral multiple.
		
		Now $z=g'-f'$ is a circulation supported on $J$. Choose an integer $k\ge0$ large enough that $z+kc\ge0$. Adding $z+kc$ at $f'$ and $kc$ at $g'$ gives the same state. This proves the first two assertions. A quantity is conserved by every step precisely when it is constant on the generated classes, proving the third.
	\end{proof}
	
	This includes all graphs covered by directed cycles. It also allows edges between components, for example two disjoint directed cycles joined by a single directed edge. Equality of boundaries then fixes the value on that edge. On the directed diamond, whose condensation contains an undirected cycle, the two unit branch flows have equal boundaries and admit no rerouting.
	
	\subsection{Pouring homology and torsion}
	\label{sec:poset-check}
	
	Passing from the relation lattice to its real span hides torsion.
	Even when $g-f$ lies in the lattice, masks can prevent integral equivalence.
	
	\begin{theorem}[Order complexes and torsion]
		\label{th:posets}
		\leavevmode
		\begin{enumerate}
			\item \textbf{Order complexes.}
			Let $P_0$ be a finite poset and	let $G(P_0)$ have an edge $x\to y$ for every strict comparison $x<y$.
			If $\Delta(P_0)$ denotes its order complex, then for $R=\ZZ,\RR$ there is a natural isomorphism
			\[
			H_1^{\rm pour}(G(P_0);R)\cong H_1(\Delta(P_0);R).
			\]
			
			\item \textbf{Torsion obstruction.}
			For any finite graph with the masks of Definition~\ref{def:homology},
			\[
			\operatorname{Tor}(Z_G^{\ZZ}/\Lambda_{\mathcal M})
			=(W_{\mathcal M}\cap Z_G^{\ZZ})/\Lambda_{\mathcal M}.
			\]
			This group is nonzero exactly when there exist strictly positive integral states that are real-equivalent but whose difference is not in $\Lambda_{\mathcal M}$.
			Such states cannot be integrally equivalent.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item The graph is the oriented one-skeleton of $\Delta(P_0)$, with no directed cycles.
			For the	related identification in path homology see~\cite{simplicial}, and for transitive digraphs and Alexandroff homology see~\cite{muranov}.
			For every $x<y<z$, the simplicial boundary is $\mathbf e_{xy}+\mathbf e_{yz}-\mathbf e_{xz}$, a path generator.
			For a longer path $x_0<\cdots<x_m$, telescoping these triangle boundaries yields $\sum_{j=0}^{m-1}\mathbf
			e_{x_jx_{j+1}}-\mathbf e_{x_0x_m}$.
			Hence the relation module is the image of the simplicial two-boundary map.
			Under an order-preserving map a strict comparison maps to the corresponding edge or to zero when its ends coincide. Each triangle boundary maps to a triangle boundary or cancels when two vertices coincide. This is the simplicial chain map in degrees zero and one, proving naturality.
			
			\item The torsion formula is the saturation identity for a sublattice~\cite[Section~1]{miller}. Indeed, the linear system expressing an integral vector in $W_{\mathcal M}$ in terms of integral generators has a rational solution by elimination. Clearing denominators puts a positive multiple in $\Lambda_{\mathcal M}$. Conversely, any vector with such a multiple lies in the real span.
			For	a nonzero torsion coset choose a representative $z\in W_{\mathcal M}\cap Z_G^{\ZZ}$ outside $\Lambda_{\mathcal M}$.
			Taking $L>\max_e|z_e|$ integral gives strictly positive $f=L\ones$, $g=f+z$.
			Theorem~\ref{th:interior} gives real equivalence and excludes integral equivalence.
			Conversely the difference of such a pair lies in $W_{\mathcal M}$ by Theorem~\ref{th:interior}(2) and defines a nonzero torsion class.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{corollary}[Realization of finitely generated abelian groups]
		\label{cor:realization}
		Every finitely generated abelian group is isomorphic to $H_1^{\rm pour}(G;\ZZ)$ for some finite acyclic comparison digraph $G$.
	\end{corollary}
	
	\begin{proof}
		Every finitely generated abelian group is the first homology of a finite simplicial complex, a finite wedge of circles and triangulated Moore spaces~\cite{hatcher}.
		Let $P_0$ be the poset of nonempty faces of this complex~\cite{simplicial}.
		Its order complex is the barycentric subdivision and has the same homology.
		Apply Theorem~\ref{th:posets}.
	\end{proof}
	
	\paragraph{An example with torsion.}
	Let $P_0$ be the poset of nonempty faces of the six-vertex triangulation of the real projective plane with facets
	\[
	123,124,135,146,156,236,245,256,345,346.
	\]
	Each pair occurs in two facets, and each vertex link is a simple $2$-regular graph on five vertices, hence a cycle.
	This is a connected closed surface of Euler characteristic $6-15+10=1$, identifying the projective plane by the classification of surfaces.
	The comparison graph has $31$ vertices, $90$ edges and cycle dimension $60$.
	By Theorem~\ref{th:posets},	$H_1^{\rm pour}(G;\ZZ)\cong\ZZ/2$~\cite{hatcher} and $H_1^{\rm pour}(G;\RR)=0$.
	Write $e_{S,T}$ for the edge from a face $S$ to a larger face $T$, and let
	\[
	z=e_{4,34}-e_{4,14}+e_{1,14}-e_{1,13}+e_{3,13}-e_{3,34}.
	\]
	The $\ZZ/2$-valued cochain equal to one on the edges $12,13,24,35,45$ of the triangulation is a cocycle.
	Pulled back along the map that sends each face to its largest vertex, it takes the value one on $z$.
	Hence $z\notin\Lambda_G$, while $2z\in\Lambda_G$.
	The strictly positive states $2\ones$ and $2\ones+z$ are therefore equivalent over the reals but not under integral steps.
	
	\begin{corollary}[A congruence obstruction from masks]
		\label{cor:mask-congruence}
		With masks, $g-f\in\Lambda_{\mathcal M}$ need not imply integral equivalence, even if $\Lambda_{\mathcal M}$ is saturated and all
		coordinates of $f$ and $g$ are arbitrarily large.
	\end{corollary}
	
	\begin{proof}
		Take edges $e:u\to v$, $a:v\to w$, $b:w\to v$ with $M_e=G$ and $M_a,M_b$ containing only their respective edges.
		Every admissible integral step is $(x,y,z)\mapsto(x,y+kx,z+kx)$, $k\in\ZZ_+$, by the column decomposition.
		Thus for $x=n\ge2$, both remaining coordinates are invariant modulo $n$ along every integral zigzag.
		The states $(n,m,m)$ and $(n,m+1,m+1)$, $m\ge1$, differ by $(0,1,1)$, the generator of the saturated relation lattice.
		They are real-equivalent by Theorem~\ref{th:interior} but not integrally equivalent. Both $n$ and $m$ can be arbitrarily large.
	\end{proof}
	
	\subsection{Integral equivalence and rigid catalysts}
	\label{sub:rigid}
	
	In Corollary~\ref{cor:mask-congruence}, edge $e$ can feed a cycle while its value remains fixed because $T_{ee}=1$ and all other masks exclude $e$.
	Rigidity alone does not prevent contributions from other columns.
	
	The distinction affects whether integral equivalence is preserved under addition of the same state to both endpoints.
	
	\begin{definition}[Rigid edges and rigid catalysts]
		\label{def:rigid}
		Let $e$ be a nonloop edge.
		\begin{enumerate}
			\item \textbf{Rigid edge.}
			$e$ is \textbf{rigid} if $e$ itself is the only simple directed path in $M_e$ from $s(e)$ to $t(e)$.
			
			\item \textbf{Rigid catalyst.}
			$e$ is a \textbf{rigid catalyst} if it is rigid and $M_e$ contains a directed cycle.
		\end{enumerate}
	\end{definition}
	
	In this section $A$ denotes the set of edges on directed cycles contained in individual masks.
	A cycle assembled from several masks need not qualify.
	Let $\Pi$ restrict vectors to $E_G\setminus A$.
	Let $D$ have as columns the nonzero forward differences $D_i=\chi_\pi-\mathbf e_e$ from Definition~\ref{def:homology}, labeled by $(e,\pi)$, and put $M=\Pi D$.
	Since $\Pi$ kills every permitted cycle indicator, the \textbf{projected rank} is
	\begin{equation}\label{eq:path-dim}
		d=r_0:=\dim\Pi W_{\mathcal M}=\operatorname{rank} M
		\le r:=\operatorname{rank}D\le\beta_G .
	\end{equation}
	The projected rank controls the lower bounds on the endpoint coordinates. We test the original difference $g-f$ in the full lattice $\Lambda_{\mathcal M}$.
	
	For a fixed graph and masks, call $c$ a \textbf{uniform threshold} if the
	lattice criterion~\eqref{eq:int-threshold} below holds whenever both
	integral states have at least $c$ units on every edge. Let $\vartheta(d)$ be
	the least nonnegative integer that works simultaneously for all
	instances of projected rank $d$ without rigid catalysts, with value
	$\infty$ if none exists. Write $R=\sqrt d/2$ and define
	\begin{equation}\label{eq:root-cutoff}
		\begin{aligned}
			K(d)&=\min\{m\in\ZZ:m\ge1,\ m(m+1)>d+1\},\\
			L(d)&=\max\{1,\lfloor\sqrt{d+1}/2\rfloor\},\\
			U(d)&=\min\{K(d),\,\max(1,\lceil d/4\rceil),\,\lceil R\rceil+6\}.
		\end{aligned}
	\end{equation}
	Deterministic circulation rounding gives $K(d)$, rounding paths gives
	the small-rank bound, and adaptive rounding gives the last term.
	Call a nonloop with a simple alternative an \textbf{input}.
	The inputs are \textbf{separated} if
	\begin{enumerate}
		\item every input lies outside $A$,
		
		\item no input lies on an alternative of another input, and
		
		\item each edge outside $A$ lies on at most one alternative of each input.
	\end{enumerate} Alternatives
	of different inputs may share edges. Define $\vartheta_{\rm sep}(d)$ by
	restricting the instances in the definition of $\vartheta(d)$ to this class.
	
	\begin{theorem}[Integral equivalence and uniform thresholds]
		\label{th:integral}
		For parts~1--3 suppose that each rigid catalyst $e$ lies on a directed cycle of its own mask. Parts~4 and~5 concern the threshold classes defined above, which exclude rigid catalysts.
		
		\begin{enumerate}
			\item \emph{Congruence.}
			Integral generated equivalence is the additive congruence on $\ZZ_+^{E_G}$ generated by
			\[
			\mathbf e_e\sim\chi_\pi,\qquad \mathbf e_e\sim\mathbf e_e+\chi_C
			\]
			for simple directed paths $\pi$ from $s(e)$ to $t(e)$ in $M_e$ (the empty path for a loop) and simple directed cycles $C$ in $M_e$.
			
			\item \emph{Decidability.}
			Integral generated equivalence is decidable.
			
			\item \emph{Lattice criterion.}
			If $f,g$ are integral states with $f_a,g_a\ge1$ for $a\in A$ and $f_a,g_a\ge U(d)$ for $a\notin A$, then
			\begin{equation}\label{eq:int-threshold}
				f\sim_{\mathcal M}g\ \text{over }\ZZ_+
				\quad\Longleftrightarrow\quad g-f\in\Lambda_{\mathcal M}.
			\end{equation}
			For explicit graphs and masks and binary-encoded states, the hypotheses, bound $U(d)$ and lattice test are computable in polynomial time.
			
			\item \emph{Worst-case threshold.}
			The worst-case uniform threshold satisfies
			\begin{equation}\label{eq:root-order}
				L(d)\le \vartheta(d)\le U(d)\le\lceil R\rceil+6 .
			\end{equation}
			Consequently
			\begin{equation}\label{eq:leading}
				\boxed{\quad \vartheta(d)=\tfrac12\sqrt d+O(1),\qquad
					\lim_{d\to\infty}\vartheta(d)/\sqrt d=\tfrac12 .\quad}
			\end{equation}
			We have $\vartheta(d)=1$ for $0\le d\le4$.
			For each $m\ge2$, instances with saturated relation lattice require a threshold of at least $m$ at both ranks $4m^2-1$ and $4m^2$.
			At rank $4m^2$ the graph can be acyclic.
			
			\item \emph{Separated inputs.}
			With separated inputs the exact worst-case threshold is
			\[
			\vartheta_{\rm sep}(0)=0,\qquad \vartheta_{\rm sep}(d)=L(d)
			\quad(d\ge1).
			\]
		\end{enumerate}
	\end{theorem}
	
	\paragraph{The effect of a rigid catalyst.}
	In Corollary~\ref{cor:mask-congruence}, the value $n$ of the catalyst scales the cycle generator by $n$. Theorem~\ref{th:frozen} below gives the resulting lattice for an entire class of masks.
	
	The proof of parts~1 and~2 uses elementary path and cycle moves. For part~3, Sections~\ref{sub:sqrt-upper}--\ref{sec:grouped} establish the three bounds defining $U(d)$ and the polynomial-time test. Section~\ref{sub:root-lower} gives the lower bound in part~4, and Section~\ref{sub:separated} proves part~5.
	
	The upper bounds use paths within a single mask to implement circulation changes. In the lower-bound construction, edges shared across masks record the path choices. The obstruction occurs even in acyclic graphs. A modification at the private connectors lowers the projected rank without removing the obstruction.
	
	\begin{proof}[Proof of Theorem~\ref{th:integral}, parts~1 and~2]\leavevmode
		\begin{enumerate}
			\item Let $T$ be an admissible integral matrix and $x\in\ZZ_+^{E_G}$. Decompose each active column into one
			path and a sum of simple cycles, with repetitions. Starting with
			one unit on $e$, add the cycles in that column one at a time,
			always retaining the unit on $e$, and then replace it by the path.
			Thus $\mathbf e_e\sim T\mathbf e_e$ in the stated congruence.
			Adding $x_e$ copies for each $e$ gives $x\sim Tx$.
			
			Conversely, fix $u\in\ZZ_+^{E_G}$ and set $n=u_e$. We show that integral steps connect $u+\mathbf e_e$ with $u+\chi_\pi$ and with
			$u+\mathbf e_e+\chi_C$. For the path relation we may assume $\pi\ne e$. If $e$ is a nonloop, a simple path from
			$s(e)$ to $t(e)$ other than $e$ does not contain $e$. If $e$ is a loop, then $\chi_\pi=0$. In both cases let $T$
			send $\mathbf e_e$ to $\chi_\pi$ and fix the other basis vectors. Then
			\[
			T(u+\mathbf e_e)=u-n\mathbf e_e+(n+1)\chi_\pi=T(u+\chi_\pi),
			\]
			
			so the two states are equivalent.
			
			For a cycle $C$ in $M_e$, first consider a rigid catalyst $e$. Write $x=u+\mathbf e_e$ and $a=x_e\ge1$.
			If $e$ lies on $C$, use~\eqref{eq:cycle-common} with edge $e$ and value $b=x_e$. Both maps change only column $e$ using $C\subseteq M_e$, so this calculation holds for the present masks on any graph.
			If $e$ lies outside $C$, the hypothesis on rigid catalysts gives a cycle $D$ in $M_e$ through $e$. By the preceding case,
			\[
			x\sim x+\chi_D\ \longrightarrow\ x+\chi_D+(a+1)\chi_C
			\sim x+(a+1)\chi_C\ \longleftarrow\ x+\chi_C .
			\]
			Both arrows add $\chi_C$ to the identity column at $e$. The second equivalence applies the common-image calculation at $x+(a+1)\chi_C$, whose $e$-coordinate is still $a$. This realizes a single cycle addition in every additive context containing the catalyst.
			
			For a nonrigid nonloop or a loop choose a path $\pi\ne e$ as above, using the empty path for a loop. Put $v=u-n\mathbf e_e+n\chi_\pi$, so $v_e=0$. Applying the
			path relation $n$ times gives $u+\mathbf e_e\sim v+\mathbf e_e$ and $u+\mathbf e_e+\chi_C\sim v+\mathbf e_e+\chi_C$.
			The admissible step that sends $\mathbf e_e$ to $\mathbf e_e+\chi_C$ takes $v+\mathbf e_e$ to $v+\mathbf
			e_e+\chi_C$, because the coordinate at $e$ is one.
			This also works for $e\in C$, in which case the output has two
			units at $e$. The two zigzags replacing the $n$ units used only the
			path substitution already proved for arbitrary $u$. Hence each
			generating relation in every additive context is realized by integral
			zigzags, proving the reverse inclusion.
			
			\item The congruence in item 1 is finitely generated and its generators can be listed.
			To allow the empty word, adjoin a symbol $z$ representing the identity,
			replace every empty word by $z$, and impose $za=a$ for each generator
			$a$, including $z$. The resulting commutative semigroup presents the
			same monoid, since deleting all copies of $z$ recovers the original words and relations.
			Decidability now follows from the word problem for finitely
			presented commutative semigroups~\cite{mayrmeyer}.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\Needspace{8\baselineskip}
	\subsection{Local changes and deterministic circulation rounding}
	\label{sub:sqrt-upper}
	
	To prove that $K(d)$ suffices, we round each circulation as a whole, allowing the paths to change.
	
	\begin{lemma}[Changing a circulation within one mask]\label{lem:mask-change}
		Under the hypothesis of parts~1--3 of Theorem~\ref{th:integral}, let $e:s\to t$ be a nonloop.
		Let $H$ be the union of $e$ and a nonempty collection of simple alternative $s$--$t$ paths in $M_e$.
		Two strictly positive integral states whose difference is a circulation supported on $H$ are integrally equivalent.
	\end{lemma}
	
	\begin{proof}
		Reverse the edges with negative coefficients in the difference and
		use the absolute coefficients as multiplicities. Decompose the resulting
		balanced directed multigraph into simple directed cycles. Restoring
		the original orientations gives signed circuits with no sign
		cancellation, so successively adding them stays coordinatewise
		between the endpoints. It suffices to implement one circuit $C$
		starting at $y$, where $y$ and $y+C$ are strictly positive.
		
		For each incident vertex $v$ of $H$ choose a simple prefix $R_v$ from
		$s$ to $v$ and a simple suffix $Q_v$ from $v$ to $t$, both avoiding
		$e$. The alternatives supply these, including the empty prefix at $s$
		and the empty suffix at $t$. Identify walks with their traversal vectors.
		For the circuit traversal $v_0,\ldots,v_\ell=v_0$, let $C_i$ be the
		signed sum of its first $i$ edges. Consider
		\[
		y_i=y+C_i+Q_{v_i}-Q_{v_0}\qquad(0\le i\le\ell).
		\]
		These states start at $y$ and end at $y+C$. Each $y+C_i$ lies between
		the two positive endpoints. Subtracting $Q_{v_0}$ costs at most one
		unit per edge and none at $e$. Hence $y_i\ge0$ and $(y_i)_e\ge1$.
		
		For a forward traversal of $a:u\to v$, the change is $W_1-W_2$ with
		\[
		W_1=R_u+\mathbf e_a+Q_v,\qquad W_2=R_u+Q_u .
		\]
		For a backward traversal interchange the walks. Both are directed
		$s$--$t$ walks in $M_e$. By part~1 of the theorem, one unit of $e$
		may be replaced by either walk in any additive context. Indeed,
		decompose the walk into a path and cycles, add the cycles first and
		then substitute the path. Thus $y_i$ and $y_{i+1}$ are both equivalent to
		$y_i-\mathbf e_e+W_1=y_{i+1}-\mathbf e_e+W_2$.
	\end{proof}
	
	\begin{lemma}[Circulation rounding]
		\label{lem:circ-box}
		Every real signed circulation $Y$ is the mean of a finite distribution on integral circulations $Z$ satisfying $\lfloor Y\rfloor\le Z\le\lceil Y\rceil$.
		In particular, given an edge $e$, some such $Z$ has $Z_e\ge Y_e$.
	\end{lemma}
	
	\begin{proof}
		The incidence equations together with the box $\lfloor Y\rfloor\le Z\le\lceil Y\rceil$ form a totally unimodular system with integral bounds, so the polytope they define is integral~\cite{schrijver}.
		It contains $Y$, which is therefore a convex combination of integral circulations in the box.
		Integral entries of $Y$, including zeros outside its support, are fixed by the box.
		The last assertion follows from the mean at $e$.
	\end{proof}
	
	\paragraph{Separating cycles and paths.}
	Necessity in~\eqref{eq:int-threshold} follows from Theorem~\ref{th:interior}(4).
	For sufficiency suppose $g-f\in\Lambda_{\mathcal M}$.
	Take an integer coefficient vector $z$ and sums $C^+,C^-$ of permitted cycle indicators, with repetitions, such that
	\begin{equation}\label{eq:split-roots}
		g-f=Dz+C^+-C^-,\qquad
		f'=f+C^+,\quad g'=g+C^-,\qquad g'-f'=Dz .
	\end{equation}
	The column $-\mathbf e_e$ for a loop can be absorbed into the signed
	cycle sum, since the loop belongs to its own mask. We may therefore
	delete loop columns from $D$ and $M$ in the proof without changing $d$.
	For every cycle choose an edge whose mask contains it. Strict positivity
	supplies a unit there at either endpoint, and adding cycles retains
	that unit. Thus $f\sim f'$ and $g\sim g'$ by part~1, with $\Pi f'=\Pi f$
	and $\Pi g'=\Pi g$.
	
	\paragraph{A path with few varying coefficients.}\label{par:root-path}
	Choose $d$ columns of $M$ forming a real basis of its image.
	Starting at $x=0$, move each nonbasis coefficient in turn to its
	target in $z$, adjusting the basis coefficients linearly to keep
	$Mx=0$. This adjustment exists and is unique. Finally move the basis
	coefficients linearly to their targets. Along this piecewise linear path
	\[
	\Pi f+Mx\ \text{lies on the segment from }\Pi f\text{ to }\Pi g .
	\]
	On each segment declare the basis and the one moving nonbasis index,
	if any, active. There are at most $d+1$ active indices, and all
	inactive entries are fixed integers. This also works for the empty
	basis when $d=0$.
	
	\begin{proof}[Proof of Theorem~\ref{th:integral}, part~3, bound $K(d)$]
		First suppose each retained coordinate of the two endpoints is at
		least $m$, where $m(m+1)>d+1$ and $m$ is a positive integer.
		We will construct a finite sequence from $f'$ to $g'$ with positive
		retained coordinates. Consecutive terms will differ by a circulation
		within one mask. We restore positivity on $A$ at the end.
		
		\emph{One group.}
		On a segment group the active columns by the input edge $e$.
		For a group $I_e$ of size $q>0$, put
		\[
		\lambda=m/2,\qquad b_q=\max\{0,(q-\lambda)/(q+1)\},\qquad
		X_e=\sum_{i\in I_e}x_iD_i,\qquad
		Y_e=X_e+(1-b_q)\sum_{i\in I_e}D_i .
		\]
		Here $D_i$ is the full column. Both $X_e$ and $Y_e$ are signed
		circulations on the union $H_e$ of $e$ and the paths of the group.
		Round $Y_e$ to $Z_e$ by Lemma~\ref{lem:circ-box}, with prescribed
		edge $e$. The rounding stays supported on $H_e$ because integral
		entries are fixed. Its loss relative to $X_e$ satisfies
		\begin{equation}\label{eq:root-loss}
			(X_e-Z_e)_a\le
			\begin{cases}
				q(1-b_q)\le\lambda+b_q,&a=e,\\
				b_q,&a\ne e .
			\end{cases}
		\end{equation}
		Indeed, every column has entry $-1$ at $e$ and the rounding there
		is upward. At each other used edge the shift adds at least $1-b_q$,
		and rounding down costs less than one. Unused edges have zero loss.
		
		\emph{Combining groups.}
		The choice of $b_q$ balances the loss at one input against the losses
		from all other groups. For integer $q\ge1$ we have
		\[
		b_q\le\frac{q}{2(m+1)},\qquad
		q(q+1)-2(m+1)(q-m/2)=(q-m)(q-m-1)\ge0 .
		\]
		Let $J$ denote the inactive indices. In
		\[
		y=f'+\sum_{i\in J}x_iD_i+\sum_e Z_e
		\]
		each row can be the input of at most one group. Its total loss
		relative to $f'+Dx$ is therefore at most
		\begin{equation}\label{eq:root-margin}
			\lambda+\sum_e b_{|I_e|}
			\le\frac m2+\frac{d+1}{2(m+1)}<m ,
		\end{equation}
		where sums run over nonempty groups. Thus $\Pi y$ is strictly positive.
		Only the weak inequalities~\eqref{eq:root-loss} are needed, so the
		same conclusion holds for any mixture of choices satisfying them
		at a common point $x$.
		
		\emph{Passing between roundings.}
		Subdivide each segment at the integer crossings of the entries of
		all $Y_e$. Each entry is affine, and an identically integral entry
		is fixed, so finitely many pieces suffice. On each open piece the
		integer boxes and prescribed ceilings are constant. Fix one rounding
		per group throughout that piece. At a breakpoint the choices from
		either side satisfy~\eqref{eq:root-loss} by continuity, even if a
		limiting choice leaves the new rounding box. Switch the groups one
		at a time. Estimate~\eqref{eq:root-margin} holds after every switch.
		
		At a joint of two original segments, first choose a rounding using
		only the basis as active, keeping all other coefficients exact.
		This gives a common intermediate state for the two segments. To
		compare it with either side, include that side's additional integral
		column, if present, in its group with its exact contribution. The
		loss is unchanged, $b_q$ is nondecreasing in $q$, and the support is
		contained in the enlarged $H_e$. Thus we can use the same one-group
		switches on each side without ever counting two nonbasis indices
		at once. At $0$ and $z$ take the exact integral contributions, which
		have zero loss. This yields the asserted finite sequence, including
		the trivial case of no columns.
		
		\emph{Implementing the changes.}
		Choose a sum $B$ of permitted cycle indicators covering $A$, with
		$B=0$ if $A$ is empty. The sequence is finite, so adding the same
		large integer multiple of $B$ to every term makes all terms strictly
		positive. Part~1 permits these additions at $f'$ and $g'$. Each switch
		changes only one integral circulation on $H_e$, so
		Lemma~\ref{lem:mask-change} joins its enlarged endpoints by legal
		integral zigzags. Reverse the additions at the final endpoint.
		This proves sufficiency for $K(d)$.
	\end{proof}
	
	\subsection{The leading constant by independent rounding}
	\label{sub:independent}
	
	In~\eqref{eq:root-margin}, only input rows can incur both input and output losses.
	Independent rounding controls their combined loss and yields the upper bound $\tfrac12\sqrt d+O(\log d)$.
	
	Here and below, $\log$ denotes the natural logarithm unless otherwise specified.
	
	\paragraph{A fixed set of groups.}
	Keep the same basis along the entire path of Section~\ref{sub:sqrt-upper}.
	Subdivide each segment into a finite mesh with $\|x-y\|_1<1/100$ for
	consecutive points, including all segment endpoints. Round the nonbasis
	entries to nearest integers, breaking ties consistently. At most one
	is fractional, so this costs at most $1/2$ on each row. Between neighbors
	at most one rounded nonbasis coefficient changes, by at most one.
	We may mix contributions from $x$ and $y$ during a switch. Since
	$|D_{aj}|\le1$, even choosing the reference point separately for each
	column on a given row costs less than $1/100$ in total. This compares
	each intermediate vector directly with $f'+Dx$, so errors do not
	accumulate along the mesh.
	
	Group the basis columns by input. The following argument also applies
	to a subset of the basis. With $n$ columns left put $\rho=\sqrt n/2$.
	While a group has size $q>8\rho$, set it aside and recompute $\rho$.
	Each removal decreases $\rho$ by $q/[4(\rho+\rho')]>1$, where $\rho'$
	is its new value. With $k_0$ groups set aside and $N$ groups remaining,
	the final $\rho$ satisfies
	\begin{equation}\label{eq:peel}
		k_0+\rho\le R,\qquad
		\sum_{i=1}^N q_i=4\rho^2,\qquad q_i\le8\rho,\qquad R=\sqrt d/2 .
	\end{equation}
	Each set-aside group is rounded in its unshifted circulation box, at
	cost at most one per row. All group choices stay supported on the
	input and its alternatives. At the endpoints of the whole path we
	store the exact integral contributions, with zero loss. This convention
	applies to the stored mesh tuples only. An auxiliary tuple drawn at the
	same point follows its own rounding law.
	If $N=0$ all estimates for the remaining groups are vacuous.
	
	\paragraph{A shifted circulation.}
	For group $I_i$ with input $e_i$ and size $q_i$, choose a number
	$s_i\in[0,c\rho]$ with $0\le c<1$ to reserve for losses from other groups. Initially
	$s_i=0$. Define
	\[
	X_i=\sum_{j\in I_i}x_jD_j,\qquad
	\gamma_i=\min\{1,(\rho-s_i)/q_i\},\qquad
	Y_i=X_i+\gamma_i\sum_{j\in I_i}D_j .
	\]
	Round $Y_i$ to an integral circulation $Z_i$ of mean $Y_i$ by
	Lemma~\ref{lem:circ-box}. If earlier choices determine $s_i$, use
	this law conditionally on the entire past. For the loss
	$\ell_i(a)=(X_i-Z_i)_a$ we have
	\begin{equation}\label{eq:biased-loss}
		\ell_i(e_i)\le\min(q_i,\rho-s_i)+1,\qquad
		\ell_i(a)\le b_i:=1-\gamma_i\quad(a\ne e_i).
	\end{equation}
	Indeed, a simple alternative avoids its input, so
	$(Y_i-X_i)_{e_i}=-q_i\gamma_i$. If $r$ alternatives in the group
	use an output $a$, then $(Y_i-X_i)_a=r\gamma_i$.
	For $r=0$ the box fixes the row at zero. For $r\ge1$ the conditional mean
	loss is $-r\gamma_i\le-\gamma_i$, and the two possible rounding values
	differ by at most one. These facts give~\eqref{eq:biased-loss}. Furthermore
	\begin{equation}\label{eq:reserve-cost}
		b_i\le\frac{q_i}{4(\rho-s_i)}
		\le\frac{q_i}{4\rho}+\frac{q_i s_i}{4(1-c)\rho^2}.
	\end{equation}
	For $b_i>0$ the first inequality reduces to
	$(q_i-2(\rho-s_i))^2\ge0$, and the second uses $\rho-s_i\ge(1-c)\rho$.
	With no reserves the output costs sum to at most $\rho$. The first
	inequality is tight at $q_i=2\rho$ when $s_i=0$ and $2\rho$ is integral.
	
	\paragraph{A probability estimate.}
	For a variable $V$ of range length at most one, Hoeffding's
	lemma~\cite{hoeffding} gives
	\begin{equation}\label{eq:loss-mgf}
		\log\mathbb E\exp(\theta V)\le\theta\mathbb E V+\theta^2/8
		\qquad(\theta\ge0).
	\end{equation}
	The estimate applies to each conditional law.
	If successive increments have conditional exponential moments at most one at $\theta>0$, then
	\begin{equation}\label{eq:loss-max}
		\mathbb P\{\text{some prefix sum reaches }u\}\le e^{-\theta u}
		\qquad(u>0).
	\end{equation}
	Freeze the exponential of $\theta$ times the running sum at the first
	crossing.
	Its expectation cannot increase from one, and on crossing its final value is at least $e^{\theta u}$.
	
	\begin{lemma}[Independent choices]\label{lem:independent}
		With $s_i=0$, the remaining groups can be rounded at every mesh point
		and switched one at a time between neighbors with total loss on each
		row at most
		\[
		\rho+1+2u,\qquad u=\log(2N+1).
		\]
		Losses are measured relative to each group's own real reference point.
	\end{lemma}
	
	\begin{proof}
		For the probabilistic estimates fix an order of the groups.
		At each interior mesh point round independently across
		groups. For row $e_i$ replace its own increment by zero. All other
		increments are zero or have mean at most $-1/8$ since $q_j\le8\rho$.
		Thus~\eqref{eq:loss-mgf} applies with $\theta=1$ and exponential moment
		at most one. By independence we can use~\eqref{eq:loss-max} in either
		order. For $N>0$ the probability that any prefix or suffix on any of
		these $N$ input rows reaches $u$ is at most $2Ne^{-u}<1$.
		Choose a successful tuple separately at each mesh point. The exact
		endpoint tuples satisfy the deterministic requirements directly.
		
		Switch groups in order. Every intermediate tuple consists of a new
		prefix and an old suffix. At row $e_i$ the combined loss is at most
		$\rho+1+2u$. At every other row
		without an input group the bound is $\sum_i b_i\le\rho$.
	\end{proof}
	
	\paragraph{The first upper bound.}
	Use the lemma on the basis after the removals, changing the set-aside
	groups and the nonbasis part separately.
	By~\eqref{eq:peel} the total loss outside $A$ is less than
	\[
	k_0+\rho+1+2u+1/2+1/100\le R+2+2u .
	\]
	As before, add a common multiple of a cycle cover of $A$ to the finite
	list. Lemma~\ref{lem:mask-change} implements each group switch, and
	part~1 implements each unit change.
	Undo the endpoint additions.
	Thus $\lceil R+2+2\log(2d+1)\rceil$ suffices off $A$.
	Together with Section~\ref{sub:root-lower} this already fixes the leading constant.
	
	\Needspace{7\baselineskip}
	\subsection{A bounded additive error by adaptive rounding}
	\label{sub:adaptive}
	
	To reduce the additive error from $O(\log d)$ to $O(1)$, we order the groups so that each reserve can be chosen according to the loss already incurred at its input.
	By~\eqref{eq:reserve-cost}, bounding the weighted average of the reserves suffices to control output losses.
	
	\begin{lemma}[Cyclic dependencies]
		\label{lem:internal}
		Under the hypotheses of Theorem~\ref{th:integral}(3), use the reduced path columns and the positive endpoints $f',g'$ of~\eqref{eq:split-roots}. There is a nonnegative integral vector $B$ with $F=\operatorname{supp}B\supseteq A$ such that $f'\sim f'+kB$ and $g'\sim g'+kB$ for every $k\in\ZZ_+$. A single sufficiently large $k$ makes any given finite list of vectors positive on $F$ after translation by $kB$.
		
		The basis columns split into two classes. Off $F$ the contribution of the first class can be rounded with absolute error at most one per row. Two such integral coefficient choices can be joined by signed unit changes with each row contribution off $F$ at least the smaller rounded endpoint contribution minus one. Grouping the other columns by input gives an order in which each group supplies only later groups' inputs.
	\end{lemma}
	
	\begin{proof}
		Form a digraph on $E_G$. For every basis column replacing $e$ by
		$\pi$, draw $e\to a$ for each edge $a$ of $\pi$. Call a column
		internal if some such $a$ belongs to the same strongly connected
		component as $e$. Fix one such $a$ for each internal column and write
		\[
		D_j=\mathbf e_a-\mathbf e_e+v_j,\qquad
		v_j=\chi_\pi-\mathbf e_a\ge0.
		\]
		Starting with a unit of $e$, apply the substitution. Follow a return
		path from $a$ to $e$ in the auxiliary digraph, using a witnessing
		substitution for each arc. Carry one designated unit forward at each
		step and keep every extra output. By part~1 this gives
		$\mathbf e_e\sim_{\mathcal M}\mathbf e_e+w_j$ with $w_j\ge v_j$,
		even if an extra output coincides with a subsequent input.
		
		Let $C_A$ be a sum of permitted cycle indicators covering $A$, with $C_A=0$ if $A$ is empty.
		Set $B=C_A+\sum_{j\text{ internal}}w_j$ and $F=\operatorname{supp}B$.
		At either positive endpoint we may add $C_A$ by Theorem~\ref{th:integral}(1).
		The preceding substitutions add each $w_j$ and restore the designated unit.
		By additivity we may thus add any common nonnegative integral multiple of $B$.
		A sufficiently large multiple makes any given finite list positive on $F$.
		We keep the original projection, basis and real path, estimating only rows in
		$E_G\setminus F\subseteq E_G\setminus A$.
		
		On the internal columns let $L$ have columns $\mathbf e_a-\mathbf e_e$,
		so $D_{\rm int}=L$ on rows outside $F$. For the real internal
		coefficients $\xi$ at a mesh point choose integral $v$ with
		\[
		\lfloor L\xi\rfloor\le Lv\le\lceil L\xi\rceil.
		\]
		Indeed, $L$ is an incidence matrix. Add an arc from each auxiliary
		vertex to a new vertex, carrying its signed entry of $L\xi$. This
		balances $\xi$, including at the new vertex since $\ones^TL=0$.
		Round this circulation in its box by Lemma~\ref{lem:circ-box}.
		At the two endpoints use the exact coefficients.
		
		To join $v$ and $v'$, orient the multiset of arcs of $v'-v$ by sign.
		Extract unit paths from net sources to net sinks until balanced, then
		unit cycles. After each completed path or cycle the net inflows lie
		coordinatewise between $Lv$ and $Lv'$. A partial path or cycle
		subtracts at most one more unit at its start. Thus the bound on
		intermediate values is relative to the two \emph{rounded} endpoints. Each arc
		changes the corresponding original coefficient by one with its sign,
		so the actual move uses $\pm D_j$. The discarded terms $\pm v_j$ affect
		only $F$.
		
		Each remaining column supplies only strictly later components in a
		topological ordering of the components. Grouping by input and breaking
		ties arbitrarily gives the asserted order.
	\end{proof}
	
	Apply~\eqref{eq:peel} to the noninternal basis columns alone and keep
	the induced order. Now $k_0,N,\rho$ refer to this application of
	\eqref{eq:peel}. We will keep the loss from the $N$ remaining groups
	at most $\rho+4.48$ on every row throughout a switch. Among these
	groups, only $j<i$ can supply $e_i$, by the component order and
	preservation of support under circulation rounding.
	If $N=0$ the required estimate is immediate. Until the final accounting
	assume $N>0$.
	
	\paragraph{Adapted choices.}
	Process the remaining groups in increasing order at a fixed real point.
	Let $\mathcal H_j$ record all outcomes through step $j$, with any
	initial data fixed. For a fixed $0\le c<1$, choose each reserve
	$s_j\in[0,c\rho]$ as a function of $\mathcal H_{j-1}$ and sample
	the shifted circulation conditionally as in~\eqref{eq:biased-loss}.
	For row $e_i$, write $p_i,t_i$
	for the largest prefix and suffix sums, respectively, of
	\[
	\ell_1(e_i),\ldots,\ell_{i-1}(e_i),
	\]
	including the empty sum. Both are known in time to choose $s_i$.
	In estimating either maximum from above, omit groups not using $e_i$
	and those with $q_j\le(1-c)\rho$. The latter have $\gamma_j=1$
	and nonpositive output loss. Deleting these terms can only increase
	the two maxima, since each prefix or suffix restricts to one of the
	same type. The retained indices depend only on the paths and group
	sizes. All outcomes, including those omitted from the sum, remain in
	the history used to choose reserves. Given $\mathcal H_{j-1}$, a
	retained increment has range length at most one and mean at most
	$-\gamma_j\le-\mu_j$, where
	\[
	\mu_j=(1-c)\rho/q_j\ge(1-c)/8.
	\]
	
	\begin{lemma}[Comparison for adaptive suffixes]\label{lem:convex-suffix}
		For a fixed $i$, let $H$ be the largest prefix sum, including zero, of the retained
		list in reverse order with independent increments $U_j-\mu_j$, where
		$U_j$ are uniform on $[-1,1]$. For every finite increasing convex
		function $\phi$ on $\mathbb R$ we have
		$\mathbb E\phi(t_i)\le\mathbb E\phi(H)$.
	\end{lemma}
	
	\begin{proof}
		First let $V$ have mean zero and range length at most one. Enclose its
		range in $[-a,1-a]$ with $0\le a\le1$. For $0\le b\le1$ the chord
		bound for the convex function $(x-b)_+$ gives
		\[
		\mathbb E(V-b)_+\le a(1-a-b)_+
		\le(1-b)^2/4=\mathbb E(U-b)_+ ,
		\]
		where $U$ is uniform on $[-1,1]$. For $b<0$ use reflection and equality
		of means. The comparison is immediate outside the support. Piecewise
		linear interpolation, using affine functions and nonnegative sums
		of these positive parts, gives $\mathbb E\psi(V)\le\mathbb E\psi(U)$
		for every finite convex $\psi$.
		
		For this comparison only, write $r_1<\cdots<r_l$ for the retained indices and put
		$X_k=\ell_{r_k}(e_i)$ and $Y_k=U_{r_k}-\mu_{r_k}$, taking the
		uniform variables independent of the rounding process. Subtract the
		conditional mean of $X_k$, apply the centered comparison, and use
		monotonicity to raise the mean to $-\mu_{r_k}$. For every increasing
		convex $\psi$ this gives
		\[
		\mathbb E[\psi(X_k)\mid\mathcal H_{r_k-1}]\le\mathbb E\psi(Y_k).
		\]
		Let $G$ be $\phi$ applied to the maximum of all suffix sums, including
		zero. It is increasing and convex in each coordinate, since the maximum
		is a maximum of affine functions with nonnegative slopes. Define
		\[
		G_k(x_1,\ldots,x_k)=
		\mathbb E\,G(x_1,\ldots,x_k,Y_{k+1},\ldots,Y_l).
		\]
		Integration preserves both properties. The first $k-1$ listed increments
		are known given $\mathcal H_{r_k-1}$, so the one-variable inequality gives
		\[
		\mathbb E[G_k(X_1,\ldots,X_k)\mid\mathcal H_{r_k-1}]
		\le G_{k-1}(X_1,\ldots,X_{k-1}).
		\]
		Taking expectations successively for $k=l,\ldots,1$ yields
		$\mathbb E\phi(t_i)\le\mathbb E G(X_1,\ldots,X_l)\le G_0$.
		Reversing the independent list turns its suffix maximum into $H$,
		so $G_0=\mathbb E\phi(H)$. For an empty list both maxima are zero.
	\end{proof}
	
	\paragraph{Maximal estimates.}
	We use $D_*=8$ for the actual prefix and $D_*=6$ for the independent
	comparison of the suffix. Let $H$ denote the corresponding maximum
	over the retained list in the appropriate order. For either process,
	the log conditional exponential moment of a listed increment is at most
	$\lambda^2/D_*-\lambda\mu_j$. For the prefix apply~\eqref{eq:loss-mgf} given the full past. Conditioning again on the preceding retained increments gives the same bound.
	For the comparison use
	$\sinh(\lambda)/\lambda\le e^{\lambda^2/6}$, by comparing series
	coefficients using $(2k+1)!\ge6^k k!$.
	
	For $\lambda>0$ put
	\[
	z_*=\frac{\lambda^2}{D_*^2(1-c)},\qquad
	v_i=\sum_{j<i}\frac{q_j}{4\rho^2}.
	\]
	Subtract $(\lambda/D_*-\mu_j)_+$ from each listed increment.
	The modified exponential moments are at most one, and the total
	subtracted is at most $z_*\rho v_i$. Indeed
	\[
	(\lambda/D_*-\mu_j)_+
	\le \frac{(\lambda/D_*)^2 q_j}{4(1-c)\rho}
	\]
	by completing the square. Applying~\eqref{eq:loss-max} to the modified
	sums gives, for $u\ge0$,
	\begin{equation}\label{eq:adaptive-tail}
		\mathbb P(H\ge u)\le e^{-\lambda(u-z_*\rho v_i)} .
	\end{equation}
	When the right side exceeds one the bound is automatic. For the
	original prefix this also bounds $\mathbb P(p_i\ge u)$.
	For the adaptive suffix Lemma~\ref{lem:convex-suffix} compares positive
	parts. Integrating~\eqref{eq:adaptive-tail} from $u-1/\lambda$ gives
	for $u\ge1/\lambda$
	\[
	\mathbb P(t_i\ge u)
	\le\lambda\mathbb E(t_i-u+1/\lambda)_+
	\le\lambda\mathbb E(H-u+1/\lambda)_+
	\le e^{1-\lambda(u-z_*\rho v_i)}.
	\]
	The factor $e$ comes from lowering the integration threshold by
	$1/\lambda$. For the mean excess we can compare positive parts directly.
	At $\theta=D_*(1-c)/8$ we have $\theta/D_*\le\mu_j$ for every
	retained increment. Thus~\eqref{eq:loss-max} applies without any
	subtraction. In both cases $\mathbb E(H_i-a)_+\le\mathbb E(H-a)_+$
	by deletion for the prefix and Lemma~\ref{lem:convex-suffix} for the
	suffix. Integrating $e^{-\theta u}$ from $a$ to infinity gives
	\begin{equation}\label{eq:adaptive-mean}
		\mathbb E(H_i-a)_+\le e^{-\theta a}/\theta
		\qquad(a\ge0),\qquad H_i=p_i\ \text{or}\ t_i ,
	\end{equation}
	with the corresponding $D_*$ in each case.
	
	\begin{lemma}[Simultaneous input estimates]\label{lem:profiles}
		Put $\delta_i=(5\rho/8-q_i)_+/2$ and
		$\overline w=\sum_i q_iw_i/(4\rho^2)$. For either row of the following
		table and any policy with $s_i\le c\rho$, there exists an outcome with
		\begin{equation}\label{eq:profiles}
			H_i\le a+\beta\rho+\delta_i\quad\text{for all }i,\qquad
			\overline{(H-a)_+}\le B .
		\end{equation}
		Here positive parts are taken entrywise. The two rows may use different
		policies and different outcomes.
		\[
		\begin{array}{c|ccccccc}
			H_i&D_*&c&a&\beta&\lambda&B&\kappa\\ \hline
			p_i&8&1/8&1.50&1/8&2.4&0.60&0\\
			t_i&6&3/8&1.98&1/4&2&1.50&1
		\end{array}
		\]
	\end{lemma}
	
	\begin{proof}
		In both rows $\lambda\ge2$ and $\lambda a\ge1$.
		We have $e^{-\lambda\delta_i}\le q_i/(5\rho/8)$. When $q_i<5\rho/8$
		this follows from
		$\log((5\rho/8)/q_i)\le(5\rho/8-q_i)/q_i\le 5\rho/8-q_i$.
		The union bound on a failure of the first inequality of~\eqref{eq:profiles}
		is therefore at most
		\begin{align*}
			\sum_i e^{\kappa-\lambda(a+\beta\rho+\delta_i-z_*\rho v_i)}
			&\le \frac{32}{5}e^{\kappa-\lambda a}
			\int_0^1 \rho e^{-\lambda\rho(\beta-z_*v)}\,dv\\
			&\le \frac{32e^{\kappa-\lambda a-1}}{5\lambda z_*}
			\log\frac{\beta}{\beta-z_*}.
		\end{align*}
		For the first inequality, the $v_i$ are left endpoints of consecutive
		intervals of lengths $q_i/(4\rho^2)$ and the integrand is increasing.
		For the second, $z_*<\beta$ in both rows and
		$\rho e^{-b\rho}\le1/(eb)$ for $b>0$.
		By~\eqref{eq:adaptive-mean} and Markov's inequality, the second failure
		probability is at most $e^{-\theta a}/(\theta B)$, since the weights
		sum to one. In the two rows $(z_*,\theta)$ equals $(18/175,7/8)$
		and $(8/45,15/32)$, respectively. Appendix~\ref{sec:checks}, item~11,
		bounds total failure by $0.963711322$ for prefixes and $0.988272734$ for suffixes.
		Each row succeeds with positive probability, possibly on different outcomes.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{th:integral}, part~3, adaptive bound and computation]
		\emph{Mesh points.}
		At every interior mesh point use $s_i=\min\{\rho/8,(p_i-1.50)_+\}$
		and store a tuple satisfying the prefix row of Lemma~\ref{lem:profiles}.
		At $0,z$ store the exact integral contributions with zero reserves.
		Their losses vanish, so they satisfy~\eqref{eq:biased-loss} and the
		prefix bounds directly. For adjacent stored tuples $V,W$ at $x,y$
		write $P_i^H=(p_i^H-1.50)_+$ for $H=V,W$. Thus
		$P_i^H\le\rho/8+\delta_i$ and $\overline{P^H}\le0.60$.
		
		\emph{A common intermediate tuple.}
		Fix $V,W$ first. Draw a fresh tuple $C$ at $x$ in increasing order,
		using the shifted law even when $x=0$. Set
		\begin{equation}\label{eq:common-reserve}
			Q_i=(t_i^C-1.98)_+,\quad S_i=\max(P_i^V,P_i^W)+Q_i,\quad
			s_i^C=\min\{3\rho/8,S_i\}.
		\end{equation}
		Only earlier groups of $C$ enter $t_i^C$, so this is an admissible
		policy for $c=3/8$. Apply only the suffix row of Lemma~\ref{lem:profiles}
		to this draw. For a successful outcome $Q_i\le\rho/4+\delta_i$ and
		$\overline Q\le1.50$. Since $\max(P_i^V,P_i^W)\le P_i^V+P_i^W$, we obtain
		\[
		S_i\le3\rho/8+2\delta_i,\qquad
		\overline S\le 2(0.60)+1.50=2.70 .
		\]
		The capped reserves satisfy
		\begin{equation}\label{eq:truncated}
			\min(q_i,\rho-s_i^C)\le\rho-S_i,\qquad
			\min(q_i,\rho-s_i^H)\le\rho-P_i^H .
		\end{equation}
		Indeed if $S_i>3\rho/8$, then $q_i<5\rho/8$ and
		$S_i\le3\rho/8+2\delta_i=\rho-q_i$. Otherwise the first inequality
		is immediate. Likewise $P_i^H>\rho/8$ implies $q_i<5\rho/8$ and
		$P_i^H\le\rho/8+\delta_i\le\rho-q_i$.
		
		\emph{Switching in decreasing order.}
		From either $H=V,W$, replace groups by those of $C$ in decreasing
		order. Suppose indices larger than $k$ have changed.
		If $i\le k$, all suppliers of $e_i$ are unchanged. By
		\eqref{eq:biased-loss} and~\eqref{eq:truncated} its loss is at most
		$1+\rho-P_i^H+p_i^H\le\rho+2.50$.
		For $i>k$ the suppliers' losses sum to
		\[
		\sum_{j\le k}\ell_j^H(e_i)+\sum_{k<j<i}\ell_j^C(e_i)
		\le p_i^H+t_i^C .
		\]
		The total including the changed group is therefore at most
		$1+\rho-S_i+p_i^H+t_i^C\le \rho+4.48$.
		Each group's loss refers to its own real point.
		On a row without a remaining input, use
		$s_i^H=\min\{\rho/8,P_i^H\}\le\min\{3\rho/8,S_i\}=s_i^C$.
		The output bound $b_i$ is nondecreasing in the reserve, so
		\eqref{eq:reserve-cost} with $c=3/8$ bounds the loss of every mixture by
		\[
		\rho+\overline{s^C}/(1-3/8)\le\rho+2.70/(5/8)=\rho+4.32 .
		\]
		
		\emph{Final accounting.}
		Switch the remaining groups from $V$ to $C$. Hold $C$ fixed while
		switching the set-aside groups one at a time, then the internal block
		and then the nonbasis part, from their choices at $x$ to those at $y$.
		Finally reverse the switch from $W$ to $C$.
		
		At each boundary of these operations, compare each rounded block with
		its own reference at $x$ or $y$. Moving all references back to $x$
		costs at most $\sum_j |D_{aj}|\,|x_j-y_j|<1/100$ on row $a$, counted
		once across all blocks. The set-aside groups cost at most $k_0$, the
		internal block at most one off $F$, and the nonbasis part at most $1/2$.
		Thus on each row outside $F$ the loss relative to $f'+Dx$ is less than
		\[
		k_0+\rho+4.48+1+1/2+1/100\le R+5.99 .
		\]
		When $N=0$ omit both switches involving $C$ and count zero loss for
		the remaining groups. Since $A\subseteq F$, the real segment bound
		gives $(f'+Dx)_a\ge\lceil R\rceil+6$ for $a\notin F$. Every boundary
		value there is therefore a positive integer. During the internal
		switch all other blocks stay fixed. Lemma~\ref{lem:internal} shows that
		each entry off $F$ stays at least as large as the smaller of its two
		boundary values minus one. All intermediate entries off $F$ are thus
		nonnegative.
		
		Form the entire finite list of integral vectors, including the internal
		unit steps, before adding a common multiple of $B$ from
		Lemma~\ref{lem:internal}. Choose the multiple to make all entries on
		$F$ positive throughout. Each group switch now joins strictly positive
		states and changes only a circulation on the input and its alternatives,
		so Lemma~\ref{lem:mask-change} applies. Each internal or nonbasis unit
		step has the form $\pm D_j=b-a$ with disjointly supported nonnegative
		vectors $a,b$. Nonnegativity of $u$ and $u+b-a$ implies $u\ge a$,
		so part~1 implements the step even at a zero coordinate. The endpoint
		additions are reversible in the equivalence relation, giving
		$f\sim f'\sim g'\sim g$. This proves the adaptive bound. The bound $K(d)$ and
		Section~\ref{sec:grouped} give the other terms of $U(d)$.
		
		\emph{Computation.}
		For each mask $M_e$, compute its strongly connected components and
		inspect only edges $a\in E(M_e)$. Such an edge lies on a directed cycle
		in $M_e$ exactly when its endpoints belong to the same component,
		since the head can then reach the tail within $M_e$. The union of the
		edges passing this test over all masks is $A$. For each nonloop $e$
		whose own mask contains a directed cycle, test for an alternative by
		checking whether $t(e)$ is reachable from $s(e)$ in $M_e-e$. If no alternative exists, the same component computation tests whether $e$ itself lies on a directed cycle in $M_e$.
		Project a basis from
		Theorem~\ref{th:interior}(3) with $S=E_G$ and compute its rank to
		obtain $d$. The quantities $K(d)$ and $\lceil R\rceil$ are computable
		by integer comparisons, as are $L(d)$ and $U(d)$. The same theorem gives the full lattice
		test. These computations decide equivalence in the stated range in polynomial time. The rounding argument establishes existence of the connecting sequence.
	\end{proof}
	
	\paragraph{Dependence on the number of edges.}
	We round the $d$ basis columns in groups and at most one further coefficient separately. Accounting for the number of edges in the simultaneous loss estimate improves the threshold for graphs of polynomial size.
	
	\begin{theorem}[A size-dependent integral threshold]\label{th:size-bound}
		Suppose every rigid catalyst lies on a directed cycle in its own mask.
		Let $n=|E_G|$ and $d=\operatorname{rank}(\Pi D)\ge1$. Put
		\[
		t=\bigl(d\log(2n+1)/4\bigr)^{1/3},\qquad c=\lceil3t+2\rceil .
		\]
		For integral states $f,g$ with at least one unit on each edge of $A$ and at least $c$ on every other edge,
		\[
		f\sim_{\mathcal M}g\quad\Longleftrightarrow\quad g-f\in\Lambda_{\mathcal M}.
		\]
		Consequently, a family requiring uniform thresholds of order $\sqrt d$ as $d\to\infty$ must satisfy $\log(2n+1)=\Omega(\sqrt d)$.
	\end{theorem}
	\begin{proof}
		Necessity follows from Theorem~\ref{th:interior}(4). For sufficiency take $g-f\in\Lambda_{\mathcal M}$.
		Use~\eqref{eq:split-roots} to obtain $g'-f'=Dz$, absorbing loop columns into the cycle sums.
		Use the coefficient path of Section~\ref{sub:sqrt-upper} and the mesh of Section~\ref{sub:independent}, keeping the same $d$ basis columns throughout.
		At every point $x$ the retained entries of $f'+Dx$ are at least $c$.
		Round the nonbasis entries to nearest with fixed ties. At most one is fractional, so the loss is at most $1/2$ per row. Between neighbors at most one rounded nonbasis entry changes, by at most one unit.
		
		\emph{Rounding the groups.}
		Group the basis columns by input $e_i$ and write $q_i=|I_i|$ and $X_i=\sum_{j\in I_i}x_jD_j$.
		For $q_i>d/t$ round $X_i$ directly by Lemma~\ref{lem:circ-box}.
		There are fewer than $t$ such groups since $\sum_i q_i=d$, and each costs at most one per row.
		At each interior mesh point independently round the remaining groups by the same lemma, with
		\[
		\gamma=t^2/d,\quad Y_i=X_i+\gamma\sum_{j\in I_i}D_j,\quad
		\mathbb E Z_i=Y_i,\quad \lfloor Y_i\rfloor\le Z_i\le\lceil Y_i\rceil .
		\]
		Each $Z_i$ is an integral circulation supported on the input and its alternatives. Since the alternatives avoid $e_i$, the loss $(X_i-Z_i)_{e_i}$ is at most $q_i\gamma+1\le t+1$.
		On another edge used by $r>0$ alternatives, the loss has mean $-r\gamma$ and range length at most one. For $r=0$ it vanishes. These estimates hold even when $\gamma>1$.
		
		\emph{Simultaneous control.}
		Fix an order of the small groups. For each row omit its own input group, if present.
		For every nonzero loss $V$ that remains,~\eqref{eq:loss-mgf} at $\theta=8\gamma$ gives
		\[
		\log\mathbb E e^{\theta V}\le-\theta\gamma+\theta^2/8=0 .
		\]
		Zero increments satisfy the same bound. Independence across groups permits~\eqref{eq:loss-max} in both orders. With $u=t/2$, the probability that some prefix or suffix on any row reaches $u$ is at most
		\[
		2n e^{-8\gamma u}=2n e^{-4t^3/d}=\frac{2n}{2n+1}<1 .
		\]
		Choose a successful tuple separately at each interior point. At the endpoints take the exact integral contributions, whose losses are zero.
		
		\emph{Switching between neighbors.}
		Switch small groups one at a time in the fixed order, then large groups, then the nonbasis part.
		The new prefix and old suffix of small groups together cost less than $2u$ on each row apart from its own small group, which costs at most $t+1$ once.
		If $J$ comprises the columns already switched from $x$ to $x'$, the change of real reference on row $a$ costs at most
		\[
		\left|\sum_{j\in J}D_{aj}(x'_j-x_j)\right|\le\|x'-x\|_1<1/100 .
		\]
		Including the large groups and the nonbasis part, the loss is below
		$2u+(t+1)+t+1/2+1/100<3t+2$.
		Hence every retained entry stays positive.
		
		Add to this finite list a common sufficiently large multiple of a sum of permitted cycles covering $A$, using zero if $A$ is empty.
		Both endpoints admit the addition by Theorem~\ref{th:integral}(1).
		Each group change is now a circulation change between positive states on the union required by Lemma~\ref{lem:mask-change}. A nonbasis change is a single path substitution in one orientation. Undo the endpoint additions by symmetry.
		The size assertion follows by cubing the lower bound on $t$ forced by $c=\Omega(\sqrt d)$.
	\end{proof}
	
	Together with Theorem~\ref{th:integral}(3), this gives the sufficient bound $\min\{U(d),c\}$ off $A$ for $d\ge1$. In particular, $n=\operatorname{poly}(d)$ gives a threshold $O((d\log d)^{1/3})=o(\sqrt d)$.
	
	\Needspace{5\baselineskip}
	\subsection{Small ranks by path rounding}
	\label{sec:grouped}
	
	Path rounding completes the proof of Theorem~\ref{th:integral}(3) with $c_*=\max\{1,\lceil d/4\rceil\}$, which is sharp for $0\le d\le4$.
	
	We use the decomposition~\eqref{eq:split-roots} and the coefficient path from Section~\ref{sub:sqrt-upper}.
	Assume both states are positive on $A$ and at least $c_*$ on every other edge.
	
	\paragraph{A sufficient walk.}
	It suffices to join $0$ to $z$ by an integer walk $w$ with unit
	coordinate steps satisfying
	\begin{equation}\label{eq:projected-walk}
		\Pi f+Mw\ge0\qquad\text{at every visit}.
	\end{equation}
	Indeed, add a common multiple of a cycle cover of $A$ to $f'$ and $g'$
	to keep $f'+Dw$ with this addition nonnegative throughout the finite
	walk. Each oriented substitution $b-a$ has disjoint input and output
	supports, since a simple alternative avoids its original edge.
	Hence $y\ge0$ and $y+b-a\ge0$ imply $y\ge a$.
	Part~1 implements every step. Unlike in Lemma~\ref{lem:mask-change},
	these individual substitutions need no extra unit on each edge.
	
	\paragraph{Rounding on a segment.}
	There are $n\le d+1\le4c_*+1$ active columns. Group them by input edge.
	Within a group of size $q$, let $u_i=x_i-\lfloor x_i\rfloor$,
	$t=\sum_i u_i$ and $k=\lceil t\rceil$. Round the $k$ largest fractions
	up and the rest down, using a fixed order for ties. Integral
	coordinates stay fixed. Write $\mathcal L=M(x-w)$ for the loss.
	At the group's input edge, if retained, its contribution is $k-t<1$.
	At every other retained row the group has only binary entries, so
	the loss is at most the sum of discarded fractions. Averaging the
	smallest $q-k$ gives
	\begin{equation}\label{eq:round-loss}
		\sum_{\text{discarded }i}u_i
		\le(q-k)t/q\le(q-t)t/q\le q/4 .
	\end{equation}
	At a row with no input group, total loss is at most $n/4<c_*+1$.
	At an input of size $p\ge1$, it is less than
	$1+(n-p)/4\le c_*+1$. Thus the integral vector $\Pi f+Mw$ is strictly
	above $-\ones$ and is nonnegative. We check this also while changing
	roundings.
	
	\paragraph{Integer crossings.}
	Subdivide at changes of floors, group ceilings or orders of fractions.
	There are finitely many pieces by linearity, and persistent ties use
	the fixed ordering. On each open piece the rounded vector is constant.
	At a breakpoint join each one-sided choice to the prescribed rounding.
	The one-sided vectors are legal by constancy on the adjacent pieces.
	
	Keep the one-sided floors initially, allowing limiting fractions in
	$[0,1]$. The selected indices are still largest and their number is
	$\lceil t\rceil$, possibly plus one when $t$ is integral. In each
	group with an extra index remove a smallest selected fraction.
	If there is exactly one singleton group, remove its extra first if
	present. Throughout these removals the input charge is at most one
	and the other bound remains $q/4$. For $p\ge2$ this gives
	$1+(n-p)/4<c_*+1$. A singleton group (one active column) contributes at most zero away
	from its own input, saving $1/4$ in the estimate. Thus if two or
	more singletons occur, each singleton input also has strict slack.
	A unique singleton has charge below one after its extra is removed.
	This covers every new state in the removal sequence.
	
	Now all limiting ones are selected and zeros unselected. Replacing
	each limiting one by zero while raising its floor by one leaves $w$
	unchanged. It remains to exchange tied fractions at the cutoff.
	Do this one pair at a time. Only the intermediate state of each
	exchange needs to be checked.
	
	\paragraph{Exchanges in a group of size two.}
	Here $k=1$. If there is a singleton, add the entering index first
	when $t>1/2$. The loss at the exchanging input is then less than
	$3/2+(n-3)/4\le c_*+1$, using the singleton saving. Other losses
	cannot increase. When $t\le1/2$, remove first. The input charge
	decreases and the discarded mass is at most $1/2$, the usual allowance.
	
	With no singleton use the cutoff $3/4$ instead. For $t>3/4$ add first,
	giving input loss less than $5/4+(n-2)/4\le c_*+1$. Otherwise remove
	first. The discarded mass is at most $3/4$, an excess of at most $1/4$.
	A different input of size $p\ge2$ then loses strictly less than
	$1+(n-p+1)/4\le c_*+1$, and a row without input loses at most
	$(n+1)/4<c_*+1$.
	
	\paragraph{Exchanges in a group of size $q\ge3$.}
	If $k-t<1/2$, add first. The input loss is less than
	$3/2+(n-q)/4\le c_*+1$. Otherwise remove first. The remaining $k-1$
	indices are still largest, so the discarded mass is at most
	\[
	\frac{(q-k+1)t}{q}\le\frac{(q-k+1)(k-1/2)}q
	\le\frac{q+1}{4}.
	\]
	The last inequality follows from $(2k-q-1)(2k-q-2)\ge0$ for
	integers $k,q$. The excess of $1/4$ is covered as above for every
	row except possibly a singleton input. Two or more singletons cover
	one another by the singleton saving.
	
	For a unique singleton rounded up with fraction $u$, the loss at
	its input is at most $1-u+n/4$. A singleton with fraction zero has
	no input charge. Thus only $0<u\le1/4$ requires an adjustment.
	In this case lower the singleton coefficient by one, perform the
	remove-first exchange, then restore the coefficient. Its input
	row gains one during the exchange. At any other row the singleton
	now contributes at most $u$. An input belonging to a different group of
	size $p\ge2$ loses strictly less than
	\[
	1+(n-1-p+1)/4+u\le c_*+1 .
	\]
	The exchanging input loses less than $1+(n-1-q)/4+u\le c_*+1$,
	since removing first decreases its charge. A row without an input
	loses at most $n/4+u<c_*+1$. These estimates include the visits just
	before and after the exchange while the singleton is lowered.
	
	At segment joints the active sets differ only on integral coordinates.
	Inserting or removing a zero fraction does not change the prescribed
	rounding. Concatenation gives the required walk and proves
	\eqref{eq:projected-walk} for the threshold $c_*$.
	
	\paragraph{Comparison with Steinitz rearrangement.}
	The weaker uniform bound $\max\{1,d\}$ needs no backtracking.
	Expand $Mz$ into a labeled list of signed columns with repetitions
	and sum $v=\Pi (g-f)$. For $v\ne0$ append $H=\|v\|_\infty$ marked
	copies of $-v/H$, as in Blondin, Mazowiecki and
	Offtermatt~\cite[preprint, proof of Lemma~4.5]{bmo-workflow}.
	For $v=0$ append nothing. All vectors have norm at most one in the
	restricted infinity norm on $\operatorname{im} M$. The sum is zero.
	For $d>0$, Steinitz's lemma~\cite{grinberg-steinitz,ew} orders the
	list with all partial sums of norm at most $d$. For $d=0$ every
	projected column vanishes and any order works.
	
	After deletion of the marks, a prefix of sum $s$ corresponds to an
	extended prefix with $j$ marks and $\|s-\alpha v\|_\infty\le d$,
	where $\alpha=j/H$ for $v\ne0$ and $\alpha=0$ otherwise.
	Thus $\Pi f+s$ lies within $d$ of $(1-\alpha)\Pi f+\alpha \Pi g$,
	giving~\eqref{eq:projected-walk} if both projected endpoints
	are at least $d$ per edge. The labels retain the original moves,
	including those with coincident or zero projections. Related
	segment estimates occur for vector addition systems~\cite{box-vas}.
	
	\subsection{Why the threshold must grow}
	\label{sub:root-lower}
	
	To prove $\vartheta(d)\ge L(d)$, we use shared edges to track simultaneous path choices and private connectors to distinguish individual paths.
	
	\begin{proof}[Proof of Theorem~\ref{th:integral}, part~4]
		Part~3 gives the upper bound. We construct an acyclic instance in
		which the lattice contains the difference of two large states, yet
		every proposed zigzag between them would force some edge below zero.
		
		\emph{The masks.}
		Fix $m\ge2$ and put $c=m-1$. Use $2m$ groups with distinct sources
		$s_i$ and sinks $t_i$. Group $i$ has a direct edge $e_i:s_i\to t_i$
		and $2m$ labeled alternative paths from $s_i$ to $t_i$, half
		labeled plus and half minus. A \emph{balanced choice} selects one
		path from each group, with exactly $m$ minus labels in total. For
		each such choice $\sigma$ create an edge $a_\sigma$ on two fresh
		vertices. Exactly the paths selected by $\sigma$ will use $a_\sigma$.
		
		To realize all $\binom{2m}{m}m^{2m}$ choices simultaneously, order
		the edges $a_\sigma$ arbitrarily. Build each labeled path by visiting
		its prescribed edges in this order. Join successive edges, as well as
		the source to the first and the last to the sink, by two-edge
		connectors, each with a fresh intermediate vertex. A topological
		ordering puts all sources first, then the ordered pairs of endpoints
		of $a_\sigma$, then all sinks, inserting each new connector vertex
		between its endpoints. Hence the graph is acyclic.
		
		Only $M_{e_i}$ is nonsingleton in group $i$. It consists of $e_i$
		and the group's own paths. Give every other edge a singleton mask.
		Two alternatives in one group are internally vertex-disjoint, since
		a choice selects just one path in that group. Thus a path in $M_{e_i}$
		cannot switch to another alternative, even at an edge shared with
		a different group. These are exactly the nontrivial path substitutions,
		and there are no cycles. One private connector edge per path gives
		an identity submatrix of $D$. Consequently $A=\varnothing$,
		$d=4m^2$, and the lattice is saturated, since $D$ has an integral
		left inverse.
		
		\emph{The endpoints.}
		Set $z_j=1$ on plus paths and $z_j=-1$ on minus paths. With positive
		parts taken coordinatewise, let
		\[
		f=c\ones+(-Dz)_+,\qquad g=c\ones+(Dz)_+ .
		\]
		Both states are at least $c$ and $g-f=Dz$. The direct edges and all
		$a_\sigma$ have value $c$ at both endpoints, by balance.
		
		\emph{An unavoidable intermediate state.}
		If the endpoints were equivalent, part~1 would give a sequence of unit
		substitutions with states $f+Dw$. Starting at $w=0$, each substitution
		changes one coefficient by $\pm1$, and the last coefficient vector
		must be $z$ by independence. Mark group $i$ when every plus coefficient
		in it is at least one. The number marked starts at zero, ends at $2m$
		and changes by at most one per step. Consider a visit with exactly $m$
		marked groups.
		
		On the direct edge of each group, nonnegativity says
		$\sum_{j\text{ in group }i}w_j\le c$. In a marked group its plus
		sum is at least $m$, so some minus coefficient is at most $-1$.
		In each unmarked group some plus coefficient is at most zero.
		Selecting these paths gives a balanced choice $\sigma$. At this visit
		\[
		(f+Dw)_{a_\sigma}
		=c+\sum_{j\text{ selected by }\sigma}w_j
		\le c-m=-1 ,
		\]
		a contradiction. This proves $\vartheta(4m^2)\ge m$.
		
		\emph{Lowering the projected rank by one.}
		Keep all the preceding masks. For every individual edge $a$ of a
		private connector, add a new reverse edge $\bar a$ with singleton
		mask and a loop $l_a$ at a fresh vertex. Give $l_a$ the mask
		$\{l_a,a,\bar a\}$. A loop may have its empty path, and its mask
		need not be connected. Only loop masks contain cycles, so there are
		no rigid catalysts. Exactly the private connector edges, their
		reverses and the new loops belong to $A$. The direct masks have not
		changed, so their alternatives are still precisely the prescribed ones.
		
		After deleting loop columns, $M$ has $4m^2$ columns and only the
		direct and balanced-choice rows. We have $Mz=0$. Conversely let $Mv=0$.
		Fix a balanced sign pattern and vary just the chosen label within one
		sign in one group. Subtracting the two equations shows that all entries
		of each sign within a group agree. The direct row forces the two
		values to be $b_i,-b_i$. Interchanging the signs of two groups $i,j$
		in a balanced pattern with opposite signs there gives
		$2(b_i-b_j)=0$. Hence
		\begin{equation}\label{eq:hidden-rank}
			\ker M=\mathbb R z,\qquad d=4m^2-1 .
		\end{equation}
		
		Use the same formulas for $f,g$ on the enlarged edge set, extending
		the path columns by zero on the new edges. Although $\Pi f=\Pi g$, every
		unit walk would still have to end with path counts $w=z$. Indeed, for
		a connector edge $a$ private to alternative $j$, the change from $f$
		to a state $y$ satisfies
		\[
		(y_a-y_{\bar a})-(f_a-f_{\bar a})=w_j.
		\]
		The only permitted cycle meeting either edge adds one to both, and
		changing the count of a loop alone leaves their difference fixed. These differences,
		one per path, also give an integral left inverse on path coefficients
		which annihilates all cycle columns. Together with the reverse and
		loop rows they recover the coefficients on the full generating family
		of path columns, two-edge cycles and loops. Thus the full relation
		lattice is saturated.
		
		The marked-group argument still applies. A cycle or loop operation
		changes neither the marks nor any direct or balanced-choice row.
		At a visit with exactly $m$ marks the same choice forces a negative
		entry. Therefore
		\[
		\vartheta(4m^2-1)\ge m>
		\left\lfloor\sqrt{4m^2-1}/2\right\rfloor\qquad(m\ge2).
		\]
		In particular, an entry bound of one fails at rank $15$. The formula
		$\max\{1,\lfloor\sqrt d/2\rfloor\}$ fails at infinitely many ranks.
		
		\emph{All ranks.}
		For the lower bound one, take parallel edges $e,a:u\to v$ and
		$b:v\to u$ with $u\ne v$. Only $M_e$ is nonsingleton and contains
		all three edges. The alternative $a$ rules out a rigid catalyst and
		$A=E_G$. The cycle $e+b$ belongs to the lattice, yet zero is isolated,
		since every column has nonzero boundary and is nonnegative.
		
		To raise any example's rank by one, adjoin an isolated pair of
		parallel edges $p,q$ directed the same way on new vertices. Let $M_p$
		be the pair and $M_q$ a singleton. This adds one independent projected
		difference. Extend both states by equal entries at the proposed
		threshold. The disjoint masks ensure that projection of a zigzag
		to the original component or components is still a zigzag.
		For $d\ge15$ put $m=\lfloor\sqrt{d+1}/2\rfloor$ and pad the
		rank-$(4m^2-1)$ instance with $d+1-4m^2$ pairs. The rank-zero
		example covers smaller ranks. This proves~\eqref{eq:root-order}.
		Since $L(d)>R-1$ and $\lceil R\rceil+6<R+7$, it also gives
		\eqref{eq:leading}. Finally $U(d)=1$ for $0\le d\le4$.
	\end{proof}
	
	\paragraph{What the bounds measure.}
	The estimate is uniform over masks of a given projected rank. A graph
	consisting only of the parallel pairs above has threshold zero,
	since each pair can transfer its entire total to the second edge.
	At rank $15$, we have $2\le \vartheta(15)\le4$.
	The next subsection proves $\vartheta_{\rm sep}(15)=2$. Table~\ref{tab:root}
	compares the estimates. The lower bound is expressed in the projected rank, the parameter that governs the threshold.
	
	\begin{table}[htbp]
		\centering
		\caption{Uniform thresholds by projected rank. The last row is the
			lower bound in~\eqref{eq:root-order}. For separated inputs this row is exact at positive ranks. At rank zero their threshold is zero, whereas the general threshold is one.
		}\label{tab:root}
		\small
		\begin{tabular}{@{}lrrrrrrrr@{}}
			\toprule
			Projected rank $d$ & 0 & 4 & 5 & 15 & 35 & 100 & $10^4$ & $10^6$\\
			\midrule
			Deterministic $K(d)$ & 1 & 2 & 3 & 4 & 6 & 10 & 100 & 1,000\\
			Combined $U(d)$ & 1 & 1 & 2 & 4 & 6 & 10 & 56 & 506\\
			Lower bound & 1 & 1 & 1 & 2 & 3 & 5 & 50 & 500\\
			\bottomrule
		\end{tabular}
	\end{table}
	
	\paragraph{Related results.}
	For real-equivalent integral states satisfying the hypotheses of
	Theorem~\ref{th:integral}(3), Theorems~\ref{th:interior}(2)
	and~\ref{th:posets}(2) identify the remaining obstruction as the
	torsion class of $g-f$ in $Z_G^{\ZZ}/\Lambda_{\mathcal M}$.
	Comparison digraphs of posets satisfy the hypothesis on catalysts
	because they are acyclic.
	
	For connections between lattice walks and primary decomposition see~\cite{diaconis}.
	For saturation of binomial ideals see~\cite{eisenbud}.
	For discrete reaction networks whose reaction vectors admit a strictly positive integer dependence, Paulev\'e, Craciun and Koeppl~\cite[Corollary~4.3]{pck} show that reachability persists under a common nonnegative integral downward translation of both endpoints, provided both translated endpoints remain above a fixed coordinatewise threshold.
	In a structurally reversible Petri net with states, Leroux~\cite[Lemma~5]{leroux} fixes a flow function on a set of coordinates. If the endpoints agree there with the values prescribed at their respective control states and are sufficiently large elsewhere, reachability follows when their difference is a path displacement between those states plus an element of the group generated by cycle displacements. Kahle, Rauh and Sullivant~\cite{krs}
	study connectivity of lattice fibers under conditions on margins.
	Here Theorem~\ref{th:integral} gives a uniform threshold in terms of the projected rank $d$. The coefficient $1/2$ comes from balancing the loss on each input
	against the aggregate output loss in~\eqref{eq:reserve-cost} and
	from realizing all balanced choices while excluding additional paths.
	The common intermediate tuple in~\eqref{eq:common-reserve} lets us
	apply the probabilistic estimates to connectivity.
	
	\Needspace{8\baselineskip}
	\subsection{An exact threshold for separated inputs}
	\label{sub:separated}
	
	For separated inputs, the threshold is $L(d)$ for $d\ge1$ and zero for $d=0$.
	
	\begin{proof}[Proof of Theorem~\ref{th:integral}, part~5]
		Both constructions in Section~\ref{sub:root-lower} have separated
		inputs, and disjoint parallel pairs preserve the property. They give
		the claimed lower bound for $d\ge15$. For a lower bound of one at
		rank one, take parallel edges $e,a$ and a disjoint directed two-edge
		cycle. Only $M_e$ is nonsingleton and contains all four edges. This
		instance has separated inputs, projected rank one and no loops. Zero
		is isolated although the cycle is in the lattice. Padding gives the
		same lower bound at every positive rank.
		
		At rank zero there is no nonloop input with a simple alternative,
		since its retained input row would be nonzero. Hence every mask
		containing a cycle belongs to a loop, by the exclusion of rigid
		catalysts. A loop unit is equivalent to zero by part~1. We may create
		a loop unit, add a cycle in its mask and remove the unit in any context.
		Thus all permitted cycles can be added freely. Two states differing by
		a signed sum of cycles admit a common enlargement, even from zero.
		This proves the rank-zero assertion.
		
		Now let $d\ge1$, $c=L(d)$ and $m=c+1$, so $d+1<4m^2$.
		Assume both endpoints are at least $c$ and their difference belongs
		to the full lattice. Use~\eqref{eq:split-roots} and the real path of
		Section~\ref{sub:sqrt-upper}. On each segment group the at most $d+1$
		active columns by input. For an active group of size $q$ put
		\[
		b_q=\max\{\varepsilon,\,1-(m-\varepsilon)/q\},
		\qquad w_j=\lceil x_j-b_q\rceil
		\]
		for its columns $j$. Take inactive coefficients exactly. We may choose
		one $0<\varepsilon<1$ so $\sum_i b_{q_i}<m$ on every segment.
		Indeed at $\varepsilon=0$ the sum is bounded by
		$\sum_i q_i/(4m)\le(d+1)/(4m)<m$, and there are finitely many
		segments. Also $0<b_q<1$ and $q(1-b_q)\le m-\varepsilon$.
		
		Each retained input loses at most $q(1-b_q)<m$, since no other
		group supplies it. On any other retained row each group contributes
		at most $b_q$ to the loss, since the row occurs in at most one of
		its alternatives. All retained entries are therefore strictly greater
		than $c-m=-1$ and hence nonnegative by integrality.
		
		At a change of ceilings, both one-sided choices and the prescribed
		value obey $-b_q\le w_j-x_j\le1-b_q$. Join them one coordinate
		at a time, retaining the same bounds. Constant entries require no
		switch. At a segment joint use the basis alone as an intermediate
		active set. The one additional index of either segment is integral
		there and stays exact. Dropping it can only decrease the group's
		$b_q$, so the basis-only rounding dominates the prescribed rounding
		on either side. Move monotonically between them. Every retained row
		has just one sign among its nonzero entries by separation. Its value
		therefore stays between the two endpoint values of this switch.
		At $0,z$ all contributions are exact.
		
		This gives a finite unit walk from $0$ to $z$ with nonnegative
		retained states. A common multiple of the cycle cover makes the full
		walk nonnegative. Every step is legal by disjointness of the input
		and output of a simple alternative. Undo the endpoint additions.
	\end{proof}
	
	\subsection{Integral equivalence with fixed catalyst values}

	A rigid catalyst $e$ is \emph{fixed} if every admissible integral step preserves $x_e$ for every state $x$.
	
	By rigidity and Proposition~\ref{prop:mask-compose}, this holds precisely when $e$ lies on no directed cycle in $M_e$ and $e\notin J_a(E_G)$ for every $a\ne e$.
	
	\begin{theorem}[A lattice on each fixed fiber]\label{th:frozen}
		Suppose every rigid catalyst is fixed or lies on a cycle of its own mask. Let $F$ consist of the fixed catalysts. Replace $M_e$ by the singleton edge mask for $e\in F$, leaving the other masks unchanged. Denote this family by $\mathcal N$, and its cycle edge set and projected rank by $A_0,d_0$.
		For a vector $a\in\ZZ_+^F$ define
		\[
		\Lambda(a)=\Lambda_{\mathcal N}+
		\sum_{e\in F} a_e\,\operatorname{span}_{\ZZ}
		\{\chi_C:C\text{ a simple directed cycle in }M_e\}.
		\]
		Integral equivalence is decidable for all states. Equivalent states agree on $F$. For states $f,g$ with $f|_F=g|_F=a$, with entries at least one on $A_0$ and at least $U(d_0)$ on $E_G\setminus(A_0\cup F)$, one has
		\[
		f\sim_{\mathcal M}g\quad\Longleftrightarrow\quad g-f\in\Lambda(a).
		\]
		The structural hypotheses and the large-state criterion are testable in polynomial bit complexity for explicit masks and binary states.
	\end{theorem}
	
	\begin{proof}
		On the fiber $X_a=\{x:x|_F=a\}$, each integral $\mathcal M$-step is an $\mathcal N$-step followed by additions of $a_e\chi_C$.
		Indeed, each column at $e\in F$ is the identity column plus a sum of cycles in $M_e$, and the fixed coordinates never change.
		Every $\mathcal N$-step is allowed by $\mathcal M$, and each scaled addition uses just one modified column. This proves necessity.
		
		Theorem~\ref{th:integral}, parts~1--3, applies to $\mathcal N$.
		In the free commutative monoid $\ZZ_+^{E_G}$, adjoin to the relations of part~1 for $\mathcal N$ the relations $0\sim a_e\chi_C$ for $e\in F$ and simple directed cycles $C$ in $M_e$.
		Both sides agree on $F$ by fixedness, so derivations starting in $X_a$ stay there.
		On $X_a$ each added relation in context is a step or its reverse.
		By the preceding decomposition the congruence therefore restricts to integral equivalence on $X_a$.
		The word-problem argument of part~2 gives decidability.
		
		For sufficiency in the stated range, split the added generators by sign to obtain nonnegative sums $P,Q$ of scaled cycles with
		$(g+Q)-(f+P)\in\Lambda_{\mathcal N}$. Both enlarged states remain in the fiber.
		To apply part~3 even when some $a_e$ vanish, delete $F$ and restrict the remaining masks.
		By fixedness no other feasible column uses $F$, so no remaining path or cycle is lost.
		In particular, each remaining rigid catalyst retains a cycle through it in its own mask.
		The singleton columns at $F$ contribute no generator.
		Restriction thus identifies $\Lambda_{\mathcal N}$ with the reduced lattice and deletes only zero rows from the projected path differences, preserving $d_0$.
		The remaining coordinates meet the bounds of part~3. Extend the resulting zigzag by the identity on $F$ and undo the endpoint additions.
		
		For the complexity assertion, test rigidity by deleting the given edge and testing reachability. Use~\eqref{eq:maskedges} to test fixedness. For each $e\in F$ restrict $M_e$ to edges on directed cycles. The integer circulation lattice there is generated by directed cycle indicators. Indeed, adding a sufficiently large multiple of a sum of directed cycle indicators covering those edges makes any signed integral circulation nonnegative, and both nonnegative circulations decompose into directed cycles. A fundamental cycle basis therefore suffices. Scale it by $a_e$ (omitting zero generators) and append it to the generators for $\Lambda_{\mathcal N}$ from Theorem~\ref{th:interior}. Integer normal forms give the membership test with polynomial bit cost.
	\end{proof}
	
	For Corollary~\ref{cor:mask-congruence}, the lattice on the fiber with first coordinate $n$ is $n\ZZ(0,1,1)$. Here two nonnegative integral states on the same fiber are equivalent exactly when their difference belongs to this lattice, since the smaller state can be increased directly by the required multiple.
	
	\Needspace{8\baselineskip}
	\subsection{Acyclic dependencies among catalysts}\label{sec:catalyst-dag}
	
	A rigid catalyst outside every directed cycle of its own mask can still receive contributions from other columns. Its current value then determines how many copies of a cycle it can add. We show that the gcd of its attainable values suffices when these dependencies are acyclic.
	
	Let $I$ be the set of these rigid catalysts. For $i\in I$ let $\mathcal C_i$ be the set of simple directed cycle indicators in $M_i$. On $I$ draw $i\to j$ if $C_j=1$ for some $C\in\mathcal C_i$. In particular $C_i=0$ for all $C\in\mathcal C_i$.
	Write $\sim$ for integral generated equivalence. Replace the masks at $I$ by singletons and denote the resulting equivalence by $R$.
	By Theorem~\ref{th:integral}(1), $R$ is an additive congruence with the stated path and cycle generators. Each generator changes any coordinate in $I$ by at most one.
	
	For $a\in\ZZ_+^I$ let $R_a$ be the additive congruence obtained from $R$ by adjoining the relations $0\equiv a_i C$ for $i\in I$, $C\in\mathcal C_i$. Put
	\[
	g_i(x)=\gcd\{u_i:u\sim x\},\qquad g(x)=(g_i(x))_{i\in I}.
	\]
	We take $\gcd\{0\}=0$ and $0\mid b$ exactly when $b=0$.
	
	\begin{theorem}[Integral equivalence with acyclic dependencies]\label{th:catalyst-dag}
		If the dependency digraph on $I$ is acyclic, then $g(x)$ is computable and
		\[
		x\sim y \quad\Longleftrightarrow\quad
		g(x)=g(y)=g\ \text{ for some }g\ \text{ and }\ x\,R_g\,y .
		\]
		In particular integral equivalence is decidable, including when $I$ consists of a single catalyst whose value can change.
	\end{theorem}
	
	\begin{proof}
		\emph{Elementary moves.}
		In addition to the generators of $R$ in arbitrary nonnegative contexts, allow both orientations of
		\begin{equation}\label{eq:scaled-move}
			u\longmapsto u+u_iC\qquad(i\in I,\ C\in\mathcal C_i).
		\end{equation}
		Each forward move is a legal step. Conversely, in an integral step the column at $i\in I$ is its identity column plus a sum of these cycles by rigidity and integral flow decomposition.
		Perform all such additions in reverse topological order. No multiplier has changed when used, since additions at $i$ affect only later indices of $I$. Apply the reduced step to the original state in the additive context of the accumulated additions, using $R$. This gives the full image.
		
		If $x\,R_a\,y$, then
		\begin{equation}\label{eq:catalyst-pad}
			x+P\,R\,y+Q,
		\end{equation}
		where $P,Q$ sum the formal additions and removals of $a_iC$, respectively.
		Indeed, pad each step by the unused additions and past removals. Formal steps become equalities, and the other steps remain valid by additivity. Keep the label $(i,C)$ even when two cycle vectors coincide.
		
		\emph{Computing the gcds.}
		Start with $a_i=x_i$. Repeat the following updates until none changes $a$.
		\begin{enumerate}
			\item For every arrow $j\to i$, set $a_i\gets\gcd(a_i,a_j)$.
			\item Set $a_i\gets1$ if the $R_a$-class of $x$ contains a state enabling an $R$-generator that changes $i$.
		\end{enumerate}
		Each zero can become positive only once, and positive entries change only to proper divisors.
		For the second update test both sides $p$ of each relevant generator. To decide whether $x\,R_a\,y$ and $y\ge p$ for some $y$, adjoin two fresh symbols $s,t$ and the single relation $s+p=t+p$. Test $s+x=t+x$ by the commutative monoid word problem as in Theorem~\ref{th:integral}(2)~\cite{mayrmeyer}. Exactly one of the two symbols occurs, with multiplicity one, throughout a derivation. Its first change witnesses the required state. Conversely, reach that state, change the symbol and retrace the derivation.
		
		Write $g=g(x)$. On every arrow $j\to i$, applying~\eqref{eq:scaled-move} with a cycle containing $i$ at an attainable state $u$ changes $i$ by $u_j$. Thus $g_i\mid g_j$. Initially $g_i\mid a_i$ for every $i$, and the arrow updates preserve this.
		
		To justify the second update, follow a zigzag from $x$ starting instead at $x+v$, $v\ge0$. At each original state $u$ let $v$ denote the current excess. Translate $R$-moves, perform forward moves~\eqref{eq:scaled-move} and skip reverse moves~\eqref{eq:scaled-move}. The excess increases respectively by $0$, $v_iC$ and $u_iC$, since $C_i=0$.
		If $g_j>0$, follow a zigzag from $x$ to a state with positive $j$-coordinate and back, inserting arbitrarily many additions at that visit. Concatenating such excursions gives an attainable state dominating $x$ plus any prescribed finite sum of cycles from indices with positive gcd.
		
		Suppose $x\,R_a\,y$ and $y$ enables a generator changing $i$.
		In~\eqref{eq:catalyst-pad} every positive summand of $P$ has $a_j>0$, hence $g_j>0$ by divisibility. Thus $x\sim x+P+v$ for some $v\ge0$, and
		$x+P+v\,R\,y+Q+v$.
		There the same generator changes $i$ by one in absolute value, forcing $g_i=1$.
		
		At termination, induction along any zigzag of elementary moves from $x$ gives $x\,R_a\,u$ and $a_i\mid u_i$ at every visited state $u$.
		Indeed an enabled $R$-generator changing $i$ forces $a_i=1$.
		A move at $j$ in either direction uses an unchanged multiple of $a_j$, and $a_i\mid a_j$ for every affected $i\in I$. Thus the move belongs to $R_a$ and preserves divisibility. We obtain $a_i\mid g_i$ as well, proving $a=g$ and the forward implication of the theorem.
		
		\emph{Realizing the formal additions.}
		Suppose $g(x)=g(y)=g$ and $x\,R_g\,y$. In~\eqref{eq:catalyst-pad} denote the coefficients of each labeled cycle in $P,Q$ by $p_{i,C},q_{i,C}$, including the factors $g_i$.
		At $x$, for each $g_i>0$ choose finitely many attainable positive $i$-values with gcd $g_i$. Successive strict gcd reductions give such a finite list.
		Their additive monoid $S_i^x$ contains every sufficiently large multiple of $g_i$. Indeed, after division by $g_i$ the residues modulo any positive generator form a submonoid of a finite cyclic group, hence a subgroup. The gcd is one, so all residues occur, and the generator can be added repeatedly. For $g_i=0$ set $S_i^x=\{0\}$.
		
		Fix a zigzag from $x$ back to $x$ visiting the chosen witnesses in reverse topological order, concatenating excursions through $x$. For any prescribed $k_{i,C}\in S_i^x$ we can reach a state
		\[
		x+\sum_{i,C}(k_{i,C}+b^x_{i,C})C,
		\]
		where $b^x_{i,C}$ is a nonnegative multiple of $g_i$ depending only on choices at strictly earlier indices in topological order.
		
		For each label $(i,C)$, fix in advance a decomposition of every $k_{i,C}\in S_i^x$ into witness values, depending only on that amount. Insert the corresponding additions at the designated visits. Start with excess zero. Follow the original zigzag as before, except that a reverse move at $i$ is executed when $v_i=0$ and skipped otherwise. When executed it is legal because the multiplier is unchanged and the other coordinates have only increased.
		By induction along the zigzag, $v_i$ depends only on insertions at earlier indices, since only these can propagate excess to $i$. At a designated visit to $i$ we therefore have $v_i=0$, as all previous insertions were at later indices or at $i$ itself.
		The extra coefficients at $i$ arise from forward moves contributing $v_i$ and skipped reverse moves contributing $u_i$. Both are multiples of $g_i$, since $u$ and $u+v$ are attainable from $x$. The decision to skip also depends only on earlier choices. This proves the assertion.
		
		\emph{Matching the two endpoints.}
		Use the same construction at $y$. In forward topological order the two extras at $i$ are already determined. For each label choose a common nonnegative multiple $h_{i,C}$ of $g_i$ large enough that
		\[
		p_{i,C}+h_{i,C}-b^x_{i,C}\in S_i^x,\qquad
		q_{i,C}+h_{i,C}-b^y_{i,C}\in S_i^y .
		\]
		When $g_i=0$ all these coefficients are zero. Use the two differences as the prescribed amounts at $x$ and $y$. With $H=\sum_{i,C}h_{i,C}C$ this yields
		\[
		x\sim x+P+H\,R\,y+Q+H\sim y .
		\]
		The middle relation follows from additivity of $R$.
		The decision procedure computes both gcd vectors and tests $R_g$ by the same finite presentation method. It need not construct the witnessing zigzags.
	\end{proof}
	
	\paragraph{Why both gcd vectors are needed.}
	Take $e:a\to b$, $f:b\to c$, $h:a\to c$ and $q:c\to a$ with $M_e=\{e,h,q\}$, $M_h=\{h,e,f\}$ and the other masks singletons. Only $e$ belongs to $I$.
	For $x=\mathbf e_h+\mathbf e_q$, replacing $h$ by $ef$ gives $g_e(x)=1$. Hence $x\,R_{g(x)}\,0$. Yet zero is isolated because every admissible column is nonnegative and nonzero on this loopless graph. Thus $g_e(0)=0$ and $x\not\sim0$.
	
	\paragraph{What fails with cyclic dependencies.}
	Take disjoint directed two-cycles $(i,i')$ and $(j,j')$, with $M_i=\{i,j,j'\}$, $M_j=\{j,i,i'\}$ and singleton masks on the reverse edges. A single matrix adding the other cycle in each of columns $i,j$ doubles the all-ones state. But $R$ is equality and each individual move~\eqref{eq:scaled-move} preserves the gcd of the two catalyst values in either direction. Thus these moves cannot realize the simultaneous step.
	
	\subsection{Comparison with directed homologies}
	\label{sub:directed-homologies}
	
	An incidence morphism maps cycles to cycles. To induce a map on pouring homology, it must send every source relation to a target relation.
	
	\begin{proposition}[Functoriality of pouring homology]
		\label{prop:functor-gp4}
		\leavevmode
		\begin{enumerate}
			\item \emph{Relation-preserving morphisms.}
			For an integral incidence morphism $(p,T)$, the induced cycle map descends to pouring homology exactly when $T(\Lambda_A)\subseteq\Lambda_B$.
			Over $\RR$ the condition is $T(W_A)\subseteq W_B$.
			The corresponding relation-preserving morphisms form categories, and the quotient maps are functorial.
			
			\item \emph{Graph homomorphisms.}
			Edge-to-edge graph homomorphisms induce homomorphisms of the unrestricted path-relation quotients over $\ZZ$ and $\RR$, preserving composition.
			
			\item \emph{Path homomorphisms.}
			Arbitrary path homomorphisms need not induce such maps.
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}
			\item \emph{Relation-preserving morphisms.}
			Incidence gives $T(Z_A)\subseteq Z_B$.
			A quotient map $[z]\mapsto[Tz]$ is well defined precisely when each defining relation maps to a relation.
			The condition is preserved by identities and composition.
			The same argument applies to integral lattices and real spans, also with masks if the inclusion is written $T(\Lambda_{\mathcal M_A})\subseteq\Lambda_{\mathcal M_B}$ or $T(W_{\mathcal M_A})\subseteq W_{\mathcal M_B}$, respectively.
			
			\item \emph{Graph homomorphisms.}
			An edge-to-edge graph homomorphism sends a path or cycle to a walk of the corresponding	endpoints.
			Decomposing the traversal counts of a walk into a simple path and directed cycles (or cycles only when endpoints coincide) shows that each relation generator maps to a relation.
			Thus the induced cycle map descends.
			Identities and composition follow from the chain maps.
			
			\item \emph{Path homomorphisms.}
			For failure, send the three edges of the acyclic triangle with shortcut to a directed diamond.
			The two successive edges map to one branch and the shortcut to the other branch.
			The triangle relation maps to the difference of the two diamond branches.
			The diamond has no cycles directed consistently and no edge-parallel alternative paths, so its relation module is zero while its cycle
			space is one-dimensional.
			This image does not vanish in the quotient.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	On poset comparison digraphs, pouring homology agrees in degree one with reachability and path homology~\cite{simplicial,reachability,muranov}.
	For the directed diamond, the reachability order has a least element, so its order complex is contractible.
	Its first path homology also vanishes.
	The difference of its two allowed two-paths has boundary equal to the cycle around the diamond~\cite{pathhomology}.
	Its pouring homology, however, is one-dimensional.
	
	The support closure cannot be dropped from the invariant for states with zero coordinates.
	Take edges $u\to m$, $m\to w_1\to v$, $m\to w_2\to v$ and $u\to v$.
	The shortcut relations span the cycle space.
	Yet the unit flow on either	branch from $m$ to $v$ has a singleton equivalence class.
	Its two edges admit no alternative paths, and the missing edge $u\to m$ prevents reverse activation of the shortcut.
	The support $S$ is therefore closed and	$W_S=0$.
	The two flows are inequivalent, although their difference lies in $W_G$.

	\Needspace{10\baselineskip}
	\section{Discussion and open questions}
	\label{sec:end}

	For signed chains with unrestricted supports, each intermediate cycle space must accommodate the distinctions that the cumulative vertex assignment erases from the boundary. A prescribed endpoint determines which of those distinctions must survive. Its rank alone does not determine whether it factors through the chain.
	
	Weighted routes impose a further restriction. In Example~\ref{prop:same-records}, the first pours have the same kernel and the same attainable states. The first record already gives the target shares. For the second, the load on $H_{k+1}$ would have to split among $k$ destinations. Replacing that path by one edge restores exact continuation without changing the first route matrix.
	
	Exact recovery also differs from stable recovery. In Figure~\ref{fig:opening}, draw the entire first edge and a fraction $\lambda<1$ of the second. The residual state and the received increment together determine the input in both constructions. As $\lambda\uparrow1$, the optimal direct inverse stays bounded, whereas the inverse through $H$ has norm asymptotic to $\sqrt{2}/(1-\lambda)$ (Proposition~\ref{prop:stable-opening}).
	
	\Needspace{20\baselineskip}
	\paragraph{Choosing a state test.}
	All tests assume nonnegative states on the same graph, fixed vertices and no shared capacities.
	One-step and mutual reachability use unrestricted masks.
	Zigzag tests allow a separate mask for each column (Definition~\ref{def:homology}).
	
	\begin{center}
		\small
		\renewcommand{\arraystretch}{1.22}
		\begin{tabular}{@{}p{.25\linewidth}p{.475\linewidth}p{.18\linewidth}@{}}
			\toprule
			Question & Criterion & Results \\
			\midrule
			One step, real &
			Equal boundaries, the zero condition and all directed path-metric inequalities. &
			Theorem~\ref{th:stateorder}\\
			Mutual, real or integral &
			Compare ordered totals and the zero flag over the reals. Compare ordered multisets and the generated monoid over the integers. &
			Corollary~\ref{th:state-mutual},\newline Theorem~\ref{th:int-state}\\
			Zigzag, real &
			Equal support closures and membership of the difference in $W_S$. &
			Theorem~\ref{th:interior}\\
			Zigzag, integral &
			Equal closures and membership in $\Lambda_S$ are necessary. For large states the exact test uses $\Lambda_{\mathcal M}$ when each rigid catalyst lies on a cycle of its own mask, and $\Lambda(a)$ on the fixed fibers of Theorem~\ref{th:frozen}. &
			\raggedright\arraybackslash Theorems~\ref{th:interior}, \ref{th:integral}, \ref{th:size-bound} and~\ref{th:frozen}\\
			Zigzag, integral with acyclic catalyst dependencies &
			Compare both gcd vectors. If equal to $g$, test the congruence $R_g$ at any state size. &
			Theorem~\ref{th:catalyst-dag}\\
			
			\bottomrule
		\end{tabular}
	\end{center}
	
	\subsection{Open questions}
	
	\paragraph{Minimum repair for general records.}
	Theorem~\ref{th:repair-dp} handles Blackwell-equivalent records. For arbitrary records, Theorem~\ref{th:general-budget} gives a $2^{O(h+r)}\operatorname{poly}(L)$ test when the replaced rows must be independent. Can we remove the factor $b^h$ from the unrestricted algorithm when the number $b$ of destinations is unbounded?
	
	\paragraph{Optimal recovery near complete depletion.}
	Proposition~\ref{prop:stable-opening} gives the optimum for Figure~\ref{fig:opening}. Deciding whether the stability bound is attained is NP-complete even for a common draw fraction (Theorem~\ref{th:stable-paths}). For which graph classes can $s_\Lambda(T)$ be maximized efficiently over nonnegative amount-preserving transfers with prescribed vertex maps, fractions and positive weights?
	
	\paragraph{Deterministic kernel recognition.}
	Can we replace the randomized test of Corollary~\ref{cor:kernel-test} by a deterministic polynomial-time algorithm when the feasible directions have no rank-one spanning family as in Proposition~\ref{prop:rank-one}?
	
	\paragraph{When do direct tests suffice?}
	For unrestricted masks, Proposition~\ref{prop:route-test} characterizes equality between the minimum chain loss and the largest direct spill by inequalities over edge subsets. Can we recognize equality from the directed routes without enumerating these subsets or solving the full block rank problem? The forest condition in Theorem~\ref{th:bounds} gives one sufficient test.
	
	\paragraph{Shared storage limits.}
	For $T\ge0$ and $c\ge y$, a pour fits all $0\le x\le w$ exactly when $Tw\le c-y$. With explicit rational constraints, Proposition~\ref{prop:convex} reduces optimal loss to the generic rank of~\eqref{eq:block}. Homogenization preserves which minors vanish identically, reducing the rank computation to Edmonds' symbolic rank problem~\cite{edmonds67} in commuting variables (see Hirai et al.~\cite[Section~1]{hirai-et-al}).
	Can we construct optimal factors deterministically in polynomial time under these limits when the column cycle spaces differ and Proposition~\ref{prop:rank-one} does not apply?
	
	\paragraph{What is the exact integral threshold?}
	Is $\vartheta(d)=L(d)$ for every $d$? Theorem~\ref{th:integral} establishes equality for $d\le4$ and, under separation, for all positive ranks. At rank $15$ we have $2\le\vartheta(15)\le4$, whereas $\vartheta_{\rm sep}(15)=2$.
	The construction in Section~\ref{sub:root-lower} uses one shared edge per balanced choice. Theorem~\ref{th:size-bound} rules out square-root growth for polynomially many edges. What is the sharp bound in terms of both $d$ and $|E_G|$?
	
	\paragraph{Interactions between catalysts.}
	Theorems~\ref{th:frozen} and~\ref{th:catalyst-dag} give decision procedures for fixed values and acyclic dependencies. Is integral equivalence decidable when the dependency digraph contains a directed cycle? The two-cycle example in Section~\ref{sec:catalyst-dag} shows why simultaneous additions must be considered.
	
	\paragraph{Frobenius error along a chain.}
	In the subspace problem of Proposition~\ref{prop:schubert}, the invariant case of Proposition~\ref{prop:flag-cost} includes the equal kernels of Section~\ref{sec:frobenius}. For rational input, can the minimum still be approximated to prescribed additive accuracy in polynomial time when $\Pi_K T^\top T|_K$ does not preserve every intermediate kernel, where $K=K_{m-1}$?

	\section{Declaration of generative AI use}
	The authors used OpenAI's ChatGPT and Anthropic's Claude for mathematical exploration, literature searches, reference checks and manuscript preparation.
	They used OpenAI Codex for proof development, mathematical and bibliographic checks, manuscript editing and computational verification.
	The authors take responsibility for the mathematics, references, originality and all other content of the manuscript.

	\appendix
	\Needspace{12\baselineskip}

	\section{Computational checks}
	\label{sec:checks}
	
	\begingroup\small
	Item~11 verifies the two numerical inequalities in the proof of Lemma~\ref{lem:profiles}. The other checks test finite instances. The ancillary files provide one script per item (\texttt{check01.py} through \texttt{check18.py}) and \texttt{run\_all.py} for the full set. We used exact arithmetic in Python~3.12.16, with SymPy~1.14.0 for item~18 only.
	
	\begin{enumerate}
		\item For Corollary~\ref{cor:observed}, we use the six arcs between distinct vertices of $\{0,1,2\}$, a second arc $0\to1$ and a loop at $2$.
		We take source $0$, sink $0$ or $1$, edge weights in $\{1,2\}$ and amounts $j/2$ for $1\le j\le6$.
		We enumerate positive solutions on all supports with independent columns in the augmented incidence matrix.
		Three edges suffice since the matrix has rank at most three.
		All $22{,}272$ vertices, counted across instances, pass the cycle-rank test and match an explicit path mixture or path plus cycle.
		
		\item For every loopless simple digraph on three or four labeled vertices with at least as many arcs as vertices, we test for a Hamiltonian cycle by enumerating cyclic orderings. We compare the result with the test given by Theorem~\ref{th:contract} in the reduction of Theorem~\ref{cor:fixed-recovery}.
		We enumerate all retained subsets of $n$ arcs and test reachability within the central region.
		The tests agree on all $3{,}839$ digraphs, including $1{,}209$ positive cases.
		
		\item In Proposition~\ref{prop:cover-realize}, we take $2\le s\le4$, uniform $p$ and $q$ proportional to $(1,\ldots,s)$.
		For every labeled conflict graph and every replacement set, we enumerate the destinations of the retained optional paths and reject shared-level collisions.
		The first path has a private level, so its optimum can be evaluated separately.
		The resulting error agrees with Corollary~\ref{cor:repair-error} in all $2{,}192$ cases.
		
		\item Separately, for $2\le s\le5$, we take $p$ uniform or proportional to $(1,\ldots,s)$ and $q$ proportional to $(a,1,\ldots,1)$ for $a=1,2,3$.
		We enumerate independent sets of retained optional paths and compare the resulting error with the minimum cover formula.
		All $406{,}368$ comparisons agree over $67{,}728$ replacement sets on $1{,}098$ labeled graphs, including the criterion for zero error.
		
		\item For $2\le s\le5$, we normalize every vector in $\{1,\ldots,5\}^s$, counting proportional vectors separately.
		For each vector, we compute both cover minima on all labeled graphs by enumeration of inclusion-minimal covers.
		For all $3{,}241{,}050$ graph and weight pairs the bound in~\eqref{eq:uniformity} holds, and each prescribed extremal clique attains equality.
		\item For Theorem~\ref{th:count}, we take two inputs, two destinations and $1\le m\le4$.
		We take all binary matrices with no zero column and divide each column by its sum to obtain $M$.
		For each column sum $d$, we enumerate target columns $(u,d-u)^\top/d$ for $0\le u\le d$ integral.
		We test both distinct levels with complete lists and alternating levels with the second destination missing the second level, with and without injectivity. Algorithm~1 agrees with direct enumeration in all $10{,}492$ cases.
		
		\item With two inputs and two paths at each of the next two stages, we take internal level sets from $\{1/3,2/3\}$, nonempty on intermediate paths.
		We use all column-stochastic $M,Y$ with entries in $\{0,1/2,1\}$.
		For both assignment conventions, we enumerate all vertex maps including the terminals, test segment lengths and check the product on every receiving edge.
		The counts agree with Algorithm~1 in all $23{,}328$ instances, of which $1{,}714$ are positive.
		In Example~\ref{prop:same-records} with $k=2$, exactly $27$ of the $11^5$ maps pass the segment tests, yielding two and zero exact continuations, respectively.
		
		\item For the projective plane in Section~\ref{sec:poset-check}, we construct a spanning forest greedily in lexicographic order of the pairs of face strings.
		Projection onto nonforest edges gives a $60\times60$ triangle-boundary matrix of absolute determinant two.
		The indicated cochain vanishes modulo two on all triangle boundaries and pairs to one with $z$.
		
		\item For Theorem~\ref{th:integral}, we use parallel edges $e,a:u\to v$ and edges $b:v\to u$, $t:v\to w$, $s:u\to w$. The only nonsingleton masks have edge sets $\{e,a,b\}$ for $e$ and $\{s,e,t\}$ for $s$.
		Only $M_e$ contains cycles, and $a$ is an alternative to $e$.
		Here $\beta_G=3$, $r=2$, $A=\{e,a,b\}$ and $r_0=1$.
		The substitutions $e\mapsto a$, $s\mapsto e+t$ and the cycle $e+b$ generate the full cycle lattice, as their displacements on the nonforest edges $e,b,s$ have determinant $\pm1$.
		We test zigzags using the two whole-column path maps and the two maps adding $e+b$ or $a+b$ to column $e$, fixing all other columns in each map.
		With all intermediate states confined to $\{0,\ldots,8\}^5$, these maps connect exactly the equal-boundary pairs among all $29{,}403$ unordered distinct pairs from $\{1,2,3\}^5$, including $1{,}107$ equal-boundary pairs.
		
		\Needspace{8\baselineskip}
		\item For Lemmas~\ref{lem:mask-change} and~\ref{lem:circ-box}, we use the direct edge $st$ and the paths $suwt,svwt,suvwt,svuwt$ in its mask, where consecutive letters denote directed edges.
		With $m=2$, $q=4$ and $b_q=3/5$, we test all $625$ coefficient vectors in $\{-1,-1/2,0,1/2,1\}^4$.
		In every shifted box an integral circulation with the prescribed ceiling exists, and every such choice satisfies \eqref{eq:root-loss}.
		For all $92$ signed simple circuit traversals, counting each starting vertex and orientation, we start at $\ones+(-C)_+$.
		We check nonnegativity, the retained unit on $st$, and equality of the two states obtained by the walk replacements.
		
		\item For Lemma~\ref{lem:profiles}, write $P_1$ for the logarithmic bound
		on the first failure probability and $P_2=e^{-\theta a}/(\theta B)$
		for the bound on the second. With $x=\beta/(\beta-z_*)$, rational
		upper bounds are
		\[
		\begin{array}{c|c|cc}
			&x&P_1\ \text{at most}&P_2\ \text{at most}\\ \hline
			\text{Prefix}&175/31&0.451051610&0.512659712\\
			\text{Suffix}&45/13&0.426076549&0.562196185
		\end{array}
		\]
		For $t\ge0$, Taylor's formula with remainder gives
		$e^{-t}\le\sum_{k=0}^{48}(-t)^k/k!$.
		For $y=1-1/x\in(0,1)$ use
		\[
		\log x\le \sum_{k=1}^{180}\frac{y^k}{k}+
		\frac{y^{181}}{181(1-y)} .
		\]
		The last term bounds the tail by a geometric series. Substitution and
		rounding upward to nine decimal places give the entries above.
		The row sums are $0.963711322$ and $0.988272734$.
		The losses $4.32,4.48,5.99$ and Table~\ref{tab:root} use exact arithmetic.
		
		\item We construct the acyclic graphs of Section~\ref{sub:root-lower} for $m=2,3$ with two-edge connectors.
		The respective counts of balanced choices, vertices, edges and rank are $(96,600,900,16)$ and $(14{,}580,116{,}688,189{,}618,36)$.
		In each nonsingleton mask we verify that the $2m$ prescribed alternatives have disjoint interiors.
		Hence these paths and the direct edge are the only choices.
		We check the private rows, the incidences of each shared edge and the equality $g-f=Dz$.
		For the enlarged instances in~\eqref{eq:hidden-rank}, we verify the null vector and exhibit $15$ and $35$ pivots modulo $101$, respectively.
		For $m=2$, we also construct the enlarged graph, check its $100$ retained and $2{,}400$ discarded edges and verify the private differences.
		The obstruction to a zigzag follows from the proof.
		
		\item For the local estimates in Section~\ref{sec:grouped}, we take all nonincreasing lists of length $1\le q\le8$ with entries in
		$\{0,1/8,\ldots,1\}$, allowing one as a limiting fraction.
		We check the loss at the original edge and the sum of discarded fractions for the ordinary rounding and both exchange rules where applicable.
		All $24{,}309$ lists satisfy the estimates.
		The checks include $3{,}063$ cases allowing an extra selection at an integral sum and $9{,}601$ ties at the cutoff.
		\item For Theorem~\ref{th:matching}, we enumerate all nonempty lists and conflict graphs on one to three branches with one to three destinations. In all $2{,}709$ feasible cases out of $3{,}097$, every matchable destination set lies in the image of some proper coloring.
		For Theorem~\ref{th:repair-dp}, we test $350$ grouped packing instances (seed $310015$) with and without label restrictions and with and without injectivity. The factored polynomial and enumeration agree at every repair size in all $1{,}400$ tests, counting retained labelings separately.
		The two cycle identities in Theorem~\ref{th:integral}, part~1, pass $2{,}400$ scalar checks for catalyst values $1$ to $50$.
		For Corollary~\ref{cor:arrow-complexity}, we generate $160$ pairs of rational $3\times3$ arrays (seed $811$). Projected colors and direct propagation of scaling ratios agree for all $1{,}080$ row and column permutations preserving support and the sets of scalable rows and columns.
		\item For Theorem~\ref{th:size-bound}, we compute first-crossing probabilities for five independent row losses $p-r\gamma-\operatorname{Bernoulli}(p)$, choosing $p\in\{1/4,1/2,3/4\}$ and $r\in\{1,2\}$ at each step. We take $16\gamma\in\{1,2,4,8,16,24\}$ and $u\in\{1/2,1,2\}$. All $139{,}968$ ordered cases satisfy the bound $e^{-8\gamma u}$, using its degree-$121$ Taylor lower bound. In $45{,}307$ cases the crossing probability is positive.
		
		\Needspace{12\baselineskip}
		\item For the construction in Theorem~\ref{th:catalyst-dag}, take four disjoint directed two-cycles. Each forward edge can add the cycles of its out-neighbors in a chosen acyclic dependency graph. At selected indices an extra parallel edge permits reversible unit substitutions. A positive value at such an index can be reduced temporarily to one and restored.
		For each of the $64$ subsets of forward arrows in a fixed order and $16$ choices of these indices, start with equal mass $a_i\in\{0,1,2,3\}$ on both edges of pair $i$ and empty parallel edges.
		In order compute $b_i=\gcd(g_j:j\to i)$, using zero for an empty set, and $g_i=\gcd(a_i,b_i)$, replacing positive $g_i$ by one at selected indices. Record $g_i$ and $a_i\bmod b_i$, using $a_i$ itself at $b_i=0$. The resulting partition agrees with connectivity by the elementary additions and their reverses in the box $0\le a_i\le6$ on all $262{,}144$ starting states across the families.
		Separately, $1{,}400$ lifted closed walks (seed $3029$) check nonnegative excess, the final increment and dependence only on earlier choices, including $11{,}674$ skipped reverse moves.
		
		\item For Theorem~\ref{th:stable-paths}, enumerate all subsets of the eight nonempty nontautological clauses on two variables with at most two distinct literals. After subdivision, disjoint routing agrees with satisfiability in all $256$ cases, including $95$ positive cases.
		We also check the layer estimate on all $153$ probability triples with denominator $16$ and the shared-edge inequality on $3{,}888$ ordered pairs with a common strict majority.
		For Proposition~\ref{prop:flag-cost}, greedy selection agrees with exhaustive search on $1{,}000$ nested quota instances (seed $2026$). Exact elimination and direct evaluation verify the examples following Propositions~\ref{prop:rank-one} and~\ref{prop:flag-cost}.
		
		\item We check the two-route inequality of Proposition~\ref{prop:stable-opening} on the $11^3$ triples of tenths in $[0,1]^3$. We compare the recurrence of Proposition~\ref{prop:route-test} with exhaustive column choices in $60$ three-stage matrix families, and verify the block rank identity of Proposition~\ref{prop:rank-one} in $80$ families (seed $29$).
		For Theorem~\ref{th:general-budget}(2), the local scores and subset recursion agree with exhaustive search over independent replacement sets and legal labels on $200$ small rational instances (seed $9048$), including $159$ feasible cases. These tests use at most five intermediate paths and three destinations, with and without pairwise conflicts.
	\end{enumerate}
	
	\endgroup
	
	\clearpage
	\phantomsection

\end{document}